\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,mathtools,amssymb,graphicx}
\usepackage[margin=31mm,headheight=14pt]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newsavebox{\formulabox}
\newcommand{\fitformula}[1]{%
  \sbox{\formulabox}{$\displaystyle #1$}%
  \ifdim\wd\formulabox>.86\linewidth
    \resizebox{.86\linewidth}{!}{\usebox{\formulabox}}%
  \else
    \usebox{\formulabox}%
  \fi}
\title[Potential plt reduction of threefolds]{Potential plt reduction and Galois representations of threefolds with trivial canonical bundle}
\date{29 December 2026}
\hypersetup{pdftitle={Potential plt reduction and Galois representations of threefolds with trivial canonical bundle},pdfsubject={Arithmetic geometry}}
\begin{document}

\begin{abstract}
Let $X$ be a smooth projective geometrically integral threefold with trivial canonical bundle over a $p$-adic field, $p>5$. We ask when finite inertia on $H^3$ forces a purely log terminal model with geometrically integral special fibre and trivial relative canonical bundle after a finite extension. Starting with a split projective strictly semistable model, we assume a relative minimal model program preserving a reduced dlt fibre. We determine the dimension of the final dual complex from coherent cohomology of the original strata and the quotients of Weil weights zero and one on $H^3$. In particular, potential plt reduction is equivalent to $N_\ell^2=0$ together with surjectivity of the alternating restriction on $H^2(\mathcal O)$ from components to double surfaces. If a Frobenius eigenvalue on $H^3$ has slope below one and weight $w$, the dimension is $3-w$.

For infinite geometric fundamental group we prove the finite-inertia implication under the model hypotheses on $X$ and, when needed, on an intermediate cover of degree two. The covering argument uses weight--monodromy for curves and surfaces. For finite geometric fundamental group the implication remains open. Assuming the middle monodromy isomorphism when several components minimize the order of a volume form, we express the remaining question as a strict inequality between Betti numbers and stratum counts. A failure would give a chain whose normalized double surfaces have a common supersingular K3 or abelian surface as minimal resolution. In the K3 case we obtain integral bounds involving the Artin invariant.
\end{abstract}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}

\subsection{The reduction problem}

Let $K$ be a finite extension of $\mathbf Q_p$, with valuation ring $R$ and residue field $k$. Let $X/K$ be a smooth projective geometrically integral threefold with $\omega_X\simeq\mathcal O_X$. Write $V_\ell=H^3_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_\ell)$, where $\ell\ne p$. What does finiteness of the image of inertia on $V_\ell$ imply about integral models of $X$?

For an abelian variety the Néron--Ogg--Shafarevich criterion, in the form proved by Serre and Tate [\hyperlink{refST}{ST}], answers the analogous question using $H^1$. For a K3 surface admitting a Kulikov model after finite extension, the nilpotency index on $H^2$ distinguishes the three Kulikov types. The projective model with rational double points and its simultaneous resolution play different roles [\hyperlink{refLM}{LM}, \hyperlink{refCLL}{CLL}]. For threefolds the difficulty arises already over a field of semistable reduction. Chmiel and Oczko [\hyperlink{refCO}{CO}], using the degeneration of Cynk and van Straten [\hyperlink{refCS}{CS}], give a threefold with unramified $V_\ell$ which has no smooth proper model over any finite extension.

To see why one should allow singularities, fix a volume form on $X$. On a reduced semistable fibre it has an order at each irreducible component. We scale it so that the least order is zero. In the relative program (M) of Section 2.2 exactly the positive-order components are contracted. If just one component attains the minimum, its image can acquire singularities. We ask whether arithmetic information forces this minimum to be unique.

We say that $X$ has \textbf{potential plt reduction} if, after a finite extension, it admits a normal flat projective model with geometrically integral special fibre, trivial relative canonical bundle and purely log terminal pair consisting of the model and its special fibre. We shall consider the following implication for $p>5$.
\[
\hypertarget{eqQ}{}\fitformula{\#\operatorname{im}(I_K\longrightarrow\operatorname{GL}(V_\ell))<\infty\quad\Longrightarrow\quad X\text{ has potential plt reduction}.}\tag{Q}
\]
The double octic of [\hyperlink{refCO}{CO}] does admit such a model, as we show in Section 11. The converse of \hyperlink{eqQ}{(Q)} fails. A single ordinary double point on an otherwise smooth quintic can contribute a nonzero vanishing cycle, even though the special fibre is integral and the pair is plt. We compute the rank of monodromy in this example in Appendix C. The general implication \hyperlink{eqQ}{(Q)} at a fixed prime remains open in this paper.

The comparison with the two classical criteria has a precise scope. In Section 18 we prove that potential plt reduction of an abelian threefold is equivalent to potential good reduction, even without assuming a relative minimal model program. For K3 surfaces we obtain the same equivalence with good reduction in algebraic spaces in Section 19. An additional model hypothesis enters when one starts with the representation on $H^2$. In the threefold case the main result separates the contribution of monodromy from one coherent restriction map. This distinction explains why replacing smoothness by the plt condition resolves the double octic example while leaving a new question about chains of surfaces.

\medskip\noindent\textbf{Relation with earlier results.} Three descriptions of a degeneration enter the problem. The weight function of Musta\c{t}\u{a} and Nicaise [\hyperlink{refMN}{MN}, Theorem 4.5.5] selects the faces where a volume form has minimum weight on a normal crossings model. Section 6 identifies the incidence relations among these faces with those on the final fibre of our relative program. In the case of maximal monodromy, Chiarellotto and Lazda [\hyperlink{refCL16}{CL16}, Theorem 11.5] determine the combinatorial type under their Calabi--Yau and logarithmic canonical bundle hypotheses. Our question focuses on the opposite end, where $N_\ell^2=0$ and the minimum can still have dimension one.

The cohomology of the double surfaces plays a second role in weight--monodromy. Ito [\hyperlink{refItoWM}{ItoWM}, Theorem 1.2] uses the Hodge index theorem under a hypothesis on the divisor classes of the components. In a model with no triple curves we can separate the rank of the restriction on these divisor classes from its rank on rational cohomology. This yields bounds on monodromy even if the two ranks differ. A third rank, that of restriction on coherent cohomology, decides whether the minimum is a point once $N_\ell^2=0$. The three maps will be compared on the same special fibre in Section 17.

\subsection{The dimension and Frobenius criteria}

Assume $p>5$. Work over a field $K$ on which a split projective strictly semistable model $\mathcal A$ of $X$ is given. We assume the relative program \hyperlink{eqM}{(M)} of Section 2.2 for this model. The optional semistable modification input in \hyperlink{thm2.2}{Lemma 2.2} concerns only the choice of an initial model after finite extension. We continue to write $K$ for the working field.

Write $r_X=h^1(X,\mathcal O_X)=h^2(X,\mathcal O_X)$, where the equality follows from Serre duality. The main theorems allow arbitrary $r_X$. We call $X$ a \emph{strict Calabi--Yau threefold} when $r_X=0$. We use this additional hypothesis explicitly for the geometry of chains and the integral bounds.

Let $F_k$ be the final special fibre and $F$ its base change to $\bar k$. Put
\[
\fitformula{d=\dim\Delta(F)}
\]
for the dimension of its dual complex. Thus $d$ is one less than the largest number of distinct components meeting at a point. Potential reduction in these statements is relative to the working field $K$.

Two of our invariants are computed on the original regular model. Let $A=\coprod A_i$ be the disjoint union of the irreducible components of its geometric special fibre, and $B=\coprod_{i<j}(A_i\cap A_j)$ the disjoint union of its double surfaces. Order the components once and for all. Put
\[
\hypertarget{eq1}{}\fitformula{\begin{aligned}g&=\sum_i\dim H^0(A_i,\omega_{A_i}),\\ P&=\operatorname{coker}\!\left[H^2(A,\mathcal O_A)\xrightarrow{\rho_0}H^2(B,\mathcal O_B)\right].\end{aligned}}\tag{1}
\]
The $(i,j)$-entry of $\rho_0$ is the difference of the two restrictions. Write $s$ for the number of components of least order of a volume form. The remaining two invariants are computed on the generic fibre. They are the dimensions of $G_0$ and $G_1$, where $G_j=\operatorname{Gr}^W_j V_\ell$ denotes the quotient of Weil weight $j$.

\begin{theorem}[the dimension formula]\hypertarget{thm1.1}{}\label{thm:1.1}
Under the hypotheses of Section 1.2, one has
\[
\fitformula{\left(\mathbf1_{d=0},\mathbf1_{d=1},\mathbf1_{d=2},\mathbf1_{d=3}\right)=\left(g,\dim_{\bar k}P,\tfrac12\dim_{\mathbf Q_\ell}G_1,\dim_{\mathbf Q_\ell}G_0\right).}
\]

\end{theorem}

There is a useful way of reading the formula from a single eigenvalue. Put $q=\#k$, fix a place above $p$ of the algebraic numbers and normalize slopes by $s_q(\alpha)=v_p(\alpha)/v_p(q)$. Let $\mathcal R_{<1}$ be the multiset of roots of geometric Frobenius on $V_\ell$ of slope strictly less than one. Write $h$ for its cardinality, with multiplicities.

\begin{theorem}[the Frobenius criterion]\hypertarget{thm1.2}{}\label{thm:1.2}
Under the same hypotheses, if $h>0$, all elements of $\mathcal R_{<1}$ have slope $1-1/h$ and the same Weil weight $w$. One has
\[
\hypertarget{eqI}{}\fitformula{d=3-w.}\tag{I}
\]

For $h>0$, potential plt reduction is equivalent to $w=3$. If $h=0$, then $d$ is either zero or one, and $d=0$ if and only if $\rho_0$ is surjective.
\end{theorem}

In particular $d$ is independent of the choice of semistable model and of the program, even if the fields on which they are defined differ.

Here is how the two theorems interact. Let $t$ be the largest integer with $N_\ell^t\ne0$ on $H^3$, taking $t=0$ for trivial monodromy. The last column below applies only when $h>0$.
\[
\fitformula{\begin{array}{c|c|c|c}
 d & \text{nonzero entry of the dimension formula} & t & w\ (h>0) \\ \hline
 0 & g=1 & 0\ \text{or}\ 1 & 3\\
 1 & \dim P=1 & 0\ \text{or}\ 1 & 2\\
 2 & \dim G_1=2 & 2 & 1\\
 3 & \dim G_0=1 & 3 & 0
\end{array}}
\]
The third column records constraints. In particular the entry $t=0$ for $d=1$ describes precisely the possibility at issue in \hyperlink{eqQ}{(Q)}. The first two columns and the weight column follow from Theorems 1.1 and 1.2. The constraint on $t$ uses the two outer monodromy isomorphisms in Appendix B. No existence assertion about this combination is intended.

For the $p$-adic realization put $D=D_{\mathrm{st}}(V_p)$ and $K_0=W(k)[1/p]$. We will identify $D_{<1}$ with the rational Witt vector cohomology of $F_k$ in degree three. With its induced filtration this subspace corresponds to a crystalline subrepresentation of $V_p$ of dimension $h$ (\hyperlink{thm8.2}{Proposition 8.2}).

Write $N_\ell$ for the logarithm of the unipotent part of inertia. The two outer monodromy isomorphisms in degree three suffice to give the following consequence of the dimension formula (\hyperlink{thm8.8}{Corollary 8.8}).
\[
\hypertarget{eqII}{}\fitformula{X\text{ has potential plt reduction}\quad\Longleftrightarrow\quad N_\ell^2=0\ \text{ and }\ P=0.}\tag{II}
\]
Surjectivity in \hyperlink{eq1}{(1)} is a geometric condition. No reconstruction of $\rho_0$ from a rational representation is implicit in \hyperlink{eqII}{(II)}.

\subsection{The case of finite inertia}

If inertia has finite image, then $N_\ell=0$. To conclude that the whole of $V_\ell$ is pure of weight three, one needs to know that the map $N_\ell:G_4\to G_2(-1)$ is an isomorphism. We denote purity of weight three by (W) and state it explicitly whenever it is used.

\begin{theorem}\hypertarget{thm1.3}{}\label{thm:1.3}
Under the hypotheses of Section 1.2 and (W), put $V_\ell^2=H^2_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_\ell)$ and define
\[
\fitformula{\varepsilon_X=r_X-L(V_\ell^2)+h_W^{0,3}(A)-g.}
\]
Then
\[
\hypertarget{eq2}{}\fitformula{\dim P=1-g=\mathbf1_{\{s>1\}}=T^{0,2}(B)-T^{0,2}(A)+\varepsilon_X.}\tag{2}
\]
For a strict Calabi--Yau threefold $\varepsilon_X=0$.
\end{theorem}

Here $L$ counts slopes $\lambda<1$ with weight $1-\lambda$, including multiplicities. The Hodge--Witt number $h_W^{0,3}$ and the domino number $T^{0,2}$ are recalled in Section 4. In particular (W) makes potential plt reduction equivalent to surjectivity of $\rho_0$. The correction in \hyperlink{eq2}{(2)} concerns only the expression in domino numbers.

Without purity, a one-dimensional dual complex can be a path or a cycle. Under (W), hard Lefschetz excludes the second possibility even for irregular threefolds.

\begin{theorem}\hypertarget{thm1.4}{}\label{thm:1.4}
Assume the hypotheses of Section 1.2 and (W). If $P\ne0$, the dual complex of the final fibre is a path with at least one edge. The minimal resolutions of its normalized double surfaces are mutually isomorphic to a single K3 surface or a single abelian surface. If in addition $r_X=0$, this surface is supersingular.

\end{theorem}

Thus a failure of \hyperlink{eqQ}{(Q)} in the setting of Section 1.2, assuming the middle monodromy isomorphism, would have to satisfy
\[
\hypertarget{eqIII}{}\fitformula{h=0,\qquad \dim P=1,\qquad G_3=V_\ell.}\tag{III}
\]
In particular, the possible failure occurs where the eigenvalue required by \hyperlink{eqI}{(I)} is unavailable. Even for a single double surface the passage from rational surjectivity to coherent surjectivity is delicate. Sections 9 and 10 give integral conditions under which such a failure can be excluded.

There is also a consequence when monodromy is nonzero. A double surface contributing an eigenvalue of slope less than one must, by conjugation, contribute another of slope greater than one. A vanishing cycle at an ordinary double point behaves differently.

\begin{corollary}\hypertarget{thm1.5}{}\label{thm:1.5}
Assume the hypotheses of Section 1.2 and suppose $h>0$. If $d=1$, then $\dim G_2\ge 2h$. If in addition the middle monodromy map is an isomorphism, then $\operatorname{rank}N_\ell\ge 2h$ in this case. Consequently, under this isomorphism, $h>0$, $N_\ell^2=0$ and $\operatorname{rank}N_\ell<2h$ imply potential plt reduction.

\end{corollary}

We prove the corollary in Section 8.6. In particular, in the presence of a low slope and the middle isomorphism, a single Jordan block of length two with all other blocks trivial cannot be accounted for by a one-dimensional dual complex.

\begin{theorem}[finite inertia and the geometric fundamental group]\hypertarget{thm1.6}{}\label{thm:1.6}
Let $p>5$ and suppose $\pi_1^{\mathrm{\acute et}}(X_{\bar K})$ is infinite. Assume that the model hypotheses of Section 1.2 can be arranged after finite extension for $X$ and, in the product-cover case, for the intermediate cover of degree at most two in Section 20. Then finite inertia on $V_\ell$ implies potential plt reduction. This includes all $r_X>0$. There is no bound on the absolute ramification index.
\end{theorem}

The two model hypotheses may be realized over independently chosen finite extensions. Their comparison in Section~20 requires no further run of (M). For $r_X>0$ the hypothesis on the intermediate cover may be omitted, as explained at the end of Section 20. The abelian-cover case needs no such hypothesis by Theorem 12.1.

In the product-cover case the character on the elliptic differential has order at most two. Taking the quotient by its kernel gives a threefold of positive irregularity whose third cohomology is pure by the covering argument and weight--monodromy for curves and surfaces. On its semistable model, hard Lefschetz and unipotence give unramified $H^1$. Purity in degrees one and two then gives surjectivity of the signed restriction on $H^1$ from the resolved components to the double surfaces of the final fibre (Lemma~20.1). If that fibre were a path with $m\ge1$ edges, the Albanese map would force the double surfaces to be abelian and the irregularity to equal one. After quotienting by the common Albanese contribution, the target would have dimension $2m$. The ends would contribute zero and the interior components at most $2(m-1)$, a contradiction. The last step descends the unique minimum of the volume form through the cover of degree at most two.

\begin{theorem}[the K3 obstruction]\hypertarget{thm1.7}{}\label{thm:1.7}
Assume Section 1.2, $r_X=0$, purity (W) and $P\ne0$. Suppose the common minimal double surface is a supersingular K3 surface of Artin invariant $\sigma$. Put $J=\dim H^2_{\log\mathrm{dR}}(Y/\bar k^{\log})-b_2(X)$ on the original geometric fibre $Y$. If there are no triple curves, or their signed divisor degree matrix has full row rank modulo $p$, then $J\ge\sigma$. If there are no quadruple points, then $J\ge\sigma-1$. For either bound $J\ge b$, condition \hyperlink{eqP1}{(P1)} implies
\[
 e\ge p^{\max(0,b-\tau_2-\tau_3)}-1,
 \qquad \tau_i=\dim_{\mathbf F_p}H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Z_p)[p].
\]
Here $e$ is measured on the field of the given strictly semistable model.
\end{theorem}

Theorem 1.7 is proved in Section 21. At the boundary $e=p^r-1$, with $r=J-\tau_2-\tau_3>0$ and (P1), Section 10.4 also determines the rank of absolute log Frobenius on third log de Rham cohomology. Section 22 gives a different obstruction, using the polarization, for certain gluings along a product of elliptic curves.

\medskip\noindent\textbf{Two other ways to test finite inertia.} There is a uniform result for families defined over a number field. For a fixed smooth projective family as in \hyperlink{thm14.1}{Theorem 14.1}, finitely many residue characteristics may be excluded so that finite inertia implies potential plt reduction with a bound on the extension degree depending only on the family. The construction uses a compactification of the parameter space and a comparison with a complex degeneration. It does not require (M) or the middle monodromy isomorphism. At a fixed prime this argument gives no conclusion if that prime was excluded. The example in \hyperlink{thm13.1}{Theorem 13.1} shows that residue characteristic two requires particular care.

For a strict threefold the remaining issue has a numerical formulation on any given model as in Section 1.2. Write $n_j$ for the number of connected geometric $j$-fold intersections, counted separately for each set of components. Section 23 identifies
\[
\hypertarget{eqdelta}{}\fitformula{\delta=b_2(X)-b_2(A)+b_2(B)+n_2-2n_3+n_4=\dim G_2.}\tag{IV}
\]
If $P\ne0$ and $\delta=0$, the model would give a counterexample to \hyperlink{eqQ}{(Q)} at every auxiliary prime. The converse at a single prime needs only the restricted monodromy input below. In the absence of triple curves, \hyperlink{thm8.11}{Proposition 8.11} bounds the possible discrepancy between $\delta$ and the actual rank of $N_\ell$.

\subsection{Which inputs are needed?}

The dimension formula and \hyperlink{eqII}{(II)} start with a marked strictly semistable model and the contractions in (M). Neither assertion requires the middle weight--monodromy map. Lemma 2.2 identifies the optional input for obtaining the starting model. The model hypothesis is kept separate from the resolution assumptions in the arithmetic minimal model program.

To deduce purity in the unresolved case we isolate one additional input, denoted by (WM$_{\ge2}$). On the given strictly semistable model, if at least two components minimize the order of a volume form, the map $N_\ell:G_4\to G_2(-1)$ is an isomorphism. This is the multiple-minimum case of the fixed-model theorem in [\hyperlink{refWM}{WM}]. We treat that result as an external input wherever it is invoked. In particular, this application does not require the divisor Tate input used in the single-minimum branch of that manuscript. Indeed a unique minimum already gives the desired model by Lemma 3.2. Otherwise finite inertia kills $N_\ell$, the outer maps of Appendix B remove weights zero, one, five and six, and (WM$_{\ge2}$) removes weights two and four. This proves (W) in the only case still requiring it. Throughout, (W) on its own denotes purity, without any assertion about the source of that purity.

There are two distinct tests in the presence of a small slope. Under (W) every such root has weight three, so Theorem 1.2 gives $d=0$. Under $N_\ell^2=0$ alone the weight can be two. Example~\ref{abx:cycle} realizes the latter possibility and computes $P$ directly. In particular the existence of a small slope alone cannot replace the coherent condition in \hyperlink{eqII}{(II)}.

\subsection{Outline of the proof}

Normalize a volume form to have minimum order zero. The strata cut out entirely by components of order zero survive every negative step. Conversely, the discrepancy formula shows that the generic point of each final stratum comes from such an intersection. A unique minimum accounts for the first entry of the dimension formula. If the minimum components meet in pairs but never in triples, the induced forms have regular and opposite residues on the double surfaces. They give a nonzero functional on $P$. In Section 6 we prove the converse and uniqueness up to a scalar. This argument also applies when the graph has a cycle.

The other two entries come from $H^3$. In Section 8 we isolate this degree in the alternating Frobenius trace formula. The main extra case is $r_X=1$. Restriction to a surface fibre of the Albanese map identifies the nondivisorial parts of degree two. Weak admissibility in degree three then bounds the total contribution of the slopes below one. Rational Witt cohomology carries these slopes through the program and locates their weights on the final fibre.

When triple curves occur without quadruple points, their normalizations have genus one. The two sections on a ruled double surface identify the corresponding elliptic cohomology groups. A calculation with the signs of the residues shows that transport around a loop acts trivially. When four components meet, iterated residues supply a nonzero integral three-cycle. These two constructions distinguish dimensions two and three.

Sections 4 and 5 give a complementary calculation in coherent cohomology. In the strict case it controls the restriction map on quotients by obstructions to lifting infinitesimal line bundles. Section 7 analyzes chains of double surfaces. Sections 9 and 10 compare integral obstructions with bounds from ramification. Sections 11--13 study specialization and finite étale covers. Sections 14--16 treat bounded families by comparing inertia with complex monodromy. Section 17 returns to the restriction maps for a supersingular K3 double surface. Sections 18 and 19 prove the comparison with abelian threefolds and K3 surfaces. Sections 20--22 prove the finite-inertia and integral results. Section 23 formulates the smoothing question and proves \hyperlink{eqdelta}{(IV)}. Appendix A compares toric rank, Kulikov type and the dimension formula. Appendix B treats the outer monodromy maps. Appendix C computes the vanishing cycle of a nodal quintic.

\section{Preliminaries}

\subsection{Models over a discrete valuation ring}

We use the notation of Section 1. Choose a uniformizer $\pi$ of $R$ and write $q=p^f$ for the cardinality of $k$. A model is flat and proper over $R$ and comes with an identification of its generic fibre with $X$. After a finite extension $L/K$ the marking is transported to $X_L$. A vertical birational map is an isomorphism on the marked generic fibre. An alteration may replace the function field by a larger one. In the latter case a separate argument is needed to recover a model of $X_L$.

A strictly semistable model is regular, flat and proper over $R$, with reduced simple normal crossings special fibre. Locally in the étale topology the equation is $x_1\cdots x_r=\pi$. We pass to a finite unramified extension to split the strata when necessary. Split means that the geometric components of all intersections are defined over the residue field. All component counts are geometric. Cohomology without an indicated coefficient ring is geometric étale cohomology with coefficients in $\mathbf Q_\ell$, for a fixed $\ell\ne p$. We use geometric Frobenius.

The dual complex is taken on the geometric special fibre. Its vertices are irreducible components. A connected stratum of the normalized intersection of $a+1$ different components gives an $a$-cell, with incidences induced by forgetting an index. We retain separate cells when the same set of vertices occurs more than once. On the final dlt model we use the strata of the reduced boundary in \hyperlink{eqM}{(M)}. This convention agrees with the usual complex for a simple normal crossings divisor. Only the dimension and certain cohomology groups of this complex enter the argument.

For a pair $(Z,B)$ with $K_Z+B$ rationally Cartier we normalize the log discrepancy of a prime on a normal birational model $f:Z'\to Z$ by
\[
\fitformula{A(E;Z,B)=1+\operatorname{ord}_E\bigl(K_{Z'}-f^*(K_Z+B)\bigr).}
\]
Compatible choices of canonical divisors are understood. The comparison is made at the discrete valuation ring of $E$ and is unchanged on passing to a higher model. In a plt pair the exceptional primes have positive log discrepancy. A reduced boundary component itself has log discrepancy zero. In the dlt case an intersection of boundary branches may also give a centre of log discrepancy zero. This distinction is why the lower strata of the final model matter.

For instance, in the chart $xy=\pi$ the exceptional divisor of the blowup of $(x,y)$ has log discrepancy $1+1-2=0$ for the pair with reduced fibre. This accounts for the distinction between dlt and plt even on a regular total space.

\begin{definition}\hypertarget{thm2.1}{}\label{thm:2.1}
A plt model is a normal flat projective model $\mathcal Z$ with geometrically integral special fibre $Y=\operatorname{div}(\pi)$ such that $(\mathcal Z,Y)$ is purely log terminal and $K_{\mathcal Z/R}$ is Cartier and linearly trivial. Potential plt reduction means existence over some finite extension. We do not require factoriality in this definition. Smooth reduction refers to a smooth proper model. These two questions will be treated separately.

\end{definition}

A smooth projective model with geometrically connected fibres is a plt model. Indeed a generic volume form has vertical divisor a multiple of the whole fibre. Rescaling makes that divisor zero.

\begin{lemma}[semistable modification]\hypertarget{thm2.2}{}\label{thm:2.2}
Let $X$ be smooth and projective over a finite extension $K$ of $\mathbf Q_p$. Assuming the semistable modification statement [\hyperlink{refSS}{SS}, Theorem A], one obtains a finite extension $L/K$ and a split projective strictly semistable model of $X_L$ with its given generic fibre.

\end{lemma}

\begin{proof}

Fix a closed immersion in projective space and let $\mathcal B$ be the schematic closure of $X$ in $\mathbf P^n_R$. On each affine chart its coordinate ring injects into its localization at $\pi$. It is thus torsion free over the discrete valuation ring and hence flat. The scheme $\mathcal B$ is separated and of finite type, and its entire generic fibre is smooth.

Apply [\hyperlink{refSS}{SS}, Theorem A and (1.1)] to $\mathcal B/R$. Completeness identifies the discrete valuation ring furnished by that theorem with the valuation ring $R'$ of a finite extension of $K$. The modification is the ordinary blowup of an ideal on $\mathcal B_{R'}$ which is the unit ideal on the generic fibre. It is projective, and the blowup morphism identifies its generic fibre with the original base change of $X$. Each point of the special fibre has a Zariski open neighbourhood admitting an étale map to a chart
\[
\fitformula{\operatorname{Spec} R'[z_0,\ldots,z_n]/(z_0\cdots z_r-\pi').}
\]
Here the number of variables is determined by the relative dimension on the chart. This gives a regular total space and a reduced strict normal crossings divisor. The finitely many geometric components of the intersections descend to one finite residue extension. The corresponding unramified extension preserves the charts and the marking, as required.

\end{proof}

\textbf{Scope of the semistable input.} Theorem A of [\hyperlink{refSS}{SS}] and Theorem D of [\hyperlink{refRO}{RO}, Section 2.2.3] both state the modification used in Lemma 2.2. The authors of the announcement [\hyperlink{refRA}{RA}] report that the anonymous Lean development compiled and caution that the accompanying expositions were generated automatically. We take the precise statement above as a hypothesis when choosing an initial model. An alteration alone would leave us with orders of forms on a different function field. The arguments beginning with a given strictly semistable model require no such existence statement.

\subsection{The relative program}

Write $\mathcal X_0=\mathcal A$. For a model $\mathcal X_i$ write $F_i$ for the reduced special fibre. A divisorial step contracts a prime divisor. A flipping step has the form
\[
\fitformula{\mathcal X_i\xrightarrow{\ u_i\ }Z_i\xleftarrow{\ u_i^+\ }\mathcal X_{i+1},}
\]
where both morphisms are small, that is, they contract no divisor. On the left $K_{\mathcal X_i/R}+F_i$ is relatively anti-ample, and on the right $K_{\mathcal X_{i+1}/R}+F_{i+1}$ is relatively ample. These signs will enter twice, first in comparing orders of forms and later in a relative vanishing argument.

\medskip\noindent\hypertarget{eqM}{}\textbf{Hypothesis (M).} Starting from the chosen split model we have a finite sequence
\[
\fitformula{\mathcal A=\mathcal X_0\dashrightarrow\mathcal X_1\dashrightarrow\cdots\dashrightarrow\mathcal X_m=\mathcal Z}\tag{M}
\]
of vertical $(K_{\mathcal X_i/R}+F_i)$-negative extremal divisorial contractions and flips, ending with $K_{\mathcal Z/R}+F_m$ relatively nef. At each stage the special fibre is reduced. The models are normal and projective, the pairs are $\mathbf Q$-factorial dlt, the generic fibre stays marked and no divisors are extracted. Each contraction has a normal target and relative Picard number one, also on the flipped side. The log canonical divisor is relatively ample on the flipped side.

We require these properties on the split model used for the argument, with the geometric strata and adjunction of [\hyperlink{refHW}{HW}, Lemmas 2.1--2.2 and Section 2]. In particular the strata have simple normal crossings generic points. Iterated adjunction on their normalizations gives dlt pairs whose integral boundaries label the next strata. The vertical components used in the program are individually $\mathbf Q$-Cartier. We make no inference from arithmetic to geometric $\mathbf Q$-factoriality. For a component $T$ with normalization $\nu:T^\nu\to T$, adjunction takes the form
\[
\fitformula{(K_{\mathcal X_i/R}+F_i)|_{T^\nu}\sim_{\mathbf Q} K_{T^\nu}+\operatorname{Diff}_{T^\nu}(F_i-T).}
\]
The different records the boundary and the failure of ordinary smooth adjunction. Its coefficient-one part records the adjacent branches. At a simple crossing this is the usual residue construction.

\textbf{The four-dimensional input.} The scheme $\mathcal A$ has dimension four. The pair $(\mathcal A,F_0)$ is regular with simple normal crossings boundary of coefficient one, hence is $\mathbf Q$-factorial dlt with standard coefficients. Its boundary contains the whole special fibre and
\[
\fitformula{\kappa(K_{\mathcal A/R}+F_0\,/\,R)=\kappa(K_X)=0.}
\]
The residue field is perfect of characteristic $p>5$. Thus, subject to its resolution hypothesis, [\hyperlink{refHW}{HW}, Theorem 5.1] gives a terminating relative minimal model program. That hypothesis concerns log resolutions of every log pair birational to the total space, obtained by blowups along the non-snc locus. Lemma 2.2 concerns a single model after extension of the base field. We keep the existence of the marked sequence with the geometric properties in (M) explicit. The relative dimension two result of [\hyperlink{refTY}{TY}, Theorem 5.12] will enter only in the comparison with K3 surfaces in Section 19.

\medskip\noindent\textbf{The signs on a negative ray.} Triviality of the generic canonical bundle gives more information about each step. Consider any intermediate marked $\mathbf Q$-factorial dlt model $\mathcal V$ with reduced fibre $E=\sum_j E_j$. Choose a volume form $\Omega$ on the generic fibre. Its divisor on $\mathcal V$ has no horizontal part. Since $E=\operatorname{div}(\pi)$, multiplying $\Omega$ by a power of $\pi$ gives
\[
\fitformula{K_{\mathcal V/R}+E\sim\sum_j a_j E_j,\qquad a_j\geq 0,\qquad \min_j a_j=0.}
\]
For a nonzero class $\gamma$ on a negative extremal ray over $R$ we therefore have
\[
\fitformula{\sum_j a_j(E_j\cdot\gamma)<0,\qquad \sum_j E_j\cdot\gamma=0.}
\]
Some $E_u$ with $a_u>0$ has negative intersection with $\gamma$, and a distinct $E_v$ has positive intersection. In particular every curve in the ray lies in $E_u$, since a positive Cartier multiple of $E_u$ is effective. A small extremal contraction of relative Picard number one in this situation satisfies [\hyperlink{refHW}{HW}, Theorem 4.3] with $S=E_u$ and $A=E_v$. This gives the flip directly. The case of a ray orthogonal to every fibre component in [\hyperlink{refHW}{HW}, Claim 5.5] cannot arise here.

For a sequence of these vertical steps, both exceptional loci of every flip lie in the respective reduced boundaries. Special termination [\hyperlink{refHW}{HW}, Theorem 2.14] rules out an infinite tail of such flips. Divisorial contractions can occur only finitely often because each removes a fibre component and no step extracts one. The sign argument applies as soon as a negative ray is given. It also explains why a model with constant orders already has nef log canonical divisor.

\subsection{The residue sequence for a pair of components}

Consider a regular smoothing whose special fibre is the transverse union of two smooth threefolds $Y_1,Y_2$ along a smooth connected surface $S$. Two restriction maps will matter. On coherent cohomology the question is which regular two-forms on $S$ occur as opposite residues of three-forms on the two components. On rational étale cohomology the image of the difference of restrictions controls monodromy, as we shall see in Section 8.7. For the first question work over $\bar k$. For $i=1,2$ consider
\[
\fitformula{0\longrightarrow\omega_{Y_i}\longrightarrow\omega_{Y_i}(S)\xrightarrow{\operatorname{res}_i}\omega_S\longrightarrow0.}
\]
Let $\partial_i:H^0(S,\omega_S)\to H^1(Y_i,\omega_{Y_i})$ be the connecting homomorphism. Under Serre duality it is the transpose of restriction $H^2(Y_i,\mathcal O_{Y_i})\to H^2(S,\mathcal O_S)$. Indeed, applying duality to the quotient of $\mathcal O_{Y_i}$ by the ideal of $S$ gives this residue sequence, with the shift by one accounted for by the codimension of $S$. Thus
\[
\fitformula{P^\vee=\ker\!\left[H^0(S,\omega_S)\xrightarrow{(\partial_1,-\partial_2)}H^1(Y_1,\omega_{Y_1})\oplus H^1(Y_2,\omega_{Y_2})\right].}
\]
To lift $\eta$ in this kernel we choose sections with residues $\eta$ and $-\eta$ respectively. The ambiguity in the choice is a pair of regular three-forms. The signs can also be seen directly. In relative differentials on the generic fibre of $xy=\pi$ one has $d\log x=-d\log y$.

If $\omega_{\mathcal A/R}$ is trivial, restriction of a generator gives generators of the two log canonical bundles. On a K3 double surface the resulting residue spans $H^0(S,\omega_S)$, of dimension one. Consequently the coherent restriction map is zero in that case. Whether the rational restriction map can nevertheless have rank $22$ is the question in Section 17. For several components the residue on a double surface might a priori have poles along the triple curves. The dual of \hyperlink{eq1}{(1)} singles out the regular residues. Section 6 explains why these suffice.

\subsection{Weights, inertia and slopes}

Write $q=|k|$ and let $\Phi$ be a lift of geometric Frobenius, so $\Phi$ acts on $\mathbf Q_\ell(-1)$ by $q$. Grothendieck's local monodromy theorem [\hyperlink{refST}{ST}, Appendix] gives an open subgroup $I'$ of inertia and a nilpotent operator for which
\[
\fitformula{\rho_\ell(\sigma)=\exp\bigl(t_\ell(\sigma)N_\ell\bigr)\quad(\sigma\in I'),\qquad \Phi N_\ell\Phi^{-1}=q^{-1}N_\ell.}
\]
Here the second equality uses the Weil action and the first uses a compatible choice of tame character. We omit the Tate twist on $N_\ell$ when discussing its rank. If inertia has finite image, its unipotent part is finite and hence trivial in characteristic zero. The tame character has open image, so taking logarithms gives $N_\ell=0$. Conversely, zero monodromy kills $I'$. This proves the equivalence used in \hyperlink{eqQ}{(Q)} without a purity assertion. Finite inertia need not be trivial on the original field.

The filtration $W$ records the complex sizes of Frobenius eigenvalues. The monodromy filtration centred at three is characterized by the conditions that $N$ lower it by two and that $N^i$ identify its levels $3+i$ and $3-i$ up to twist. The spectral sequence \hyperlink{eq6}{(6)} constructs the former filtration. Its degeneration alone does not identify the two filtrations. The comparison in degree three requires three maps
\[
\fitformula{N^i:G_{3+i}\longrightarrow G_{3-i}(-i),\qquad i=1,2,3.}
\]
The two maps with $i=2,3$ follow from the classical argument of [\hyperlink{refRZ}{RZ}] and [\hyperlink{refItoWM}{ItoWM}, Section 4], recalled in Appendix B. For $i=1$ the intersection pairing on surfaces intervenes, as the calculation of \hyperlink{thm8.9}{Proposition 8.9} will illustrate.

\medskip\noindent \textbf{Hypothesis (W).} The only nonzero weight quotient of $V_\ell$ is $G_3$.

In particular (W) implies $N_\ell=0$. For the reverse implication the two outer isomorphisms remove weights $0,1,5,6$ and leave weights $2,3,4$. The middle isomorphism then removes weights two and four.

The size and valuation of an eigenvalue answer different questions. For an algebraic eigenvalue $\alpha$, weight $j$ means that every complex absolute value is $q^{j/2}$. Slope means the number $v_p(\alpha)/v_p(q)$ at a chosen place above $p$. For example $q$ has weight two and slope one. Multiplication by $q$ adds two to weight and one to slope. All uses of the slope of a root in an $\ell$-adic representation are numerical, after fixing compatible embeddings of algebraic numbers.

A further finite extension does not change the normalized slopes or the weights over a semistable field. Its residue degree raises the Frobenius roots and $q$ to the same power. Its ramification index multiplies the logarithm of tame inertia by a nonzero scalar in compatible coordinates. By contrast, the absolute ramification index $e$ in Section 10 must be computed over the field carrying the integral model. A numerical inequality on the original field cannot be substituted there after a ramified extension.

The geometric strata used in adjunction, in residue computations and in the closed-cover sequences are taken after splitting. Whenever we replace $k$ by a larger finite field in a calculation with a fixed model, the objects being compared are its base changes. The negative program is used over its specified field. In particular we do not have to restart it on a normalization of an arbitrary ramified pullback.

\subsection{The part of slope less than one}

For a semistable representation $V_p=H^3_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_p)$ the module $D=D_{\mathrm{st}}(V_p)$ is a finite dimensional $K_0$-vector space equipped with a Frobenius $\varphi$, a monodromy operator, and a decreasing filtration on $D_K=D\otimes_{K_0}K$. Frobenius is semilinear for the Witt vector Frobenius of $K_0$ and $\Phi=\varphi^f$ is linear. The normalization above gives the Newton slopes of $D$ when applied to the roots of this linear operator. The relation $N\varphi=p\varphi N$ lowers slopes by one.

For a subspace $D'$ stable under $\varphi$ and $N$, give $D'_K$ the induced filtration and put
\[
\fitformula{t_N(D')=\frac{v_p(\det(\Phi|D'))}{f},\qquad t_H(D')=\sum_i i\,\dim_K\operatorname{gr}^i(D'_K).}
\]
The first number is integral. In a basis, if $\varphi$ is represented by a matrix followed by the Witt Frobenius, the determinant of $\Phi$ is the norm of the determinant of that matrix. Weak admissibility gives $t_H(D')\le t_N(D')$, with equality for $D$. In the present degree $\operatorname{gr}^0 D_K$ is $H^3(X,\mathcal O_X)$, which is one-dimensional by duality. Consequently $t_H(D')\ge\dim D'-1$. It is this loss of at most one which makes the slope bound in Section 8 effective.

For a proper $k$-scheme $T$ let $W_m\mathcal O_T$ be the sheaf of length $m$ Witt vectors. Write $\mathcal W_T=W\mathcal O_T[1/p]$, using the inverse limit for truncation. For $T$ smooth and proper the rational de Rham--Witt comparison identifies $H^i(T,\mathcal W_T)$ with the part of crystalline cohomology of slope less than one. The comparison with rigid cohomology of [\hyperlink{refBBE}{BBE}] permits singular $T$. In particular the low slopes of a proper union can be computed by a closed cover.

For a semistable model the comparison of [\hyperlink{refBER}{BER}, (2.1.5), (2.1.7)] identifies the part of slope less than one on the generic side with rational Witt cohomology of the special fibre. The final dlt model need no longer be strictly semistable. Section 8 applies the comparison on the initial regular model and proves a separate invariance statement for the birational steps.

\section{The divisor of a volume form}

The components of a semistable fibre need not all have the same standing. Blowing up a smooth centre of codimension two in the smooth locus of the special fibre introduces a new component, and the order of a volume form on the new component exceeds its order on the old one by one. We shall use the order to distinguish the components which persist on passing to a minimal model. The converse question, whether a component can cease to be minimal after a ramified extension, will be important for potential reduction.

\subsection{Vertical divisors and the minimum}

Choose a generator $\Omega$ of $\omega_X$. Since $X$ is proper and geometrically integral, a second choice differs from the first by an element of $K^\times$. Regarding $\Omega$ as a rational section of the relative dualizing sheaf, write
\[
\hypertarget{eq3}{}\fitformula{\operatorname{div}_{\mathcal A}(\Omega)=\sum_i\nu_i A_i,\qquad m=\min_i\nu_i,\qquad s=\#\{i:\nu_i=m\}.}\tag{3}
\]
Here and below we use the same letters for the split components and their geometric fibres. Multiplication by $\pi^c$ adds $c$ to every order in \hyperlink{eq3}{(3)}. More generally it adds $bc$ to the order at a vertical prime of multiplicity $b$, hence $c$ to the weight $(1+\operatorname{ord}(\Omega))/b$ of [\hyperlink{refMN}{MN}]. The use of the unweighted minimum in \hyperlink{eq3}{(3)} is justified by the reducedness of the fibre.

We record the local meaning of this convention. Complete the parameters in $x_1\cdots x_r=\pi$ by $z_1,\ldots,z_{4-r}$. Up to sign a generator of the relative dualizing sheaf is
\[
\fitformula{\theta=d\log x_1\wedge\cdots\wedge d\log x_{r-1}\wedge dz_1\wedge\cdots\wedge dz_{4-r}.}
\]
Indeed, hypersurface adjunction divides the wedge with $dx_r$ omitted by $\partial(x_1\cdots x_r-\pi)/\partial x_r=x_1\cdots x_{r-1}$. This also explains why a different omission changes only the sign. If the local branches are numbered $1,\ldots,r$, then $\Omega=u\prod_j x_j^{\nu_j}\theta$ with $u$ a unit. To see that $u$ is a unit it suffices to take the divisor of the quotient on the regular chart.

\begin{lemma}\hypertarget{thm3.1}{}\label{thm:3.1}
The components of the initial fibre which survive on the final model $\mathcal Z$ are precisely those of order $m$. Its special fibre $F$ is reduced, the divisor $K_{\mathcal Z/R}$ is Cartier and linearly trivial, and $\mathcal Z$ is terminal.

\end{lemma}

\begin{proof}

On any model in the sequence, the valuations of its vertical primes already occur on $\mathcal A$. In particular they have value one on $\pi$. The model is integral and dominates the trait, hence is flat. By normality it satisfies $S_2$, and its Cartier special fibre satisfies $S_1$. The latter is reduced at its generic points and therefore reduced everywhere.

Put $\Omega_0=\pi^{-m}\Omega$. Its divisor on each successive model is the transform of the effective divisor
\[
\fitformula{D=\sum_i(\nu_i-m)A_i.}
\]
As the reduced special fibre is principal, this transform represents the class of the log canonical divisor over the trait. Suppose a component of coefficient zero were contracted. On a general positive-dimensional fibre of its contraction one could choose a complete curve through a point outside the support of the transform of $D$. A positive Cartier multiple of the transform restricts to an effective divisor on the curve, contradicting negativity. A flip preserves the generic points of divisors. Thus all the minimum components survive.

Write the final transform as $\sum_i d_iF_i$ and let $H$ be relatively ample. Nefness and $\sum_j F_j=\operatorname{div}(\pi)$ give
\[
\hypertarget{eq4}{}\fitformula{0\le D\cdot F_i\cdot H^2=\sum_{j\ne i}(d_j-d_i)(F_j\cdot F_i\cdot H^2).}\tag{4}
\]
The intersection number in parentheses is positive if the components meet, and zero otherwise. Indeed, a positive Cartier multiple of $F_j$ cuts out an effective Cartier divisor on $F_i$ whenever they meet. We can make this computation over the splitting field of (M), before passing to geometric components. At a vertex where $d_i$ is maximal, every summand on the right of \hyperlink{eq4}{(4)} is nonpositive. Equality forces the same maximum at every neighbour. The fibre is geometrically connected by Stein factorization, since $X$ is geometrically connected and the base is a normal trait. The coefficients are therefore constant. At least one of them is zero. In particular $\Omega_0$ trivializes the relative canonical sheaf as a rank-one reflexive sheaf, proving the Cartier assertion as well.

Finally let $E$ be a vertical exceptional divisor over $\mathcal Z$. Then
\[
\fitformula{A(E;\mathcal Z,0)=A(E;\mathcal Z,F)+\operatorname{ord}_E(\pi).}
\]
If the first term on the right is positive, the sum exceeds one. Otherwise its centre is a log canonical stratum of the dlt pair. An exceptional valuation cannot be centred at the generic point of a divisor on a normal scheme. At the generic point of the stratum there are consequently at least two branches of $F$, each of positive order at $E$. Again the sum exceeds one. Horizontal exceptional divisors are treated on the smooth generic fibre.

\end{proof}

\subsection{Regular forms on the components}

We shall use a simple observation about top differentials over the perfect residue field. Let $T$ be a normal projective variety birational to a smooth proper variety $V$. A regular top form on $V$ defines a rational form on $T$ without divisorial poles. In fact the birational map $T\dashrightarrow V$ is defined at the generic point of every divisor by the valuative criterion of properness. At that point $T$ is smooth, so the assertion follows by pulling back ordinary differentials. No factorization of the birational map into blowups is required.

\begin{lemma}\hypertarget{thm3.2}{}\label{thm:3.2}
For the sequence (M), $g=\mathbf1_{\{s=1\}}$. If $s=1$, the final pair is plt and its special fibre is normal, Gorenstein and canonical, with trivial dualizing sheaf.

\end{lemma}

\begin{proof}

Put $S_{ij}=(A_i\cap A_j)_{\mathrm{red}}$, with all connected components included. Adjunction on the original regular model gives
\[
\hypertarget{eq5}{}\fitformula{K_{A_i}\sim\sum_{j\ne i}(\nu_j-\nu_i-1)S_{ij}.}\tag{5}
\]
Indeed the coefficient of $A_i|_{A_i}$ in $(K_{\mathcal A/R}+A_i)|_{A_i}$ is $\nu_i+1$, and $A_i|_{A_i}\sim-\sum_{j\ne i}S_{ij}$. In particular a unique minimum carries a nonzero regular three-form. A neighbour of order exactly $m+1$ contributes no zero to the divisor in \hyperlink{eq5}{(5)}, a point we shall use in Section 11.

Conversely, suppose that $A_i$ carries a nonzero regular three-form $\eta$. As long as this component is present, let $T$ be the normalization of its transform and $\Delta_T$ its different. The preceding observation gives
\[
\fitformula{(K+F)|_T\sim_{\mathbf Q}\operatorname{div}_T(\eta)+\Delta_T\ge0.}
\]
Here restriction includes pullback to the normalization. If the component were contracted, the map from $T$ to its image would have positive-dimensional general fibre. Cutting such a fibre by hyperplanes through a general point off the displayed divisor gives a curve of nonnegative degree against the restricted class. Its image is a curve since normalization is finite. This contradicts negativity. Hence the component survives, and the displayed effective divisor is rationally linearly trivial on the final $T$ by \hyperlink{thm3.1}{Lemma 3.1}. It must be zero. If there were another surviving component, connectedness and adjunction would give a boundary divisor of coefficient one on this $T$. We conclude that $s=1$.

It remains to compute the dimension in that case. A dlt pair with a single reduced boundary component here is plt, since there is no higher intersection stratum on its simple normal crossings locus. The special fibre is normal by the complete DVR case of [\hyperlink{refHW}{HW}, Lemma 6.3], applied to our projective fourfold over the complete trait. Adjunction gives klt singularities on the fibre. There is no divisorial different, since the fibre is normal and Cartier and the total space is regular at its codimension-one points. Indeed a local ring modulo the nonzerodivisor $\pi$ is regular there, which implies regularity of the local ring itself. By [\hyperlink{refABL}{ABL}, Corollary 1.3] the fibre has rational singularities and is Cohen--Macaulay. Lifting across $\pi$ shows that the total space is Cohen--Macaulay along the fibre. \hyperlink{thm3.1}{Lemma 3.1} and Cartier adjunction now give $\omega_F\simeq\mathcal O_F$. Since $K_F$ is Cartier, the discrepancies of this klt variety are integral, so $F$ is canonical. The top forms on the original minimum inject into $H^0(F,\omega_F)$ by the same codimension-one argument. This last space has dimension one, and \hyperlink{eq5}{(5)} supplies the opposite inequality.

\end{proof}

\subsection{A ramified extension}

We next compare the original semistable model with a plt model over a different trait. This direction of the comparison does not require (M).

\begin{lemma}\hypertarget{thm3.3}{}\label{thm:3.3}
If $X$ has a plt model after a finite extension of $K$, then $s=1$ on $\mathcal A$.

\end{lemma}

\begin{proof}

Let $L/K$ be such an extension, $t$ a uniformizer of $L$, and $e$ the ramification index. Write $\mathcal Z'$ for the plt model, $Y$ for its geometrically integral special fibre, and $c=\operatorname{ord}_Y(\Omega)$. All orders over $L$ are relative to $\mathcal O_L$. On $\mathcal Z'$ the divisor of $\Omega$ equals $cY$, as there is no horizontal contribution. The discrepancy calculation of \hyperlink{thm3.1}{Lemma 3.1} applies to this plt pair.

The base change of the smooth locus along each original component supplies a divisorial valuation $v_i$ on $L(X)$ with $v_i(t)=1$. Its order on $\Omega$ is $e\nu_i$ by smooth base change for differentials. If $v_i$ differs from the valuation of $Y$, it is exceptional over $\mathcal Z'$ and terminality gives
\[
\fitformula{e\nu_i-c=A(v_i;\mathcal Z',0)-1>0.}
\]
For the valuation of $Y$ the difference is zero. Thus $c\le em$, and equality for an individual minimum can hold only at $Y$.

For the opposite inequality, take the centre of the valuation of $Y$ on $\mathcal A$. Work in the chart of Section 3.1 at this centre, making an étale localization of the valuation ring if necessary. The base change of $\mathcal A$ need not be regular at the centre. All computations take place in the valuation ring at the generic point of $Y$, where $\mathcal Z'$ is smooth over $\mathcal O_L$ by geometric reducedness and flatness. Write $x_j=t^{b_j}u_j$ with $u_j$ a unit. Then $\sum b_j=e$, and on the generic fibre the pullback of $d\log x_j$ equals $d\log u_j$, since $t$ belongs to the base field. These latter differentials and the differentials of the $z_i$ are regular at the valuation. The expression for $\Omega$ therefore gives
\[
\fitformula{c\ge\sum_{j=1}^r b_j\nu_j\ge em.}
\]
Every original minimum would consequently give the valuation of $Y$. The valuations $v_i$ have distinct centres on $\mathcal A$ for distinct $i$, proving uniqueness.

\end{proof}

Combining the three lemmas, we obtain potential plt reduction precisely when $s=1$, or equivalently $g=1$. In that event the terminal model furnished by the given program already has plt reduction over its working field.

\section{The first three rows of the weight spectral sequence}

Let $Y$ be the geometric special fibre of $\mathcal A$. We shall compute $\chi(\mathcal O_Y)$ by summing over the strata of $Y$. The same strata occur in the weight spectral sequence, some of them with Tate twists. In the first three rows every twisted summand has slope at least one. This observation will allow us to express the first terms of the Euler characteristic in terms of the low weights of the generic fibre. There remains an integral correction, which we shall compute by means of the slope spectral sequence.

\subsection{The low weights of the generic fibre}

Write $Y^{(a)}$ for the disjoint union of the $a$-fold intersections of the components of $Y$. We use the abbreviations
\[
\fitformula{A=Y^{(1)},\qquad B=Y^{(2)},\qquad C=Y^{(3)},\qquad D=Y^{(4)}.}
\]
In this calculation $D$ denotes a finite union of points. Put $n_a=\#\pi_0(Y^{(a)})$, counting the connected components of each intersection separately. If $T$ is a disjoint union of smooth projective varieties, put $q(T)=b_1(T)/2$. We use $q$ without an argument for the cardinality of the residue field.

The weight spectral sequence of Rapoport and Zink [\hyperlink{refRZ}{RZ}, Satz 2.10] takes the form
\[
\hypertarget{eq6}{}\fitformula{E_1^{i,j}=\bigoplus_{u\ge\max(0,-i)} H^{j-2u}(Y^{(i+2u+1)})(-u)\ \Longrightarrow\ H^{i+j}(X_{\bar K}).}\tag{6}
\]
Here $H^j$ without coefficients means geometric étale cohomology with coefficients in $\mathbf Q_\ell$, for $\ell\ne p$. The first differential is a signed sum of restrictions and Gysin maps. On a summand with $u=0$ only the restrictions occur. Each summand on row $j$ is pure of weight $j$ by [\hyperlink{refDe}{De}]. For $r\ge2$ the differential $d_r$ changes the weight by $1-r$, so it vanishes. In particular $G_j=E_2^{3-j,j}$. This argument does not identify the weight filtration with the monodromy filtration.

\textbf{The strict case.} For the remainder of this subsection assume $r_X=0$. This assumption enters the following row counts, but neither the spectral sequence nor the definition of $L$ below requires it. We recall why the abutment has so few terms off the middle degree. The vanishing of $H^1(X,\mathcal O_X)$ implies $H^1(X_{\bar K})=0$. Moreover, $H^2(X,\mathcal O_X)=0$, so the degree-two Betti cohomology of a complex realization has type $(1,1)$. By the Lefschetz theorem on classes of type $(1,1)$ it is generated over $\mathbf Q$ by Chern classes of line bundles. Comparison gives the corresponding assertion for $H^2(X_{\bar K})$. In making this argument one can descend $X$ to a finitely generated field of characteristic zero and use invariance of the geometric Néron--Severi group under extensions of algebraically closed fields. Finitely many line bundles suffice, and they are all defined over a finite extension of $K$. Thus the roots on $H^2(X_{\bar K})$ are $q$ times roots of unity. In particular they have weight two and slope one. Poincaré duality gives the corresponding assertions in degrees four and five.

The row $j=0$ is the complex
\[
\fitformula{H^0(A)\longrightarrow H^0(B)\longrightarrow H^0(C)\longrightarrow H^0(D)}
\]
in columns zero to three. Its cohomology in column zero consists of the constants, and its cohomology in columns one and two vanishes by the preceding paragraph. The last cohomology group is $G_0$. For $j=1$ the complex ends one term earlier,
\[
\fitformula{H^1(A)\longrightarrow H^1(B)\longrightarrow H^1(C).}
\]
The first two cohomology groups vanish and the last one is $G_1$. Taking Euler characteristics gives
\[
\fitformula{\begin{aligned} n_1-n_2+n_3-n_4&=1-\dim G_0,\\ q(A)-q(B)+q(C)&=\tfrac12\dim G_1. \end{aligned}}
\]
The factor $1/2$ in the second equality will enter again through the dimension of the reduced Picard variety.

For the next row we use a weighted count of Frobenius roots. Fix a place above $p$ on the field of algebraic numbers. To a root $\alpha$ assign the slope $\lambda=v_p(\alpha)/v_p(q)$. For a Frobenius module $V$ with algebraic roots define
\[
\fitformula{L(V)=\sum_{\lambda<1}(1-\lambda)\operatorname{mult}_V(\lambda).}
\]
We count roots with algebraic multiplicity. After extending coefficients, taking the sum of the generalized eigenspaces for the selected roots is exact by primary decomposition. In particular $L$ is additive in exact sequences. There is no semisimplicity assumption here.

In row two, columns $-1$ through $2$, the complex is
\[
\fitformula{\begin{aligned} H^0(B)(-1)&\longrightarrow H^2(A)\oplus H^0(C)(-1)\\ &\longrightarrow H^2(B)\oplus H^0(D)(-1)\longrightarrow H^2(C). \end{aligned}}
\]
The twists on the degree-zero summands give slope one, as does the top cohomology of every curve in $C$. After selecting slopes less than one, the only map left is the difference of the two restrictions from $H^2(A)$ to $H^2(B)$. Its kernel would contribute to $H^2(X_{\bar K})$ in slope less than one, hence vanishes. Its cokernel is precisely the part of $G_2$ of slope less than one. We obtain
\[
\fitformula{L(H^2(B))-L(H^2(A))=L(G_2).}
\]
These three calculations use only the strictly semistable model and the strict Calabi--Yau hypotheses.

\subsection{The first column of the Hodge--Witt numbers}

For a smooth projective stratum $T$, write $m^{0,j}(T)=L(H^j(T))$. The theorem of Katz and Messing [\hyperlink{refKM}{KM}] identifies the characteristic polynomial used here with the one on rational crystalline cohomology, so that $m^{0,j}$ is the first slope number in degree $j$. The denominator of a slope in lowest terms divides the dimension of its isoclinic summand. Consequently each distinct slope less than one contributes a positive integer to $m^{0,j}$. For instance, a slope $1-1/h$ of multiplicity $h$ contributes one, independently of $h$.

We recall the integral invariant that accompanies $m^{0,j}$. On the first page of the slope spectral sequence for $T$, consider the differential
\[
\fitformula{d:M=H^j(T,W\mathcal O_T)\longrightarrow H^j(T,W\Omega^1_T).}
\]
Write $V$ for Verschiebung and let
\[
\fitformula{Z_\infty=\{x\in M\mid d(V^a x)=0\text{ for all }a\ge0\},\qquad \overline M=M/Z_\infty.}
\]
The source of the domino associated with $d$ is $\overline M$. The domino number is
\[
\fitformula{T^{0,j}(T)=\dim_{\bar k}\bigl(\overline M/V\overline M\bigr),}
\]
with cohomology here taken on the geometric stratum. Indeed $Z_\infty$ is the largest $V$-stable submodule of $\ker d$. The quotient in this dimension formula is killed by $p$, since $p=VF$ on $M$, and is finite dimensional by the structure theory of the slope spectral sequence [\hyperlink{refJo}{Jo}, Sections 2.8--2.13 and 2.23]. In particular the correction takes account of all the iterates of Verschiebung.

In the first column, Crew's formula [\hyperlink{refCr}{Cr}, Theorem 4 and the following remark] and Ekedahl's formulas [\hyperlink{refEk}{Ek}, IV, 3.1--3.3] [\hyperlink{refJo}{Jo}, Sections 2.22--2.26] give
\[
\hypertarget{eq7}{}\fitformula{\begin{gathered} \chi(\mathcal O_T)=\sum_j(-1)^j h_W^{0,j}(T),\qquad h_W^{0,1}(T)=q(T),\\ h_W^{0,j}(T)=m^{0,j}(T)+T^{0,j}(T),\qquad 0\le h_W^{0,j}(T)\le h^j(T,\mathcal O_T). \end{gathered}}\tag{7}
\]
To see the simplification in this column, the other two domino terms in the general formula for $h_W^{i,j}$ have first indices $i-1$ and $i-2$, hence vanish for $i=0$. In dimension $n$, domino duality pairs $T^{0,1}$ with $T^{n-2,n+1}=0$. The slopes in degree one are in $[0,1]$ and occur in pairs $\lambda,1-\lambda$, by the description in terms of the Picard variety. Their contribution is $b_1(T)/2$. Also $h_W^{0,0}(T)$ is the number of connected components. We extend all these formulas additively to disjoint unions.

\subsection{The contribution of the three-dimensional components}

\begin{lemma}\hypertarget{thm4.1}{}\label{thm:4.1}
For the starting model in (M) with $r_X=0$, $h_W^{0,3}(A)=g$.

\end{lemma}

\begin{proof}

By \hyperlink{eq7}{(7)} and Serre duality we have
\[
\fitformula{0\le h_W^{0,3}(A_i)\le h^0(A_i,\omega_{A_i}).}
\]
\hyperlink{thm3.2}{Lemma 3.2} reduces the question to the unique minimum $A_0$ when $s=1$. In this case its birational transform is the entire final geometric special fibre $F$. By that lemma $F$ is normal with rational singularities. We shall use
\[
\fitformula{\chi(\mathcal O_{A_0})=\chi(\mathcal O_F),\qquad b_1(A_0)=b_1(F).}
\]
We explain both comparisons since they will also be used for individual components in Section 7.

Let $S$ be a normal projective threefold with rational singularities, and let $f:\widetilde S\to S$ be a projective resolution with $Rf_*\mathcal O_{\widetilde S}=\mathcal O_S$. This immediately gives equality of the two Euler characteristics. To compare Picard schemes, let $R'$ be a local Artin $\bar k$-algebra with residue field $\bar k$ and maximal ideal $\mathfrak m$. On a constant thickening of $S$, the reduction map on units is split by pullback from $S$. Its kernel $1+\mathfrak m\mathcal O_{S_{R'}}$ is filtered by the powers of $\mathfrak m$, with successive quotients
\[
\fitformula{(\mathfrak m^a/\mathfrak m^{a+1})\otimes_{\bar k}\mathcal O_S,\qquad a\ge1.}
\]
The same description holds for $\widetilde S$. Pullback is an isomorphism on cohomology for each of the displayed quotients, hence also for the kernels of reduction on units. Taking first cohomology identifies the two formal Picard functors at the origin. Thus the completed local rings at the identities have equal Krull dimension. This is the dimension of the reduced identity component on each side. For a normal projective variety that component is an abelian variety, of dimension $b_1/2$ by the Kummer sequence. The use of Krull dimension here allows the Picard scheme to be nonreduced.

It remains to compare two smooth projective birational representatives. Equality of their coherent Euler characteristics follows from [\hyperlink{refCR}{CR}, Theorem 1], applied over the ground field with the closure of the graph as a common proper birational correspondence. For $H^1$, the birational map is defined away from a closed subset of codimension at least two by properness of the target. Purity identifies first cohomology with that of this domain of definition. The pullbacks for the two inverse rational maps are then inverse, as is seen by restriction to the common dense open. Indeed restriction on $H^1$ of a smooth integral variety to a dense open is injective. This proves both comparisons.

In our situation $\chi(\mathcal O_F)=\chi(\mathcal O_X)=0$ by flatness and Serre duality. The geometric special fibre is reduced and connected, so specialization is surjective on fundamental groups [\hyperlink{refSP}{SP}, Tag 0BUQ, Lemma 58.30.1]. Hence $H^1(F)$ injects into $H^1(X_{\bar K})=0$. Applying \hyperlink{eq7}{(7)} to $A_0$ gives
\[
\hypertarget{eq8}{}\fitformula{h_W^{0,3}(A_0)=1+h_W^{0,2}(A_0)\ge1.}\tag{8}
\]
The upper bound is $h^0(A_0,\omega_{A_0})=1$, which proves the assertion.

\end{proof}

\subsection{The numerical identity}

\begin{proposition}\hypertarget{thm4.2}{}\label{thm:4.2}
Assume $r_X=0$. Put $d_W=T^{0,2}(B)-T^{0,2}(A)$. Then
\[
\hypertarget{eq9}{}\fitformula{\mathbf1_{\{s>1\}}=\dim G_0+\tfrac12\dim G_1+L(G_2)+d_W.}\tag{9}
\]

\end{proposition}

\begin{proof}
On the reduced simple normal crossings fibre the alternating restriction complex
\[
\fitformula{0\longrightarrow\mathcal O_Y\longrightarrow\mathcal O_A\longrightarrow\mathcal O_B\longrightarrow\mathcal O_C\longrightarrow\mathcal O_D\longrightarrow0}
\]
is exact, where the sheaves on the strata are pushed forward to $Y$. Exactness is local. In a completed normal crossings chart one can separate the monomials in the local coordinates. A monomial surviving on $Y$ occurs on the faces of the simplex spanned by the components on which it survives. The corresponding augmented simplex complex is exact.

Taking Euler characteristics and using flatness gives
\[
\fitformula{0=\chi(\mathcal O_Y)=\chi(\mathcal O_A)-\chi(\mathcal O_B)+\chi(\mathcal O_C)-n_4.}
\]
By \hyperlink{eq7}{(7)} and \hyperlink{thm4.1}{Lemma 4.1} this becomes
\[
\fitformula{\begin{aligned}0={}&(n_1-n_2+n_3-n_4)-\bigl(q(A)-q(B)+q(C)\bigr)\\ &+m^{0,2}(A)-m^{0,2}(B)-d_W-g. \end{aligned}}
\]
The three row calculations of Section 4.1 now give
\[
\fitformula{0=1-\dim G_0-\tfrac12\dim G_1-L(G_2)-d_W-g.}
\]
By \hyperlink{thm3.2}{Lemma 3.2} the difference $1-g$ is $\mathbf1_{\{s>1\}}$.

\end{proof}

Under (W) the three terms involving the $G_j$ in \hyperlink{eq9}{(9)} vanish. Thus we have computed the domino difference in the strict case. For the general formula it is useful to keep all cohomological degrees in the calculation.

\medskip\noindent\textbf{The alternating identity for arbitrary irregularity.} Let $V_\ell^i=H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_\ell)$ and retain $d_W=T^{0,2}(B)-T^{0,2}(A)$. Then
\[
\hypertarget{eq9a}{}\fitformula{0=1-r_X+L(V_\ell^2)-L(V_\ell^3)-d_W-T^{0,3}(A).}\tag{9a}
\]
Indeed $\chi(\mathcal O_X)=0$ by Serre duality even when $r_X>0$. Apply \hyperlink{eq7}{(7)} to the alternating restriction resolution of the special fibre used above. In \hyperlink{eq6}{(6)} each twisted summand has slopes at least one. The untwisted summand $H^b(Y^{(a+1)})$ occurs with sign $(-1)^{a+b}$, exactly the sign in the resolution. Hard Lefschetz excludes all slopes below one above the middle degree of a stratum. In particular no term of total degree greater than three contributes. Additivity of $L$ therefore identifies the alternating sum of slope numbers with $\sum_{i=0}^3(-1)^i L(V_\ell^i)$. The three domino terms left by \hyperlink{eq7}{(7)} are $T^{0,2}(A)-T^{0,2}(B)-T^{0,3}(A)$.

For completeness, $L(V_\ell^1)=r_X$. After finite extension the Albanese variety has split semistable reduction. In its Raynaud description [\hyperlink{refRay}{Ray}], toric rank $t$ contributes $t$ roots of slope zero and $t$ of slope one to first cohomology. The good abelian part contributes $r_X-t$ to $L$ by polarization. Normalized slopes are unchanged by the extension. This proves \hyperlink{eq9a}{(9a)} without either coherent vanishing.

\section{Infinitesimal line bundles and the restriction map}

The numerical applications of this section are for $r_X=0$. The construction of the obstruction spaces works for any smooth projective stratum in characteristic $p$. Section 6 returns to arbitrary irregularity.

For a smooth projective variety $T$ over $\bar k$ put
\[
\fitformula{\delta(T)=h^1(T,\mathcal O_T)-q(T).}
\]
The two terms are respectively the tangent dimension and the dimension of the Picard scheme at the identity. The Euler characteristic of $\mathcal O_Y$ involves the former, whereas row one of \hyperlink{eq6}{(6)} measures the latter. For example, when $G_0=G_1=0$, subtracting the first two row identities from the coherent Euler characteristic gives
\[
\fitformula{h^2(B,\mathcal O_B)-h^2(A,\mathcal O_A)=1-g+\delta(B)-\delta(A).}
\]
If all the Picard schemes were smooth, the difference of the two dimensions would already give the desired lower bound for $\dim P$. In general one must also estimate the rank of $\rho_0$. The observation is that each of the defects $\delta(T)$ can be realized inside the very group $H^2(T,\mathcal O_T)$ on which we wish to compute the rank.

\subsection{The obstruction to lifting a jet}

\begin{lemma}\hypertarget{thm5.1}{}\label{thm:5.1}
In a finite diagram of smooth projective varieties over a finite field, the geometric cohomology groups $H^2(T,\mathcal O_T)$ contain subspaces $U(T)$ of dimension $\delta(T)$ preserved by pullback along every arrow. They can be obtained as the images of the obstruction to lifting a line bundle from order $n-1$ to order $n$, for a single sufficiently large power $n$ of $p$.

\end{lemma}

\begin{proof}

After a finite extension, again denoted by $k$, we may suppose that the connected components are geometrically connected and that each has a rational point. All the groups below commute with disjoint unions in the sense of finite products. We work on one component and write $T$ also for its model over $k$.

Put $k_n=k[t]/(t^{n+1})$, $T_n=T\times_k\operatorname{Spec} k_n$, and
\[
\fitformula{L_n(T)=\ker\bigl(\operatorname{Pic}(T_n)\longrightarrow\operatorname{Pic}(T)\bigr).}
\]
Thus $L_0(T)=0$. Since $k_n$ is local and $T$ has a rational point, rigidifying line bundles at this point identifies $L_n(T)$ with the group of $k_n$-valued points of the Picard scheme reducing to its identity. We shall use this description only to count the jets. The pullback of a class in $L_n(T)$ is defined without making any choice of points.

For $n\ge1$ the last power of $t$ gives an exact sequence of abelian sheaves on the common underlying space
\[
\fitformula{1\longrightarrow\mathcal O_T\xrightarrow{\,a\mapsto1+t^na\,}\mathcal O_{T_n}^{\times}\longrightarrow\mathcal O_{T_{n-1}}^{\times}\longrightarrow1.}
\]
The first group is written additively. Since $H^0(T_n,\mathcal O_{T_n})=k_n$, the global units lift. Constant line bundles also lift, so restricting the cohomology sequence to the kernels of reduction gives
\[
\hypertarget{eq10}{}\fitformula{0\longrightarrow H^1(T,\mathcal O_T)\longrightarrow L_n(T)\longrightarrow L_{n-1}(T)\xrightarrow{\partial_n} H^2(T,\mathcal O_T).}\tag{10}
\]
In terms of transition functions, lift a cocycle of units on $T_{n-1}$ arbitrarily to units on $T_n$. Its coboundary has the form $1+t^na_{ijk}$. The class of the additive cocycle $(a_{ijk})$ is the obstruction $\partial_n$.

There are two useful substitutions in \hyperlink{eq10}{(10)}. First $t\mapsto ct$, for $c\in k$, multiplies the obstruction by $c^n$. For $n$ a power of $p$ the map $c\mapsto c^n$ is a bijection of $k$, so the additive subgroup $U_n(T)=\operatorname{im}\partial_n$ is a $k$-linear subspace. Second, $t\mapsto t^p$ takes the last extension at $n$ to the last extension at $pn$. It sends $1+t^na$ to $1+t^{pn}a$, leaving the coefficient $a$ unchanged. Hence $U_n(T)\subseteq U_{pn}(T)$. Both constructions commute with pullback.

It remains to determine the dimension at which these subspaces stabilize. By Dieudonné--Cartier [\hyperlink{refSGA3}{SGA3}, Exposé VII B, Theorem 5.2 and Corollary 5.4], applied to the identity component of the Picard scheme with the trivial subgroup, its completed local ring at the origin is isomorphic to
\[
\fitformula{k[[x_1,\ldots,x_b,y_1,\ldots,y_c]]/(y_1^{p^{e_1}},\ldots,y_c^{p^{e_c}}),\qquad e_i\ge1.}
\]
This is an assertion about the completed local ring. We do not need coordinates compatible with the group law. Its Krull dimension is $b=q(T)$, and its embedding dimension is $b+c=h^1(T,\mathcal O_T)$, so $c=\delta(T)$.

A jet sends each $x_i$ to an arbitrary element of $t k_n$. If $y_j$ has image $\sum_{a=1}^n u_a t^a$, then its $p^{e_j}$-th power vanishes precisely when $u_a=0$ for $a\le\lfloor n/p^{e_j}\rfloor$. Writing $a_n=\log_{|k|}|L_n(T)|$, we find
\[
\fitformula{a_n=nb+\sum_{j=1}^c\left(n-\left\lfloor n/p^{e_j}\right\rfloor\right).}
\]
When $n=p^r$ and $r\ge e_j$ for every $j$, the last $c$ summands are unchanged on passing from $n-1$ to $n$. Thus $a_n-a_{n-1}=b$. On the other hand, counting the kernel and cokernel of $L_n(T)\to L_{n-1}(T)$ in \hyperlink{eq10}{(10)} gives
\[
\fitformula{a_n-a_{n-1}=h^1(T,\mathcal O_T)-\dim_k U_n(T).}
\]
We conclude that $\dim_k U_n(T)=\delta(T)$ for all sufficiently large powers of $p$.

Choose $r$ large enough for every object of the diagram and extend the resulting spaces to $\bar k$. They are independent of any further increase of $r$ by the inclusions just proved. Under a further finite extension the old obstruction classes map into the new obstruction space, and the dimension formula gives equality after extension of scalars. This also proves independence of the chosen splitting field. Functoriality follows from \hyperlink{eq10}{(10)}.

\end{proof}

\subsection{The rank calculation}

For $T=A,B$ define
\[
\fitformula{Q(T)=H^2(T,\mathcal O_T)/U(T).}
\]
The maps of interest are the two inclusions of each double surface in the components containing it. By \hyperlink{thm5.1}{Lemma 5.1} their signed differences induce a map $\bar\rho:Q(A)\to Q(B)$. Neither a splitting of the quotient map nor a choice of a splitting of the Picard scheme is involved.

\begin{proposition}\hypertarget{thm5.2}{}\label{thm:5.2}
Under the strict Calabi--Yau and semistability hypotheses, without using (M) or (W), one has
\[
\fitformula{\dim P\ge 1-g-\dim G_0-\tfrac12\dim G_1.}
\]

Equality holds precisely when $\bar\rho$ is injective and $\rho_0(U(A))=U(B)$. In particular, if $G_0=G_1=0$, then $\dim P\ge1-g$.
\end{proposition}

\begin{proof}

In the alternating resolution of Section 4.4 use the ordinary coherent dimensions. We have $h^3(A,\mathcal O_A)=g$ by Serre duality. Curves have smooth Picard schemes, so $\delta(C)=0$. Collecting the terms gives
\[
\fitformula{\begin{aligned}0={}&n_1-n_2+n_3-n_4-\bigl(q(A)-q(B)+q(C)\bigr)\\ &+\bigl(h^2(A,\mathcal O_A)-\delta(A)\bigr)\\ &-\bigl(h^2(B,\mathcal O_B)-\delta(B)\bigr)-g. \end{aligned}}
\]
The first two row calculations of Section 4.1 and \hyperlink{thm5.1}{Lemma 5.1} yield
\[
\hypertarget{eq11}{}\fitformula{\dim Q(B)-\dim Q(A)=1-g-\dim G_0-\tfrac12\dim G_1.}\tag{11}
\]
In particular, when $G_0=G_1=0$, the difference of the two corrected dimensions is $1-g$.

The map from $H^2(B,\mathcal O_B)$ to $Q(B)$ induces a short exact sequence
\[
\fitformula{0\longrightarrow U(B)/(U(B)\cap\operatorname{im}\rho_0)\longrightarrow P\longrightarrow\operatorname{coker}\bar\rho\longrightarrow0.}
\]
Thus the precise difference between $\dim P$ and the right side of \hyperlink{eq11}{(11)} is
\[
\fitformula{\dim\ker\bar\rho+\dim\bigl(U(B)/(U(B)\cap\operatorname{im}\rho_0)\bigr).}
\]
Both terms are nonnegative. If the first vanishes, every preimage under $\rho_0$ of a class in $U(B)$ belongs to $U(A)$. In that case the second term vanishes exactly when $\rho_0(U(A))=U(B)$.

\end{proof}

There is a numerical link with Section 4. \hyperlink{thm4.1}{Lemma 4.1} and \hyperlink{eq7}{(7)} give $\dim Q(T)=h_W^{0,2}(T)$ for $T=A,B$, by comparing the two expressions for $\chi(\mathcal O_T)$. The argument above also provides the map between these quotients. To determine its cokernel we turn to the dual of $\rho_0$ and the geometry of residues.

\section{Residues and the contraction of a component}

Throughout this section $X$ may have arbitrary irregularity. We keep the split model and (M).

Blow up a smooth model along a smooth surface $S$ in its special fibre. The new double locus is $S$, and the exceptional component is a projective line bundle over $S$ with this double locus as a section. A two-form on $S$ can disappear altogether when the blowup is undone. Yet restriction from the exceptional component to $S$ on $H^2(\mathcal O)$ is an isomorphism, so none of these forms contributes to the dual of the cokernel $P$ in \hyperlink{eq1}{(1)}.

The point of working with $P^\vee$ is that its elements satisfy a residue condition on every component. This condition will prevent the contraction of any component on which a nonzero residue occurs.

\subsection{Lifting a system of residues}

Order the components once and for all. For a double surface $S\subset A_i\cap A_j$ with $i<j$, take $\rho_0(a)_S=a_i|_S-a_j|_S$ and put $\epsilon_{iS}=1$, $\epsilon_{jS}=-1$. We work over the geometric residue field.

\begin{lemma}\hypertarget{thm6.1}{}\label{thm:6.1}
An element $\alpha\in P^\vee$ determines regular two-forms $\alpha_S$ on the double surfaces. On each $A_i$ there is a rational three-form $\eta_i$ with simple poles exactly along the incident surfaces $S$ for which $\alpha_S\ne0$, and with residues $\epsilon_{iS}\alpha_S$. The lifts are unique if $g=0$.

\end{lemma}

\begin{proof}

Serre duality identifies $P^\vee$ with the annihilator of $\operatorname{im}\rho_0$ in $\bigoplus_S H^0(S,\omega_S)$. Let $D_i$ be the reduced union of the double surfaces on $A_i$. The adjunction sequence for this Cartier divisor is
\[
\hypertarget{eq12}{}\fitformula{0\longrightarrow\omega_{A_i}\longrightarrow\omega_{A_i}(D_i)\xrightarrow{\operatorname{Res}}\omega_{D_i}\longrightarrow0.}\tag{12}
\]
Although $D_i$ can be reducible, it is Gorenstein. For each of its components $S$ the quotient $\mathcal O_{D_i}\to\mathcal O_S$ induces an inclusion $\omega_S\to\omega_{D_i}$ by finite duality. In normal crossings coordinates a regular form on $S$ is viewed as a logarithmic form whose further residues along intersections with other branches vanish. Denote the induced map on global sections by $\iota_S$.

Put $b_i=\sum_{S\subset D_i}\epsilon_{iS}\iota_S(\alpha_S)$. If $\partial_i$ is the connecting homomorphism of \hyperlink{eq12}{(12)}, then for $a\in H^2(A_i,\mathcal O_{A_i})$,
\[
\fitformula{\langle a,\partial_i b_i\rangle=\sum_{S\subset D_i}\epsilon_{iS}\langle a|_S,\alpha_S\rangle.}
\]
Indeed \hyperlink{eq12}{(12)} is dual to the restriction sequence for $D_i$, and restriction to $D_i$ followed by projection to $S$ is restriction to $S$. The right side vanishes by applying the annihilator condition to the vector supported at $i$ with entry $a$. Thus $b_i$ lifts. The residue at the generic point of $S$ detects whether a section of $\omega_{A_i}(D_i)$ has a pole there. The ambiguity is precisely $H^0(A_i,\omega_{A_i})$. When $b_i=0$ take the zero lift.

\end{proof}

Regularity of the residues at the triple curves is essential to the next assertion. Arbitrary logarithmic poles would admit new polar divisors on blowing up intersections.

\begin{lemma}\hypertarget{thm6.2}{}\label{thm:6.2}
On a normal birational model of $A_i$ the only possible divisorial poles of $\eta_i$ are the valuations of the original polar surfaces.

\end{lemma}

\begin{proof}

Let $E$ be a prime on such a model, with local parameter $t$ at its generic point. The map to $A_i$ is defined there by properness. If the centre of $E$ has codimension one, the two valuation rings coincide. Suppose therefore that the centre has dimension at most one. At its generic point the polar surfaces form a simple normal crossings divisor. There is nothing to prove off this divisor.

Suppose just one polar surface, say $x=0$, contains the centre. Locally write $\eta_i=d\log x\wedge\beta$ with $\beta$ a regular two-form. In the valuation ring $x=t^bu$ with $u$ a unit. The possible pole is simple, and its residue is $b$ times the pullback of $\beta|_{x=0}$. This pullback factors through the function field of the centre, on which the second exterior power of the module of differentials is zero. Thus the pole is absent, also when $p$ divides $b$.

Now suppose $a\ge2$ polar branches contain the centre. Write locally
\[
\fitformula{\eta_i=f\,d\log x_1\wedge\cdots\wedge d\log x_a\wedge dz_1\wedge\cdots\wedge dz_{3-a}}
\]
with $f$ regular. Regularity of the residue on $x_1=0$ implies $f\in(x_1,x_2)$, as is seen at the generic point of the intersection of these two branches. Thus $v_E(f)\ge1$. Each logarithmic differential becomes a regular form plus a scalar multiple of $d\log t$. At most one such factor can occur in a nonzero term of the wedge. Multiplication by $f$ makes the expression regular.

\end{proof}

\subsection{Persistence of the polar divisors}

Fix a nonzero $\alpha\in P^\vee$. Call an edge active if $\alpha_S\ne0$, and a vertex active if it is incident to an active edge. We keep track of the generic points of these strata through the program.

\begin{proposition}\hypertarget{thm6.3}{}\label{thm:6.3}
In the sequence (M) every active component survives, and each step is an isomorphism at the generic point of every active double surface.

\end{proposition}

\begin{proof}

We first recall two facts about a contraction $f:Z\to Z'$ of (M). If $T$ is the normalization of a stratum and $\dim f(T)<\dim T$, then $(K_Z+F)|_T$ cannot be represented by an effective rational divisor. Otherwise on a positive-dimensional general fibre one could choose a complete curve through a point off its support. Its image in $Z$ is a curve by finiteness of normalization. Negativity contradicts the nonnegative degree of the representative on the curve.

For a divisorial contraction the exceptional locus is supported on the contracted prime. Here is a verification in our vertical setting. Let $E$ be a contracted prime and choose a component of the special fibre of $Z'$ containing $f(E)$. Its strict transform $F_j$ is distinct from $E$ and meets the fibre of $f$ over a general point of $f(E)$. This connected fibre also contains points of $E$ off $F_j$. An irreducible component of the fibre therefore meets $F_j$ without being contained in it. Cutting by hyperplanes gives a contracted curve $C$ with $F_j\cdot C>0$. As $\sum_iF_i$ is principal, some $F_i$ has $F_i\cdot C<0$. The relative Picard number is one, so every contracted curve lies in this $F_i$. The contraction fibres through general points of $E$ force $F_i=E$. Properness, connected fibres and normality of the target then give the assertion. This argument uses the split divisors over the field of (M). The degree inequalities persist on residue field extensions by the projection formula.

Suppose there is a first step at which the proposition fails. On the normalization $T$ of an active component just before that step, all the original polar surfaces are still present as double strata. By \hyperlink{thm6.2}{Lemma 6.2} the only poles of $\eta_i$ there are these simple poles. Each occurs in the different $\Delta_T$ with coefficient one by adjunction in (M). Thus
\[
\fitformula{(K_Z+F)|_T\sim_{\mathbf Q}\operatorname{div}_T(\eta_i)+\Delta_T\ge0.}
\]
The first observation excludes contraction of the component. This also treats the possibility that a double surface on the contracted component maps generically finitely onto the contraction centre.

It remains to consider an active surface $S$ with both endpoints retained. At its generic point only the two endpoint components meet. Hence a divisorial contraction is an isomorphism there by the second observation. For a small contraction the exceptional set has dimension at most two. If it contains $S$, then $S$ is an irreducible component of that set and its dimension must drop. Indeed the fibres over its general image points have positive dimension, since a proper birational contraction to a normal target with connected fibres is an isomorphism near a zero-dimensional fibre. On the normalization $U$ of the current surface the original regular two-form $\alpha_S$ has no divisorial poles by the observation of Section 3.2. Twice applying adjunction gives an effective representative $\operatorname{div}_U(\alpha_S)+\Delta_U$ of the restriction. This precludes the dimension drop. Finally a flip is unchanged over the isomorphism locus of its contraction. All possibilities for the first failure have been excluded.

\end{proof}

\subsection{The dimension of the cokernel}

Write $Y$ and $F$ for the initial and final geometric fibres. Put $d=\dim\Delta(F)$. Recall from Section 3.1 that $\Omega_0=\pi^{-m}\Omega$ has divisor
\[
\fitformula{D_\Omega=\sum_i a_iA_i,\qquad a_i=\nu_i-m\geq0.}
\]
Call a stratum of $Y$ a \emph{minimum stratum} if all the components containing its generic point have $a_i=0$. We claim that the minimum strata of $Y$ correspond to the strata of $F$, with their labels and incidence relations. The birational map is an isomorphism near the generic points of these strata.

Indeed, work on the split models of (M). At each step the transform of $D_\Omega$ is effective and represents the relative log canonical class. Every curve contracted on the negative side lies in its support. By connectedness of the fibres and normality of the target, the contraction is an isomorphism off that support, and a flip is unchanged over the same open set of the target. Thus every minimum stratum survives, since its generic point lies outside $\operatorname{Supp}D_\Omega$.

Conversely, for a stratum of the final fibre take a divisorial valuation $v$ of log discrepancy zero centred at its generic point. For a component use its own valuation, and in higher codimension blow up the stratum near its generic normal crossings point. By \hyperlink{thm3.1}{Lemma 3.1} the divisor of $\Omega_0$ on $\mathcal Z$ is zero. Computing the two log discrepancies on a common normal model carrying $v$, with the same relative canonical form and the same principal fibre $\operatorname{div}(\pi)$, gives
\[
\fitformula{A(v;\mathcal Z,F)=A(v;\mathcal A,Y)+v(D_\Omega).}
\]
Both terms on the right are nonnegative. Thus the centre on $\mathcal A$ is a log canonical centre of the simple normal crossings pair, and its generic point lies outside $\operatorname{Supp}D_\Omega$. The isomorphism there identifies this minimum stratum with the prescribed final stratum at their generic points. The incidences are preserved since the faces through each such point are obtained by omitting labels in the same local chart. This argument applies to each irreducible intersection separately. In particular, \hyperlink{thm3.2}{Lemma 3.2} and connectedness give $g=\mathbf1_{\{d=0\}}$.

\medskip\noindent\textbf{Interpretation on the skeleton.} On $\mathcal A$ every component has multiplicity one. The vertex weights in [\hyperlink{refMN}{MN}, Theorem 4.5.5] are therefore $1+\nu_i$. Since $\Omega$ has no zeros on $X$, the condition on the horizontal zero divisor in that theorem is empty. A face belongs to the minimum locus precisely when all its vertices have order $m$. By the preceding comparison, the geometric realization of this subcomplex is identified with the realization of $\Delta(F)$ through the labelled faces. In particular
\[
\fitformula{d=\dim\operatorname{Sk}(X,\Omega)=\max\{\,|I|-1\mid \bigcap_{i\in I} A_i\ne\varnothing,\ \nu_i=m\text{ for every }i\in I\,\}.}
\]
The right-hand expression is computed entirely on the split regular model. The comparison with $F$ uses (M). No assertion about an analytic retraction onto a singular model is needed.

\begin{proposition}\hypertarget{thm6.4}{}\label{thm:6.4}
One has $\dim_{\bar k}P=\mathbf1_{\{d=1\}}$. If $P\ne0$, the active edges for any nonzero functional correspond bijectively to the final edges, and every final vertex is active.
\end{proposition}

\begin{proof}
On a minimum component $A_i$ let $\Omega_i$ be the rational three-form induced by $\Omega_0$ under adjunction. The local expression of Section 3.1 gives the divisor equality
\[
\fitformula{\operatorname{div}_{A_i}(\Omega_i)=\sum_{j\ne i}(a_j-1)S_{ij}.}
\]
Suppose first that $d=1$. Two minimum components meet and no three do. Thus the poles of $\Omega_i$ are simple and lie on disjoint smooth surfaces. Their residues are regular, including along intersections with a component of positive order, where the corresponding exponent $a_j-1$ is nonnegative. The two residues at a minimum double surface are opposite, as one sees at its generic point from $d\log x=-d\log y$ in the relative chart $xy=\pi$.

Take $\eta_i=\Omega_i$ on the minimum components and $\eta_i=0$ elsewhere. Define $\alpha_S$ by $\operatorname{Res}_S\eta_i=\epsilon_{iS}\alpha_S$ on either branch. In the notation of \hyperlink{thm6.1}{Lemma 6.1}, the section $b_i$ is the image of $\eta_i$ in $\omega_{D_i}$ by \hyperlink{eq12}{(12)}. Indeed they agree at every generic point of the reduced divisor $D_i$, whose dualizing sheaf is invertible. Hence $\partial_i b_i=0$ for every $i$. The duality calculation in that lemma shows that the tuple annihilates $\operatorname{im}\rho_0$. At least one residue is nonzero, so $P^\vee\ne0$.

Conversely, a nonzero functional gives an active edge, hence two distinct surviving components by \hyperlink{thm6.3}{Proposition 6.3}. On the normalization $T$ of any active final component the effective representative constructed above is $\mathbf Q$-linearly trivial by \hyperlink{thm3.1}{Lemma 3.1}. Since $T$ is proper,
\[
\hypertarget{eq13}{}\fitformula{\operatorname{div}_T(\eta_i)+\Delta_T=0.}\tag{13}
\]
Thus $\Delta_T$ is integral and its components are exactly the polar divisors of $\eta_i$. Each incident final edge gives such a pole. By \hyperlink{thm6.2}{Lemma 6.2} its valuation on $T$ is that of an original active surface. By \hyperlink{thm6.3}{Proposition 6.3} the generic point of this surface has persisted with both its original endpoints. Uniqueness of the centre of a valuation gives back the prescribed final edge. In particular its other endpoint is active. Connectedness propagates the assertion to the whole final fibre, including every edge between a given pair of vertices.

On $T$ the rational form $\Omega_i$ has divisor $-\Delta_T$ as well. Indeed the generic points of the double surfaces lie in the common normal crossings charts above. At any other codimension-one point the component is normal by [\hyperlink{refHW}{HW}, Lemma 2.2] and is locally cut out by $\pi$. Regularity of the quotient by $\pi$ gives regularity of the total space there, so the generator $\Omega_0$ induces a generator by ordinary adjunction. Consequently $\eta_i/\Omega_i$ is a global unit on the proper normal geometric component $T$, hence constant.

If three minimum components met, at the generic point of their intersection the residue of $\Omega_i$ on either incident minimum double surface would have a simple pole along the triple curve. This follows from the two logarithmic factors in the local expression of Section 3.1. Proportionality holds in the common function field of $T$ and $A_i$, so this contradicts regularity of $\alpha_S$ on the original surface. Thus $d=1$.

Finally $g=0$ since there are at least two surviving components. Fix a final vertex $i$. Uniqueness in \hyperlink{thm6.1}{Lemma 6.1} makes $\alpha\mapsto\eta_i$ linear. Every nonzero functional is active there, so this map embeds $P^\vee$ in the line spanned by $\Omega_i$.
\end{proof}

\medskip\noindent\textit{Remark.} The argument allows cycles in the dual graph and uses no purity assumption. We defer the proof of \hyperlink{thm1.3}{Theorem 1.3} to Section 8.

\section{Paths and cycles of double surfaces}

Suppose $P\ne0$. Formula \hyperlink{eq13}{(13)} has a consequence in codimension two. On a double surface the residue is already regular, and there is no room in its adjunction formula for another boundary. We first work out the resulting geometry without assuming (W). Either $r_X=0$ or purity suffices to rule out a cycle. We use both assumptions when computing the slopes of the double surfaces.

\subsection{The shape of the fibre}

\begin{lemma}\hypertarget{thm7.1}{}\label{thm:7.1}
If $P\ne0$, the dual complex of the final fibre is a path with at least one edge or a cycle. If $r_X=0$ or (W) holds, the graph is a path. The normalization of every double surface has canonical singularities and trivial canonical bundle. Their smooth minimal resolutions are mutually isomorphic.

\end{lemma}

\begin{proof}

Denote the geometric final fibre by $F$. Choose a nonzero functional on $P$. By \hyperlink{thm6.4}{Proposition 6.4} each final edge comes from an original double surface $S$ carrying a nonzero regular two-form $\alpha_S$. On the normalization $U$ of the final edge this form defines an effective canonical divisor, by properness of $S$. Iterated adjunction and \hyperlink{thm3.1}{Lemma 3.1} give
\[
\fitformula{0\sim_{\mathbf Q}(K_{\mathcal Z}+F)|_U\sim_{\mathbf Q}\operatorname{div}_U(\alpha_S)+\Delta_U.}
\]
Both terms on the right are effective and hence both vanish. In particular $K_U$ is Cartier and trivial. The pair $(U,0)$ is dlt, hence klt, and integrality of discrepancies gives canonicity. A triple stratum would give a component of coefficient one in $\Delta_U$, so no such stratum occurs.

Let $T$ be the normalization of a final component. By \hyperlink{eq13}{(13)} its boundary is a reduced divisor $D_T$ with $K_T+D_T\sim0$. The pair is dlt and has no stratum of codimension greater than one, hence is plt. As the fractional boundary is zero, [\hyperlink{refBMP}{BMP}, Corollary 7.17] gives normality of $D_T$, so its irreducible components are disjoint. We explain why these can be used as the normalized edges. By [\hyperlink{refHW}{HW}, Lemmas 2.1--2.2] the normalization of the component is a finite universal homeomorphism, with strata corresponding under adjunction. Over the generic point of each double surface we are in the simple normal crossings locus. Thus the corresponding branch of $D_T$ maps finitely and birationally to the reduced double surface and is its normalization. This map too is a universal homeomorphism, by restriction and reduction. In particular these replacements do not change étale cohomology.

Suppose that $D_T$ has at least two components. We apply [\hyperlink{refFW}{FW}, Theorem 1.2] to $T$ over the algebraically closed residue field, with base a point. The variety is projective and connected, the negative log canonical class is numerically trivial, and the non-klt locus is exactly the disconnected divisor $D_T$. It follows that $D_T$ has two components, and that the pair is birational to a standard $\mathbf P^1$-link. We need the correspondence of the two divisorial places. In the proof of that theorem, Steps 3 and 4, the birational map preserves the two log canonical centres. On the link the two divisors are sections isomorphic to the same base. Hence the two branches on $T$ are birational to one another, and $T$ is birational to the product of either of them with $\mathbf P^1$.

Every vertex consequently has degree at most two. Connectedness and the existence of an edge leave exactly paths and cycles, including a cycle with two parallel edges. To decide when a cycle is possible we use the first cohomology of the whole special fibre. By [\hyperlink{refSP}{SP}, Tag 0BUQ, Lemma 58.30.1] specialization of geometric fundamental groups is surjective. Indeed the model is proper and flat, its fibres are geometrically connected, and the special fibre is geometrically reduced. We obtain a Frobenius-equivariant injection $H^1(F)\hookrightarrow H^1(X_{\bar K})$. Since no point lies on three components, the sequence for the closed cover by components gives
\[
\fitformula{0\longrightarrow H^1(\Delta(F),\mathbf Q_\ell)\longrightarrow H^1(F)\longrightarrow\bigoplus_T H^1(T)\longrightarrow\bigoplus_U H^1(U).}
\]
In fact the first term is the cokernel of the incidence map from constants on the components to constants on the connected double surfaces. It has weight zero. If $r_X=0$, the entire group $H^1(X_{\bar K})$ vanishes. Alternatively suppose (W) holds. Cup product with an ample class defined over $K$ injects $H^1(X_{\bar K})(-1)$ into $H^3(X_{\bar K})$ by hard Lefschetz, since cup product with its square is an isomorphism onto $H^5(X_{\bar K})$ after twisting. Hence $H^1(X_{\bar K})$ is pure of weight one. In either case $H^1(\Delta(F),\mathbf Q_\ell)=0$, excluding every cycle. When $r_X=0$ we also have $H^1(F)=0$, which will be used for the end components.

The minimal resolution of $U$ is crepant, with trivial canonical bundle. The classification of smooth projective surfaces in characteristic $p>5$ gives either a K3 surface or an abelian surface [\hyperlink{refBM}{BM}]. By the link argument any two successive resolutions are birational. Smooth minimal surfaces of Kodaira dimension zero in the same birational class are isomorphic.

\end{proof}

\medskip\noindent\textbf{A cycle.} Let $E/K$ have split multiplicative reduction of type $I_m$ with $m\ge3$, and let $S/K$ be a K3 surface with good reduction. The product of the regular minimal model of $E$ and a smooth projective model of $S$ has trivial relative canonical bundle. Its fibre consists of $m$ products $\mathbf P^1\times S_{\bar k}$ in a cycle, where $S_{\bar k}$ denotes the geometric special fibre. The map $\rho_0$ is the signed incidence map of that cycle tensored with $H^2(S_{\bar k},\mathcal O)$. Its cokernel has dimension one, as in \hyperlink{thm6.4}{Proposition 6.4}. Here $r_X=1$.

\subsection{Counting the low slopes on the edges}

We retain (W) for the proof of Theorem 1.4. Its final assertion and Corollary 7.2 below use $r_X=0$.

\begin{proof}[Proof of \hyperlink{thm1.4}{Theorem 1.4}]

Lemma 7.1 gives the path and identifies the common minimal surface for any $r_X$ under (W). To prove supersingularity assume now $r_X=0$. Let $\Sigma$ denote this surface. Write $r=s-1$ for the number of edges. Let $A^\circ$ denote the disjoint union of the surviving components on the original model and $B^\circ$ the disjoint union of its active double surfaces. These are smooth projective varieties. In particular $B^\circ$ has $r$ connected components, each birational to $\Sigma$. The normalization of a final component need not itself be smooth, which is why the two descriptions of the fibre will both be needed.

On the original semistable model the weight-two row of \hyperlink{eq6}{(6)} reads
\[
\fitformula{H^0(B)(-1)\longrightarrow H^2(A)\oplus H^0(C)(-1)\longrightarrow H^2(B)\oplus H^0(D)(-1)\longrightarrow H^2(C).}
\]
All summands apart from $H^2(A)$ and $H^2(B)$ have slope one. The kernel of the restriction on the parts of slope below one vanishes by the description of $H^2(X_{\bar K})$ in Section 4. Its cokernel is the corresponding part of $G_2$, hence zero by (W). Project now to the summands indexed by $B^\circ$. No component outside $A^\circ$ is incident to one of those surfaces. We get a surjection on the low-slope parts from $A^\circ$ to $B^\circ$, and so
\[
\hypertarget{eq14}{}\fitformula{m^{0,2}(B^\circ)\le m^{0,2}(A^\circ)\le h_W^{0,2}(A^\circ).}\tag{14}
\]
The first inequality uses the positive weights $1-\lambda$ of the slopes $\lambda<1$ in the definition of $m^{0,2}$.

We compute the right side on the final fibre. On the normalized component $T$ the divisor $D_T$ is rationally Cartier. Indeed it is the sum of the restrictions of the other vertical components, with multiplicity one at the generic points of the edges. Here we use their rational Cartier multiples on the split model, with no factoriality assumption on $T$ itself. Removing $D_T$ from the plt pair gives a klt threefold. Hence $T$ has rational singularities and is Cohen--Macaulay by [\hyperlink{refABL}{ABL}, Corollary 1.3]. By \hyperlink{eq13}{(13)} its dualizing sheaf is isomorphic to the divisorial ideal $\mathcal O_T(-D_T)$. This is exactly the reduced boundary ideal, since on a normal variety a regular function belongs to that ideal if and only if it vanishes at the generic point of every boundary component. Three-dimensional Serre duality gives $\chi(\omega_T)=-\chi(\mathcal O_T)$. We have proved
\[
\hypertarget{eq15}{}\fitformula{0\longrightarrow\omega_T\longrightarrow\mathcal O_T\longrightarrow\mathcal O_{D_T}\longrightarrow0,\qquad 2\chi(\mathcal O_T)=\chi(\mathcal O_{D_T}).}\tag{15}
\]
The branches on each $T$ are disjoint and each normalized edge occurs twice in the sum over $T$. Thus $\sum_T\chi(\mathcal O_T)=\sum_U\chi(\mathcal O_U)$. The same argument as in \hyperlink{thm4.1}{Lemma 4.1} permits replacing $T$ by the corresponding smooth original component. On the surface side the canonical singularities are rational and a point blowup preserves the Euler characteristic. Consequently
\[
\fitformula{\chi(\mathcal O_{A^\circ})=\chi(\mathcal O_{B^\circ}),\qquad q(A^\circ)\le q(B^\circ).}
\]
For the inequality use the injection $\bigoplus_T H^1(T)\hookrightarrow\bigoplus_U H^1(U)$ in \hyperlink{thm7.1}{Lemma 7.1} and the first Betti number comparison of \hyperlink{thm4.1}{Lemma 4.1}.

Each constituent of $B^\circ$ is obtained from $\Sigma$ by point blowups. It has geometric genus one and smooth Picard scheme, whence $\chi(\mathcal O_{B^\circ})=2r-q(B^\circ)$. On the other hand all the components of $A^\circ$ have geometric genus zero by \hyperlink{thm3.2}{Lemma 3.2}. The first column of \hyperlink{eq7}{(7)} gives
\[
\hypertarget{eq16}{}\fitformula{\begin{aligned}h_W^{0,2}(A^\circ)&=\chi(\mathcal O_{A^\circ})-s+q(A^\circ)\\ &\le\chi(\mathcal O_{B^\circ})-s+q(B^\circ)=r-1.\end{aligned}}\tag{16}
\]
If $H^2(\Sigma)$ had a slope below one, $m^{0,2}(\Sigma)$ would be a positive integer by Section 4. Point blowups add only slope one. The left side of \hyperlink{eq14}{(14)} would then be at least $r$, in contradiction with \hyperlink{eq16}{(16)}. By duality, every slope of $H^2(\Sigma)$ is one. For an abelian surface this is equivalent to all four slopes on $H^1$ being $1/2$, since every pairwise sum is one. This proves the asserted supersingularity.

\end{proof}

The Euler characteristic calculation used no hypothesis on the weight-two part. We record a consequence which will identify its low slopes in Section 8.

\begin{corollary}\hypertarget{thm7.2}{}\label{thm:7.2}
Assume $r_X=0$ and $P\ne0$. Then the irregularities $q=b_1/2$ of the two end components are both zero for a K3 chain and both one for an abelian chain. Every interior component is birational to $\mathbf P^1\times\Sigma$.

\end{corollary}

\begin{proof}

The link description of \hyperlink{thm7.1}{Lemma 7.1} gives the last assertion. The $r-1$ interior components each contribute $q(\Sigma)$ to $q(A^\circ)$. Since $q(B^\circ)=r q(\Sigma)$, the sum of the two end contributions is at most $q(\Sigma)$. At either end \hyperlink{eq15}{(15)} gives $\chi(\mathcal O_T)=1-q(\Sigma)/2$. On a smooth representative $V$ of that component we have $h_W^{0,3}(V)=0$, and hence
\[
\fitformula{0\le h_W^{0,2}(V)=\chi(\mathcal O_T)-1+q(T)=q(T)-q(\Sigma)/2.}
\]
Each end therefore contributes at least half the available sum, so equality holds at both ends. In particular $h_W^{0,2}$ vanishes there.

\end{proof}

\clearpage

\section{Galois representations and the minimal fibre}

The two models of $X$ at our disposal serve rather different purposes. The regular model $\mathcal A$ gives the weight spectral sequence \hyperlink{eq6}{(6)}. On the final model one can recognize the components picked out by a volume form, but even a single such component may have singularities with nontrivial vanishing cycles. To use both models in the same calculation we need a piece of cohomology which can be followed through the contractions.

We shall use the slopes below one. Two facts account for the effectiveness of this choice. On a strictly semistable model these slopes are computed by a sheaf on the underlying special fibre. On the generic fibre the single Hodge number $h^{0,3}=1$ leaves very little room for them. In particular, if the weight-zero part accounts for any of these slopes, it accounts for all of them. \hyperlink{thm8.1}{Theorem 8.1} transports these slopes to the final fibre. \hyperlink{thm8.2}{Proposition 8.2} and \hyperlink{thm8.3}{Lemma 8.3} will require only the original strictly semistable model and the triviality of $\omega_X$.

\subsection{Rational Witt cohomology under contractions and flips}

Let $Y_k$ and $F_k$ denote the special fibres of the initial and final models over $k$. Retain $F$ for the base change of $F_k$ to $\bar k$. For a scheme $Z$ of finite type over $k$ write
\[
\fitformula{\mathcal W_Z=(W\mathcal O_Z)[1/p],\qquad W\mathcal O_Z=\varprojlim_n W_n\mathcal O_Z.}
\]
Here $W_n$ denotes the $p$-typical Witt vectors of length $n$. Cohomology of $\mathcal W_Z$ is Zariski cohomology over $k$. It is a vector space over $K_0=W(k)[1/p]$ and for proper $Z$ it is finite dimensional [\hyperlink{refBBE}{BBE}, Section 2]. Frobenius $\varphi$ is semilinear over the Witt Frobenius of $K_0$. For $q=|k|=p^f$ we take characteristic polynomials of the linear operator $\Phi=\varphi^f$.

Set
\[
\fitformula{D^i=D_{\mathrm{st}}\bigl(H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_p)\bigr),\qquad D=D^3.}
\]
We use $N\varphi=p\varphi N$. In particular a linear Frobenius eigenvalue $\alpha$ of $D^i$ has Newton slope $v_p(\alpha)/f$, where $v_p(p)=1$. The sum of the isoclinic summands with slope strictly less than one is denoted by $(D^i)_{<1}$.

\begin{theorem}\hypertarget{thm8.1}{}\label{thm:8.1}
The sequence of contractions and flips in (M) gives, in every degree, an isomorphism of isocrystals
\[
\hypertarget{eq17}{}\fitformula{(D^i)_{<1}\simeq H^i(F_k,\mathcal W_{F_k}).}\tag{17}
\]

The same assertion holds at every intermediate stage.
\end{theorem}

\begin{proof}

For $\mathcal A$, the semistable comparison theorem identifies $D^i$ with the rational Hyodo--Kato cohomology of the logarithmic special fibre. In the logarithmic de Rham--Witt spectral sequence, the summand in differential degree $a$ has slopes in $[a,a+1)$ after inverting $p$. Hence the part of the abutment of slope below one is the edge term in degree zero. Logarithmic forms of degree zero are just Witt vectors of functions. In the notation of [\hyperlink{refBER}{BER}, (2.1.5), (2.1.7)] this gives
\[
\fitformula{(D^i)_{<1}\simeq H^i(Y_k,\mathcal W_{Y_k}).}
\]
We have used strict semistability in this step. The rest of the proof will concern proper morphisms of schemes in characteristic $p$.

\textbf{Excision.} Let $u:Y\to Z$ be proper and an isomorphism away from a reduced closed subscheme $C\subset Z$. Write $S=(u^{-1}C)_{\mathrm{red}}$. We claim that the comparison $\mathcal W_Z\to Ru_*\mathcal W_Y$ is an isomorphism if
\[
\hypertarget{eq18}{}\fitformula{\mathcal W_C\xrightarrow{\sim}R(u|_S)_*\mathcal W_S.}\tag{18}
\]
Indeed, for the ideal $\mathcal I$ of $C$, the kernel of $W\mathcal O_Z\to W\mathcal O_C$ consists of the Witt vectors with all coordinates in $\mathcal I$. We denote this kernel by $W\mathcal I$, viewing sheaves on $C$ as sheaves on $Z$ by direct image. The sequence
\[
\fitformula{0\longrightarrow (W\mathcal I)[1/p]\longrightarrow\mathcal W_Z\longrightarrow\mathcal W_C\longrightarrow0}
\]
has a counterpart on $Y$ with ideal $\mathcal I\mathcal O_Y$. The comparison for the two left-hand terms is an isomorphism in the derived category by [\hyperlink{refBBE}{BBE}, Theorem 2.4]. The ideal on $Y$ can be replaced by its radical, since a power of Witt Frobenius kills the difference and Frobenius is invertible after inverting $p$. The assertion follows by comparing the two exact triangles.

We shall use the same invariance under finite universal homeomorphisms. In that case the map on the underlying spaces is a homeomorphism, and locally a power of absolute Frobenius factors through the given map. Equivalently one can use [\hyperlink{refNT}{NT}, Lemma 2.17] in degree zero. To clarify the coefficients in the vanishing theorems below, some of these results are stated in the category of sheaves modulo bounded torsion. Vanishing there implies vanishing after tensoring with $\mathbf Q$ by [\hyperlink{refGNT}{GNT}, Remark 2.17(2)--(4)]. Higher direct images commute here with the filtered colimit defining inversion of $p$, since the schemes are noetherian.

\textbf{The negative contraction.} Consider first a divisorial or flipping contraction $c:\mathcal Y\to\mathcal Z$ in (M). Use $Y,Z$ for the respective reduced special fibres and $u$ for the induced morphism. By the sign calculation of Section 2.2, some vertical component $S$ of $\mathcal Y$ has negative degree on the contracted ray.

Every contracted curve lies on $S$. Indeed an effective $\mathbf Q$-Cartier divisor has nonnegative intersection with any complete curve not contained in its support. The fibres of $c$ are geometrically connected by proper birationality and normality of the target. Every positive-dimensional geometric fibre is covered by contracted curves, and a zero-dimensional geometric fibre has only one point. Consequently, for $C=u(S)_{\mathrm{red}}$ we have
\[
\fitformula{(u^{-1}C)_{\mathrm{red}}=S.}
\]
Over the complement of $C$ the total contraction is quasi-finite, hence an isomorphism by normality of $\mathcal Z$. This verifies the hypotheses of excision. It remains to prove \hyperlink{eq18}{(18)}. The argument follows the idea of [\hyperlink{refHW}{HW}, proof of Corollary 4.7].

We record the vanishing on an arbitrary normalized component, since another component will be needed for a flip. Let $T$ be the normalization of a component $Y_i$ of $Y$. Write $a:T\to Z_T$ for the first map in the Stein factorization of $T\to u(Y_i)_{\mathrm{red}}$. The scheme $Z_T$ is normal. Adjunction gives a dlt threefold pair
\[
\fitformula{K_T+\Delta_T=(K_{\mathcal Y/R}+Y)|_T,\qquad B_T=\lfloor\Delta_T\rfloor.}
\]
The restriction of $\sum_{j\ne i}Y_j$ to $T$ equals $B_T$ as a Weil divisor. Indeed these divisors have the same support by adjunction and coefficient one by the simple normal crossings description at the generic points of double strata. Thus $B_T$ is $\mathbf Q$-Cartier. For $0<\epsilon\ll1$ the pair $(T,\Delta_T-\epsilon B_T)$ is klt. The negative of its log canonical divisor remains $a$-ample by openness of relative ampleness. Here restriction to the component, finite pullback to its normalization and passage to the finite Stein target preserve relative ampleness.

We can now apply [\hyperlink{refNT}{NT}, Theorem 3.11] over the perfect field $k$ of characteristic $p>5$. It gives $R^ja_*\mathcal W_T=0$ for $j>0$. In degree zero, $a_*\mathcal O_T=\mathcal O_{Z_T}$ gives the corresponding equality at every Witt length and then in the limit. In particular
\[
\fitformula{\mathcal W_{Z_T}\xrightarrow{\sim}Ra_*\mathcal W_T.}
\]
For $T=S^\nu$ the map to $S$ is a universal homeomorphism [\hyperlink{refHW}{HW}, Lemma 2.1]. The geometric fibres of $T\to C$ are connected, since those of $S\to C$ are the underlying fibres of $u$ over $C$. The finite surjection $Z_T\to C$ therefore has one geometric point in every fibre and is a universal homeomorphism. Applying the preceding comparison to $T$ proves \hyperlink{eq18}{(18)}.

\textbf{The other side of a flip.} Let $c^+:\mathcal Y^+\to\mathcal Z$ be the flipped contraction and use $u^+:Y^+\to Z$ for the map of reduced special fibres. Now $K_{\mathcal Y^+/R}+Y^+$ is relatively ample. Its class is still vertical, so some component $S^+$ has negative degree on the contracted ray by the same sum-of-degrees argument. With $C^+=u^+(S^+)_{\mathrm{red}}$ we can again apply excision. The change of sign prevents the preceding vanishing argument on $(S^+)^\nu$.

Instead let $S'$ be the strict transform of $S^+$ on the negative side. Since both contractions are small, the two normalized components
\[
\fitformula{T^-=(S')^\nu,\qquad T^+=(S^+)^\nu}
\]
are birational to $C^+$. They map to its normalization $Z'$, and both maps $a^\pm:T^\pm\to Z'$ have connected fibres by proper birationality. Thus $Z'$ is the Stein target on each side. In particular $Z'\to C^+$ is a universal homeomorphism by the argument on the fibres of $u^+$.

Choose a smooth projective common resolution $M$ of $T^-$ and $T^+$ over $Z'$ by resolving the closure of the graph [\hyperlink{refCP}{CP}]. This is a resolution of a threefold over $k$. Write $b^\pm:M\to T^\pm$ for the projections. Decreasing the integral boundaries as above gives klt pairs on both threefolds, irrespective of the sign of their log canonical divisors. Hence both have Witt-rational singularities [\hyperlink{refGNT}{GNT}, Theorem 3.16 and Remark 3.1]. In particular $\mathcal W_{T^\pm}\to Rb^\pm_*\mathcal W_M$ is an isomorphism. Since $a^-b^-=a^+b^+$, the natural pullbacks fit into isomorphisms
\[
\fitformula{\begin{aligned}\mathcal W_{Z'}&\xrightarrow{\sim}Ra^-_*\mathcal W_{T^-}\xrightarrow{\sim}R(a^-b^-)_*\mathcal W_M,\\ Ra^+_*\mathcal W_{T^+}&\xrightarrow{\sim}R(a^+b^+)_*\mathcal W_M.\end{aligned}}
\]
The first arrow uses the vanishing for an arbitrary component on the negative side. It follows that $\mathcal W_{Z'}\to Ra^+_*\mathcal W_{T^+}$ is an isomorphism as well. This proves \hyperlink{eq18}{(18)} for $u^+$ without any singularity assumption on $Z'$ beyond normality.

For a flip we have thus identified the Witt cohomology on both sides with that of the same contracted fibre. Composing these identifications and the pullbacks for divisorial contractions proves \hyperlink{eq17}{(17)}. All the comparisons are functorial for Frobenius.

\end{proof}

Only the isocrystal has entered \hyperlink{eq17}{(17)}. To obtain a subrepresentation we must put a filtration on it, and for this purpose we return to the generic fibre.

\subsection{A crystalline subrepresentation of middle cohomology}

For a $\varphi$-stable subspace $E$ of $D$ let $E_K=E\otimes_{K_0}K$ have the filtration induced from $D_K=H^3_{\mathrm{dR}}(X/K)$. Recall that
\[
\fitformula{t_H(E)=\sum_i i\dim_K\operatorname{gr}^i(E_K),\qquad t_N(E)=\frac1f v_p\bigl(\det(\Phi|E)\bigr).}
\]
The latter number is integral. If $A_E$ is a matrix for the semilinear operator $\varphi$ in a basis of $E$, then $\det(\Phi|E)$ is the product of the $f$ Frobenius conjugates of $\det A_E$, so $t_N(E)=v_p(\det A_E)\in\mathbf Z$. Weak admissibility gives $t_H(E)\le t_N(E)$ whenever $E$ is also stable under $N$.

For the duration of this proof we use $h$ for the dimension of $D_{<1}$. \hyperlink{thm8.3}{Lemma 8.3} below will identify it with the cardinality of $\mathcal R_{<1}$ in the introduction.

\begin{proposition}\hypertarget{thm8.2}{}\label{thm:8.2}
Let $h=\dim_{K_0}D_{<1}>0$. With its induced filtration, $D_{<1}$ corresponds to a unique crystalline subrepresentation $U\subset V_p$. It has slope $1-1/h$ throughout. Its only possible nonzero Hodge graded pieces are in degrees zero and one, of dimensions $1$ and $h-1$, respectively. The representation $U$ remains irreducible over $\mathbf Q_p$ upon restriction to every finite extension of $K$.

\end{proposition}

\begin{proof}

First, all slopes of $D$ are nonnegative. Otherwise its smallest slope summand would be killed by $N$, which sends slope $\lambda$ to slope $\lambda-1$. On this summand the Newton number would be negative and the Hodge number nonnegative, contrary to weak admissibility. The same argument works for every $D^i$ [\hyperlink{refBER}{BER}, Section 2.1].

It follows that $N$ kills $D'=D_{<1}$. The image of $D'_K$ in $\operatorname{gr}^0 D_K=H^3(X,\mathcal O_X)$ has dimension at most one by Serre duality and the triviality of $\omega_X$. All other Hodge degrees are at least one. Thus
\[
\hypertarget{eq19}{}\fitformula{h-1\le t_H(D')\le t_N(D')<h.}\tag{19}
\]
The strict inequality comes from summing the $h$ slopes, each strictly less than one. Integrality gives $t_N(D')=t_H(D')=h-1$. Equality on the Hodge side requires a one-dimensional quotient in degree zero and precisely $h-1$ dimensions in degree one.

For the slopes, write $D'=\bigoplus_{\lambda<1}D_\lambda$ and $h_\lambda=\dim D_\lambda$. Each nonzero summand contributes a positive integer to
\[
\fitformula{1=h-t_N(D')=\sum_{\lambda<1}\bigl(h_\lambda-t_N(D_\lambda)\bigr).}
\]
Hence there is just one such summand, of slope $(h-1)/h$.

The weak inequalities for subobjects of $D'$ are inherited from $D$ because the filtrations are induced. Together with equality of the two numbers on $D'$ this proves weak admissibility. By the Colmez--Fontaine theorem [\hyperlink{refCF}{CF}] and full faithfulness of the semistable comparison functor, the inclusion $D'\hookrightarrow D$ comes from a unique subrepresentation $U$ of $V_p$. It is crystalline since $N|D'=0$.

If a nonzero $\varphi$-stable subspace of $D'$ has dimension $b$, its Newton number is $b(h-1)/h$. Integrality forces $h\mid b$, hence $b=h$. After any finite extension, semistable base change extends the isocrystal by the corresponding unramified coefficient extension and preserves its normalized slopes. The same divisibility argument applies over the new field. As a subrepresentation of a crystalline representation is crystalline, there can be no proper nonzero subrepresentation after restriction.

\end{proof}

The statement about irreducibility concerns restriction of the Galois group. The coefficients of the representation are kept equal to $\mathbf Q_p$.

\subsection{Comparing the Frobenius roots}

Fix embeddings of the algebraic numbers into $\overline{\mathbf Q}_\ell$ and $\overline{\mathbf Q}_p$. We use geometric Frobenius, so that a twist by $(-1)$ multiplies the roots by $q$. Write $V_\ell^i=H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_\ell)$. The first step is to separate the contribution of $H^3$ in a comparison of alternating traces. When $X$ is irregular, the two preceding degrees can themselves contribute slopes below one.

\begin{lemma}\hypertarget{thm8.3}{}\label{thm:8.3}
After a common finite extension, the Frobenius characteristic polynomials on $V_\ell^i$ and $D^i$ agree in every degree and belong to $\mathbf Q[t]$. Over the original field the multisets of pairs consisting of a normalized slope and a Weil weight agree, with multiplicities. In particular $\#\mathcal R_{<1}=\dim_{K_0}D_{<1}$. If $H^1(X,\mathcal O_X)=0$, the characteristic polynomials already agree over the original field. With the function $L$ of Section 4 one has
\[
\hypertarget{eq20}{}\fitformula{\begin{aligned} L(G_0)&=\dim G_0,\qquad L(G_1)=\tfrac12\dim G_1,\\ L(G_3)&=m^{0,3}(A),\qquad L(G_j)=0\quad(j>3).\end{aligned}}\tag{20}
\]
\end{lemma}

\begin{proof}
For a smooth proper variety $Z$ over a finite extension of $K$, Ochiai's theorem [\hyperlink{refOch}{Och}, Theorem D] compares the alternating traces of every positive power of a geometric Frobenius lift on the $\ell$-adic cohomology and on the linear Weil representations attached to its $p$-adic cohomology. Their common values are rational integers. Over a field of semistability the latter traces are those of the corresponding powers of the linear crystalline Frobenius. We may enlarge the field finitely to achieve semistability for the auxiliary representations used below. Once the traces in all but one degree agree and are rational, the same follows for the remaining degree. Newton's identities then give equality and rationality of the characteristic polynomials.

In degree one we may pass to the Albanese variety. For an abelian variety with split semistable reduction, let $t$ be its toric rank and $J$ the abelian variety with good reduction in its Raynaud extension. After trivializing the period lattice, the two exact sequences of Tate modules in Raynaud uniformization [\hyperlink{refRay}{Ray}] give, on dualizing, a filtration of first cohomology with factors
\[
\fitformula{\mathbf Q_\nu^{\,t},\qquad H^1_{\mathrm{\acute et}}(J_{\bar K},\mathbf Q_\nu),\qquad \mathbf Q_\nu(-1)^{\,t}\qquad(\nu=\ell,p).}
\]
The semistable functor is exact on these representations. Smooth proper base change, crystalline comparison and Katz--Messing [\hyperlink{refKM}{KM}] compare the middle factors. This proves the degree-one assertion after finite extension. For a smooth projective geometrically connected surface, duality also gives degree three. Degrees zero and four are immediate, so Ochiai's theorem gives the comparison in degree two for every such surface.

We reduce degree two of $X$ to this surface calculation. Put $r=h^1(X,\mathcal O_X)$. On a complex realization the pairing
\[
\fitformula{H^0(X,\Omega_X^1)\times H^0(X,\Omega_X^2)\longrightarrow H^0(X,\omega_X),\qquad (\alpha,\beta)\longmapsto\alpha\wedge\beta}
\]
is perfect. Indeed it is conjugate under Hodge symmetry to the cup product into $H^3(X,\mathcal O_X)$, which is perfect by Serre duality after trivializing $\omega_X$. Each nonzero $\alpha$ therefore pairs with a $\beta$ to give a nowhere vanishing volume form. Evaluation of global one-forms is injective at every point, so $r\le3$. If $r=2$, the wedge of a basis would be a nonzero two-form pairing trivially with every one-form. This excludes $r=2$. These assertions about differential forms hold over $\bar K$ by base change.

If $r=0$, the second cohomology is of type $(1,1)$ and is spanned by divisor classes by the Lefschetz theorem on $(1,1)$-classes. Thus in both realizations it is the geometric Néron--Severi representation tensored with $\mathbf Q_\nu(-1)$. Its finite inertia action after untwisting is trivial by unipotence on the $\ell$-adic side. The same rational unramified representation gives the untwisted $p$-adic realization. As first cohomology vanishes, duality and Ochiai's theorem now give the comparison over $K$ itself.

If $r=3$, the Albanese morphism is everywhere étale by the evaluation property. It is proper and hence a finite étale cover of the Albanese variety. After choosing an origin over a finite extension, $X$ is an abelian variety, and exterior powers of first cohomology suffice.

Suppose $r=1$. After choosing a point over a finite extension, let $a:X\to E$ be the Albanese map to its elliptic base. The pullback $\alpha$ of a nonzero invariant differential on $E$ has no zero, so $a$ is smooth. Take a geometric connected component $S$ of a fibre, defined after further finite extension. By adjunction $\omega_S\simeq\mathcal O_S$. If $\alpha\wedge\beta$ is a volume form, then $\beta|_S$ generates $\omega_S$. Since $h^{2,0}(X)=r=1$, restriction
\[
\fitformula{H^2(X(\mathbf C),\mathbf Q)\longrightarrow H^2(S(\mathbf C),\mathbf Q)}
\]
is an isomorphism on the $(2,0)$ and $(0,2)$ parts after complexification. Its kernel and a rational Hodge complement to its image are of type $(1,1)$. Such a complement exists by polarizability. Both spaces are spanned by divisor classes, again by Lefschetz. Invariance of the geometric Néron--Severi group under algebraically closed field extensions allows us to choose these divisors over $\bar K$. Descend them to a common finite extension. Compatibility of Betti--étale comparison with pullback and cycle classes identifies the kernel and cokernel of restriction in both realizations with sums of the same numbers of Tate lines. The surface calculation thus gives the assertion for $H^2(X)$. For the threefold, duality now treats degrees four and five. Cancelling all the other degrees in Ochiai's theorem proves the assertion in degree three.

If the residue degree of the extension is $b$, the roots for $X$ become their $b$-th powers. Indeed the inertia action on the weight quotients of \hyperlink{eq6}{(6)} is trivial, and semistable base change on $D^i$ replaces $\Phi$ by $\Phi^b$ after extending scalars. All original roots are therefore algebraic. Raising the roots and $q$ to the same power preserves normalized slopes and Weil weights. This gives the asserted comparison of pairs over the original field.

It remains to evaluate $L$. The bottom row of \hyperlink{eq6}{(6)} consists of permutation modules. In row one, degeneration at $E_2$ gives
\[
\fitformula{G_1=\operatorname{coker}\bigl(H^1(B)\longrightarrow H^1(C)\bigr).}
\]
By the Kummer sequence this is the rational Tate module, twisted by $(-1)$, of the quotient of $\operatorname{Pic}^0(C)_{\mathrm{red}}$ by the image of $\operatorname{Pic}^0(B)_{\mathrm{red}}$ under the signed restriction map. Indeed the rational Tate module is exact up to isogeny. Polarization gives slopes in $[0,1]$ symmetric about $1/2$, hence $L(G_1)=\dim G_1/2$. No vanishing in the earlier columns of this row is needed.

In row three the complex around column zero is
\[
\fitformula{H^1(B)(-1)\longrightarrow H^3(A)\oplus H^1(C)(-1)\longrightarrow H^3(B).}
\]
Hard Lefschetz gives $H^3(B)\simeq H^1(B)(-1)$. Thus the roots below slope one in the middle cohomology are exactly those of $H^3(A)$ below slope one. In rows $j>3$ every untwisted term is above the middle degree of its stratum and hence a negative Tate twist by hard Lefschetz. All negatively twisted terms have slopes at least one by integrality. This proves \hyperlink{eq20}{(20)}.
\end{proof}

Suppose $h>0$. By \hyperlink{thm8.3}{Lemma 8.3} the roots of $\Phi$ on $D_{<1}$ are Weil numbers. Group its generalized eigenspaces by Weil weight. Each group descends to $K_0$, since conjugation preserves Weil weight, and is stable under $\varphi$, which is semilinear and commutes with $\Phi$. By the divisibility argument of \hyperlink{thm8.2}{Proposition 8.2} only one group occurs. Write $w$ for its weight. The same weight and the same slope $1-1/h$ occur throughout $\mathcal R_{<1}$.

The sum of $1-\lambda$ over the low slopes is $h-t_N(D_{<1})=1$ when $h>0$, and is zero otherwise. Together with \hyperlink{eq20}{(20)} this gives
\[
\hypertarget{eq21}{}\fitformula{\dim G_0+\tfrac12\dim G_1+L(G_2)+L(G_3)=\mathbf 1_{h>0}.}\tag{21}
\]
When the right side is one, exactly one summand is nonzero, since all low roots have the same weight. For $w=0$ we get $h=1$. For $w=1$ we get $\dim G_1=2$, and slope symmetry gives slopes $0,1$ if $h=1$ and $1/2,1/2$ if $h=2$.

More generally, in any Frobenius-equivariant filtration of $H^3(F_k,\mathcal W_{F_k})$ with pure graded pieces of distinct weights, the piece of weight $b$ has the same slopes, with multiplicities, as the slope-below-one part of $G_b$. This follows from \hyperlink{eq17}{(17)} and the comparison of pairs in \hyperlink{thm8.3}{Lemma 8.3}. In particular the two contributions to $L$ agree.

\subsection{Weights and the dimension of the final dual complex}

Recall that $d=\dim\Delta(F)$. For a cell $\sigma$ of dimension $a$ write $S_\sigma$ for the corresponding closed stratum, an irreducible component of an $(a+1)$-fold intersection. We work with geometric cells, extending the residue field to split them as needed. This raises the Frobenius roots and $q$ to the same power and preserves the weights and normalized slopes.

\begin{lemma}\hypertarget{thm8.4}{}\label{thm:8.4}
For the final model in (M) one has
\[
\hypertarget{eq22}{}\fitformula{\dim G_0=b_3(\Delta(F)),\qquad d\le1\ \Longrightarrow\ G_0=G_1=0.}\tag{22}
\]

\end{lemma}

\begin{proof}
We first describe the intersections that will occur in the closed-cover resolution of $F_k$. This matters because the components of a dlt fibre in our setting are initially known to be normal only up to universal homeomorphism.

Fix a component $F_i$ and let $T=F_i^\nu$. By [\hyperlink{refHW}{HW}, Lemmas 2.1--2.2] the map $T\to F_i$ is a finite universal homeomorphism and the pair induced by adjunction on $T$ is dlt. For each $j\ne i$ the union of boundary divisors on $T$ lying over $F_i\cap F_j$ is the restriction of $F_j$ to $T$. In particular this reduced divisor is $\mathbf Q$-Cartier. Call it $B_j$. Its multiplicities are one by the normal crossings description at the generic points.

Here is why two branches with the same label $j$ are disjoint on $T$. Retain $B_j$ with coefficient one and decrease all other integral boundary groups to coefficient $1-1/m$ for a sufficiently large integer $m$. The resulting pair is plt. Indeed a higher-codimension log canonical centre of the original pair has, at its generic point, at least two distinct boundary labels, so reducing the other groups removes every such centre. The fractional different has standard coefficients by [\hyperlink{refHW}{HW}, Lemma 2.2]. The reduced boundary of this plt pair is normal by [\hyperlink{refBMP}{BMP}, Corollary 7.17], proving the assertion. On each of these normal boundary surfaces the restrictions of the remaining groups are again $\mathbf Q$-Cartier and generically reduced. The same perturbation and the normality of plt surface boundaries separate the curves of any one further label.

Thus the components of a given intersection can be counted separately. The maps from the corresponding reduced strata on $T$ are finite universal homeomorphisms, by base change from $T\to F_i$ and reduction. These strata are normal and have rational singularities by [\hyperlink{refBK}{BK}, Theorems 3 and 19(4)]. The bijections of strata in (M) identify the incidence maps with the maps which forget one label.

Order the components. The resolution for a finite closed cover [\hyperlink{refBBE}{BBE}, Proposition 2.2 and Corollary 2.3] gives a Frobenius-equivariant spectral sequence
\[
\hypertarget{eq23}{}\fitformula{E_1^{a,b}=\bigoplus_{\dim\sigma=a}H^b(S_\sigma,\mathcal W_{S_\sigma})\ \Longrightarrow\ H^{a+b}(F_k,\mathcal W_{F_k}).}\tag{23}
\]
Here the stratum on the right of the direct-sum sign is taken over the splitting field, still denoted by $k$. In column zero one takes the components themselves. The differential $d_1$ is the alternating sum of pullbacks. To see the origin of \hyperlink{eq23}{(23)}, for two closed pieces the sequence of sheaves is
\[
\fitformula{0\to\mathcal W_{Z_1\cup Z_2}\to\mathcal W_{Z_1}\oplus\mathcal W_{Z_2}\to\mathcal W_{Z_1\cap Z_2}\to0.}
\]
One can replace the intersections by their reductions. Iterating this sequence gives the resolution used in \hyperlink{eq23}{(23)}.

Every group in row $b$ of \hyperlink{eq23}{(23)} is pure of weight $b$. Indeed we can replace a stratum by its normalization as just explained. For a normalized component we use the Witt-rationality proved in Section 8.1. For a normal double surface the vanishing of the higher direct images of the structure sheaf on a resolution gives the same result for Witt sheaves. In detail, apply induction to the truncation sequences for $W_n\mathcal O$ whose kernels are copies of $\mathcal O$ as abelian sheaves. In degree zero the direct images are $W_n\mathcal O$ of the base and the truncation maps are surjective on affine opens. Hence passage to the inverse limit adds no higher term. The normal curves are smooth over the perfect field.

In each case the Witt group in \hyperlink{eq23}{(23)} is therefore the slope-below-one part of the crystalline cohomology of a smooth projective resolution. Purity follows from [\hyperlink{refKM}{KM}] and the Weil conjectures [\hyperlink{refDe}{De}].

For $r\ge2$ the differential $d_r$ would go from row $b$ to row $b-r+1$. Their Frobenius spectra are disjoint, so $E_2=E_\infty$. By \hyperlink{eq17}{(17)} and \hyperlink{thm8.3}{Lemma 8.3}, the roots on $E_2^{a,3-a}$ agree after a common finite extension with the roots of slope below one on $G_{3-a}$, with multiplicities. In particular $L(E_2^{a,3-a})=L(G_{3-a})$ over the working field. This comparison takes place at the abutments. The spectral sequence \hyperlink{eq6}{(6)} was formed on the original model and \hyperlink{eq23}{(23)} on the final one. There is no termwise comparison of their first pages.

In row zero every cell contributes one copy of $K_0$ and the row differential is the cellular coboundary. Thus
\[
\fitformula{E_2^{3,0}=H^3(\Delta(F),K_0).}
\]
The incidence matrices have integral entries, so this space has dimension $b_3(\Delta(F))$ over $K_0$. All weight-zero roots of \hyperlink{eq6}{(6)} have slope zero, which yields the first equality in \hyperlink{eq22}{(22)}. If $d\le1$, columns two and three in \hyperlink{eq23}{(23)} are empty. In particular no root of weight one below slope one occurs. To deduce the vanishing of the entire group $G_1$ we use $L(G_1)=\dim G_1/2$ from \hyperlink{eq20}{(20)}. This gives the second claim.

\end{proof}

For an arbitrary complex the existence of three-cells need not give a nonzero top Betti number. In our situation the missing ingredient is supplied by the volume form.

\begin{lemma}\hypertarget{thm8.5}{}\label{thm:8.5}
If $d=3$, then $b_3(\Delta(F))>0$.

\end{lemma}

\begin{proof}

By \hyperlink{thm3.1}{Lemma 3.1} the final relative canonical divisor is linearly trivial, and the fibre is the principal divisor of $\pi$. Choose a generator of the resulting log canonical line bundle. We shall use its iterated residues to orient a collection of three-cells.

On the normalization $T$ of a component the generator induces a rational three-form with simple poles along the reduced double locus and no other zeros or poles. This can be checked in codimension one on $T$. At a double stratum the pair is generically simple normal crossings. Away from the other components the fibre is locally defined by $\pi$, and at the codimension-one points in question it is normal by [\hyperlink{refHW}{HW}, Lemma 2.2]. Its local ring there is a discrete valuation ring. Regularity of the quotient by $\pi$ gives regularity of the total space there as well, and ordinary adjunction applies.

The subsequent residues are taken over the residue field. Suppose a rational log form on a normalized stratum trivializes the sum of its canonical divisor and its boundary. For a sufficiently divisible exponent $m$, adjunction along a coefficient-one component carries the $m$-th power of the form to the $m$-th power of its residue at the generic normal crossings point [\hyperlink{refKo}{Ko}, (1.90.1)]. The two sides agree as rational sections, so the divisor of the residue is the negative of the different. In particular this different is integral. Since its coefficients are at most one, it consists just of the next boundary strata. This argument also shows that the residues obtained along any chosen flag are nonzero.

Work over $\bar k$. Let $C$ be the normalized triple curve corresponding to a face of a three-cell. The resulting one-form $\eta_C$ satisfies
\[
\fitformula{\operatorname{div}(\eta_C)=-\sum_{x\in C\text{ a quadruple point}}x.}
\]
Taking degrees gives $2g(C)-2=-n_C$, where $n_C$ is the number of these points. Since $n_C>0$, the curve is rational and $n_C=2$. In particular each such face is incident to exactly two tetrahedra, and the residues of $\eta_C$ at the two points add to zero.

To verify compatibility of the signs, order the vertices of each tetrahedron by the fixed ordering of the components. For a quadruple point $x$ let $c_x\in\bar k^\times$ be the full residue in this order. Locally the equation of the fibre is $\pi=u x_0x_1x_2x_3$, with $u$ a unit. One may absorb $u$ in one parameter. Omitting the first parameter in the relative logarithmic volume form then gives, up to a common unit, the wedge of the three remaining logarithmic differentials. The relation among the four logarithmic differentials shows that permuting the four labels multiplies the full residue by the sign of the permutation. Equivalently the regular term $d\log u$ contributes no full residue.

For a face corresponding to $C$, write $[x:C]$ for the incidence sign. The ordering which takes the three labels of $C$ first and the remaining label last differs from the incidence convention by a sign independent of $x$. Thus for the two tetrahedra $x,x'$ meeting along $C$ we obtain
\[
\fitformula{[x:C]c_x+[x':C]c_{x'}=0.}
\]
Choose one connected component of the adjacency graph of tetrahedra, adjacency meaning that a face is shared. Divide by the coefficient of a fixed tetrahedron in this component. Every coefficient is now $1$ or $-1$. Since $p>2$ these signs lift uniquely to integer signs, and the displayed two-term cancellations hold over $\mathbf Z$. Set the coefficients of all other tetrahedra equal to zero. This gives a nonzero integral three-cycle. There are no four-cells, so its image in rational homology is nonzero.

\end{proof}

\medskip\noindent\textbf{The contribution of the triple curves.} \hypertarget{secTripleCurves}{}Suppose $d=2$. We shall prove that $G_0=0$ and $\dim G_1=2$. The first assertion follows from \hyperlink{eq22}{(22)}. For the second, put $M(Y)=H^1(Y,\mathcal W_Y)$. In \hyperlink{eq23}{(23)} the last term of row one lies in column two, so
\[
\fitformula{E_2^{2,1}=\operatorname{coker}\left[
\bigoplus_S M(S)\xrightarrow{\ \partial\ }\bigoplus_i M(C_i)\right].}
\]
Here $S$ runs through the normalized double surfaces of the final fibre and $C_1,\ldots,C_m$ are its normalized triple curves. By \hyperlink{thm8.4}{Lemma 8.4} we may compute the restrictions on these normalizations. Indeed, the branch on each incident surface is finite over the triple curve and is an isomorphism at its generic normal crossings point. Being normal, it identifies with the same $C_i$ on all three surfaces. Write $\epsilon_{Si}=[C_i:S]$ for the incidence sign in $\partial$. We work geometrically and enlarge the finite residue field to define all strata, maps and choices below. This does not change $L$.

\textbf{Adjunction on a double surface.} Fix a generator of the log canonical bundle as in the proof of \hyperlink{thm8.5}{Lemma 8.5}. Its iterated residues in label order give a two-form $\beta_S$ on $S$ and a one-form $\eta_i$ on $C_i$. Since there are no quadruple points, $\operatorname{div}(\eta_i)=0$, so each $C_i$ has genus one. Write $D_S$ for the union on $S$ of the incident triple curves. The same adjunction calculation gives
\[
\fitformula{\operatorname{div}(\beta_S)=-D_S,\qquad
\operatorname{Res}_{C_i}(\beta_S)=\epsilon_{Si}\eta_i.}
\]
Indeed, if the omitted label occupies position $a$ in the ordered triple, starting at zero, moving it to the end has sign $(-1)^{2-a}=(-1)^a$. The pair $(S,D_S)$ is dlt with no zero-dimensional log canonical centres, hence plt. Its boundary consists of disjoint smooth curves and $K_S+D_S$ is Cartier and linearly trivial.

Only surfaces with $D_S\ne0$ contribute to $\partial$. For such a surface take the minimal resolution $f:Z\to S$, and write
\[
\fitformula{K_Z+D'=f^*(K_S+D_S)+E,}
\]
with $D'$ the strict transform. The exceptional discrepancies are integers greater than $-1$, so $E$ is effective. For every exceptional integral curve $J$, adjunction gives $K_Z\cdot J=2p_a(J)-2-J^2\ge0$, since a smooth rational exceptional curve of self-intersection $-1$ would contradict minimality. Also $D'\cdot J\ge0$. Thus $E\cdot J\ge0$ for all such $J$, and negative definiteness gives $E=0$. Both intersections on the left vanish. In particular $D'$ misses the exceptional locus. We identify $D'$ with $D_S$ and compute the restrictions from $M(S)$ on $Z$ by \hyperlink{thm8.4}{Lemma 8.4}.

\textbf{The restriction maps.} Since $K_Z\sim-D'$ and $D'\ne0$, we have $\kappa(Z)=-\infty$. By [\hyperlink{refLie}{Lie}, Theorems 4.4--4.5], $Z$ is rational or admits a morphism $r:Z\to C_0$ obtained by blowing up a geometrically ruled surface over a curve of positive genus. In the rational case $M(Z)=0$, and the exact sequence
\[
\fitformula{0\longrightarrow\omega_Z\longrightarrow\mathcal O_Z
\longrightarrow\mathcal O_{D'}\longrightarrow0}
\]
shows that $D'$ is connected, since $H^1(Z,\omega_Z)=0$.

In the second case every component of $D'$ is horizontal, since all components of fibres of $r$ are rational. Intersection with a general fibre gives total degree two over $C_0$. These maps are separable since $p>5$, so Riemann--Hurwitz gives $g(C_0)=1$. If $D'$ were a single bisection, the connecting map $H^1(D',\mathcal O_{D'})\to H^2(Z,\omega_Z)$ would be surjective since $H^2(Z,\mathcal O_Z)=0$. It would be an isomorphism between lines. Thus restriction from $H^1(Z,\mathcal O_Z)$ would vanish, although its composite with pullback from $C_0$ is injective by the trace for a degree-two map.

We are left with two sections $C_i,C_j$. Let $u:C_i\to C_j$ be their identification over $C_0$. Pullback by $r$ induces an isomorphism $M(C_0)\to M(Z)$, since projective bundles and blowups at smooth points preserve degree-one crystalline cohomology and we may take slopes below one. The two restrictions therefore contribute to $\operatorname{im}\partial$ the vectors
\[
\fitformula{\bigl(\epsilon_{Si}x,\ \epsilon_{Sj}(u^{-1})^*x\bigr),\qquad x\in M(C_i),}
\]
supported on these two curves.

\textbf{Compatibility around a circuit.} The forms on the two sections satisfy
\[
\fitformula{\epsilon_{Si}\eta_i+\epsilon_{Sj}u^*\eta_j=0.}
\]
To see this, choose a nonzero regular differential $\theta$ on $C_0$ and write $f^*\beta_S=\xi\wedge r^*\theta$ at the generic point of $Z$. The class of $\xi$ modulo differentials from the base defines a rational differential on the generic fibre $\mathbf P^1_{k(C_0)}$ with poles only at the two sections. Its two residues sum to zero. Multiplying by $\theta$ and pulling back to $C_i$ gives the displayed identity.

Form a graph whose vertices are the $C_i$, joining two vertices for each surface on which they are the two sections. In the cokernel, the relation from an edge identifies $x\in M(C_i)$ with
\[
\fitformula{-\epsilon_{Si}\epsilon_{Sj}(u^{-1})^*x\in M(C_j).}
\]
The same signed pullback on regular differentials carries $\eta_i$ to $\eta_j$. Along a closed walk the composite thus has the form $\delta v^*$, where $\delta=\pm1$, $v$ is an automorphism of $C_i$ and $\delta v^*\eta_i=\eta_i$.

Choose an origin on $C_i$. Up to translation, $v$ is an automorphism fixing the origin. In characteristic greater than three such automorphisms act faithfully on differentials, as is seen from the transformations $(x,y)\mapsto(a^2x,a^3y)$ of a short Weierstrass equation. Hence the part fixing the origin is $[\delta]$. Translations act trivially on degree-one crystalline cohomology and $[\delta]^*$ acts by $\delta$. Thus the composite on $M(C_i)$ is the identity.

The relations along a spanning tree of each connected component now leave one copy of $M(C_i)$, and the remaining edges impose no further relations. This includes isolated vertices. Each copy contributes one to $L$, since the two slopes of the first crystalline cohomology of an elliptic curve sum to one and lie in $[0,1]$. There is at least one vertex. By \hyperlink{thm8.3}{Lemma 8.3}, \hyperlink{thm8.4}{Lemma 8.4} and \hyperlink{eq21}{(21)},
\[
\fitformula{1\le L(E_2^{2,1})=L(G_1)=\tfrac12\dim G_1\le1.}
\]
This proves the claim and also shows that the graph is connected.

\subsection{Proofs of Theorems 1.1--1.3}

\begin{proof}[Proof of \hyperlink{thm1.1}{Theorem 1.1}]

Put $z=\dim G_0+\tfrac12\dim G_1$. The slope identity \hyperlink{eq21}{(21)} gives $z\le1$. Connectedness of $F$, \hyperlink{thm3.2}{Lemma 3.2} and \hyperlink{thm6.4}{Proposition 6.4} give the first two entries directly,
\[
\fitformula{g=\mathbf1_{\{d=0\}},\qquad \dim P=\mathbf1_{\{d=1\}}.}
\]
For $d\le1$, \hyperlink{thm8.4}{Lemma 8.4} gives $G_0=G_1=0$. For $d=2$ the \hyperlink{secTripleCurves}{triple-curve calculation} gives $\dim G_1=2$ and $G_0=0$. For $d=3$, Lemmas 8.4 and 8.5 give $\dim G_0\ge1$, so $z\le1$ forces $\dim G_0=1$ and $G_1=0$. This proves
\[
\fitformula{\left(g,\dim P,\tfrac12\dim G_1,\dim G_0\right)=\left(\mathbf1_{d=0},\mathbf1_{d=1},\mathbf1_{d=2},\mathbf1_{d=3}\right).}
\]
In particular,
\[
\hypertarget{eq24}{}\fitformula{\dim P=1-g-z,\qquad G_0=G_1=0\ \Longrightarrow\ \dim P=1-g.}\tag{24}
\]
For $r_X=0$ this proves sharpness of the bound of \hyperlink{thm5.2}{Proposition 5.2}.

\textbf{Independence of the model.} The weights and their multiplicities are determined by the characteristic roots of a lift of geometric Frobenius on $V_\ell$. Over a semistable field inertia acts trivially on the graded pieces of \hyperlink{eq6}{(6)}, so the lift is immaterial. Restriction to a further finite extension of residue degree $b$ raises the roots and $q$ to their $b$-th powers. Thus $\dim G_0$ and $\dim G_1$ do not depend on the chosen semistable field.

By \hyperlink{thm3.2}{Lemma 3.2} the remaining datum $g$ records uniqueness of the minimum of the canonical order. We recall the valuation comparison of Section 11. Take a common finite extension of two semistable fields, of ramification indices $e_1,e_2$, and use the same volume form. At the valuation of a component of the first model, a local equation $x_1\cdots x_a=\pi_2$ on the second gives $x_j=t^{b_j}u_j$, with $t$ a uniformizer of the common field, $u_j$ units and $\sum b_j=e_2$. The relative logarithmic differentials pull back to $d\log u_j$. Writing $\nu_i$ and $\nu'_j$ for the two sets of orders, we obtain
\[
\fitformula{e_1\nu_i\ge\sum_j b_j\nu'_j\ge e_2m_2.}
\]
Taking the minimum over $i$ gives $e_1m_1\ge e_2m_2$, and equality follows by symmetry.

At the centre of any minimizing component, every branch through the centre has $b_j>0$, so all these branches are themselves minimizing. If the second minimum is unique, the centre must lie on its one-branch locus. A proper centre there would kill the reduction of the pulled-back top form, by factoring it through a field of transcendence degree at most two over the residue field. This contradicts equality of the orders. Thus the two valuations coincide at the generic point, proving uniqueness on the first model too. This argument uses smoothness at the generic points of components after base change, and requires no regularity of the entire base change. It follows that $g$, then $\dim P$, and finally $d$ are independent of the choices.

\end{proof}

\begin{proof}[Proof of \hyperlink{thm1.2}{Theorem 1.2}]

Suppose $h>0$. By \hyperlink{thm8.3}{Lemma 8.3} and \hyperlink{thm8.2}{Proposition 8.2}, every root in $\mathcal R_{<1}$ has slope $1-1/h$. We have seen just before \hyperlink{eq21}{(21)} that they have a single weight $w$. If $d=0$, \hyperlink{eq23}{(23)} has just column zero, and in degree three it has only weight three. If $d=1$, then $g=0$, so \hyperlink{eq7}{(7)} gives
\[
\fitformula{0\le m^{0,3}(A)\le h_W^{0,3}(A)\le h^3(A,\mathcal O_A)=0.}
\]
By \hyperlink{eq20}{(20)} this eliminates weight three below slope one, and \hyperlink{eq22}{(22)} eliminates weights zero and one. The remaining weight is two. In dimensions two and three the equality $z=1$ and \hyperlink{eq21}{(21)} have already identified the weight as one and zero, respectively. In all four cases we obtain
\[
\fitformula{d=3-w.}
\]
Hence $w=3$ is equivalent to $d=0$. By connectedness, Lemmas 3.1--3.3 identify the latter condition with potential plt reduction over the working field.

If $h=0$, \hyperlink{eq21}{(21)} forces $z=0$, so $d\le1$. In this case \hyperlink{eq24}{(24)} says that $\rho_0$ is surjective exactly when $g=1$, equivalently when $d=0$.

\end{proof}

\begin{proof}[Proof of \hyperlink{thm1.3}{Theorem 1.3}]
Purity (W) kills $G_0,G_1,G_2$. By \hyperlink{eq24}{(24)} and \hyperlink{thm3.2}{Lemma 3.2}, $\dim P=1-g=\mathbf1_{\{s>1\}}$. Also $L(V_\ell^3)=L(G_3)=m^{0,3}(A)$ by \hyperlink{eq20}{(20)}. Hence \hyperlink{eq9a}{(9a)} and \hyperlink{eq7}{(7)} give
\[
\fitformula{d_W=1-r_X+L(V_\ell^2)-h_W^{0,3}(A).}
\]
Adding $\varepsilon_X$ gives \hyperlink{eq2}{(2)}. For $r_X=0$, Section 4.1 gives $L(V_\ell^2)=0$ and \hyperlink{thm4.1}{Lemma 4.1} gives $h_W^{0,3}(A)=g$.
\end{proof}

\medskip\noindent\textbf{A nonzero correction at good reduction.} Take $E:y^2=x^3-x$ over $\mathbf Q_7$ and $X=E^3$ with its smooth model. The reduction has trace zero by pairing $x$ and $-x$ in the character sum. The two slopes of $E$ are $1/2$, so all slopes of $V_\ell^2$ are one. The special fibre is an abelian threefold. Its crystalline cohomology is torsion free and its Hodge--de Rham sequence degenerates, so its Hodge--Witt numbers equal its Hodge numbers [\hyperlink{refJo}{Jo}, Section 2.36]. Thus $T^{0,2}(A)=3$, $h_W^{0,3}(A)=g=1$, and $B$ is empty. We obtain $\varepsilon_X=3$ and $d_W=-3$, in agreement with $P=0$.

\textbf{The contribution of a chain.} Assume $r_X=0$ and $d=1$ for this calculation. Purity (W) is unnecessary. Let $r$ be the number of edges of the path, and let $\Sigma$ be the common smooth minimal resolution of the normalized double surfaces from \hyperlink{thm7.1}{Lemma 7.1}. After a finite residue extension over which the identifications are defined, we claim that, with multiplicities,
\[
\hypertarget{eq25}{}\fitformula{\operatorname{Roots}(\Phi\mid D_{<1})=\operatorname{Roots}\bigl(H^2(\Sigma)\bigr)_{<1}.}\tag{25}
\]

\begin{proof}
The number of double surfaces alone would suggest $r$ copies of the multiset on the right.

Write $F_i$ for the components and $S_j$ for the double surfaces over the splitting field. Put $W^b(Z)=H^b(Z,\mathcal W_Z)$ for the rest of the proof. The two columns of \hyperlink{eq23}{(23)} give an exact sequence
\[
\fitformula{\begin{aligned}0\longrightarrow W^2(F_k)&\longrightarrow\bigoplus_i W^2(F_i)\xrightarrow{\delta}\bigoplus_{j=1}^{r}W^2(S_j)\\ &\longrightarrow W^3(F_k)\longrightarrow\bigoplus_i W^3(F_i)\longrightarrow0.\end{aligned}}
\]
The last zero uses $\dim S_j=2$. The first Witt group vanishes by \hyperlink{eq17}{(17)} and the divisorial description of $V_\ell^2$ in Section 4.1 together with \hyperlink{thm8.3}{Lemma 8.3}. The last direct sum also vanishes. Indeed the normalized components have Witt-rational singularities, and a smooth birational representative of each is the corresponding surviving original component. On it $h^3(\mathcal O)=0$ since $g=0$, so \hyperlink{eq7}{(7)} excludes every slope below one in degree three. In making this comparison one may use a common resolution as in Section 8.1.

Consider now the degree-two terms. Each edge contributes one copy of the roots on the right of \hyperlink{eq25}{(25)} by rationality of the surface singularities and [\hyperlink{refKM}{KM}]. Each interior vertex contributes the same roots. By \hyperlink{thm7.2}{Corollary 7.2} it is birational to $\mathbf P^1\times\Sigma$, and the additional degree-two class of $\mathbf P^1$ has slope one. Neither end contributes any root. Indeed let $T$ be an end and $\widetilde T$ a smooth projective birational representative. By \hyperlink{eq15}{(15)}, \hyperlink{thm4.1}{Lemma 4.1} and the calculation of \hyperlink{thm7.2}{Corollary 7.2},
\[
\fitformula{\chi(\mathcal O_{\widetilde T})=1-\tfrac12 q(\Sigma),\qquad q(\widetilde T)=\tfrac12 q(\Sigma).}
\]
As $h_W^{0,3}(\widetilde T)=0$, equation \hyperlink{eq7}{(7)} gives $h_W^{0,2}(\widetilde T)=\chi(\mathcal O_{\widetilde T})-1+q(\widetilde T)=0$.

Thus $\delta$ is injective and its source contributes $r-1$ copies of the same multiset that occurs $r$ times in its target. Taking the quotient and using \hyperlink{eq17}{(17)} proves \hyperlink{eq25}{(25)}. This reasoning includes $r=1$, when there are no interior vertices. By duality the slopes of $H^2(\Sigma)$ are symmetric about one. Hence $h=0$ for this chain precisely when all those slopes equal one, which is the supersingular alternative of the theorem.

\end{proof}

\subsection{Arithmetic consequences}

\textbf{The equality case in \hyperlink{thm5.2}{Proposition 5.2}.} Assume $r_X=0$ for this paragraph. Recall the subspaces $U(T)\subset H^2(T,\mathcal O_T)$ obtained from the obstruction to lifting line bundles, and write $Q(T)=H^2(T,\mathcal O_T)/U(T)$. There is an exact sequence
\[
\fitformula{0\longrightarrow Q(A)\xrightarrow{\bar\rho}Q(B)\longrightarrow P\longrightarrow0.}
\]
Indeed the dimension formula says that the lower bound in \hyperlink{thm5.2}{Proposition 5.2} is attained. Both error terms in its proof must vanish. The first gives injectivity of $\bar\rho$, and the second then gives $\rho_0(U(A))=U(B)$. Thus the map to $P$ factors through $Q(B)$ and has precisely the indicated kernel. In particular every restriction class in $U(B)$ can be lifted to a class in $U(A)$. This conclusion concerns an actual map in characteristic $p$, although the proof of equality used Frobenius weights.

The two terms in the strict domino formula have a useful extension to all irregularities. Recall $\varepsilon_X$ from Theorem 1.3. Its definition makes sense independently of (W).

\begin{corollary}\hypertarget{thm8.6}{}\label{thm:8.6}
For $X$ as in Section 1.2 set $c_3=T^{0,3}(A)+g-h_W^{0,3}(A)$ and $c_2=d_W+\varepsilon_X$, where $d_W=T^{0,2}(B)-T^{0,2}(A)$. Then
\[
\hypertarget{eq26}{}\fitformula{g=L(G_3)+c_3,\qquad \dim P=L(G_2)+c_2,\qquad c_3+c_2=\mathbf1_{\{h=0\}}.}\tag{26}
\]

Both $c_3$ and $c_2$ are nonnegative. For $h>0$ they vanish. For $h=0$, $c_3=1$ detects a point and $c_2=1$ detects a one-dimensional complex. When $r_X=0$, $c_3=T^{0,3}(A)$ and $c_2=d_W$.
\end{corollary}

\begin{proof}

Equations \hyperlink{eq7}{(7)} and \hyperlink{eq20}{(20)} give the first equality. In \hyperlink{eq9a}{(9a)} substitute $L(V_\ell^3)=z+L(G_2)+L(G_3)$ and $h_W^{0,3}(A)=L(G_3)+T^{0,3}(A)$. Using \hyperlink{eq24}{(24)} gives the second equality. The third follows by addition and \hyperlink{eq21}{(21)}. If $h>0$, Theorem 1.2 locates the sole contribution to $L(V_\ell^3)$ in weight $3-d$, and that contribution is one. Hence $c_3=c_2=0$. If $h=0$, these two terms are $g$ and $\dim P$. The strict specialization follows from Lemma 4.1 and Section 4.1.

\end{proof}

Let $(r_\ell,N_\ell)$ be the Weil--Deligne parameter of $V_\ell$, $\ell\ne p$, over the semistable field. Frobenius on $V_\ell$ and on $r_\ell$ has the same characteristic polynomial since the monodromy correction acts trivially on every weight quotient. Inertia on $V_\ell$ is unipotent, so vanishing of $N_\ell$ is equivalent here to unramifiedness. Before this extension the corresponding statement is potential unramifiedness.

\begin{corollary}\hypertarget{thm8.7}{}\label{thm:8.7}
Under the hypotheses of Section 1.2, potential plt reduction implies $N_\ell^2=0$, and $G_2(1)$ becomes trivial after semisimplification and a finite residue extension. If $G_3$ contains a root of slope below one, there is plt reduction over the working field.

\end{corollary}

\begin{proof}

Lemmas 3.2--3.3 identify potential plt reduction with $d=0$. Then $G_0=G_1=0$ and duality removes $G_5,G_6$. Monodromy lowers weights by two, proving the bound. By \hyperlink{thm1.2}{Theorem 1.2}, $G_2$ has no slope below one if $d=0$.

Pass to the common finite extension of \hyperlink{thm8.3}{Lemma 8.3}. The characteristic polynomial on $V_\ell$ there has rational coefficients. Its factor of weight two also has rational coefficients because Weil weight is invariant under algebraic conjugacy. Write $q'$ for the new residue cardinality. Each root $\alpha$ of this factor is an algebraic integer by \hyperlink{eq6}{(6)}. Every conjugate has slope at least one, so $\alpha/q'$ is integral at every place above $p$ and is integral away from $p$ as well. Its complex absolute values are all one. Kronecker's theorem gives the asserted finite order after twisting, and a further residue extension kills those roots of unity. If $G_3$ contains a root of slope below one, Theorem 1.2 gives $d=0$ and the working model itself ends in a plt fibre.

\end{proof}

\begin{corollary}[dimension and monodromy]\hypertarget{thm8.8}{}\label{thm:8.8}
Work in the setting of Section 1.2. Then
\[
\hypertarget{eq27}{}\fitformula{\begin{aligned}d=3&\iff N_\ell^3\ne0,\\ d=2&\iff N_\ell^3=0,\ N_\ell^2\ne0,\\ d=0&\iff N_\ell^2=0,\ P=0,\\ d=1&\iff N_\ell^2=0,\ P\ne0.\end{aligned}}\tag{27}
\]

If $G_2$ has no root of slope below one and $N_\ell=0$ with $h>0$, the model gives plt reduction. For $N_\ell=0$ and $h=0$, \hyperlink{eq27}{(27)} retains the coherent test. When only the square of monodromy vanishes, weight two can also occur for nonzero $D_{<1}$.
\end{corollary}

\begin{proof}

If $G_0\ne0$, the isomorphism $N^3:G_6\to G_0(-3)$ gives $N^3\ne0$. If $G_0=0$, duality removes $G_6$, so lowering weight by six gives the zero map. With these two extremes absent, the only possible nonzero part of $N^2$ runs from weight five to weight one, and is an isomorphism by \hyperlink{thmB.1}{Proposition B.1}. Thus $N^2=0$ if and only if $G_0=G_1=0$. Now apply \hyperlink{thm1.1}{Theorem 1.1} and distinguish the two remaining cases by \hyperlink{eq1}{(1)}. Lemmas 3.1--3.3 identify the third line with \hyperlink{eqII}{(II)}.

For the extra assertion $N=0$ removes weights zero and one. The extra hypothesis removes low roots in weight two. By \hyperlink{eq20}{(20)} every low root must therefore have weight three, giving $d=0$. When the middle isomorphism also holds and $N=0$, we have $G_2=0$ and the extra hypothesis follows.

\end{proof}

\begin{proof}[Proof of \hyperlink{thm1.5}{Corollary 1.5}]

Suppose $d=1$. As in the proof of \hyperlink{thm8.7}{Corollary 8.7}, pass to an extension over which the weight-two factor has rational coefficients. This does not change the dimensions of the weight quotients or the multiplicities of normalized slopes. Write $q$ for the residue cardinality after this extension. \hyperlink{thm1.2}{Theorem 1.2} puts all $h$ roots of slope less than one in $G_2$.

Choose a complex embedding of the splitting field, enlarging to a normal field if necessary. Since every root $\alpha$ on $G_2$ has weight two, complex conjugation carries it to $q^2/\alpha$. The multiset is stable under this involution, with multiplicities. Returning to the fixed place above $p$, we obtain
\[
\fitformula{s_q(q^2/\alpha)=2-s_q(\alpha).}
\]
The $h$ roots of slope less than one are therefore paired with $h$ roots of slope greater than one. In fact, if $m_1$ is the multiplicity of slope one on $G_2$, then $\dim G_2=2h+m_1$.

Only weights two, three and four occur when $d=1$. In the splitting into Frobenius spaces the only possible nonzero component of $N_\ell$ goes from weight four to weight two. The middle isomorphism thus gives $\operatorname{rank}N_\ell=\dim G_2$. Finally $N_\ell^2=0$ leaves just $d=0$ and $d=1$ by \hyperlink{eq27}{(27)}. The strict rank inequality rules out the latter, and \hyperlink{thm3.2}{Lemma 3.2} gives the asserted model.

\end{proof}

\textbf{Point counts.} Let $k_n/k$ have degree $n$. By \hyperlink{eq17}{(17)} and [\hyperlink{refBBE}{BBE}, Corollary 1.3], the part of the zeta function of $F_k$ of slopes below one is the alternating product of the Frobenius determinants on $(D^i)_{<1}$. Only degrees zero through three occur, by the dimension of the special fibre or the degree bound in the proof of \hyperlink{eq9a}{(9a)}. Taking logarithmic derivatives gives
\[
\hypertarget{eq28}{}\fitformula{\# F_k(k_n)\equiv\sum_{i=0}^3(-1)^i\operatorname{Tr}\bigl(\Phi^n\mid(D^i)_{<1}\bigr)\pmod{q^n}.}\tag{28}
\]
The congruence is $p$-adic. All discarded roots have slope at least one. It holds on every intermediate special fibre by the same Witt cohomology comparison.

If $r_X=0$, the middle two terms vanish and the right side becomes $1-\operatorname{Tr}(\Phi^n\mid D_{<1})$. For $h=0$ a path and a point then both have count $1$ modulo $q^n$ for every $n$. For irregular threefolds the two extra terms can change the answer, as in Appendix A.

\subsection{Two components and the divisor Tate conjecture}

We return to the situation of Section 2.3. The coherent restriction map detects regular residues. To compute monodromy we now use the difference of restrictions with rational étale coefficients. Consider a projective strictly semistable model with precisely two smooth geometric components meeting along one smooth connected surface $S$. We use neither (M) nor (W) in the following calculation. Put
\[
\fitformula{H=H^2(S,\mathbf Q_\ell(1)),\qquad U_S=\operatorname{im}\bigl(H^2(A,\mathbf Q_\ell(1))\xrightarrow{\rho}H\bigr)}
\]
and use the intersection form on $H$. The letter $U_S$ in this subsection denotes a space of restrictions. It is unrelated to the crystalline subrepresentation of \hyperlink{thm8.2}{Proposition 8.2}.

\begin{proposition}\hypertarget{thm8.9}{}\label{thm:8.9}
Up to the common Tate twist, the only possible nonzero graded map of monodromy in degree three is
\[
\hypertarget{eqR1}{}\fitformula{N_\ell: U_S^\perp\longrightarrow H/U_S,\qquad x\longmapsto [x].}\tag{R1}
\]

Consequently weight--monodromy in degree three is equivalent here to nondegeneracy of $U_S$. Under this condition
\[
\hypertarget{eqR2}{}\fitformula{\operatorname{rank}N_\ell=b_2(S)-\dim U_S,\qquad N_\ell=0\iff U_S=H.}\tag{R2}
\]
\end{proposition}

\begin{proof}
In row two of \hyperlink{eq6}{(6)}, the last term is $H^2(S)$ and the incoming arrow is restriction. In row four the first term is $H^2(S)(-1)$ and the outgoing arrow is signed Gysin to $H^4(A)$. The projection formula identifies its kernel with the orthogonal complement of the restriction image after twist. The operator from column $-1$ to column $1$ is induced by the identity on the common surface term of the first page. Orientations can be chosen to give the sign in \hyperlink{eqR1}{(R1)}. There are no columns farther out. In degree three the only possible weights are $2,3,4$, so this computes the entire rank. The two spaces have the same dimension and the kernel is $U_S\cap U_S^\perp$.

\end{proof}

\begin{corollary}\hypertarget{thm8.10}{}\label{thm:8.10}
Suppose $U_S$ is spanned over $\mathbf Q_\ell$ by classes of divisors on $S$. Then \hyperlink{eqR2}{(R2)} holds. A sufficient condition for this hypothesis is finite Frobenius action on $H$ together with the divisor Tate conjecture for both components after a common residue extension on which Frobenius acts trivially on $H$.

\end{corollary}

\begin{proof}

The image contains the class of the restriction of a relatively ample line bundle. On the rational span of the indicated divisors the form is nondegenerate by the surface Hodge index theorem, since the orthogonal complement to that ample class is negative definite modulo numerical equivalence. Divisor classes modulo numerical equivalence with rational coefficients agree with rational Néron--Severi classes and inject after extension of scalars by the Kummer sequence. Thus nondegeneracy persists over $\mathbf Q_\ell$.

For the sufficient condition take Frobenius $\Phi$ over the stated extension. On each component $A_i$ the divisor subspace of $H^2(A_i,\mathbf Q_\ell(1))$ spanned by divisors defined over that field has nondegenerate pairing $(x,y)\mapsto\deg(xyL)$ for the chosen ample class $L$, by the Hodge index theorem for divisors. This follows also by restricting to a smooth ample surface and using the numerical Hodge index theorem. The pairing is perfect on the whole cohomology by hard Lefschetz. Split off the divisor subspace orthogonally. Tate surjectivity says its complement has no fixed vectors. Hence $\Phi-1$ is invertible on that complement. The restriction map kills the complement since the target is fixed by $\Phi$. This gives the claimed spanning property without a separate semisimplicity assumption.

\end{proof}

The Hodge index theorem applies to a space spanned by rational divisor classes. Merely knowing that a subspace of $H$ is contained in the $\mathbf Q_\ell$-span of divisors does not give that conclusion. An anisotropic form over the rationals can become isotropic over $\mathbf Q_\ell$. This is the reason for taking the fixed part on the source in \hyperlink{thm8.10}{Corollary 8.10}.

\subsection{A rank bound when the original fibre has no triple curves}

Consider a split projective strictly semistable model of a strict Calabi--Yau threefold. Assume in this subsection that $Y^{(3)}$ is empty on this model. We do not assume (M), (W), or the middle monodromy isomorphism. Write $B=\coprod_e S_e$ for the disjoint union of the connected double surfaces. Set
\[
\fitformula{H_B=\bigoplus_e H^2(S_e,\mathbf Q_\ell(1)),\qquad U=\operatorname{im}\bigl[H^2(A,\mathbf Q_\ell(1))\longrightarrow H_B\bigr],}
\]
with signed restriction and the orthogonal sum of the intersection forms. Define an integer $a$ over the rationals by
\[
\fitformula{a=\operatorname{rank}_{\mathbf Q}\left[\bigoplus_i\operatorname{NS}(A_i)_{\mathbf Q}\longrightarrow\bigoplus_e\operatorname{NS}(S_e)_{\mathbf Q}\right].}
\]
Here the Néron--Severi groups are geometric. This image is generated by signed restrictions of divisor classes on the components. In particular $a$ can be smaller than the sum of the Picard numbers of the double surfaces.

\begin{proposition}[the tree case]\hypertarget{thm8.11}{}\label{thm:8.11}
Put $b=b_2(B)$ and $u=b_2(A)-b_2(X)-n_2$. The dual graph of the original fibre is a tree, $\dim U=u$, and $n_2\le a\le u$. For every prime $\ell\ne p$ one has
\[
\hypertarget{eqR3}{}\fitformula{\max\{0,b-2u+a\}\ \le\ \operatorname{rank} N_\ell\ \le\ b-u.}\tag{R3}
\]
If inertia has finite image at one prime and $a\ge b-1$, the whole of $H^3$ is pure of weight three at every prime different from $p$.
\end{proposition}

\begin{proof}
Connectedness follows from properness and the geometrically connected generic fibre. With no triple curves, the cokernel of the graph coboundary $H^0(A)\to H^0(B)$ is $\operatorname{Gr}^W_0H^1(X_{\bar K})$. This group vanishes by strictness. The graph is therefore a tree, with a separate edge for each connected double surface.

The row of weight two in \hyperlink{eq6}{(6)} becomes
\[
\fitformula{H^0(B)(-1)\longrightarrow H^2(A)\longrightarrow H^2(B).}
\]
The first arrow is injective because its kernel contributes to $H^1(X_{\bar K})$. The cohomology at the middle term has dimension $b_2(X)$ by purity of $H^2(X_{\bar K})$ in Section 4.1. This proves the formula for $u$. The last cokernel has dimension $b-u$. As in \hyperlink{thm8.9}{Proposition 8.9}, Gysin is adjoint to restriction. Identifying the two copies of the double-surface term on the first page gives
\[
\fitformula{\operatorname{rank}N_\ell=b-u-\dim(U\cap U^\perp).}
\]
Indeed there are only three columns, so the map from weight four to weight two accounts for the entire rank.

Let $R_{\mathbf Q}$ be the rational image defining $a$. A relatively ample line bundle on the model induces an ample class $L_e$ on each $S_e$. Prescribe any rational numbers $t_e$ on the oriented edges. Starting at a root and proceeding along the unique paths, choose numbers $c_i$ at the vertices whose signed differences are the $t_e$. Restricting $c_i$ times the polarization on $A_i$ now gives the tuple $(t_e L_e)_e$. Thus the independent polarization lines all belong to $R_{\mathbf Q}$.

The sum of these lines is positive definite. Its orthogonal complement in $\bigoplus_e\operatorname{NS}(S_e)_{\mathbf Q}$ is negative definite by the surface Hodge index theorem on each summand. Consequently $R_{\mathbf Q}$ is nondegenerate and has dimension at least $n_2$. The Kummer sequence realizes $R_{\mathbf Q}\otimes\mathbf Q_\ell$ as a nondegenerate subspace of $U$. Its orthogonal complement inside $U$ has dimension $u-a$ and contains $U\cap U^\perp$. Substitution proves \hyperlink{eqR3}{(R3)}.

Finally, finite inertia forces $2(b-u)\le b-a$. If $a\ge b-1$, integrality gives $b-u=0$. All three integers $a,b,u$ are independent of $\ell$, by their definitions and comparison for smooth projective varieties. Both outer terms $G_2$ and $G_4$ therefore vanish at every prime, which proves the assertion.
\end{proof}

When $a=u$ both bounds give the exact rank $b-u$. In this case only the restriction image needs to be generated by divisors. No hypothesis on the algebraicity of the kernel of restriction enters the calculation. The estimate also applies to components that will disappear in the relative program, since all three terms in the spectral sequence were computed on the initial model.

Even if the rational restriction is surjective, there is still a question about its integral image. To see which integral information is needed, we return to the log de Rham complex of the original special fibre.

\clearpage

\section{An integral obstruction on the semistable fibre}

Consider the two-component situation of Sections 2.3 and 8.7. Even if rational restriction is surjective, a class on the double surface may lift only after inverting $p$. To measure the obstruction to lifting integrally we compare the dimension of logarithmic de Rham cohomology on the special fibre with the second Betti number of the generic fibre. The strata give a lower bound for the difference. Section 10 gives an upper bound in terms of absolute ramification and integral étale torsion.

Throughout this section we impose the hypotheses of Section 1.2 and the additional \emph{strict Calabi--Yau} condition
\[
\fitformula{H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0.}
\]
These vanishings concern the generic fibre. They enter the calculation of the first three rows of \hyperlink{eq6}{(6)}. Under (W) the geometric equality $\dim P=1-g=\mathbf1_{\{s>1\}}$ of \hyperlink{thm1.3}{Theorem 1.3} holds without them. In the strict case the same theorem recovers $\dim P=T^{0,2}(B)-T^{0,2}(A)$.

Write $a=n_1$, $b=n_2$, $c=n_3$ for the numbers of components, double surfaces and triple curves on the original geometric fibre, counting connected strata separately. We retain $n_4$ for the number of quadruple points.

Return to the original model and write $Y=\mathcal A_k$. Let $k^{\log}$ denote the standard log point and equip $Y$ with the log structure induced by the model. Define
\[
\fitformula{J=\dim H^2_{\log\mathrm{dR}}(Y/k^{\log})-b_2(X).}
\]
Here the log point is given by the chart $\mathbf N\to k$, $1\mapsto0$. The relative log de Rham complex on $Y$ has the usual smooth generators and the logarithmic generators $d\log x_i$ on a crossing chart. They satisfy $x_i\,d\log x_i=dx_i$ and $\sum d\log x_i=0$. We write $H^j_{\log\mathrm{dR}}$ for hypercohomology of this complex. The integer $J$ compares its dimension with the characteristic-zero Betti number. It need not be identified with the dimension of the cokernel in \hyperlink{eq1}{(1)}.

\begin{proposition}\hypertarget{thm9.1}{}\label{thm:9.1}
Suppose $X$ is strict Calabi--Yau and (W) holds. If the original strictly semistable model has no triple curves and $s>1$, then $J\ge1$. The relative canonical bundle of the original model need not be trivial.

\end{proposition}

\begin{proof}

Strictness gives $H^1(X_{\bar K},\mathbf Q_\ell)=0$ and makes $H^2(X_{\bar K},\mathbf Q_\ell)$ divisorial, by Hodge decomposition and the Lefschetz theorem on $(1,1)$-classes. Thus the latter group is pure of weight two and its dual in degree four is pure of weight four. Together with (W), this leaves only the constants in row zero of \hyperlink{eq6}{(6)}, no cohomology in row one and only $H^2(X_{\bar K},\mathbf Q_\ell)$ in row two. Since $C=D=\varnothing$, their Euler characteristics give
\[
\fitformula{a-b=1,\qquad b_1(A)=b_1(B),\qquad b_2(X)=b_2(A)-b_2(B)-b.}
\]

By \hyperlink{thm1.3}{Theorem 1.3} the coherent cokernel $P$ has dimension one. Choose a nonzero functional on it and an active surface $S$. By \hyperlink{thm6.4}{Proposition 6.4} and \hyperlink{thm7.1}{Lemma 7.1}, $S$ is birational to a K3 or abelian surface. It is obtained from that minimal surface by point blowups. The map $H^2_{\mathrm{dR}}(S)\to H^2(S,\mathcal O_S)$ is onto and crystalline cohomology is torsion free. For K3 surfaces see [\hyperlink{refLi}{Li}, Proposition 2.5]. For an abelian surface these assertions follow from the exterior algebra description of cohomology and the degree-one Hodge filtration. Each point blowup adds only a divisor class in degree two.

For a smooth stratum $T$ the universal coefficient sequence for crystalline cohomology reads
\[
\fitformula{0\to H^j_{\mathrm{cris}}(T/W(k))/p\to H^j_{\mathrm{dR}}(T/k)\to H^{j+1}_{\mathrm{cris}}(T/W(k))[p]\to0.}
\]
Let $V_T$ be the image of the left term in degree two, and put $t_j(T)=\dim_k H^j_{\mathrm{cris}}(T/W(k))[p]$. The dimension of $V_T$ is $b_2(T)+t_2(T)$. On the chosen surface $S$, $V_S$ is all of second de Rham cohomology. The composite $V_S\to H^2(S,\mathcal O_S)\to P$ is surjective, since its dual is nonzero on our chosen functional. On the other hand $V_A$ maps to zero in $P$ by the definition of the cokernel. Thus restriction on $V_A$ has rank at most $\dim V_B-1$. Enlarging the source to all of $H^2_{\mathrm{dR}}(A)$ increases the rank by at most the dimension $t_3(A)$ of the last term in the sequence. For the rank $u$ of the full restriction we obtain
\[
\hypertarget{eq29}{}\fitformula{u\le t_3(A)+b_2(B)+t_2(B)-1.}\tag{29}
\]
For the ordinary gluing complex $M^\bullet=\ker(\Omega_A^\bullet\to\Omega_B^\bullet)$ and relative log de Rham complex $\mathcal L^\bullet$ on $Y$, one has
\[
\fitformula{0\to M^\bullet\to\mathcal L^\bullet\to Q^\bullet\to0,\qquad Q^0=0,\quad Q^1\simeq\mathcal O_B .}
\]
On the chart $xy=0$, the module of compatible ordinary one-forms is generated by the common smooth directions and $dx,dy$. In the relative log complex $d\log y=-d\log x$, while $dx=x\,d\log x$ and $dy=-y\,d\log x$. Thus the quotient in degree one is generated by $d\log x$ with annihilator $(x,y)$. Ordering the branches fixes the sign, and changing $x$ by a unit adds an ordinary form. The injection in each degree can be checked on the dense smooth loci of the two branches.

Put $a_j=h^j_{\mathrm{dR}}(A)$ and $b_j'=h^j_{\mathrm{dR}}(B)$. The termwise surjection $\Omega_A^\bullet\to\Omega_B^\bullet$ gives, by its long exact sequence,
\[
\fitformula{\dim\mathbb H^2(M^\bullet)\ge a_2-u+b'_1-a_1.}
\]
The quotient in degree one costs at most $h^0(\mathcal O_B)=b$. Since $t_1=0$ by the universal coefficient sequence in degree zero, we have
\[
\fitformula{a_2-a_1=b_2(A)-b_1(A)+t_3(A),\qquad b'_1=b_1(B)+t_2(B).}
\]
Substitution of \hyperlink{eq29}{(29)} cancels both torsion terms. The lower bound for second log de Rham cohomology is $b_2(A)-b_2(B)-b+1=b_2(X)+1$.

\end{proof}

\begin{corollary}\hypertarget{thm9.2}{}\label{thm:9.2}
Assume that $X$ is a strict Calabi--Yau threefold, that (W) holds and that there are no triple curves, as in \hyperlink{thm9.1}{Proposition 9.1}, with no restriction on $s$. Suppose $2e_K<p-1$, where $e_K=v_K(p)$ and $v_K(\pi)=1$. If $H^2_{\mathrm{\acute et}}(X_{\bar K},\mathbf Z_p)$ and $H^3_{\mathrm{\acute et}}(X_{\bar K},\mathbf Z_p)$ are torsion free, then the terminal fibre is irreducible and gives plt reduction.

\end{corollary}

\begin{proof}

The mod $p$ case of Caruso's comparison [\hyperlink{refCa}{Ca}, Theorems 1.1, 2.3.12, 4.1.24] permits $n=1$ and $i=r=2$. We spell out the numerical specialization used here. The dimension of the representation equals the rank of the free $S_1$-module in the comparison. In the proof of [\hyperlink{refCa}{Ca}, Section 4.1.3, pp. 47--48 of the author version], this rank is the rank of the filtration quotient over $k[u]/u^{e_K}$. Its $e_K$ successive pieces each have dimension $h^2(\overline{\mathcal O}^{\mathrm{st}})$, the log crystalline dimension over the standard residue log point. Log smooth comparison identifies this with log de Rham dimension. Thus
\[
\fitformula{J=\dim_{\mathbf F_p}H^2_{\mathrm{\acute et}}(X_{\bar K},\mathbf F_p)-b_2(X)=0.}
\]
The final equality is the multiplication-by-$p$ sequence and characteristic-zero comparison. Apply \hyperlink{thm9.1}{Proposition 9.1}.

\end{proof}

The bound concerns the actual field of semistable reduction. At higher ramification the log de Rham dimension can still be tested directly. No assertion about the comparison at the boundary $2e_K=p-1$ is needed.

\subsection{The correction contributed by triple curves}

We now allow all intersection depths. Work over $\bar k$ with $X$ strict Calabi--Yau, $\mathcal A$ strictly semistable and (W) in force. For the following calculation we do not use (M). The same description of the cohomology of rows zero, one and two of \hyperlink{eq6}{(6)} as in the proof of \hyperlink{thm9.1}{Proposition 9.1} gives
\[
\hypertarget{eqT1}{}\fitformula{\begin{gathered}a-b+c-n_4=1,\qquad b_1(A)-b_1(B)+b_1(C)=0,\\ b_2(X)=b_2(A)-b_2(B)+2c-b-n_4=b_2(A)-b_2(B)+c-a+1.\end{gathered}}\tag{T1}
\]
Indeed in row two the entries in columns $-1,0,1,2$ have dimensions $b,b_2(A)+c,b_2(B)+n_4,c$. Its only surviving cohomology is in column zero.

Use the spaces $V_T$ of \hyperlink{thm9.1}{Proposition 9.1} including the image of crystalline torsion. Define
\[
\hypertarget{eqT2}{}\fitformula{\begin{aligned}\Psi:V_B&\longrightarrow H^2_{\mathrm{dR}}(C)\oplus P,\\ x&\longmapsto(\rho_{BC}x,[\operatorname{pr}_0 x]),\qquad \varepsilon=\dim\operatorname{coker}\Psi .\end{aligned}}\tag{T2}
\]
The first coordinate is alternating restriction. The second is induced by projection of the de Rham complex to functions in degree zero and passage to \hyperlink{eq1}{(1)}. This construction requires no degeneration of the Hodge spectral sequence.

\begin{proposition}\hypertarget{thm9.3}{}\label{thm:9.3}
Under the strict Calabi--Yau, strict semistability and purity hypotheses above one has
\[
\hypertarget{eqT3}{}\fitformula{J\ \ge\ \dim\operatorname{coker}(V_A\to V_B)-c\ \ge\ \dim P-\varepsilon,\qquad \dim P\ge1-g .}\tag{T3}
\]

\end{proposition}

\begin{proof}
The last inequality is \hyperlink{thm5.2}{Proposition 5.2}. Put $M^\bullet$ equal to the compatible tuples of ordinary forms on the components of $Y$ and write $\mathcal L^\bullet$ for the relative log de Rham complex. All strata complexes are pushed forward to $Y$. The following sequence is termwise exact.
\[
\fitformula{0\to M^\bullet\to\Omega_A^\bullet\to\Omega_B^\bullet\to\Omega_C^\bullet\to\Omega_D^\bullet\to0 .}
\]
One may check this on a normal crossings chart. Fix a differential monomial in the ambient coordinates and a coefficient monomial. The permitted faces are indexed by coordinates absent from both the coefficient support and the differentials. Their augmented simplex complex is exact. Taking all monomials also identifies $M^\bullet$ with the image of ordinary forms on $Y$. These computations commute with étale localization.

The map of ordinary forms into log forms therefore factors as an inclusion $M^\bullet\hookrightarrow\mathcal L^\bullet$. Indeed a section restricting to zero on the smooth dense parts of all components vanishes in either image, by local freeness of log forms on $Y$ and ordinary forms on the smooth components. The quotient $Q^\bullet$ has $Q^0=0$ and
\[
\fitformula{Q^1\simeq\operatorname{coker}(\mathcal O_Y\to\mathcal O_A)\simeq\ker(\mathcal O_B\to\mathcal O_C).}
\]
Modulo ordinary forms the generators $d\log x_i$ have relations $x_i d\log x_i=0$ and $\sum_i d\log x_i=0$. Changing a parameter by a unit adds an ordinary form. This proves the global description. Write $\Delta$ for the original dual complex and $u_1=\dim H^1(\Delta,\bar k)$. Its connectedness gives
\[
\hypertarget{eqT4}{}\fitformula{\dim\mathbb H^1(Q^\bullet)\le h^0(Q^1)=a-1+u_1 .}\tag{T4}
\]
Put $A_j=h^j_{\mathrm{dR}}(A)$ and use $B_j,C_j$ analogously. Write $r_0$ for the rank of the full restriction on second de Rham cohomology from $A$ to $B$. In the spectral sequence of the four columns for $M^\bullet$, the initial sum in total degree two is $A_2+B_1+c$. Incoming differentials cost at most $A_1+b-(a-1)-u_1$. Indeed the constants have already hit $a-1$ dimensions, and the $E_2^{1,0}$ term of dimension $u_1$ survives for degree reasons. Outgoing differentials hit column one of row two in rank exactly $r_0$ on the first page. The only other targets are $(2,1)$ and $(3,0)$, which together have initial dimension $C_1+n_4$. A given target loses each dimension at most once across all pages. Thus by \hyperlink{eqT1}{(T1)}
\[
\fitformula{\dim\mathbb H^2(M^\bullet)\ge A_2-A_1+B_1-C_1-r_0+u_1 .}
\]
Subtracting \hyperlink{eqT4}{(T4)} cancels $u_1$. No assertion about the absence of $p$-torsion in integral cohomology of $\Delta$ is needed.

The same universal coefficient calculation as in \hyperlink{thm9.1}{Proposition 9.1} gives $A_2-A_1=b_2(A)-b_1(A)+t_3(A)$ and $B_1=b_1(B)+t_2(B)$. Moreover $C_1=b_1(C)$ by torsion freeness for curves. Since $V_A$ has codimension $t_3(A)$ and $V_B$ has dimension $b_2(B)+t_2(B)$,
\[
\fitformula{r_0\le t_3(A)+b_2(B)+t_2(B)-\dim\operatorname{coker}(V_A\to V_B).}
\]
Substitute and use \hyperlink{eqT1}{(T1)}. This proves the first inequality. Two successive alternating restrictions compose to zero, and the second coordinate of \hyperlink{eqT2}{(T2)} kills the image of $V_A$ by functoriality. The rank $c+\dim P-\varepsilon$ of $\Psi$ is therefore at most the cokernel dimension.

\end{proof}

\begin{corollary}\hypertarget{thm9.4}{}\label{thm:9.4}
Under the hypotheses of \hyperlink{thm9.3}{Proposition 9.3}, use the sequence (M) of Section 2.2. If $\Psi$ is onto and $J=0$, the final fibre gives plt reduction. The equality $J=0$ holds under the ramification and torsion conditions of \hyperlink{thm9.2}{Corollary 9.2} even with triple curves. At arbitrary ramification it is equivalent to the absence of $\pi$-torsion in both $L^2$ and $L^3$, where $L^j=\mathbb H^j(\mathcal A,\Omega^\bullet_{\mathcal A/R,\log})$.

\end{corollary}

\begin{proof}

When $\Psi$ is onto, $\varepsilon=0$, so \hyperlink{eqT3}{(T3)} and $J=0$ imply $P=0$. By the geometric equality of \hyperlink{thm1.3}{Theorem 1.3}, $s=1$. Apply \hyperlink{thm3.2}{Lemma 3.2}. The comparison argument in \hyperlink{thm9.2}{Corollary 9.2} makes no restriction on the intersection depths. For the last assertion the differential sheaves are $R$-flat. Multiplication by $\pi$ in the relative complex and comparison on the characteristic-zero generic fibre give
\[
\hypertarget{eqT5}{}\fitformula{J=\dim_k L^2[\pi]+\dim_k L^3[\pi].}\tag{T5}
\]
This also displays precisely which integral torsion must be tested after a ramified extension.

\end{proof}

\subsection{A test by degrees of divisors}

\begin{proposition}\hypertarget{thm9.5}{}\label{thm:9.5}
Suppose $V_B\to H^2(B,\mathcal O_B)$ is onto. Form the signed matrix whose rows are triple curves $C_j$ and whose columns are divisors on individual double surfaces $S$. Its entries are $\pm\deg(\mathcal O_S(H)|_{C_j})$ with the incidence signs, and zero off the incidence relation. If a finite collection of columns has rank $c$ modulo $p$, then $\Psi$ is onto.

In the absence of quadruple points mark a row when $C_j$ has self-intersection prime to $p$ on at least one such $S$. Write $I$ for the unmarked rows. The rank condition holds if $p\nmid 2g(C_j)-2$ for $j\in I$ and the cellular coboundary matrix from edges to faces restricted to rows $I$ has rank $|I|$ over $\mathbf F_p$.

\end{proposition}

\begin{proof}

First lift the $P$-coordinate. Crystalline first Chern classes belong to $V_B$ after reduction. Their de Rham representatives use logarithmic derivatives of transition functions, hence map to zero in the cohomology of functions. Their restrictions to curves give exactly the displayed degrees under the trace map. Full row rank thus allows us to correct the remaining coordinates independently.

If there are no quadruple points, distinct triple curves on a fixed surface are disjoint. The column for $C_j$ itself on a marking surface isolates that row. On every $S$ take the divisor $K_S+\sum_{C_j\subset S}C_j$. Adjunction gives degree $2g(C_j)-2$ on each incident curve. Modulo the marked coordinates these columns form
\[
\fitformula{\operatorname{diag}\bigl(2g(C_j)-2\bigr)_{j\in I}\,(\partial^1_\Delta)_{I,*}.}
\]
The stated hypotheses give the rank.

\end{proof}

For example, if $\Delta$ is contractible, there are no quadruple points and every triple curve is rational, this degree condition is automatic. With a single elliptic triple curve the adjunction column has degree zero, but a divisor of degree prime to $p$ on any one incident surface suffices. With quadruple points the off-diagonal intersections must be retained. In every case the coherent lifting condition still needs verification.

\section{Ramification and logarithmic prismatic cohomology}

We now bound the difference between second log de Rham and second mod $p$ étale dimensions. For example, if the generic fibre has no integral $p$-torsion in degrees two and three, this difference equals $J$. In the situation of \hyperlink{thm9.1}{Proposition 9.1} it is then positive. The upper bound uses three coherent cohomology groups of the original fibre. It applies at arbitrary ramification.

\subsection{Statement and comparison maps}

Let $p>5$ and let $\mathcal A/R$ be a split projective strictly semistable model as in Section 1.2. Theorem 10.1 imposes no minimal model hypothesis. We continue to assume that $X$ is strict Calabi--Yau, so $H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0$. Equip $\mathcal A$ and $R$ with their divisorial log structures and write $Y=\mathcal A_k$ over $k^{\log}$ as in Section 9. Put $e=e_K=v_K(p)$, where $v_K(\pi)=1$. Write $\Omega^j_{\log}$ for relative logarithmic differentials over the indicated log base. We shall specify when we use the following special-fibre condition.
\[
\hypertarget{eqP1}{}\fitformula{H^1(Y,\mathcal O_Y)=H^2(Y,\mathcal O_Y)=0,\qquad H^0(Y,\Omega^2_{\log})=0.}\tag{P1}
\]
Define
\[
\fitformula{\tau_i=\dim_{\mathbf F_p}H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Z_p)[p],\qquad r=J-\tau_2-\tau_3.}
\]
The multiplication-by-$p$ sequence and characteristic-zero comparison identify this difference with
\[
\hypertarget{eqP2}{}\fitformula{r=\dim_k H^2_{\log\mathrm{dR}}(Y/k^{\log})-\dim_{\mathbf F_p}H^2_{\mathrm{\acute et}}(X_{\bar K},\mathbf F_p).}\tag{P2}
\]

\begin{theorem}\hypertarget{thm10.1}{}\label{thm:10.1}
For the model above satisfying \hyperlink{eqP1}{(P1)} one has
\[
\hypertarget{eqP3}{}\fitformula{\boxed{\quad r\ge 0,\qquad p^r-1\le e.\quad}}\tag{P3}
\]

If $e=p-1$ and absolute Frobenius acts nilpotently on $H^3(Y,\mathcal O_Y)$, then $r=0$.
\end{theorem}

The theorem requires neither (M) nor (W). Triple intersections are allowed. The integer $e$ refers to the field over which the model satisfying \hyperlink{eqP1}{(P1)} is defined.

For $e<p-1$ the estimate gives equality of the two dimensions in \hyperlink{eqP2}{(P2)}. The further content of \hyperlink{eqP3}{(P3)} is that several independent contributions to the difference require successively larger ramification. The mechanism is a restriction on the elementary divisors of a single finite length module. We first construct the map that gives this restriction.

Here is the algebra behind the bound. Frobenius pullback of a finite length $k[[u]]$-module multiplies the lengths of its elementary divisors by $p$. We shall find a submodule of that pullback which embeds into the original module, with cyclic quotient of length at most $e$. A length calculation by itself gives a linear bound on the number of elementary divisors. Cyclicity forces each successive length, in increasing order, to be at least $p$ times the preceding one. This is the source of the exponential in \hyperlink{eqP3}{(P3)}.

Let $\mathfrak S=W(k)[[u]]$, $I=(E)$, with $E$ the Eisenstein polynomial of $\pi$. Use the pre-log structure $1\mapsto u$ and the Frobenius $\varphi$ given by Witt Frobenius and $u\mapsto u^p$. Put $\Lambda=\mathfrak S/p=k[[u]]$. Then $E\bmod p=u^e$ and $R/p=\Lambda/(u^e)$. For the $p$-adic completion of the model put
\[
\fitformula{\mathcal C=R\Gamma_{\Delta,\log}(\widehat{\mathcal A}/\mathfrak S),\qquad C=\mathcal C\otimes_{\mathbf Z_p}^{\mathbf L}\mathbf F_p,\qquad C^{(1)}=\varphi^* C.}
\]
We use the logarithmic prismatic theory of Koshikawa and Yao [\hyperlink{refKY}{KY}]. The semistable charts, with diagonal map of monoids from $\mathbf N$ to $\mathbf N^m$ at a point on $m$ components, give log smoothness and the Cartier type condition on the reduction. In particular the relative log differentials are locally free and commute with base change. The Frobenius on the base is finite flat, so formation of $C^{(1)}$ commutes with taking cohomology [\hyperlink{refKY}{KY}, Remark 9.5].

\begin{lemma}\hypertarget{thm10.2}{}\label{thm:10.2}
The complex $C$ is perfect over $\Lambda$. In every degree $i$ we have
\[
\hypertarget{eqP4}{}\fitformula{\begin{aligned} \dim_k H^i(C\otimes_\Lambda^{\mathbf L}k)&=\dim_k H^i_{\log\mathrm{dR}}(Y/k^{\log}),\\ \operatorname{rank}_\Lambda H^i(C)&=\dim_{\mathbf F_p}H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf F_p). \end{aligned}}\tag{P4}
\]

After scalar twist by the Frobenius of $k$, the first comparison identifies the induced Frobenius with the reduction of log crystalline Frobenius.
\end{lemma}

\begin{proof}

Derived completeness and the Hodge--Tate comparison in [\hyperlink{refKY}{KY}, Theorem 2] give perfectness. Indeed the reduction modulo $I$ has a finite filtration with graded pieces the coherent cohomology complexes of the relative log differentials, shifted and tensored with invertible twists. These are perfect over $R$ by properness and flatness over the discrete valuation ring. The derived complete criterion for perfectness, or derived Nakayama applied to a finite free resolution modulo $(p,u)$, gives the claim. Base change to the crystalline prism of $k$ with its standard log point, followed by the Frobenius-equivariant crystalline comparison [\hyperlink{refKY}{KY}, Theorem 2(2)--(3)], computes the Frobenius twist of the specialisation. Derived reduction modulo $p$ gives the log de Rham complex of $Y$. As $k$ is perfect, the scalar twist preserves dimensions and nilpotence.

For the second equality choose compatible $p$-power roots of $\pi$ in $\mathbf C_p$. Use them to map $\mathfrak S$ to $A_{\inf}(\mathcal O_{\mathbf C_p})$, sending $u$ to the Teichmüller lift of $\pi^\flat$. Apply prismatic base change and the mod $p$ assertion of [\hyperlink{refKY}{KY}, Corollary 7.31]. Over $\mathbf C_p^\flat$ the two complexes being compared are obtained from $C$ and from geometric generic-fibre cohomology with $\mathbf F_p$ coefficients, respectively. The generic log structure is trivial, so the latter is ordinary étale cohomology, using proper analytic comparison. Since $u$ maps to a nonzero element of positive valuation, $\Lambda$ embeds in $\mathbf C_p^\flat$ and the map extends to $k((u))$. Taking dimensions gives the second equality. This argument uses only the comparison after extension to a field. The small-ramification module isomorphism of [\hyperlink{refKY}{KY}, Corollary 9.7] is unnecessary.

\end{proof}

\subsection{A divided Frobenius in degree three}

Write $\mathcal A/p$ for the base change to $R/p$ with its induced log structure. Let $N^1$ be the derived reduction modulo $p$ of the first Nygaard step on the Frobenius twist of $\mathcal C$. Fixing the generator $E$ of $I$, we have a triangle and a divided Frobenius
\[
\hypertarget{eqP5}{}\fitformula{N^1\xrightarrow{\iota} C^{(1)}\longrightarrow R\Gamma(\mathcal A/p,\mathcal O_{\mathcal A/p})\xrightarrow{+1},\qquad \varphi_1:N^1\longrightarrow C.}\tag{P5}
\]
The triangle follows from the zeroth Nygaard graded piece in [\hyperlink{refKY}{KY}, Construction 5.26 and Corollary 5.27]. We also use the map $\mu:C^{(1)}\to N^1$ induced by multiplication by $E$. For the linearised Frobenius $\Phi:C^{(1)}\to C$ the compatibilities in [\hyperlink{refKY}{KY}, (5.21)--(5.22)] give
\[
\hypertarget{eqP6}{}\fitformula{\iota\mu=u^e\operatorname{id}_{C^{(1)}},\qquad \varphi_1\mu=\Phi.}\tag{P6}
\]

\begin{lemma}\hypertarget{thm10.3}{}\label{thm:10.3}
Under the last vanishing in \hyperlink{eqP1}{(P1)}, $H^2(\varphi_1)$ is an isomorphism and $H^3(\varphi_1)$ is injective.

\end{lemma}

\begin{proof}

We refine the degree estimate in the proof of [\hyperlink{refKY}{KY}, Lemma 9.8] for $i=1$ in their map (9.2). Filter the source by the subsequent Nygaard steps, starting at step one, and the target by the $I$-adic filtration after division by $E$. Both filtrations are complete by [\hyperlink{refKY}{KY}, Corollary 5.35] and derived completeness of prismatic cohomology. Derived reduction modulo $p$ preserves these limits since $\mathbf F_p$ is perfect over $\mathbf Z_p$.

For $j\ge0$, the map on graded pieces before reduction is, up to an invertible twist, the inclusion of the conjugate filtration through degree $1+j$ in the Hodge--Tate complex, followed by derived global sections. This is the graded Frobenius description in [\hyperlink{refKY}{KY}, Corollary 5.27]. Consequently the graded piece of the cone has a finite filtration with terms given, up to twists, by
\[
\fitformula{R\Gamma(\mathcal A/p,\Omega^a_{\log})[-a],\qquad 1+j<a\le3,}
\]
after derived reduction modulo $p$. Here flatness of the sheaves over $R$ is essential. It allows the reduction to be performed on the sheaves before taking cohomology. In degree two the only possible contribution is $H^0(\mathcal A/p,\Omega^2_{\log})$ for $j=0$. Its vanishing follows by filtering modulo $p$ by powers of $\pi$, since each successive quotient is $\Omega^2_{\log}$ on $Y$. Thus the cone is concentrated in degrees at least three. The asserted maps follow from the cohomology sequence. We make no claim that this lower degree bound persists after a further derived reduction modulo $u$.

\end{proof}

\subsection{Elementary divisors of the torsion}

For each $i$ let $T_i=H^i(C)[u^\infty]$. These modules have finite length over the discrete valuation ring $\Lambda$. Write $M=T_3$.

\begin{lemma}\hypertarget{thm10.4}{}\label{thm:10.4}
Under \hyperlink{eqP1}{(P1)}, $T_2=0$. After choosing a generator of $H^3(\mathcal A/p,\mathcal O)$ over $\Lambda/(u^e)$, there is a homomorphism $\alpha:\varphi^*M\to\Lambda/(u^e)$ whose kernel $D_0$ admits a natural injection
\[
\hypertarget{eqP7}{}\fitformula{D_0=\ker(\alpha)\hookrightarrow M.}\tag{P7}
\]

\end{lemma}

\begin{proof}
The reduced proper fibre $Y$ is geometrically connected and $\chi(\mathcal O_Y)=\chi(\mathcal O_X)=0$. The first two vanishings in \hyperlink{eqP1}{(P1)} therefore give $h^3(\mathcal O_Y)=1$. The successive extensions of the structure sheaf on $\mathcal A/p$ by copies of $\mathcal O_Y$ give
\[
\fitformula{H^1(\mathcal A/p,\mathcal O)=H^2(\mathcal A/p,\mathcal O)=0,\qquad H^3(\mathcal A/p,\mathcal O)\simeq\Lambda/(u^e).}
\]
For the last assertion the extensions give length $e$. To see cyclicity, the exact sequence from multiplication by $\pi$ on the flat model gives $H^3(\mathcal A,\mathcal O)/\pi\simeq H^3(Y,\mathcal O_Y)$, since the relative cohomological dimension is three. The same argument with $p$ in place of $\pi$ identifies $H^3(\mathcal A/p,\mathcal O)$ with the reduction of this finite $R$-module modulo $p$. Nakayama gives a single generator.

The triangle \hyperlink{eqP5}{(P5)} identifies $H^2(N^1)$ with $\varphi^* H^2(C)$. \hyperlink{thm10.3}{Lemma 10.3} embeds its torsion $\varphi^*T_2$ into $T_2$. Since Frobenius pullback multiplies length by $p$, this forces $T_2=0$. In degree three $H^3(\iota)$ is injective, with image the kernel of the arrow to $H^3(\mathcal A/p,\mathcal O)$. Restrict that arrow to $\varphi^*M$ to obtain $\alpha$. Every element of $D_0$ has a unique lift to $H^3(N^1)$ and this lift is torsion by injectivity. Applying $H^3(\varphi_1)$ gives \hyperlink{eqP7}{(P7)} by \hyperlink{thm10.3}{Lemma 10.3}.

\end{proof}

\begin{proof}[Proof of the inequality in \hyperlink{thm10.1}{Theorem 10.1}]

The universal coefficient sequence over $\Lambda$ reads
\[
\fitformula{0\longrightarrow H^2(C)/u\longrightarrow H^2(C\otimes_\Lambda^{\mathbf L} k)\longrightarrow H^3(C)[u]\longrightarrow0.}
\]
By \hyperlink{eqP4}{(P4)} and $T_2=0$, the integer $r$ of \hyperlink{eqP2}{(P2)} equals $\dim_k M[u]$. This proves nonnegativity. If $r>0$, write
\[
\fitformula{M\simeq\bigoplus_{i=1}^r\Lambda/(u^{n_i}),\qquad n_1\ge n_2\ge\cdots\ge n_r\ge1.}
\]
Write $\ell_\Lambda$ for length. Since the quotient of $\varphi^*M$ by $D_0$ embeds into $\Lambda/(u^e)$, \hyperlink{eqP7}{(P7)} gives
\[
\hypertarget{eqP8}{}\fitformula{(p-1)\sum_{i=1}^r n_i\le \ell_\Lambda(\operatorname{im}\alpha)\le e.}\tag{P8}
\]
The cyclicity of this quotient gives more information. For a finite length module $L$ let $m_t(L)$ count its cyclic summands of length at least $t$, where $t\ge1$. This number is both the minimum number of generators of $u^{t-1}L$ and the dimension of $(u^{t-1}L)[u]$. The module $\varphi^*M$ is generated by $D_0$ and at most one additional element. Multiplying by $u^{t-1}$ and using the first description, then applying \hyperlink{eqP7}{(P7)} and the second description, gives
\[
\fitformula{m_t(\varphi^*M)\le m_t(D_0)+1\le m_t(M)+1.}
\]
For $1\le i<r$ take $t=p n_{i+1}$. Frobenius pullback multiplies every elementary divisor exponent by $p$, so the left side is at least $i+1$. It follows that $n_i\ge p n_{i+1}$. Thus $n_i\ge p^{r-i}$, and summing in \hyperlink{eqP8}{(P8)} gives $e\ge p^r-1$. The case $r=0$ is immediate.

\end{proof}

\subsection{The boundary value}

\begin{proof}[Proof of the remaining assertion of \hyperlink{thm10.1}{Theorem 10.1}]

Suppose $e=p-1$ and $r>0$. By \hyperlink{eqP8}{(P8)} there is just one summand and its exponent is one. Then
\[
\fitformula{M\simeq\Lambda/(u),\qquad \varphi^*M\simeq\Lambda/(u^p),\qquad D_0=u^{p-1}\varphi^*M.}
\]
Indeed $\alpha$ must have image of length $p-1$, so its kernel is the unique submodule of length one. The injection \hyperlink{eqP7}{(P7)} is now an isomorphism. On $\varphi^*M$, the first identity of \hyperlink{eqP6}{(P6)} and injectivity of $H^3(\iota)$ identify $H^3(\mu)$ with multiplication by $u^{p-1}$ followed by the unique lift used in \hyperlink{thm10.4}{Lemma 10.4}. The second identity of \hyperlink{eqP6}{(P6)} therefore gives a surjection from $\varphi^*M$ to $M$ under $H^3(\Phi)$.

As a submodule of $H^3(C)$, $M$ meets $u H^3(C)$ trivially. Indeed $ux\in M$ implies $x\in M$, and $uM=0$. Thus $M$ injects into $H^3(C)/u$ and then, by the universal coefficient sequence, into $H^3(C\otimes_\Lambda^{\mathbf L}k)$. Functoriality for the semilinear Frobenius gives a stable line on which Frobenius is bijective. Here the twist of the residue field is harmless because $k$ is perfect.

On the other hand, modulo $p$ the log crystalline Frobenius of $Y$ is represented under log crystalline--de Rham comparison by pullback under absolute log Frobenius. In degree zero this sends $f$ to $f^p$. On positive degrees it vanishes since $d(f^p)=0$ and $d\log(m^p)=p\,d\log m=0$. Hence the endomorphism factors through the projection to $\mathcal O_Y$ in degree zero followed by the map of complexes sending a function to its $p$th power. Composing these two arrows in the opposite order induces absolute Frobenius on $H^3(Y,\mathcal O_Y)$. Nilpotence there implies nilpotence on third log de Rham cohomology. By \hyperlink{thm10.2}{Lemma 10.2} this contradicts the stable line just constructed. This proves \hyperlink{thm10.1}{Theorem 10.1}.

\end{proof}

\medskip\noindent\textbf{Equality at higher ramification.} Assume \hyperlink{eqP1}{(P1)} and $r>0$. If $e=p^r-1$, absolute log Frobenius on $H^3_{\log\mathrm{dR}}(Y/k^{\log})$ has rank one. Its restriction to its image is bijective for $r=1$ and zero for $r>1$. In particular, vanishing of this Frobenius on the entire group implies the stronger bound $e\ge p^r$.

\begin{proof}
Equality forces $n_i=p^{r-i}$ for each $i$, since every lower bound $n_i\ge p^{r-i}$ contributes to the sum in \hyperlink{eqP8}{(P8)}. Both inequalities there are equalities. Thus $\alpha$ is surjective and the injection $\beta:D_0\to M$ of \hyperlink{eqP7}{(P7)} is an isomorphism by length. Write $L=\varphi^*M$. Since $D_0\subset L$ and both $D_0[u]$ and $L[u]$ have dimension $r$, we have $D_0[u]=L[u]$.

Choose generators $m_i$ of the cyclic summands of $M$ in the indicated order and put $x_i=1\otimes m_i$ in $L$. The summand generated by $x_1$ has length $p^r=e+1$. Each other summand has length strictly less than $e$, so $\alpha(x_1)$ generates $\Lambda/(u^e)$. We claim that
\[
\fitformula{u^e x_1\in D_0[u]\setminus uD_0.}
\]
Indeed, if $u^e x_1=uy$ for $y\in D_0$, then $u^{e-1}x_1-y\in L[u]=D_0[u]$. This contradicts $u^{e-1}\alpha(x_1)\ne0$.

By \hyperlink{eqP6}{(P6)} and the construction of $\beta$, the linearised Frobenius $H^3(\Phi)$ on $L$ sends $x$ to $\beta(u^e x)$. Its reduction sends $x_1$ to a nonzero class in $M/uM$ and kills every $x_i$ with $i>1$. The image of $M[u]$ in $M/uM$ is the line spanned by the class of $m_r$, since only the last summand has length one. This is precisely the image of the induced semilinear Frobenius on $M/uM$.

To see this action inside log de Rham cohomology, use the natural injections
\[
\fitformula{M/uM\hookrightarrow H^3(C)/uH^3(C)\hookrightarrow H^3(C\otimes_\Lambda^{\mathbf L} k).}
\]
The first follows from $M\cap uH^3(C)=uM$, since $ux$ torsion implies $x$ torsion. The second is the universal coefficient injection. Both are compatible with Frobenius by flatness of $\varphi$ and functoriality of derived reduction. More explicitly, $L/uL$ is the scalar twist of $M/uM$ by Frobenius on $k$, and the reduction of $H^3(\Phi)$ is the linearisation of the induced action. The further scalar twist in \hyperlink{thm10.2}{Lemma 10.2} preserves the rank and the action on the image up to scalar twist.

Finally, absolute log Frobenius on the ambient group factors through $H^3(Y,\mathcal O_Y)$ as above. This space has dimension one by \hyperlink{eqP1}{(P1)} and the Euler characteristic calculation in \hyperlink{thm10.4}{Lemma 10.4}. The line already found therefore exhausts the image. Frobenius acts bijectively on that line when $r=1$, and kills it when $r>1$ because $x_r$ then belongs to a shorter summand.
\end{proof}

\subsection{Consequences for reduction}

\begin{corollary}\hypertarget{thm10.5}{}\label{thm:10.5}
Assume that $X$ is strict Calabi--Yau and that (W) and \hyperlink{eqP1}{(P1)} hold in the setting of Section 1.2. Suppose that the original model has no triple curves, $\tau_2=\tau_3=0$ and $e\le p-1$. The final fibre has a single geometric component and gives plt reduction.

\end{corollary}

\begin{proof}

Suppose $s>1$. \hyperlink{thm9.1}{Proposition 9.1} gives $J\ge1$. For the endpoint $e=p-1$ we check the nilpotence required by \hyperlink{thm10.1}{Theorem 10.1}. Work over the algebraic closure of the residue field. By the geometric equality of \hyperlink{thm1.3}{Theorem 1.3}, $g=0$ and $\dim P=1$. The structure sheaf sequence for the union, with only pairwise intersections, identifies $H^3(Y,\mathcal O_Y)$ after scalar extension with $P$, compatibly with Frobenius. Indeed $H^3(A,\mathcal O_A)=0$ by Serre duality and $g=0$.

An active surface $S$ supplies a surjection $H^2(S,\mathcal O_S)\to P$. By \hyperlink{thm1.4}{Theorem 1.4} and its proof, $S$ is obtained by point blowups of a supersingular K3 or supersingular abelian surface. Frobenius on its second coherent cohomology is nilpotent. To see this, the slopes of second crystalline cohomology are all one, also after the blowups. On its torsion-free crystalline lattice some iterate of Frobenius has image in $p$ times the lattice. This follows after definition over a finite field by taking a linear power of Frobenius and using the positive valuations of all eigenvalues. The map from the reduction of this lattice to $H^2(S,\mathcal O_S)$ is surjective as in \hyperlink{thm9.1}{Proposition 9.1} and commutes with Frobenius. Thus nilpotence passes to $P$. \hyperlink{thm10.1}{Theorem 10.1} now gives $J=r=0$ throughout the stated range, contradicting \hyperlink{thm9.1}{Proposition 9.1}. Apply \hyperlink{thm3.2}{Lemma 3.2} to the unique minimum.

\end{proof}

\begin{corollary}\hypertarget{thm10.6}{}\label{thm:10.6}
In the same strict Calabi--Yau setting, suppose $\mathcal A$ has trivial relative canonical bundle and two geometric components $A_1,A_2$ meeting along a K3 surface $S$. Assume (W) and
\[
\fitformula{H^1(A_i,\mathcal O_{A_i})=H^2(A_i,\mathcal O_{A_i})=H^0(A_i,\Omega^2_{A_i})=0\qquad(i=1,2).}
\]

Then $\tau_2+\tau_3>0$ or $e\ge p$. The surface $S$ is supersingular. Write $\sigma$ for its Artin invariant. One has
\[
\hypertarget{eqP9}{}\fitformula{e\ge p^{\max(0,\sigma-\tau_2-\tau_3)}-1.}\tag{P9}
\]
\end{corollary}

\begin{proof}
The structure sheaf sequence and $H^1(S,\mathcal O_S)=0$ give the first two vanishings in \hyperlink{eqP1}{(P1)}. On each component a relative log two-form restricts to a two-form with at most logarithmic poles along $S$. Its residue lies in $H^0(S,\Omega^1_S)=0$. Both restrictions therefore vanish by hypothesis. Since the relative log differential sheaf is locally free on the reduced fibre, the section vanishes. This proves \hyperlink{eqP1}{(P1)}.

Both components are minimal, so the empty program suffices. In particular $s=2$ and $\dim P=1$ by \hyperlink{thm1.3}{Theorem 1.3}. \hyperlink{thm1.4}{Theorem 1.4} gives supersingularity and \hyperlink{thm10.5}{Corollary 10.5} gives the first assertion. The first part of Theorem~\ref{thm:21.1} below gives $J\ge\sigma$, since $c=0$. Its proof uses Proposition 9.3 and the geometry of Sections 6--7 independently of the present corollary. Applying \hyperlink{eqP3}{(P3)} gives \hyperlink{eqP9}{(P9)}.

\end{proof}

The argument in Section 21 controls the integral restriction by projecting to Witt cohomology. There is a limit to the elementary divisor argument. When $e=p$, the abstract choice $M=\Lambda/(u)$ permits $\alpha$ to be the identity of $\Lambda/(u^p)$, with $D_0=0$. This meets the kernel and length constraints. Whether such data occur for a semistable smoothing is a separate geometric question.

\subsection{Combining the two bounds}

\begin{corollary}\hypertarget{thm10.7}{}\label{thm:10.7}
For a strict Calabi--Yau threefold with the given strictly semistable model, assume (W) and \hyperlink{eqP1}{(P1)}. Put
\[
\fitformula{\delta_{\mathrm{int}}=\dim\operatorname{coker}(V_A\to V_B)-c,\qquad \tau=\tau_2+\tau_3 .}
\]

For any number of triple curves and quadruple points,
\[
\hypertarget{eqP10}{}\fitformula{\dim P-\varepsilon\ \le\ \delta_{\mathrm{int}}\ \le\ \tau+\lfloor\log_p(e+1)\rfloor .}\tag{P10}
\]
If $\tau=0$, $\Psi$ is onto and $e<p-1$, the model at the end of the program gives plt reduction. The conclusion also holds for $e=p-1$ provided Frobenius is nilpotent on $H^3(Y,\mathcal O_Y)$.
\end{corollary}

\begin{proof}

\hyperlink{thm9.3}{Proposition 9.3} puts $\delta_{\mathrm{int}}$ between $\dim P-\varepsilon$ and $J$. \hyperlink{thm10.1}{Theorem 10.1} gives $J=\tau+r$ with $0\le r\le\lfloor\log_p(e+1)\rfloor$. In the specified ranges it gives $r=0$, including the boundary case under nilpotence. Apply \hyperlink{thm9.4}{Corollary 9.4}.

\end{proof}

\begin{corollary}\hypertarget{thm10.8}{}\label{thm:10.8}
Let $X$ be strict Calabi--Yau and let the starting projective strictly semistable model have trivial relative canonical bundle. Assume weight--monodromy in degree three, $\tau=0$ and $2e<p-1$. Then $N_\ell=0$ if and only if this model is smooth over $R$.

\end{corollary}

\begin{proof}

One direction is smooth proper base change. Conversely, if $N_\ell=0$, weight--monodromy gives (W). Take the empty sequence in (M), since the log canonical divisor is trivial. If the special fibre were reducible, then $s>1$ and \hyperlink{thm1.3}{Theorem 1.3} would give $\dim P=1$. Under the strict Calabi--Yau hypothesis, \hyperlink{thm1.4}{Theorem 1.4} would make its dual complex a path and hence rule out triple curves. \hyperlink{thm9.2}{Corollary 9.2} then gives a contradiction. A single component of a strictly semistable fibre is smooth when there are no other components. The model is flat with smooth geometric fibres, hence smooth.

\end{proof}

This last equivalence concerns the specified model. Triviality of its relative canonical bundle ensures that every component is already minimal. A general strictly semistable model can acquire further components by blowups, even when its generic fibre has good reduction.

\clearpage

\section{Specialization at a unique minimum}

Suppose the argument of Section 3 has ended with a single component. The criterion for plt reduction is then satisfied, but smooth reduction has a further consequence. After passing to a common field the cohomology of a smooth special fibre would have to agree with that of the geometric generic fibre. To use this observation on a semistable model, one must first decide which divisors on its distinguished component can be discarded without changing the answer.

In this section we retain only the smooth projective geometrically integral threefold, a trivial canonical bundle and a strictly semistable model with a unique geometric minimum $A_0$. Neither (M) nor (W) is used, and there is no bound on residue characteristic. Put
\[
\fitformula{S=\bigcup_{\nu_j\ge m+2}(A_0\cap A_j)_{\mathrm{red}},\qquad U=A_0\setminus S .}
\]
Index the distinct geometric surface components of $S$ by $S_i$. We claim that, after comparing over a common finite extension, the Frobenius modules
\[
\hypertarget{eq30}{}\fitformula{V^j_w(X)=\operatorname{Gr}^W_w H^j_c(U,\mathbf Q_\ell),\qquad w>2,}\tag{30}
\]
are independent of the chosen semistable model. Here the weights are ordinary finite-field weights on compactly supported cohomology.

\begin{proof}[Proof of independence]

Apply the valuation comparison in Section 8.5, which uses only the two semistable models and their volume forms for this step. It identifies the component valuations at a unique minimum and proves that a minimum on the other model is also unique.

In particular the second minimum is unique. The restrictions of the normalized forms agree up to a residue-field scalar in the common function field. The resulting form $\eta$ on $A_0$ is regular and its divisor is the actual divisor in \hyperlink{eq5}{(5)} for $i=0$, obtained by restricting the normalized volume form via adjunction. Its support is exactly $S$. A neighbour whose order is larger by one is retained in $U$.

The birational map between two representatives is defined at every codimension-one point by properness. No divisor off the zeros of $\eta$ can map into the zero locus on the other side, or be contracted there, since either event would make the pulled-back form vanish. Applying this to the inverse gives a common open in the two copies of $U$ with complements of dimension at most one. This argument uses the same volume-form comparison as in [\hyperlink{refBa}{Ba}, Proposition 3.1] and [\hyperlink{refCO}{CO}, Lemma 4.6]. Compactly supported cohomology of those complements has weights at most two [\hyperlink{refDe}{De}]. The localization sequences identify \hyperlink{eq30}{(30)} on the common open. These identifications are compatible by further restriction.

\end{proof}

\begin{theorem}\hypertarget{thm11.1}{}\label{thm:11.1}
For $i=3,4$ there are exact sequences
\[
\hypertarget{eq31}{}\fitformula{0\to V^i_i(X)\to H^i(A_0)\to\bigoplus_j H^i(S_j)\to V^{i+1}_i(X)\to0.}\tag{31}
\]

In particular the following integers are intrinsic.
\[
\hypertarget{eq32}{}\fitformula{\beta_2=b_2(A_0)-\#\{S_j\},\qquad \beta_3=b_3(A_0)-\sum_j b_1(S_j).}\tag{32}
\]
If $X$ has potential smooth reduction then $\beta_i=b_i(X)$ for $i=2,3$. Both middle restriction maps in \hyperlink{eq31}{(31)} must be onto, and the left terms must agree with the generic cohomology in the indicated degrees over a common extension.
\end{theorem}

\begin{proof}

Intersections of distinct $S_j$ have dimension at most one. In the alternating resolution of $S$ every positive column of total degree $i$ has weight at most $i-1$, and the restriction out of $\bigoplus H^i(S_j)$ is zero for dimension reasons. Thus the weight-$i$ quotient of $H^i(S)$ is precisely this direct sum. In the localization sequence
\[
\fitformula{H^{i-1}(S)\to H^i_c(U)\to H^i(A_0)\to H^i(S)\to H^{i+1}_c(U)\to H^{i+1}(A_0)}
\]
the first term has weights at most $i-1$ and the last is pure of weight $i+1$. Taking weight $i$ gives \hyperlink{eq31}{(31)}. For $i=4$ the alternating difference of the end dimensions is $b_4(A_0)-\sum_j b_4(S_j)$, and for $i=3$ it is $b_3(A_0)-\sum_j b_3(S_j)$. Poincaré duality gives precisely \hyperlink{eq32}{(32)}.

On a smooth proper model the normalized form has no zeros. In that case $U$ is the entire smooth fibre. Smooth proper base change and purity identify the left term of \hyperlink{eq31}{(31)} with the generic cohomology and kill the right term. The asserted necessary conditions now follow from independence.

\end{proof}

\textbf{A change of model.} Start with a smooth projective model and blow up a smooth connected curve $G$ in its geometric special fibre, after splitting the data. The centre has codimension three in the total space. The exceptional divisor has order two more than the strict transform of the old fibre. The latter is now the blowup along $G$, so its third Betti number has increased by $b_1(G)$. The deleted surface is a projective line bundle over $G$. It subtracts exactly this term in \hyperlink{eq32}{(32)}, and it also cancels the new divisor in degree two. The quadric bundle in Section 11.2 has order difference one. Deleting its double surface would give an incorrect correction in degree two.

\subsection{A formula on a canonical special fibre}

A resolution of the singular representative explains what the open set in \hyperlink{eq30}{(30)} retains. Suppose a plt model over the working field has a normal canonical special fibre $Y$ with trivial dualizing sheaf. Assume a projective log resolution $f:T\to Y$ is given, an isomorphism outside a closed set $Z$ of dimension at most one. Write
\[
\fitformula{K_T=f^*K_Y+\sum_i a_i E_i,\qquad E_+=\bigcup_{a_i>0}E_i.}
\]
Use the same generator on the generic fibre to trivialize the relative canonical sheaf of the model. \hyperlink{thm3.3}{Lemma 3.3} identifies the component valuation of $Y$ with the unique minimum, and the volume forms agree up to a scalar on the common residue field. Thus the proof of \hyperlink{eq30}{(30)} also permits the representative $T\setminus E_+$. In particular a crepant exceptional surface is not deleted.

\begin{proposition}\hypertarget{thm11.2}{}\label{thm:11.2}
In this setting one has a Frobenius-equivariant sequence
\[
\hypertarget{eq33}{}\fitformula{\begin{aligned}0\to\operatorname{Gr}^W_3H^3(Y)&\to V^3_3(X)\to\bigoplus_{a_i=0}H^3(E_i)\\ &\to\operatorname{Gr}^W_3H^4(Y)\to V^4_3(X)\to0.\end{aligned}}\tag{33}
\]

In particular,
\[
\fitformula{\beta_3=\dim\operatorname{Gr}^W_3H^3(Y)-\dim\operatorname{Gr}^W_3H^4(Y)+\sum_{a_i=0}b_1(E_i).}
\]
\end{proposition}

\begin{proof}
Apply proper base change to the abstract blowup square of $f$ and $Z$. The cone of the unit map is supported on $Z$ and restricts there to the corresponding cone for $f^{-1}Z\to Z$. Taking weight three gives an exact sequence with middle map $H^3(T)\to\bigoplus_iH^3(E_i)$. The kernel and cokernel are the weight-three parts of $H^3(Y)$ and $H^4(Y)$. Lower-dimensional pieces of the exceptional locus make no contribution. Projecting the target onto just the positive-discrepancy summands gives the map of \hyperlink{eq31}{(31)} computed on $T$. The kernel-cokernel sequence of this composition is \hyperlink{eq33}{(33)}.

\end{proof}

This formula depends on the singularities of the chosen fibre through its crepant divisors. It does not identify the cohomology of an arbitrary singular fibre with nearby cycles.

\subsection{The double octic of Chmiel and Oczko}

We work with $p>5$ to stay inside the hypotheses of both the geometric construction in [\hyperlink{refCO}{CO}, arXiv v2, Section 2] and the adjunction results used here. We use the semistable model and smooth lifts in [\hyperlink{refCO}{CO}] and the Hodge numbers of [\hyperlink{refCS}{CS}, Main Theorem, parts (2) and (5)].

After adjoining $\pi$ with $\pi^2=p$, the model $\mathcal W$ has fibre $W=R_0\cup_D Q$. The first component is a smooth rigid Calabi--Yau threefold. The second is a quadric surface bundle over $L\simeq\mathbf P^1$ with four simple degenerations. Their intersection is a conic bundle over $L$. If $\operatorname{div}_{\mathcal W}\Omega=aR_0+bQ$, then
\[
\fitformula{0\sim K_{R_0}\sim (b-a-1)D.}
\]
The divisor $D$ is nonzero and effective, so $b=a+1$. The unique minimum is $R_0$ and no surface is deleted in \hyperlink{eq30}{(30)}. The Hodge pairs $(h^{1,1},h^{1,2})$ for the characteristic-zero lifts of $R_0$ and the generic threefold are $(46,0)$ and $(41,1)$, respectively. Smooth proper base change for the lift of $R_0$ and the identities $b_2=h^{1,1}$ and $b_3=2+2h^{1,2}$ now give
\[
\hypertarget{eq34}{}\fitformula{(\beta_2,\beta_3)=(46,2),\qquad (b_2(X),b_3(X))=(41,4).}\tag{34}
\]
Thus the two differences $\beta_i-b_i(X)$ are $+5$ and $-2$. Either one obstructs potential smooth reduction, independently of (M).

\begin{proposition}\hypertarget{thm11.3}{}\label{thm:11.3}
The example has a plt model. For this assertion one need not know whether the contracted total space is $\mathbf Q$-factorial.

\end{proposition}

\begin{proof}

Let $\mathcal Z$ be the normalization of the main component of the base change of the third-step model in [\hyperlink{refCO}{CO}]. The fourth step blows up the double line. Normalizing after the quadratic base change gives $\mathcal W$ and a projective birational morphism $f:\mathcal W\to\mathcal Z$. In the notation of [\hyperlink{refCO}{CO}], a chart $FG^2=p$ becomes $u^2=F$, $uG=\pi$. The divisor $Q$ maps into the line and $R_0$ is the only vertical divisor that is not exceptional. Normality and the codimension-one isomorphism give a single reduced fibre $Y$ on $\mathcal Z$, using $S_1$ for the Cartier fibre as in \hyperlink{thm3.1}{Lemma 3.1}.

Normalize $\Omega$ so that its divisor on $\mathcal W$ equals $Q$. Pushing forward gives the zero canonical Weil divisor on $\mathcal Z$, which is Cartier. Since $f^*Y=R_0+Q$,
\[
\fitformula{K_{\mathcal W/R}+R_0=f^*(K_{\mathcal Z/R}+Y).}
\]
The left pair is regular with one smooth boundary, hence plt. Crepant comparison gives plt on the right. The normality and canonical singularity argument of \hyperlink{thm3.2}{Lemma 3.2} applies by [\hyperlink{refHW}{HW}, Lemma 6.3].

\end{proof}

\subsection{The weight-three contribution}

Let $h:E\to L$ be the actual discriminant double cover of the quadric bundle. The four simple branch points give genus one. Keeping this cover retains the arithmetic twist. On the smooth locus, the two rulings generate second cohomology after twist. At a quadric cone only the hyperplane direction remains. Proper base change and this invariant line identify $R^2u_*\mathbf Q_\ell(1)$ with $h_*\mathbf Q_\ell$ for $u:Q\to L$. The odd direct images vanish. Leray therefore gives
\[
\fitformula{H^3(Q)=H^1(E)(-1),\qquad b_2(Q)=2 .}
\]
The conic bundle $D$ has $H^1(D)=H^3(D)=0$. Its four reducible fibres each contribute one punctual summand to the second direct image, giving $b_2(D)=6$. The weight-two row provides a check on \hyperlink{eq34}{(34)}, giving $46+2-6-1=41$ once purity follows from the next paragraph.

Mayer--Vietoris surjects $H^3(W)$ onto $H^3(R_0)\oplus H^3(Q)$. For a two-component strictly semistable model the only nonzero vanishing-cycle sheaf is $\mathbf Q_{\ell,D}(-1)$ in degree one. Thus specialization on $H^3(W)$ is injective because $H^1(D)=0$. The dimensions in \hyperlink{eq34}{(34)} make both maps isomorphisms.

The abstract blowup square for $W\to Y$ has centre $L$ and inverse-image support $Q$. The finite intermediate image over $L$ is $L$ itself because $u_*\mathcal O_Q=\mathcal O_L$. In degree two the base class from $L$ and a relatively ample class on $\mathcal W$ span $H^2(Q)$. The square therefore yields
\[
\hypertarget{eq35}{}\fitformula{0\longrightarrow H^3(Y)\longrightarrow H^3(X_{\bar K})\longrightarrow H^1(E)(-1)\longrightarrow0 .}\tag{35}
\]
This sequence is equivariant for the local Galois group, with the outer terms inflated from the residue field. The quotient has dimension two and weight three. Its slopes are at least one, so the slope test in \hyperlink{thm1.2}{Theorem 1.2} does not see this quotient. Trivial monodromy permits this entire contribution to be lost on contraction. For the complex counterpart see [\hyperlink{refCS}{CS}, Section 3].

\section{Descent from finite étale covers}

We now allow $H^1(X,\mathcal O_X)$ to be nonzero. Throughout this section $X/K$ is smooth, projective and geometrically integral of dimension three, with $\omega_X\simeq\mathcal O_X$. Write $V_\ell=H^3(X_{\bar K},\mathbf Q_\ell)$, where $\ell\ne p$. All extensions of the ground field below are finite unless otherwise indicated. We continue to write $K,R,k$ after such an extension.

If $A\to X$ is a Galois étale cover with group $G$, the third cohomology of $X$ is the invariant subspace of $H^3(A)$. It is conceivable that the part of $H^3(A)$ on which inertia acts nontrivially has no invariants at all. For an abelian threefold $A$ the freeness of the action and the invariance of a volume form rule this out. We first isolate the representation-theoretic assertion and then explain why the group action stays free after specialization. For a cover by a K3 surface times an elliptic curve the second step changes, since stabilizers can appear in the special fibre. Neither argument uses (M) or weight--monodromy.

\subsection{Abelian covers}

\begin{theorem}\hypertarget{thm12.1}{}\label{thm:12.1}
Suppose $p>3$ and there is a finite étale surjection from an abelian threefold onto $X_{\bar K}$. The following conditions are equivalent.

(i) $V_\ell$ is potentially unramified for one prime $\ell\ne p$.

(ii) After a finite extension, $X$ has a smooth projective model over $R$.

(iii) $V_\ell$ is potentially unramified for every prime $\ell\ne p$.

\end{theorem}

In fact the model in (ii) can be taken to be a finite étale quotient of an abelian scheme. The conclusion includes varieties without a group law. The issue in passing to a cover is that inertia could act trivially on its invariant third cohomology while acting nontrivially on its first cohomology. We use the volume form and freeness to exclude this possibility.

\begin{lemma}\hypertarget{thm12.2}{}\label{thm:12.2}
After a finite extension one can write $X=A/G$, where $A$ is an abelian threefold and $G$ is a finite group of affine automorphisms acting freely with faithful linear part. There is a three-dimensional representation $L$ of $G$ over $\overline{\mathbf Q}_\ell$ with
\[
\hypertarget{eqF1}{}\fitformula{\det L=\mathbf 1,\qquad H=H^1(A_{\bar K},\overline{\mathbf Q}_\ell)\simeq L\oplus L \quad\text{as }G\text{-modules}.}\tag{F1}
\]

Every prime divisor of $|G|$ is either $2$ or $3$.
\end{lemma}

\begin{proof}

Take a connected Galois closure of the given geometric cover. Its map to the original abelian variety is again finite étale. To see that the source is abelian, recall that the geometric fundamental group of an abelian threefold in characteristic zero is $\widehat{\mathbf Z}^{\,6}$, with multiplication by $m$ inducing multiplication by $m$ on this group. This follows by comparison with the period lattice over $\mathbf C$. Thus for suitable $m$ the isogeny $[m]$ dominates the cover, which is consequently a quotient by a subgroup of translations by $m$-torsion points. Choosing an origin gives the desired abelian variety.

Every deck transformation is a translation followed by a group automorphism, by rigidity. Divide first by the normal subgroup of pure translations. The remaining group still acts freely, since a fixed orbit would give a fixed point after composing with a translation in that subgroup. The induced linear action is faithful. Indeed, an endomorphism inducing zero on the quotient by a finite translation subgroup has finite image and is zero. The abelian variety, group action and isomorphism of the quotient with $X$ descend to a common finite extension by finite presentation.

Choose an embedding of $\bar K$ into $\mathbf C$. We use inverse pullback for left actions on cohomology. Put $L_{\mathbf C}=H^{1,0}(A_{\mathbf C})$. The pullback of a generator of $\omega_X$ trivializes $\bigwedge^3 L_{\mathbf C}$ as a $G$-representation. Write a group element as $x\mapsto u(x)+a$. If $1-u$ were an isogeny, $(1-u)x=a$ would have a solution. Freeness therefore forces $1$ to be an eigenvalue of every element on $L_{\mathbf C}$. The determinant condition gives the three eigenvalues
\[
\fitformula{1,\quad \lambda,\quad \lambda^{-1}.}
\]
Here $\lambda$ is a root of unity. The character is real, so $\overline{L_{\mathbf C}}\simeq L_{\mathbf C}$. The Hodge decomposition of first Betti cohomology and comparison with étale cohomology give \hyperlink{eqF1}{(F1)}, transporting the finite group characters through a common cyclotomic field. This is a statement about $G$ alone. The two copies need not be Galois stable.

The trace on rational first Betti cohomology is $2(1+\lambda+\lambda^{-1})$. Hence $\lambda+\lambda^{-1}$ is a rational algebraic integer of absolute value at most two. It follows that the order of $\lambda$ belongs to $\{1,2,3,4,6\}$. The linear action on differentials is faithful in characteristic zero, so the same list bounds the possible element orders. Cauchy's theorem gives the assertion about $|G|$.

\end{proof}

\begin{lemma}\hypertarget{thm12.3}{}\label{thm:12.3}
Let $H=L\oplus L$ satisfy \hyperlink{eqF1}{(F1)} over an algebraically closed field of characteristic zero. Let $N$ be a nilpotent endomorphism of $H$ commuting with $G$. If the derivation induced by $N$ on $\bigwedge^3 H$ kills $(\bigwedge^3 H)^G$, then $N=0$.

\end{lemma}

\begin{proof}

For any $G$-submodule $W\subset H$ isomorphic to $L$, its determinant line is fixed pointwise. Choose a basis $w_1,w_2,w_3$ of $W$. We have
\[
\hypertarget{eqF2}{}\fitformula{Nw_1\wedge w_2\wedge w_3+w_1\wedge Nw_2\wedge w_3+w_1\wedge w_2\wedge Nw_3=0.}\tag{F2}
\]
Modulo $\bigwedge^3 W$, the left side belongs to the canonical subquotient $\bigwedge^2 W\otimes(H/W)$. The three complementary wedges form a basis of $\bigwedge^2 W$, so each $Nw_i$ vanishes modulo $W$. Thus $N$ preserves every such copy of $L$.

Write $L=\bigoplus_S S\otimes M_S$ over the distinct irreducible constituents $S$. On $S\otimes(M_S\oplus M_S)$, Schur's lemma expresses $N$ as $1\otimes N_S$. Choose independently any subspace $U_S\subset M_S\oplus M_S$ of dimension $m_S=\dim M_S$. Taking $W=\bigoplus_S S\otimes U_S$ shows that $N_S$ preserves all $m_S$-planes in a space of dimension $2m_S$. Each line is the intersection of the $m_S$-planes containing it. An endomorphism preserving every line is scalar, as one sees by applying it to two independent vectors and their sum. Nilpotence makes each scalar zero.

\end{proof}

\begin{proof}[Proof of \hyperlink{thm12.1}{Theorem 12.1}]

Assume (i) and choose the presentation of \hyperlink{thm12.2}{Lemma 12.2}. Transfer for the finite étale quotient and the exterior algebra description of abelian cohomology yield
\[
\hypertarget{eqF3}{}\fitformula{V_\ell\otimes_{\mathbf Q_\ell}\overline{\mathbf Q}_\ell \simeq \left(\bigwedge^3 H\right)^G.}\tag{F3}
\]
This identification commutes with the Galois action because the cover and all deck transformations are defined over the working field. After extension inertia acts trivially on \hyperlink{eqF3}{(F3)} and unipotently on $H$ by the local monodromy theorem. For each inertia element $\sigma$ set $N=\log(\sigma|H)$. It commutes with $G$, and on the exterior power the logarithm is the derivation in \hyperlink{eqF2}{(F2)}. This follows by taking the exterior power of $\exp(tN)$ and differentiating at $t=0$. \hyperlink{thm12.3}{Lemma 12.3} gives $N=0$. Thus $H$ is unramified, and the Néron--Ogg--Shafarevich criterion [\hyperlink{refST}{ST}, Theorem 1] gives good reduction of $A$.

Let $\mathcal B/R$ be the resulting abelian scheme. The Néron mapping property extends the affine action to $\mathcal B$. Suppose a nonidentity $g$ fixes a geometric special point. After an unramified extension this point is rational. Given a fixed lift modulo $\pi^j$, smoothness supplies lifts modulo $\pi^{j+1}$. They form an affine space under the tangent space tensored with $(\pi^j)/(\pi^{j+1})$. The cyclic group generated by $g$ acts affinely, and its order is invertible by \hyperlink{thm12.2}{Lemma 12.2}. The barycentre of an orbit is a fixed lift. Induction and completeness give a fixed section, contradicting freeness on the generic fibre.

The action is therefore free. The quotient exists as a scheme and the quotient map is a finite étale torsor [\hyperlink{refFree}{Free}]. Properness and smoothness descend. Tensoring the translates of a relatively ample line bundle gives a linearized ample bundle which descends to an ample bundle on the quotient. This proves (ii). Smooth proper base change gives (iii), and (iii) implies (i).

\end{proof}

\subsection{A K3 surface and an elliptic curve}

Suppose that after extension we have a presentation
\[
\hypertarget{eqF4}{}\fitformula{X=(S\times E)/G,}\tag{F4}
\]
where $S$ is a K3 surface, $E$ is an elliptic curve and $G$ acts freely by pairs of automorphisms. The automorphisms of $E$ may include translations. We take both actions to be defined over $K$. In fact any automorphism of this product preserves its Albanese fibration up to an automorphism of the base $E$. After removing the base action, the automorphisms on the fibres are constant because the automorphism scheme of a K3 surface in characteristic zero is discrete.

\begin{proposition}\hypertarget{thm12.4}{}\label{thm:12.4}
In \hyperlink{eqF4}{(F4)}, potential unramifiedness of $V_\ell$ is equivalent to simultaneous potential unramifiedness of $H^2(S_{\bar K},\mathbf Q_\ell)$ and $H^1(E_{\bar K},\mathbf Q_\ell)$. This assertion imposes no restriction on the order of $G$.

\end{proposition}

\begin{proof}

Work first over $\mathbf C$ and let $\chi$ be the character of $G$ on $H^{1,0}(E)$. The product volume form is invariant, so the character on $H^{2,0}(S)$ is $\chi^{-1}$. If $\chi(g)\ne 1$, the affine action of $g$ on $E$ has a fixed point, since the identity minus its linear part is a nonzero endomorphism of an elliptic curve. Thus $g$ acts without fixed points on $S$. Its holomorphic Lefschetz number on $\mathcal O_S$ vanishes [\hyperlink{refAB}{AB}, Section 4]. The contributions of $H^0$ and $H^2$ are $1$ and $\chi(g)$, respectively. It follows that
\[
\hypertarget{eqF5}{}\fitformula{\chi^2=1,\qquad H^1(E,\mathbf Q)\simeq\chi\oplus\chi \quad\text{as rational }G\text{-modules}.}\tag{F5}
\]
Let $B$ be the $\chi$-isotypic part of $H^2(S,\mathbf Q)$. Its rational projector is
\[
\fitformula{e_\chi=|G|^{-1}\sum_{g\in G}\chi(g)^{-1}g.}
\]
The image contains both $H^{2,0}$ and $H^{0,2}$ after complexification. The complementary summand is a rational Hodge structure of type $(1,1)$, hence is spanned by divisor classes by the Lefschetz theorem on $(1,1)$-classes. These classes come from the geometric Néron--Severi group, which is unchanged by extension of algebraically closed fields. Write $B_\ell$ for the image of this same projector in $H^2(S_{\bar K},\mathbf Q_\ell)$. Both summands are Galois stable. The complement of $B_\ell$ has finite inertia image because a finite collection of divisors is defined after finite extension and the Tate twist is unramified for $\ell\ne p$.

The first and third cohomology groups of the K3 surface vanish. Consequently Künneth, transfer and \hyperlink{eqF5}{(F5)} give a Galois-equivariant equality under pullback,
\[
\hypertarget{eqF6}{}\fitformula{V_\ell=B_\ell\otimes H^1(E_{\bar K},\mathbf Q_\ell).}\tag{F6}
\]
In particular, $B_\ell$ is nonzero even when no ample class belongs to it. This point is essential when the elliptic character is nontrivial.

Suppose inertia acts trivially on \hyperlink{eqF6}{(F6)} after extension. For each inertia element the two invertible matrices on the factors must be inverse scalars. Indeed, applying their tensor product to every decomposable tensor shows that the first matrix preserves every line, and similarly for the second. On the elliptic factor the determinant is the unramified character on $\mathbf Q_\ell(-1)$, so the scalar is $1$ or $-1$. A further extension kills both finite inertia actions. Combining this with the algebraic complement gives the forward implication. The converse follows at once from \hyperlink{eqF6}{(F6)}.

\end{proof}

\subsection{Projective models for tame quotients}

We return to $p>5$. For a K3 surface, potential good reduction in this subsection allows a proper smooth algebraic space over the valuation ring. The model we construct for the threefold itself is a projective scheme.

\begin{proposition}\hypertarget{thm12.5}{}\label{thm:12.5}
Suppose \hyperlink{eqF4}{(F4)} holds with $p\nmid |G|$ and both $S$ and $E$ have potential good reduction. After extension there exists a normal flat projective $R$-model $\mathcal X$ of $X$ with geometrically integral reduced special fibre $D$ such that
\[
\hypertarget{eqF7}{}\fitformula{\omega_{\mathcal X/R}\simeq\mathcal O_{\mathcal X},\qquad (\mathcal X,D)\ \text{is plt},\qquad D_{\bar k}\ \text{is canonical}.}\tag{F7}
\]

If the action on $S$ is symplectic, there is also a proper smooth model of $X$ in the category of algebraic spaces.
\end{proposition}

\begin{proof}

Pass to a common field of good reduction. Write $\mathcal E$ for the elliptic scheme. On $S$ take the tensor product of all translates of an ample line bundle. By [\hyperlink{refMat}{Mat}, Propositions 4.4 and 4.6] this invariant polarization gives a projective $G$-equivariant model $\mathcal S$ whose geometric special fibre is a K3 surface with at worst rational double points. Here and below one applies the results on automorphisms of $S$ to the image of $G$ in $\operatorname{Aut}(S)$. The action on $E$ extends to $\mathcal E$ by the Néron mapping property.

Put $\mathcal Y=\mathcal S\times_R\mathcal E$ and $C=\mathcal Y_k$. The total space is normal, since it is flat with geometrically normal fibres over a regular trait. The special fibre is geometrically integral. The pair $(\mathcal Y,C)$ is plt. To see this, take a simultaneous resolution of $\mathcal S$ after extension, using [\hyperlink{refMat}{Mat}, Theorem 5.1(1)] with the trivial group. Its product with $\mathcal E$ gives a proper birational map from a smooth model over $R$. The exceptional locus lies over the isolated singular points of the special surface and consists there of curves times the elliptic fibre. It has codimension two in the four-dimensional total space. The relative canonical divisor downstairs is principal, since the divisor of a generic volume form is supported on the single reduced fibre, itself principal. Thus the map is small and crepant also for the pairs with their special fibres. The smooth pair upstairs is plt, which proves the assertion. This argument uses only a resolution of the underlying model. It requires no lift of the group to the resolution.

Form the finite quotient $f:\mathcal Y\to\mathcal X=\mathcal Y/G$. A projective scheme over the affine base has invariant affine neighbourhoods of finite orbits, obtained by intersecting translates of affine neighbourhoods. The affine invariant rings give a normal quotient, flat by torsion freeness. For projectivity one may take the invariant graded ring of a section ring for the tensor product of the translates of an ample bundle. The section ring is finite over its invariant subring and the associated Proj construction gives the same quotient on invariant affine charts. Averaging commutes with passage to the residue field and its algebraic closure. Hence $D=C/G$ is geometrically integral and normal, and $f^*D=C$ as Cartier divisors.

A fixed point of a nonidentity element in the relative smooth locus would lift to a fixed point in characteristic zero by the averaging argument of \hyperlink{thm12.1}{Theorem 12.1}. Thus every stabilizer on that locus is trivial. Its complement in the special fibre has dimension at most one. In particular $f$ is étale in codimension one, and the map on special fibres is also étale in codimension one. Again the divisor of a generic volume form downstairs is an integral multiple of $D$. It follows that the relative canonical class is Cartier and trivial. The dualizing sheaf here is invertible. Indeed, $\mathcal Y$ is Cohen--Macaulay by flatness and the Cohen--Macaulay property of its fibres. Averaging splits the inclusion into the finite direct image of its structure sheaf, so local cohomology gives the same property for $\mathcal X$.

Choose compatible canonical divisors. We have $K_{\mathcal Y/R}+C=f^*(K_{\mathcal X/R}+D)$. Let $v$ be a divisorial valuation downstairs and $w$ a prolongation, with ramification index $e$. Since the cover is Galois of order prime to $p$, all such extensions are tame, including those above exceptional divisors. The different has order $e-1$. Applying the canonical divisor formula to the normalization of a model extracting $v$ gives, for log discrepancies,
\[
\hypertarget{eqF8}{}\fitformula{A_{\mathcal Y,C}(w)=e\,A_{\mathcal X,D}(v).}\tag{F8}
\]
Indeed, the ordinary discrepancy upstairs is $e$ times the one downstairs plus $e-1$ by the different formula [\hyperlink{refDiff}{Diff}]. An exceptional valuation downstairs has exceptional prolongations since $f$ is finite. Their log discrepancies are positive, proving the plt assertion.

Over $\bar k$, the product of a surface with rational double points and a smooth curve is canonical, as is seen by taking the product of the minimal resolution with the curve. Apply the same tame calculation without boundary to $C_{\bar k}\to D_{\bar k}$. Adjunction gives $\omega_{D_{\bar k}}\simeq\mathcal O_{D_{\bar k}}$, so the positive log discrepancies downstairs are integers. This proves canonicity.

Finally, in the symplectic case [\hyperlink{refMat}{Mat}, Theorem 1.1] gives an equivariant proper smooth algebraic space model of $S$. The product with $\mathcal E$ is smooth everywhere. The fixed point lifting argument now shows that the action is free on the whole product, and its finite étale quotient is proper and smooth.

\end{proof}

\begin{corollary}\hypertarget{thm12.6}{}\label{thm:12.6}
In \hyperlink{eqF4}{(F4)} let $p>5$, $p\nmid |G|$, and suppose $V_\ell$ is potentially unramified. Then \hyperlink{eqF7}{(F7)} holds if, after extension, a smooth surface birational to $S$ has a projective strictly semistable scheme model. It also holds if $S_{\bar K}$ admits an ample line bundle $M$ with $p>M^2+4$, if it admits an elliptic fibration with a section, or if its Picard number is at least $12$.

\end{corollary}

\begin{proof}

By \hyperlink{thm12.4}{Proposition 12.4} and [\hyperlink{refST}{ST}, Theorem 1], $E$ has potential good reduction. For $S$ pass to a field where its second cohomology is unramified and the indicated geometric data are defined. In the semistable case [\hyperlink{refLM}{LM}, Proposition 3.1 and Theorem 3.3] give potential good reduction. The polarization bound follows from [\hyperlink{refLM}{LM}, Theorems 3.2 and 3.3]. For an elliptic fibration with section apply [\hyperlink{refItoK}{ItoK}, Theorem 2.5]. The Picard number condition supplies such a fibration by [\hyperlink{refItoK}{ItoK}, Proposition 2.3]. \hyperlink{thm12.5}{Proposition 12.5} applies in every case.

\end{proof}

\begin{example}\hypertarget{thm12.7}{}\label{thm:12.7}
Let $\iota$ be a fixed point free involution of $S$ and take the quotient by $(\iota,[-1])$. The two signs on the top forms cancel. The invariant part in degree three is exactly
\[
\fitformula{H^2(S_{\bar K},\mathbf Q_\ell)^{\iota=-1}\otimes H^1(E_{\bar K},\mathbf Q_\ell).}
\]

\end{example}
The missing invariant part of $H^2(S)$ is algebraic. Thus the criterion still detects both factors although $H^1(X_{\bar K},\mathbf Q_\ell)=0$. With any of the geometric inputs in \hyperlink{thm12.6}{Corollary 12.6} this gives a projective plt model. An equivariant smooth resolution of the K3 model is unnecessary.

\begin{example}\hypertarget{thm12.8}{}\label{thm:12.8}
Let $\tau$ be a symplectic involution of $S$ and let $P$ be a nonzero point of $E[2]$. The generator $(\tau,x\mapsto x+P)$ acts freely. Now \hyperlink{eqF6}{(F6)} uses the invariant part of $H^2(S)$ and $H^1(X_{\bar K},\mathbf Q_\ell)=H^1(E_{\bar K},\mathbf Q_\ell)$. Under the same hypotheses we obtain both the projective model in \hyperlink{eqF7}{(F7)} and a smooth proper algebraic space model. In these examples the cohomological argument is independent of the residue characteristic. The bound on the group order enters the geometric descent through fixed point lifting and the tame different in \hyperlink{eqF8}{(F8)}.

\end{example}

\section{Wild quotients in residue characteristic two}

A volume form on a finite étale quotient can acquire a smaller order along a vertical divisor than the order suggested by the covering variety. The difference is measured by the different of an extension of discrete valuation rings. In our example two successive quadratic extensions both contribute, even though both ramification indices are one.

\begin{theorem}\hypertarget{thm13.1}{}\label{thm:13.1}
There exist a finite extension $K/\mathbf Q_2$ and a smooth projective geometrically integral threefold $X/K$ such that
\[
\fitformula{\omega_X\simeq\mathcal O_X,\qquad H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0.}
\]

For every odd prime $\ell$, the representations $H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_\ell)$ are unramified in every degree. For no finite extension $L/K$ does $X_L$ admit a normal flat projective model over $\mathcal O_L$ with geometrically integral special fibre $Y$ for which the pair consisting of the model and $Y$ is plt.
\end{theorem}

We will exclude even a proper model whose special fibre has irreducible support and whose pair with that reduced support is plt. We allow arbitrary multiplicities throughout the argument. The obstruction comes from an automorphism of the generic fibre which would have to fix the unique valuation of least weight.

The proof compares two sets of valuations. A plt model would select a unique minimum of the weight of the descended volume form. Translation by a suitable two-torsion point preserves the form and would therefore fix this minimum. We construct one valuation whose weight is strictly smaller than the weight of every translation-invariant valuation. All comparisons will be made after an arbitrary finite extension, including extensions which are wildly ramified.

\subsection{The covering variety and its involutions}

Choose $\alpha^6=2$ and consider the elliptic curves
\[
\fitformula{E_o:\ y^2+xy=x^3+1,\qquad E_s:\ y^2+\alpha xy+y=x^3.}
\]
Take $K$ to contain $\alpha$, a twelfth root of $2$ and all the two-torsion points of both curves. Their discriminants are $-433$ and $\alpha^3-27$. Both are units in $R=\mathcal O_K$, so the equations give good models. Fix an arbitrary finite extension $L/K$. Write $R_L=\mathcal O_L$, let $\pi$ be a uniformizer, and denote the residue field by $k_L$. Put
\[
\fitformula{v_L(\pi)=1,\qquad s=v_L(2)/12\in\mathbf Z_{>0},\qquad v_L(\alpha)=2s.}
\]
We describe the choices of points over $K$ using these valuations. Every depth in this description scales by the same factor upon further extension.

At the origin $O$ of either curve use $t=-x/y$ and $z=-1/y$. Write $\iota$ for inversion. On $E_o$ we have $\iota(t)=-t/(1-t)$. The unique nonzero two-torsion point $c_1$ in the formal group has $t(c_1)=2$. Indeed, $t$ identifies the kernel of reduction with the maximal ideal as a set, and this is the unique nonzero solution of $\iota(t)=t$ there. The geometric fixed points of inversion on the special fibre are $O$ and $(0,1)$. Choose $D\in E_o[2](K)$ reducing to $(0,1)$.

On the special fibre of $E_s$ inversion sends $(x,y)$ to $(x,y+1)$, so all four two-torsion points specialize to $O$. The identities $z(1-\alpha t-z)=t^3$ and $\iota(t)=-t/(1-\alpha t-z)$ give
\[
\hypertarget{eqD1}{}\fitformula{\iota(t)-t=-\frac{t(t^3-\alpha t+2)}{(1-\alpha t-z)(1+z)}.}\tag{D1}
\]
Both denominator factors are units in the formal neighbourhood of $O$. The three nonzero torsion parameters are precisely the roots of the cubic in \hyperlink{eqD1}{(D1)}. The vertices of its Newton polygon are $(0,12s),(1,2s),(3,0)$. Thus the depths are $s,s,10s$. In each of two copies of $E_s$ choose the point of depth $10s$, denoted respectively by $c_2$ and $c_3$.

On $A=E_o\times E_s\times E_s$ define
\[
\fitformula{\begin{aligned}a(P,Q,T)&=(P+c_1,-Q,-T),\\ b(P,Q,T)&=(-P,Q+c_2,-T+c_3),\\ ab(P,Q,T)&=(-P+c_1,-Q+c_2,T+c_3).\end{aligned}}
\]
The first two maps are commuting involutions with product as displayed. Every nonidentity element of $G=\langle a,b\rangle$ acts by a nonzero translation on at least one factor. The action is free, so $q:A\to X=A/G$ is finite étale and $X$ is smooth, projective and geometrically integral. Here one may use the tensor product of the translates of an ample line bundle to construct the projective quotient.

Let $\eta$ be the exterior product of generators of the invariant differentials on the three good models over $R$. Each involution changes two signs, so $\eta$ descends on the generic fibre to a nowhere vanishing form $\omega$ on $X$. The three summands of $H^1(A,\mathcal O_A)$ carry the three distinct nontrivial characters of $G$. Their pairwise products are again nontrivial. Taking invariants in the first two exterior powers gives the asserted coherent cohomology vanishing. For odd $\ell$, finite étale trace [\hyperlink{refSP}{SP}, Tag 03SH] gives
\[
\fitformula{H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_\ell)\simeq H^i_{\mathrm{\acute et}}(A_{\bar K},\mathbf Q_\ell)^G.}
\]
Smooth proper base change makes the right side unramified. In degree three only the tensor product of the three first cohomology groups survives, of dimension eight. Translation by $D$ on the first factor commutes with $G$ and descends to an automorphism $\tau$ preserving $\omega$. We denote its lift by $\widetilde\tau$.

\subsection{A minimum forced by a plt model}

We use vertical divisorial valuations, normalized to have value group $\mathbf Z$. For such a valuation $w$ of $L(X)$, the order of $\omega$ is computed in the relative dualizing line at the generic point of a divisor realizing $w$. This line depends only on the local ring over $R_L$, with its generic identification with top differentials. Equivalently one may compare models on the normalization of the closure of their graph. Define
\[
\hypertarget{eqD2}{}\fitformula{W(w)=\frac{\operatorname{ord}_w(\omega)+1}{w(\pi)}.}\tag{D2}
\]

\begin{lemma}\hypertarget{thm13.2}{}\label{thm:13.2}
Suppose a normal proper flat model $\mathcal X$ has special fibre supported on a prime divisor $Y$ and $(\mathcal X,Y)$ is plt. Then $w_*=\operatorname{ord}_Y$ is the unique minimizer of $W$ and $\tau w_*=w_*$.

\end{lemma}

\begin{proof}

The divisor of $\omega$ on the model has no horizontal part. Thus it is $\operatorname{ord}_{w_*}(\omega)Y$, while $\operatorname{div}(\pi)=w_*(\pi)Y$. Every other vertical divisorial valuation has centre of codimension at least two by properness and normality. Its log discrepancy is
\[
\hypertarget{eqD3}{}\fitformula{\begin{aligned}0<A(w;\mathcal X,Y)&=1+\operatorname{ord}_w(\omega)-w(\pi)W(w_*)\\ &=w(\pi)\bigl(W(w)-W(w_*)\bigr).\end{aligned}}\tag{D3}
\]
This gives uniqueness. Transport of the valuation ring by $\tau$ preserves the order of $\omega$ and the value of $\pi$, hence the minimum. No extension of $\tau$ to $\mathcal X$ is required.

\end{proof}

\subsection{Orders under a finite map}

For any extension $v$ of $w$ to $L(A)$ put $e=e(v/w)$ and $M=v(\pi)=e\,w(\pi)$. Let $d(v/w)$ denote the exponent of the different, measured upstairs. The residue fields of these valuations can be imperfect.

\begin{lemma}\hypertarget{thm13.3}{}\label{thm:13.3}
With $q^*\omega=\eta$ one has
\[
\hypertarget{eqD4}{}\fitformula{\operatorname{ord}_v(\eta)=e\operatorname{ord}_w(\omega)+d(v/w).}\tag{D4}
\]

For an intermediate valuation $u$ one has $d(v/w)=d(v/u)+e(v/u)d(u/w)$. In a quadratic extension of complete discrete valuation rings $B/C$ with nontrivial field automorphism $\sigma$ and normalized upper valuation $v$, one has
\[
\hypertarget{eqD5}{}\fitformula{d(B/C)=\min_{f\in B}v(\sigma f-f).}\tag{D5}
\]
\end{lemma}

\begin{proof}
Normalize a model realizing $w$ in the upper function field. This normalization is finite by excellence. Over the discrete valuation ring downstairs its algebra is finite free. Completion splits the algebra into the complete valuation rings for the extensions of $w$. Both duality for finite free modules and the trace pairing commute with this base change. It is therefore enough to work with the factor $B$ corresponding to $v$, over the completed lower ring $C$.

By finite duality the upper dualizing line is the tensor product of the lower line with $\operatorname{Hom}_C(B,C)$. On fraction fields, the trace identifies a scalar $h$ with the functional $x\mapsto\operatorname{Tr}(hx)$. Under this identification pullback of a generic differential corresponds to the scalar one. The integral dual corresponds to the inverse different, namely the fractional ideal of valuation $-d(v/w)$. The pullback of a lower generator consequently has order $d(v/w)$ in the upper line, giving \hyperlink{eqD4}{(D4)}. See [\hyperlink{refSP}{SP}, Tags 0AU3, 0DWM, 0C14]. Applying the same comparison twice, or using transitivity of traces, gives the tower formula.

In the quadratic case the free $C$-module $B$ has a basis $1,\theta$, since $1$ has nonzero image in $B/\mathfrak m_C B$. Thus $B=C[\theta]$. The different is generated by the derivative of the monic minimal polynomial at $\theta$, which is $\theta-\sigma\theta$ [\hyperlink{refSP}{SP}, Tag 0BWB]. For $f=x+y\theta$ with $x,y\in C$ the difference is $y(\sigma\theta-\theta)$. This proves \hyperlink{eqD5}{(D5)}, including the case of a purely inseparable quadratic residue extension.

\end{proof}

\subsection{A valuation moved by translation}

\begin{lemma}\hypertarget{thm13.4}{}\label{thm:13.4}
There is a vertical divisorial valuation $w_0$ of $L(X)$ with $\tau w_0\ne w_0$ and $W(w_0)\le 1-s$.

\end{lemma}

\begin{proof}

On the good model of $A$ over $R_L$ take the parameters $t_i$ at the three origins. Set $U_i=t_i/\pi^s$ and take the Gauss valuation $v_0$ for which $v_0(\pi)=1$ and the residues of the $U_i$ are algebraically independent. Concretely, blow up the point where the zero section meets the special fibre, and then the corresponding point of the lifted section, for a total of $s$ blowups. In the successive $\pi$-charts the origin has étale coordinates $t_i/\pi^j$ after step $j$. The generic point of the last exceptional divisor gives $v_0$. Its residue field is $k_L(\bar U_1,\bar U_2,\bar U_3)$. Since each invariant differential is a unit times $dt_i$ near the origin, the order of $\eta$ is $3s$.

For the formal group law $F$ the difference $F(t,h)-t$ is $h$ times a unit at $(0,0)$. Thus translation by $c_i$ changes the parameter by an element of valuation $v_L(t(c_i))$. Combining this with the ordinary inversion formula and \hyperlink{eqD1}{(D1)} gives
\[
\hypertarget{eqD6}{}\fitformula{\begin{array}{c|ccc} & i=1&i=2&i=3\\ \hline v_0(aU_i-U_i)\ \ge &11s&3s&3s\\ v_0(bU_i-U_i)\ \ge &s&9s&3s \end{array}}\tag{D6}
\]
For instance, at depth $s$ the three terms of the cubic in \hyperlink{eqD1}{(D1)} have valuations $3s,3s,12s$, giving the lower bound $3s$ after scaling. These congruences show that each translated valuation is centred at the generic point of the same exceptional divisor. Indeed the parameters still have depth $s$ and the scaled residues are unchanged. Hence $G$ preserves $v_0$.

The two bounds $v_0(af-f)\ge 3s$ and $v_0(bf-f)\ge s$ hold for every integral element $f$ of the completed valuation field. To see this, lift the residue of $f$ by a rational expression in the $U_i$ with coefficients in $R_L$ and unit denominator. Subtract this lift and divide by $\pi$. Repetition approximates $f$ modulo any prescribed power of $\pi$ by expressions to which \hyperlink{eqD6}{(D6)} applies.

Let $w_0$ be the restriction of $v_0$ to $L(X)$. It has value group $\mathbf Z$ since $\pi$ has value one. Its residue field has transcendence degree three because the residue extension is finite. In particular it is divisorial. Explicitly, take the normalized graph of three rational functions lifting a residue transcendence basis on a proper model. The centre dominates the three-dimensional product of projective lines in the special fibre, hence has codimension one.

The whole Galois group preserves $v_0$, so completion gives a Galois extension with group $G$ [\hyperlink{refSP}{SP}, Tag 09E3]. Insert the fixed field of $a$. Each of the two quadratic steps has ramification index one because $\pi$ is still a uniformizer. The first bound on integral elements gives different exponent at least $3s$ for the upper step. Restricting the second bound to the integral elements fixed by $a$ gives exponent at least $s$ for the lower step, whose involution is induced by $b$. \hyperlink{thm13.3}{Lemma 13.3} yields
\[
\hypertarget{eqD7}{}\fitformula{d(v_0/w_0)\ge 4s,\qquad W(w_0)=1+3s-d(v_0/w_0)\le 1-s.}\tag{D7}
\]
The extensions of $w_0$ form one $G$-orbit, so $v_0$ is the only extension. Its centre on the first good elliptic model is moved from $O$ to $(0,1)$ by $\widetilde\tau$. Thus $\tau w_0\ne w_0$.

\end{proof}

\subsection{A differential estimate for arbitrary valuations}

We need a lower bound valid even when the multiplicity $M$ is divisible by the residue characteristic and the valuation is not monomial in the chosen coordinates.

\begin{lemma}\hypertarget{thm13.5}{}\label{thm:13.5}
Every vertical divisorial valuation $v$ on $L(A)$ satisfies $\operatorname{ord}_v(\eta)\ge M-1$. If $u_2,u_3$ are relative parameters on the second and third good elliptic models vanishing at the corresponding centres, put $m_i=v(u_i)$. Then
\[
\hypertarget{eqD8}{}\fitformula{\operatorname{ord}_v(\eta)\ge M-1+m_2+m_3.}\tag{D8}
\]

\end{lemma}

\begin{proof}
Use a normal model realizing $v$ and dominating the good model, obtained by taking a normalized graph. Work at the generic point of the divisor of $v$, where the local ring is regular. Locally embed the model in a smooth $R_L$-scheme of relative dimension $3+r$. Its ideal there is generated by a regular sequence $F_1,\ldots,F_r$, since the ambient and quotient local rings are regular. Let $\lambda$ be a uniformizer of the quotient local ring. Write $\pi=U\lambda^M$ and $u_i=B_i\lambda^{m_i}$ for units $U,B_i$, and lift these units and $\lambda$ to the ambient ring.

If $M>1$, we may take $F_1=\pi-U\lambda^M$. Indeed $\pi$ is part of a regular system of parameters in the smooth ambient ring. The indicated equation has the same nonzero linear term and hence extends to a minimal generating set of the ideal. By complete intersection adjunction [\hyperlink{refSP}{SP}, Tag 0AU3], the coefficient of a three-form in the dualizing line is computed, up to a unit, by wedging an ambient lift with $dF_1,\ldots,dF_r$ and taking its coefficient in the ambient top relative differentials. This follows on the generic fibre from the conormal sequence with the chosen basis of the conormal module. The adjunction line with that basis supplies the integral lattice.

The two parameter directions of $\eta$ are unit multiples of $du_2,du_3$ and the remaining differential is regular. For the indicated lifts we have
\[
\fitformula{\begin{aligned}dF_1&=-\lambda^M dU-MU\lambda^{M-1}d\lambda,\\ du_i&=\lambda^{m_i}dB_i+m_iB_i\lambda^{m_i-1}d\lambda.\end{aligned}}
\]
At most one term containing $d\lambda$ can occur in a nonzero exterior product. The total power of $\lambda$ is therefore at least $M+m_2+m_3-1$. Omitting the parameter conditions gives $M-1$ by the same calculation with $dF_1$ alone. If $M=1$, take $\lambda=\pi$. Then $d\lambda=0$ in relative differentials, and the two parameters contribute at least $m_2+m_3$ without any choice of $F_1$. Regular forms alone give order at least zero in this case.

\end{proof}

\subsection{All translation-invariant valuations}

\begin{lemma}\hypertarget{thm13.6}{}\label{thm:13.6}
Every vertical divisorial valuation $w$ of $L(X)$ fixed by $\tau$ satisfies $W(w)\ge 1-s$.

\end{lemma}

\begin{proof}

Choose any extension $v$ to $L(A)$. Write $I_v$ for the subgroup of the decomposition group acting trivially on the entire residue field $\kappa(v)$. The good model gives a reduction point in $A_{k_L}(\kappa(v))$ by properness. If $b$ or $ab$ belongs to $I_v$, its first coordinate is fixed by inversion, since $c_1$ reduces to zero. This coordinate must be $O$ or $(0,1)$. Each of the two points is preserved by all of $G$, whereas $\widetilde\tau$ exchanges them. This contradicts the fact that $\widetilde\tau v$ is a $G$-conjugate of $v$, since both extend $w$. Thus
\[
\hypertarget{eqD9}{}\fitformula{I_v\subseteq\langle a\rangle.}\tag{D9}
\]
After completion, the decomposition group is the local Galois group. The maximal separable subextension of the residue extension lifts by Hensel's lemma to the maximal unramified subextension. The remaining residue extension is purely inseparable, so the subgroup fixing the unramified subextension is precisely $I_v$ [\hyperlink{refSP}{SP}, Tag 09E3]. If $I_v$ is trivial we have $e=1$ and $d(v/w)=0$. Lemmas 13.3 and 13.5 give $W(w)\ge 1$.

Suppose now that $I_v=\langle a\rangle$. The different comes entirely from the quadratic step above the unramified subextension. In particular \hyperlink{eqD5}{(D5)} applies with involution $a$. The second and third reduction points are fixed by inversion and hence are both $O$. Denote the corresponding projections of the generic point by $Q_i$. Choose $P_i$ among the four two-torsion points on the respective factor to maximize
\[
\fitformula{m_i=v(u_i),\qquad u_i=t(Q_i-P_i),\qquad i=2,3.}
\]
All four choices have positive depth. The translated $u_i$ are relative parameters to which \hyperlink{eqD8}{(D8)} applies, and $a$ acts on them by inversion because $2P_i=0$.

For any nonzero two-torsion point $C$ on that factor one has
\[
\fitformula{v(u_i-t(C))=\min\{m_i,v(t(C))\}.}
\]
Indeed the formal subtraction series in two variables is their difference times a unit. Cancellation at equal depth would therefore increase the depth on replacing $P_i$ by $P_i+C$. Factoring the cubic in \hyperlink{eqD1}{(D1)} and using $v|_L=Mv_L$ now gives
\[
\hypertarget{eqD10}{}\fitformula{\begin{aligned}v(au_i-u_i)-m_i&=g(m_i),\\ g(t)&=2\min(t,Ms)+\min(t,10Ms)\\ &\le\min(3t,t+2Ms).\end{aligned}}\tag{D10}
\]
Let $\varpi$ be a uniformizer for $w$, so $v(\varpi)=e$. It is fixed by $a$. Apply \hyperlink{eqD5}{(D5)} to the integral element $f_i=u_i/\varpi^{\lfloor m_i/e\rfloor}$. The remainder on division by $e$ gives
\[
\fitformula{d(v/w)\le v(af_i-f_i)=g(m_i)+m_i-e\lfloor m_i/e\rfloor\le g(m_i)+e-1.}
\]
This step accounts for possible ramification even when $u_i$ cannot be scaled to a unit by an element of the lower field. Put $m=\min(m_2,m_3)$. Combining \hyperlink{eqD4}{(D4)}, \hyperlink{eqD8}{(D8)} and \hyperlink{eqD10}{(D10)} gives
\[
\fitformula{\begin{aligned} e\bigl(\operatorname{ord}_w(\omega)+1\bigr)&=\operatorname{ord}_v(\eta)+e-d(v/w)\\ &\ge M+m_2+m_3-g(m)\\ &\ge M+\max\{-m,m-2Ms\}\\ &\ge M(1-s).\end{aligned}}
\]
Dividing by $M=e\,w(\pi)$ proves the assertion for every extension $v$.

\end{proof}

\begin{proof}[Proof of \hyperlink{thm13.1}{Theorem 13.1}]

The construction in Section 13.1 establishes the geometric and cohomological assertions. A plt model over $R_L$ as above would give the fixed valuation $w_*$ of \hyperlink{thm13.2}{Lemma 13.2}. \hyperlink{thm13.4}{Lemma 13.4} supplies a distinct valuation $w_0$, and \hyperlink{thm13.6}{Lemma 13.6} gives the incompatible inequalities
\[
\fitformula{1-s\le W(w_*)<W(w_0)\le 1-s.}
\]
The extension $L/K$ was arbitrary. This excludes potential plt reduction.

\end{proof}

This example has an abelian étale cover of degree four, so it leaves open the question for geometrically simply connected threefolds. For the same action on three elliptic curves with good reduction in odd residue characteristic, nonzero two-torsion sections remain nonzero on the special fibre. The action then stays free on the good model and its quotient is smooth. In residue characteristic two the loss of freeness is reflected in the two contributions to the different in \hyperlink{eqD7}{(D7)}.

\clearpage

\section{A uniform theorem for a bounded family}

There is another way to approach \hyperlink{eqQ}{(Q)} if $X$ is allowed to vary in a fixed family. One can first construct models over a parameter space in characteristic zero and then specialize them. Two difficulties arise. A point with finite inertia must specialize to a stratum on which the complex central fibre is sufficiently mild. Moreover, reduction of that stratum must preserve the required singularity condition for every point of the stratum at once. The first problem is addressed in Section 15 and the second in Section 16. The argument imposes no bound on the absolute ramification index.

\begin{theorem}[uniform version]\hypertarget{thm14.1}{}\label{thm:14.1}
Let $B$ be a scheme of finite type over a number field $F$ and let $\mathcal V\to B$ be a smooth projective family of geometrically integral threefolds with trivial geometric canonical bundles. There are a finite set $\Sigma$ of rational primes and an integer $d_0$, depending only on the family, with the following property. Suppose $K$ is a finite extension of $\mathbf Q_p$ equipped with an embedding $F\hookrightarrow K$, with $p\notin\Sigma$. Let $b\in B(K)$ and put $X=\mathcal V_b$. If $V_\ell(X)$ has finite inertia image for some $\ell\ne p$, there exists a finite extension $L/K$ of degree at most $d_0$ over which $X$ has a projective plt model. Its special fibre is geometrically integral and geometrically strongly $F$-regular.

\end{theorem}

Neither (M) nor (W) is used. A bounded family here consists of geometric objects parametrized in characteristic zero. It need not come with a specified integral model. We will distinguish the family from the compactifying models that enter the proof.

\begin{corollary}[volume version]\hypertarget{thm14.2}{}\label{thm:14.2}
For every real $v>0$ there is a finite set $\Sigma(v)$ such that the implication of \hyperlink{thm14.1}{Theorem 14.1} holds, without the degree bound, for every $X/K$ as above admitting on $X_{\bar K}$ an integral nef and big Cartier divisor $H$ with $H^3\le v$. Here $K$ is any finite extension of $\mathbf Q_p$ with $p\notin\Sigma(v)$.

\end{corollary}

\begin{proof}[Proof from \hyperlink{thm14.1}{Theorem 14.1}]

Apply Birkar [\hyperlink{refBir}{Bir}, Corollary 1.6] with dimension three, the coefficient set $\{0\}$, boundary zero, and the divisor $H$. The pair is klt and $K_X$ is trivial, while $\operatorname{vol}(H)=H^3$. Boundedness of the underlying varieties gives finitely many choices of ambient dimension and Hilbert polynomial in which they may be embedded. Indeed one can take a relative very ample line bundle on a bounded family and stratify the base by flatness and Hilbert polynomial.

For each choice use the Hilbert scheme over $\mathbf Q$ and take the smooth geometrically integral locus with trivial canonical bundle. On the smooth locus the last condition is detected by the simultaneous existence, geometrically, of nonzero sections of the canonical bundle and its inverse. Their product is a nonzero constant. Semicontinuity therefore gives a finite type locus, which we may take with its reduced structure. Triviality over the point field also follows from base change for sections. A geometric embedding and the identifying isomorphism descend to some finite extension of $K$. Apply \hyperlink{thm14.1}{Theorem 14.1} to that point and take the union of the exceptional sets. This argument gives no bound on the degree needed to choose the geometric embedding.

\end{proof}

\begin{example}\hypertarget{thm14.3}{}\label{thm:14.3}
The smooth quintics in $\mathbf P^4$ form one such family over $\mathbf Q$. Their hyperplane class has cube five. There is a single exceptional set for the whole family, and a single degree bound if the quintic equation is given over $K$. This includes fibres with arbitrarily high orders of contact with the discriminant.

\end{example}

\subsection{Characteristic-zero charts}

Call a fibre good in this section if it is geometrically integral and klt. This convention permits singularities.

\begin{lemma}\hypertarget{thm14.4}{}\label{thm:14.4}
After finite extensions of the number field there are finitely many smooth projective parameter spaces $S$, with a simple normal crossings divisor $D_S$, and flat projective families $\mathcal Z\to S$ having the following properties.

\textbf{(i)} Over $U=S\setminus D_S$ the fibres are smooth with trivial canonical bundle. Every geometric fibre $D$ over $S$ is reduced, connected, semi-log-canonical and satisfies $K_D\sim_{\mathbf Q}0$.

\textbf{(ii)} Every member of the original family, after a field extension of uniformly bounded degree, is isomorphic to a fibre at a point of some $U$.

\textbf{(iii)} The locus of good fibres is a union of open strata for the boundary. The boundary strata are locally closed, obtained by specifying the exact set of branches through the point. We include the open stratum itself. One may separate disjoint geometric components of an intersection.

\end{lemma}

\begin{proof}

Work first over an algebraic closure of the number field and an irreducible reduced piece of $B$. At its generic point choose a sufficiently ample smooth divisor $H$. The polarized Calabi--Yau pair with auxiliary divisor $H$ and zero boundary satisfies the hypotheses of Kollár and Xu [\hyperlink{refKX}{KX}, Lemma 7]. After a finite extension of the function field this pair extends to a stable family of polarized Calabi--Yau pairs over a projective variety. The boundary remains zero because it has no vertical components and is zero generically. Forget the auxiliary divisor. The definition in [\hyperlink{refKX}{KX}, paragraph 4] supplies flatness, the semi-log-canonical property and rational triviality on every fibre. The family is projective because the stable pair with a sufficiently small positive coefficient on the polarization is projective.

Resolve the parameter space and pull back the flat family. Connectedness follows by Stein factorization on the normal base with geometrically connected generic fibre, also after extending the field of constants. The smooth generic family and its isomorphism with the original one extend over a dense open of the new base. This follows by spreading both directions of the isomorphism and their composites. In particular the generic fibre is unchanged as a variety over the enlarged function field.

The good locus is constructible. First stratify by geometric integrality and normality. On an integral subbase with normal geometric generic fibre, spread a log resolution of that fibre, shrinking so that the resolving source and each intersection of exceptional divisors are smooth over the subbase, with fibrewise simple normal crossings and a fixed list of exceptional components. After shrinking, take a common Cartier multiple of the canonical class, with formation compatible with the fibres. Indeed one can spread the reflexive power and its trivialization on the relative smooth locus with complement of fibrewise codimension at least two. The discrepancy coefficients on this resolution are constant after shrinking. This decides klt on that open. Noetherian induction treats the complement.

Use characteristic-zero principalization [\hyperlink{refHi}{Hi}] on the complement of the smooth open and on the finitely many proper closed sets defining the constructible decomposition. The pullbacks of those closed sets are supported on unions of boundary components, so membership in the good locus is determined by the exact set of boundary branches through a point. Enlarge the boundary if necessary. All charts, morphisms and open identifications descend to a finite extension of $F$ by finite presentation.

The rational map to the original irreducible piece of $B$ is generically finite. There are dense opens on which it is finite, flat and surjective. To see that shrinking the source causes no difficulty, take a finite model of the extension over a normal dense affine open of the target. It is birational to the projective parameter space. Remove the finite image of the complement of the common open and apply generic flatness. Any point in the resulting target open lifts over an extension of degree at most the rank of this finite flat map. The auxiliary number field extension multiplies this bound by at most its degree.

Repeat on the proper closed complement in the original base. This is a finite induction by dimension with finitely many irreducible pieces at each stage. Take the largest of the resulting degree bounds.

\end{proof}

\subsection{A characteristic-zero test on the actual fibre}

The following lemma explains the choice of compactification. Existence of another canonical filling would still leave a comparison of the two central fibres to be made.

\begin{lemma}\hypertarget{thm14.5}{}\label{thm:14.5}
Let a flat projective family over a smooth complex algebraic curve be smooth over a punctured neighbourhood of a point. Suppose the nearby fibres have dimension $n$, are connected and have trivial canonical bundle, and the central fibre $D$ is connected, reduced, semi-log-canonical, with $K_D\sim_{\mathbf Q}0$. If local monodromy on $H^n$ has finite image, then $D$ is normal, has canonical singularities and has trivial canonical sheaf.

\end{lemma}

\begin{proof}

The central fibre is Du Bois by [\hyperlink{refFL}{FL}, Corollary 1.2]. The specialization theorem [\hyperlink{refKL}{KL}, Theorem 9.3] gives an isomorphism
\[
\hypertarget{eqE1}{}\fitformula{\operatorname{Gr}_F^0 H^n(D,\mathbf C)\longrightarrow\operatorname{Gr}_F^0 H^n_{\lim}.}\tag{E1}
\]
One can first make a finite cyclic base change killing the semisimple monodromy. The schematic central fibre remains $D$ and remains reduced. The total space is reduced by flatness and generic smoothness. All families here come from algebraic curves, so the algebraicity condition in [\hyperlink{refKL}{KL}] is satisfied.

The logarithm of unipotent monodromy vanishes. By the monodromy weight theorem for complex degenerations [\hyperlink{refSch}{Sch}], the limit mixed Hodge structure is pure of weight $n$. Its Hodge numbers equal those of a nearby smooth fibre, in particular $h^{0,n}=1$. Specialization is a morphism of mixed Hodge structures. Strictness and \hyperlink{eqE1}{(E1)} imply
\[
\fitformula{\operatorname{Gr}_F^0\operatorname{Gr}^W_n H^n(D,\mathbf C)\ne0.}
\]
Let $\widetilde Z_i$ be resolutions of the normalization components $Z_i$ of $D$. Deligne [\hyperlink{refDH}{DH}, Proposition 8.2.5] applied to their disjoint union gives an injection of pure Hodge structures
\[
\fitformula{\operatorname{Gr}^W_n H^n(D,\mathbf Q)\hookrightarrow \bigoplus_i H^n(\widetilde Z_i,\mathbf Q).}
\]
Hodge symmetry gives a nonzero regular top form $\eta$ on some $\widetilde Z_i$. On the corresponding normalization component $Z$ its divisor has no negative coefficients. If $\Theta$ denotes the conductor boundary, normalization adjunction gives
\[
\fitformula{0\le\operatorname{div}_Z(\eta)+\Theta\sim_{\mathbf Q}K_Z+\Theta\sim_{\mathbf Q}0.}
\]
An effective rationally trivial divisor on a projective integral variety is zero, by taking a principal multiple. Thus $\Theta=0$ and $\operatorname{div}_Z(\eta)=0$. A connected, equidimensional, reduced $S_2$ scheme is connected in codimension one. Distinct components of a semi-log-canonical scheme can meet in codimension one only along the conductor. Consequently there is just one component, with no codimension-one nonnormal locus. The $S_2$ condition gives normality.

The zero canonical Weil divisor given by $\eta$ is Cartier. On the resolution its pullback as a rational form has effective divisor, so every discrepancy there is nonnegative. The same holds on a log resolution dominating it. This proves canonicity and triviality of the canonical sheaf.

\end{proof}

\section{Comparing inertia with a complex loop}

The point defined over the local field need not be algebraic over the number field. It therefore does not suffice to check local monodromy along a previously chosen collection of algebraic curves. We construct a curve over the ring of integers of the local field itself. A parameter on this curve will pull back to a uniformizer on the arithmetic section, even if the original boundary was met with very high multiplicities.

Spread the finite list of charts in \hyperlink{thm14.4}{Lemma 14.4} over open subschemes of the rings of integers of their fields of definition. After inverting finitely many rational primes we have smooth projective bases with relative simple normal crossings boundary, and flat projective families smooth off the boundary. Keep the finite collection of boundary labels, including the empty label. By spreading the equalities of closed sets used in principalization and separating the components when necessary, we can arrange that the labels of the strata agree with the characteristic-zero list. We call the models of the good strata the good strata over the ring of integers. This designation refers to their labels. Their singularities in residue characteristic will be treated in Section 16.

Take a lift of the point in \hyperlink{thm14.1}{Theorem 14.1} over $L/K$ as in \hyperlink{thm14.4}{Lemma 14.4}. Write $R=\mathcal O_L$ in this section and let $\pi$ be a uniformizer. By properness, the lifted point extends to a section $\alpha$ of the base over $R$. Denote the closed point of this section by $x$. If $x$ lies off the boundary, the family already gives a smooth model. We consider the remaining case.

\subsection{A curve through the arithmetic point}

After base change to $R$ and localization around $x$, take relative étale coordinates $t_1,\ldots,t_r,y_1,\ldots,y_s$ in which the branches through $x$ are the coordinate divisors $t_i=0$. The branches can be taken to be defined separately by the choice of split charts. Since the generic point lies in the open, we have
\[
\fitformula{t_i(\alpha)=\epsilon_i\pi^{a_i},\qquad \epsilon_i\in R^\times,\qquad a_i\ge1.}
\]
Pull the étale chart back to the relative affine line by the map
\[
\hypertarget{eqE2}{}\fitformula{t_i=\epsilon_i z^{a_i},\qquad y_j=y_j(\alpha).}\tag{E2}
\]
The resulting scheme $T$ is étale over the line near the chosen closed point. It carries our original section over $z=\pi$. Hensel's lemma gives a section $\beta$ over $z=0$ through the same closed point. Near that point the reduced boundary is a single smooth horizontal divisor, with parameter $z$. We may shrink around the point and discard other components of the inverse image of zero. The generic point of $\beta$ has exactly the label of $x$, by \hyperlink{eqE2}{(E2)}. In particular these two points are tested against the same list of good strata.

No divisibility condition on any $a_i$ is needed. Passing to a curve first allows us to work with just one ramification index, which will depend on the horizontal local system. The exponents in \hyperlink{eqE2}{(E2)} can grow without bound.

\subsection{A common cyclic quotient}

Embed $L$ as an abstract field in $\mathbf C$. On the characteristic-zero curve obtained from $T$, let $T_B$ denote positive monodromy about the point of $\beta$, acting on the torsion-free quotient of integral third Betti cohomology of a nearby fibre. Denote its rank by $b$. The local monodromy theorem [\hyperlink{refKa}{Ka}] gives quasi-unipotence. Put
\[
\hypertarget{eqE3}{}\fitformula{m_0(b)=\operatorname{lcm}\{j\ge1\mid \varphi(j)\le b\},\qquad T_B^{m_0(b)}\ \text{unipotent}.}\tag{E3}
\]
Here $\varphi$ is Euler's function. The assertion follows since an eigenvalue of order $j$ has cyclotomic polynomial of degree $\varphi(j)$ dividing the characteristic polynomial. The ranks $b$ form a finite list by smooth proper base change on the finitely many open families. Exclude $p\le b+1$ for each of these ranks. A multiple of $p$ has totient at least $p-1$, so $p\nmid m_0(b)$.

\begin{lemma}\hypertarget{thm15.1}{}\label{thm:15.1}
If the inertia action on $V_\ell$ at $\alpha$ has finite image of exponent $h_\alpha$, then $T_B^{h_\alpha}=1$.

\end{lemma}

\begin{proof}

On the complement of $z=0$ use the free $\mathbf Z_\ell$-local system $\Lambda$ obtained by dividing the third smooth proper direct image by its torsion. At level $n$ we use $\Lambda/\ell^n\Lambda$. This retains the lattice on which the rational inertia hypothesis is imposed. We do not identify it with the entire third cohomology with finite coefficients.

At the generic point of the horizontal divisor the geometric inertia action on this quotient is generated, up to conjugacy and choice of generator, by the reduction of $T_B$. Indeed in characteristic zero one may base change the punctured curve to $\mathbf C$, use comparison for smooth proper cohomology [\hyperlink{refSGA4}{SGA4}, XVI, Theorem 4.1], and identify the inertia of a punctured complex disc on finite covers with the cyclic group generated by a loop. A unipotent integral matrix has order a power of $\ell$ modulo $\ell^n$, since its reduction modulo $\ell$ is unipotent and the congruence kernel is an $\ell$-group. Consequently the horizontal inertia order divides
\[
\hypertarget{eqE4}{}\fitformula{m=m_0(b)\ell^{c_n},\qquad (m,p)=1}\tag{E4}
\]
for an integer $c_n\ge0$. The order of the full finite image on the parameter space need not be prime to $p$.

Let $A$ be the strict henselization of the local ring of $T$ at $x$ and put $A'=A[w]/(w^m-z)$. Here $A/(z)=R^{\mathrm{sh}}$ with the chosen residue embedding, and $\alpha$ induces $A\to R^{\mathrm{sh}}$. The ring $A'$ is a strictly henselian regular local ring, with parameters $\pi,w$. Pull back the finite étale frame torsor for the level $n$ quotient to the punctured spectrum where $w$ is invertible. Normalize $\operatorname{Spec}A'$ in this torsor. The normalization is finite by excellence. At the prime $(w)$ the extension is unramified by the tame ramification lemma [\hyperlink{refSP}{SP}, Tag 0BRM] and \hyperlink{eqE4}{(E4)}. At every other prime of height one, including the vertical prime, it was already étale. Purity of the branch locus [\hyperlink{refSP}{SP}, Tag 0BMB] makes the normalization étale everywhere. Hence it splits.

Over $A[1/z]$ the finite representation therefore factors through the single Kummer group $\mu_m$. At the section $\alpha$ the equation is $w^m=\pi$, of full ramification index $m$ even over the maximal unramified extension. Its inertia surjects onto $\mu_m$. At the generic point of $\beta$ a small complex loop also generates $\mu_m$. To compare the base points explicitly, descend the trivialization, the finite group action and their identities to one étale neighbourhood of $x$ by finite presentation. Both sections lift to that neighbourhood after a common unramified extension by henselianity. On the complex curve the lift is a local analytic isomorphism at the point above $\beta$. The two computations thus give the same cyclic image up to conjugacy. This construction may be made separately at each finite level.

Since the free lattice embeds in the rational representation, the exponent at the arithmetic point divides $h_\alpha$ on every quotient. We obtain $T_B^{h_\alpha}\equiv1\bmod\ell^n$ for all $n$. Their intersection gives the asserted equality on the integral Betti lattice.

\end{proof}

\begin{corollary}\hypertarget{thm15.2}{}\label{thm:15.2}
The point $x$ lies on a good stratum of the integral chart.

\end{corollary}

\begin{proof}

Finiteness of inertia persists over $L$. Apply \hyperlink{thm15.1}{Lemma 15.1} and then \hyperlink{thm14.5}{Lemma 14.5} to the projective family over the complex curve near $\beta$. The chosen central fibre is geometrically integral and canonical, in particular klt. These properties are geometric in characteristic zero. Thus the label at $\beta$ is good. By \hyperlink{eqE2}{(E2)} so is the label at $x$.

\end{proof}

The unramified extensions in this proof test finite local systems. The desired model remains the pullback by the original section over $R$, so those tests contribute nothing to the degree bound.

\section{Good strata and the plt model}

At this point we know the label of the stratum met by the arithmetic section. The remaining argument is local on the chosen family. We first pass from the characteristic-zero singularities on the entire stratum to strong $F$-regularity in almost all characteristics. We then apply inversion of adjunction on the pullback to the arithmetic trait. Only this last operation takes place on the four-dimensional mixed-characteristic total space of the desired model.

\subsection{A uniform reduction statement}

Strong $F$-regularity will always mean the local property at every point. A reduction theorem for one number-field fibre at a time would allow the bad primes to vary with that fibre.

\begin{lemma}\hypertarget{thm16.1}{}\label{thm:16.1}
After removing finitely many rational primes, the geometric fibres over all closed points of the integral good strata are integral and strongly $F$-regular.

\end{lemma}

\begin{proof}

Take an integral closed subscheme $C$ of a good stratum. If $C$ is vertical, remove its residue characteristic. Otherwise the member of the family at its generic point is geometrically integral and klt over the characteristic-zero function field of $C$, by construction of the label. Work over a dense affine open of $C$. Shrink to keep geometric integrality by constructibility. Cover the projective family by finitely many affine opens. By flatness every nonempty chart meets the generic fibre.

The equivalence between klt singularities and strongly $F$-regular type in the rationally Gorenstein case [\hyperlink{refTa}{Ta}, Corollary 3.4], in the model formulation of [\hyperlink{refEj}{Ej}, Definition 5.1 and Theorem 5.3], gives a dense open of this base on which every closed fibre of each chart is strongly $F$-regular. Here the base ring is a finitely generated subring of the field of definition of the generic chart. The finitely many equations and isomorphisms comparing two spreads can be defined after localization or passage to a common finitely generated domain. Its good open has constructible dense image containing a dense open of the original base. Each closed point there lifts to a closed point with finite residue extension. A Frobenius splitting for a nonzero test element descends across this field extension by restriction followed by a linear retraction of the residue extension. This proves the assertion for the given model. Intersect the finitely many dense opens.

Apply the argument to the irreducible components of the closed complement. Dimension drops, so only finitely many vertical primes occur. There are finitely many strata. Finally, the residue fields are finite, hence perfect. For a nonzero test element defined after a finite residue extension, take its norm down to the original ring. This is nonzero by geometric integrality. A splitting for the norm base changes across the perfect field extension, since Frobenius pushforward commutes with this scalar extension. Precompose it with multiplication inside the Frobenius pushforward by the product of the other conjugates. The result splits for the original test element. Each test element over the algebraic closure is defined over some finite extension. This proves the geometric assertion.

\end{proof}

\subsection{Adjunction in mixed characteristic}

\begin{lemma}\hypertarget{thm16.2}{}\label{thm:16.2}
Let $\mathcal X$ be flat and projective over the ring of integers of a $p$-adic field. Suppose that the generic fibre is smooth and geometrically integral with trivial canonical bundle and that the special fibre $Y$ is geometrically integral and strongly $F$-regular. Then $\mathcal X$ is a plt model in the sense of \hyperlink{thm2.1}{Definition 2.1}.

\end{lemma}

\begin{proof}

Flatness and normality of the two fibres give normality of the total space. One checks regularity in codimension one at the generic point of $Y$ and on the generic fibre, and obtains the depth condition along $Y$ by lifting along the nonzerodivisor $\pi$. Strong $F$-regularity gives Cohen--Macaulayness of $Y$, which lifts in the same way. A nonvanishing generic volume form $\omega$ has no horizontal zeros or poles. The whole fibre is a single prime divisor of multiplicity one. Hence
\[
\hypertarget{eqE5}{}\fitformula{\operatorname{div}_{\mathcal X}(\omega)=cY=\operatorname{div}_{\mathcal X}(\pi^c),\qquad c\in\mathbf Z.}\tag{E5}
\]
The relative dualizing sheaf is therefore invertible and trivial. In particular $K_{\mathcal X}+Y$ is Cartier. At each codimension-one point of $Y$ the total space is regular, as is seen by lifting a regular system of parameters modulo $\pi$. Adjunction has zero different.

Complete at a closed point of $Y$. Excellence preserves normality. The local ring of $Y$ is $F$-finite and its completion is strongly $F$-regular. Indeed choose a nonzero element on whose principal open the local ring is regular. Regularity there persists by excellence. The splitting for that element persists under completion since the Frobenius modules are finite. The test-element criterion gives the assertion. By [\hyperlink{refMS}{MS}, Corollary 6.23] the completed special fibre is BCM-regular. Inversion of adjunction at the normal Cartier boundary gives pure BCM-regularity of the complete pair [\hyperlink{refMSTWW}{MSTWW}, Theorem A and Corollaries 3.4--3.5]. The discrepancy comparison in [\hyperlink{refMSTWW}{MSTWW}, Theorem B] gives strict positivity of log discrepancies for all exceptional divisors. We use the comparison on arbitrary normal proper birational models. No resolution of the four-dimensional total space is required.

For clarity, a failure of positivity before completion would be witnessed by a prime on some such model. Choose a closed point of its centre on $Y$ and base change the model to the completed local ring at this point. This is a faithfully flat regular base change after localization. The model remains normal and birational to the completed base, by flatness on the dense open of isomorphism. At a generic point of a component over the chosen prime its local parameter has order one, since the fibre of the regular base change is reduced. Relative dualizing complexes for the proper birational morphism commute with flat base change, with the dualizing sheaf of the Gorenstein base trivialized. Comparing in codimension one gives the same discrepancy coefficient. The centre still has codimension at least two by flatness. Thus such a prime would also violate the completed inequality. On the generic fibre positivity follows from smoothness.

\end{proof}

\begin{proof}[Proof of \hyperlink{thm14.1}{Theorem 14.1}]

Include $2,3,5$ in the excluded set, together with the rational primes lost in spreading out the charts, in \hyperlink{eqE3}{(E3)}, and in \hyperlink{thm16.1}{Lemma 16.1}. Choose the extension $L$ and lift in \hyperlink{thm14.4}{Lemma 14.4}. Pull the flat projective family back along $\alpha$. The generic fibre is isomorphic to $X_L$ with its original marking. If the section meets the boundary, \hyperlink{thm15.2}{Corollary 15.2} and \hyperlink{thm16.1}{Lemma 16.1} give the required special fibre. Otherwise the special fibre is smooth and geometrically integral, after shrinking the spread as above. Apply \hyperlink{thm16.2}{Lemma 16.2}. The only extension in constructing the model is the one in \hyperlink{thm14.4}{Lemma 14.4}. Its uniform degree bound is $d_0$. The exclusions are independent of the ramification index of $K$, the contact orders, and the choice of $\ell\ne p$.

\end{proof}

\begin{remark}\hypertarget{thm16.3}{}\label{thm:16.3}
For a fixed smooth projective family of positive relative dimension $n$, the same argument uses $H^n$ in place of $H^3$. The complex argument uses $h^{0,n}=1$, the bounded order argument uses the middle Betti number, and the mixed-characteristic step uses adjunction in arbitrary dimension. This observation concerns a fixed family. It supplies no dimension-only bound for the prime and no classification of the possible special fibres.

\end{remark}

\clearpage

\section{The case of a supersingular double surface}

We now compare the two restriction maps of Sections 2.3 and 8.7 on the same surface. Let $\mathcal A$ be projective and strictly semistable over $R$ with trivial relative dualizing sheaf. Suppose that its special fibre is $Y_1\cup Y_2$, that $S=Y_1\cap Y_2$ is a supersingular K3 surface, and that the generic fibre is smooth and geometrically integral. Its canonical bundle is automatically trivial. We assume $p>5$ and that the model is split. Write $A=Y_1\amalg Y_2$.

\begin{proposition}\hypertarget{thm17.1}{}\label{thm:17.1}
In this situation $X$ has no potential plt reduction over the working field. Moreover,
\[
\fitformula{N_\ell=0\quad\Longleftrightarrow\quad U_S^\perp\subset U_S,}
\]
where inclusion is understood to allow equality. If the middle monodromy map is an isomorphism, vanishing of $N_\ell$ is equivalent to the first equality below. The second equality always holds.
\[
\fitformula{\begin{aligned}\operatorname{rank}_{\mathbf Q_\ell}\left(H^2(A,\mathbf Q_\ell(1))\to H^2(S,\mathbf Q_\ell(1))\right)&=22,\\ \operatorname{rank}_{\bar k}\left(H^2(A,\mathcal O_A)\to H^2(S,\mathcal O_S)\right)&=0.\end{aligned}}
\]

\end{proposition}

\begin{proof}
Choose a generator of the relative dualizing sheaf. Both components have order zero, so \hyperlink{thm3.3}{Lemma 3.3} excludes a plt model after any finite extension. \hyperlink{thm8.9}{Proposition 8.9} computes $N_\ell$ on the two outer weights as the map from the orthogonal complement of the restriction image to its cokernel. This gives the asserted inclusion criterion. Under the middle isomorphism the image is nondegenerate and the criterion reduces to surjectivity. The second Betti number of a K3 surface is $22$. Finally the residue in Section 2.3 is nonzero, so the image of the coherent restriction is annihilated by a nonzero linear functional on a one-dimensional space.

\end{proof}

The two equalities refer to different coefficient theories. There is no map from the rational restriction image to its putative reduction modulo $p$ without an intervening choice of integral structure and a comparison theorem. Even after identifying rational ranks, the map $W(k)\xrightarrow{p}W(k)$ shows how surjectivity over the fraction field can coexist with zero reduction. In the geometric situation the integral defect has a cost. If $r_X=0$, \hyperlink{eqP1}{(P1)} holds, $\tau_2=\tau_3=0$ and $e\le p-1$, \hyperlink{thm10.5}{Corollary 10.5} excludes the simultaneous equalities. Indeed the first equality makes both outer weights zero here, hence gives (W), and the second contradicts the conclusion of that corollary.

\medskip\noindent\textbf{Betti numbers in the two-component case.} Suppose in addition that $X$ is strict. Define $a$ as in \hyperlink{thm8.11}{Proposition 8.11}, with just one edge. Write $u=b_2(Y_1)+b_2(Y_2)-b_2(X)-1$. The common polarization gives $a\ge1$. Since $b_2(S)=22$, finite inertia at any one prime forces
\[
\hypertarget{eqKbound}{}\fitformula{22+a\le 2u,\qquad b_2(Y_1)+b_2(Y_2)\ge b_2(X)+13.}\tag{R4}
\]
Indeed, the lower bound in \hyperlink{eqR3}{(R3)} must be zero. If the difference of Betti numbers in the second inequality is exactly $13$, then $u=12$ and $a\le2$. If instead $a\ge21$, then the same estimate forces $u=22$, so
\[
\fitformula{b_2(Y_1)+b_2(Y_2)=b_2(X)+23.}
\]
In this last range, equality with $b_2(X)+23$ is also sufficient for finite inertia, since it makes the rational restriction surjective. These tests use neither a Tate conjecture for $Y_i$ nor a middle monodromy isomorphism. The number $a$ concerns the divisors that restrict from the two threefolds. Supersingularity of $S$ alone gives no equality between $a$ and $22$.

\subsection{What finite inertia implies}

We record the conclusions for a smooth projective geometrically integral threefold with trivial canonical bundle. In the following statement finite inertia refers to $H^3$ for one prime $\ell\ne p$.

\begin{corollary}\hypertarget{thm17.2}{}\label{thm:17.2}
Suppose that inertia has finite image. Each of the following three sets of assumptions suffices for potential plt reduction.

\textbf{(i)} The threefold belongs to a fixed family as in \hyperlink{thm14.1}{Theorem 14.1} and $p$ avoids its exceptional set. The same conclusion holds for a geometric nef and big Cartier divisor of bounded volume outside $\Sigma(v)$.

\textbf{(ii)} The threefold has a geometric finite étale cover by an abelian threefold and $p>3$. In this case the resulting model can be chosen smooth. For quotients of a K3 surface times an elliptic curve, the assumptions on the action and the K3 factor in \hyperlink{thm12.6}{Corollary 12.6} suffice for the plt conclusion.

\textbf{(iii)} The hypotheses of Section 1.2 hold and $\rho_0$ is surjective. In this case surjectivity is also necessary. If the middle monodromy map is an isomorphism, the additional assumption on $\rho_0$ can be replaced by $h>0$.

\end{corollary}

\begin{proof}

For (i) apply \hyperlink{thm14.1}{Theorem 14.1} and its volume corollary. In (ii) apply \hyperlink{thm12.1}{Theorem 12.1} or \hyperlink{thm12.6}{Corollary 12.6}, respectively. A smooth projective model is plt in the sense of \hyperlink{thm2.1}{Definition 2.1} by the observation following the definition. In (iii) the logarithm of inertia vanishes, hence \hyperlink{eqII}{(II)} gives precisely the claimed equivalence. With the middle isomorphism we have (W), so any slope below one has weight three. Apply \hyperlink{thm1.2}{Theorem 1.2}.

\end{proof}

For $r_X=0$ under (W) the integral hypotheses of \hyperlink{thm10.5}{Corollary 10.5} give another sufficient condition in (iii). If the original model has triple curves, one can instead use $J=0$ and surjectivity of $\Psi$ in \hyperlink{eqT2}{(T2)}. The first two parts of the corollary construct a model, whereas the last part decides whether the prescribed program ends in one component.

\subsection{Varying the residue characteristic}

\begin{corollary}\hypertarget{thm17.3}{}\label{thm:17.3}
Suppose $p_j\to\infty$ and suppose that $X_j/K_j$ violate \hyperlink{eqQ}{(Q)}, where $K_j$ is a finite extension of $\mathbf Q_{p_j}$. Define
\[
\fitformula{\mu(X_j)=\min\{H^3\mid H\text{ an integral nef and big Cartier divisor on }X_{j,\bar K_j}\}.}
\]

Then $\mu(X_j)\to\infty$. If in addition Section 1.2 and (W) apply to each $X_j$, then $d=1$, $h=0$ and $\dim P=1$ for each minimal fibre. Its dual complex is a path. If $r_{X_j}=0$ the double surfaces have supersingular minimal resolutions. Whenever the assumptions of \hyperlink{thm10.5}{Corollary 10.5} other than the bound on $e$ hold, one must have $e_j\ge p_j$ over the chosen semistable field.
\end{corollary}

\begin{proof}

The set defining $\mu$ is a nonempty subset of the positive integers by projectivity. A bounded subsequence would give a common volume bound $v$. Eventually the residue characteristics of this subsequence would avoid the finite set $\Sigma(v)$, contrary to \hyperlink{thm14.2}{Corollary 14.2}. The geometric assertion follows from Theorems 1.3 and 1.4, and $h=0$ follows from \hyperlink{thm1.2}{Theorem 1.2} and (W). The last assertion is the contrapositive of \hyperlink{thm10.5}{Corollary 10.5}.

\end{proof}

\section{Abelian threefolds and good reduction}\label{abx:section}

For abelian threefolds one can compare the two reduction conditions directly. The geometric argument uses the Néron mapping property and the order of an invariant form. In particular, it does not require a semistable modification or a run of the relative minimal model program.

\begin{lemma}\label{abx:neron}
Let $D/K$ be an abelian variety of dimension $b$ with Néron model $\mathcal N$. Let $\mathcal Z/R$ be a normal proper flat model with geometrically integral special fibre $Y$ such that $(\mathcal Z,Y)$ is plt. Then $Y$ is birational over $k$ to $\mathcal N_k^\circ$. If $Y_{\bar k}$ has canonical singularities and trivial canonical bundle, $D$ has good reduction.
\end{lemma}

\begin{proof}
Choose a generator $\eta$ of the module of invariant relative top forms on $\mathcal N$. It is nowhere vanishing. The identity of the generic fibre induces a morphism
\[
   \mathcal Z^{\mathrm{sm}}\longrightarrow \mathcal N
\]
on the relative smooth locus by the Néron mapping property [\hyperlink{refBLR}{BLR}]. Since $k$ is perfect and $Y$ is reduced, this locus contains the generic point of $Y$. Pulling back $\eta$ there gives $a=\operatorname{ord}_Y(\eta)\geq 0$. The associated relative canonical divisor on $\mathcal Z$ is $aY$, since the generic form has no zeros or poles.

The generic point of $C=\mathcal N_k^\circ$ determines a divisorial valuation with centre on $\mathcal Z$ by properness. To compute its discrepancy one may take a normal compactification of $\mathcal N$ over $R$ and normalize the closure of the graph of the generic identification with $\mathcal Z$. The projection to the compactification is an isomorphism at the generic point of $C$. The order of $\eta$ there is zero and the order of a uniformizer of $R$ is one. Thus its log discrepancy is
\[
   A_{(\mathcal Z,Y)}(C)=1+0-(a+1)=-a.
\]
An exceptional divisor would have positive log discrepancy by the plt assumption. Hence the two vertical valuations coincide, $a=0$, and taking residue fields gives $k(C)=k(Y)$.

Over $\bar k$ write the Chevalley sequence of $C_{\bar k}$ as
\[
     1\longrightarrow L\longrightarrow C_{\bar k}
       \longrightarrow B\longrightarrow 1,
\]
where $B$ is an abelian variety and $L$ is smooth, connected, commutative and affine. Put $u=\dim L$. A filtration of $L$ with successive quotients $\mathbf G_a$ or $\mathbf G_m$ shows that it is rational and its torsors over fields containing $\bar k$ are trivial. Indeed, the assertion about torsors follows by induction from additive and multiplicative Hilbert 90, and applying it at each generic point gives rationality. In particular $Y_{\bar k}$ is birational to $B\times\mathbf P^u$.

Suppose now that $Y_{\bar k}$ is canonical with trivial canonical bundle. A generator of its canonical bundle defines a nonzero rational top form on $B\times\mathbf P^u$. It has no pole at any prime divisor there. This follows from the discrepancy inequality on the normalized graph for exceptional divisors and regularity in codimension one for the remaining divisors. The form therefore extends to a global section of $\omega_{B\times\mathbf P^u}$. For $u>0$ this contradicts the restriction of that bundle to the projective-space fibres. Hence $C_{\bar k}$ is abelian, which gives good reduction by the Néron criterion [\hyperlink{refST}{ST}, proof of Theorem~1].
\end{proof}

\begin{theorem}\label{abx:criterion}
Let $D/K$ be an abelian threefold and $p>5$. The following conditions are equivalent.
\begin{enumerate}
\item $D$ has potential plt reduction.
\item $D$ has potential good reduction.
\item Inertia has finite image on $H^1_{\mathrm{\acute et}}(D_{\bar K},\mathbf Q_\ell)$.
\item Inertia has finite image on $H^3_{\mathrm{\acute et}}(D_{\bar K},\mathbf Q_\ell)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Work over a finite extension on which a plt model as in (1) exists. The special fibre $Y$ is normal by [\hyperlink{refHW}{HW}, Lemma~6.3]. In this application the valuation ring is complete with perfect residue field, the model is projective, and the special fibre is reduced of dimension three. Adjunction as in the proof of that lemma gives klt singularities on $Y$. Indeed the model is regular at the codimension-one points of the normal Cartier fibre, so the different vanishes. The equality $K_Y=(K_{\mathcal Z/R}+Y)|_Y$ gives $K_Y\sim 0$. The discrepancies are integers and thus nonnegative. These assertions persist under separable residue field extension, so Lemma~\ref{abx:neron} applies. Conversely, an abelian scheme is projective over the valuation ring, and a basis of its invariant differentials trivializes its relative canonical bundle by exterior product. Its smooth special fibre gives a plt pair.

The equivalence of (2) and (3) is the Néron--Ogg--Shafarevich criterion [\hyperlink{refST}{ST}, Theorem~1] after finite extension. For (3) and (4), put $V=H^1_{\mathrm{\acute et}}(D_{\bar K},\mathbf Q_\ell)$. The third cohomology is $\bigwedge^3 V$. In the other direction, cup product with the class of an ample line bundle defined over $K$ embeds $V$ equivariantly into $(\bigwedge^3 V)(1)$ by hard Lefschetz. The Tate twist is unramified since $\ell\ne p$.
\end{proof}

\subsection{How restrictive is the slope condition?}

Suppose first that $D$ has good reduction over the working field. Let $\lambda_1\leq\cdots\leq\lambda_6$ be the normalized Frobenius slopes on $V$. The smallest slope on $\bigwedge^3 V$ is $\lambda_1+\lambda_2+\lambda_3$. The table uses exponents in parentheses for multiplicities and $f$ for the $p$-rank of the special fibre.
\[
\begin{array}{c|c|c|c}
 f &\text{slopes on } V &\min\text{ slope on } H^3&h\\ \hline
 3&0^{(3)},1^{(3)} &0&1\\
 2&0^{(2)},(\tfrac12)^{(2)},1^{(2)} &\tfrac12&2\\
 1&0,(\tfrac12)^{(4)},1 &1&0\\
 0&(\tfrac13)^{(3)},(\tfrac23)^{(3)} &1&0\\
 0&(\tfrac12)^{(6)} &\tfrac32&0
\end{array}
\]
Indeed the Newton slopes are symmetric about $1/2$ by duality, zero has multiplicity $f$, and the multiplicity of a slope is divisible by its reduced denominator by Dieudonné--Manin theory. A slope strictly between zero and $1/2$ must therefore have denominator three and occupy three places, with its dual occupying the other three. These constraints give the list, and the last column follows by counting triples of distinct indices. Thus among abelian threefolds with good reduction the condition $h>0$ holds precisely for $f\geq 2$. In every row the smooth model gives $P=0$.

\begin{example}[A cycle of abelian double surfaces]\label{abx:cycle}
Take a uniformizer $\pi$ of $R$, the split Tate curve $E$ of parameter $\pi^m$ with $m\geq 3$, and an abelian surface $S/K$ with good reduction. Put $D=E\times S$ and let $S_0$ denote the geometric special fibre of the abelian scheme. The minimal regular model of $E$ has split fibre of type $I_m$ [\hyperlink{refSilAdv}{Sil}, Chapters IV--V]. Its product with the abelian scheme is strictly semistable. The components are copies of $\mathbf P^1\times S_0$, the double surfaces are copies of $S_0$, and the dual graph is a cycle. With $U=H^2(S_0,\mathcal O_{S_0})$ each restriction to an adjacent double surface is the identity on $U$ by Künneth. Orienting the cycle gives
\[
  U^m\xrightarrow{\ (x_i)\mapsto(x_{i+1}-x_i)\ }U^m
     \xrightarrow{\ (y_i)\mapsto\sum_i y_i\ } U\longrightarrow 0 .
\]
Indices are cyclic and the sequence is exact by successive summation, even if $p$ divides $m$. Hence $P\simeq U$ has dimension one.

Write $V_E$ and $V_S$ for the first cohomologies. In the decomposition
\[
 H^3_{\mathrm{\acute et}}(D_{\bar K},\mathbf Q_\ell)
  =\bigwedge^3 V_S
    \oplus (V_E\otimes\bigwedge^2 V_S)
    \oplus (\bigwedge^2 V_E\otimes V_S)
\]
monodromy acts nontrivially only on the middle summand, where it is $N_E\otimes 1$. Tate uniformization gives $\operatorname{rank}N_E=1$ and $N_E^2=0$. Thus $N_\ell^2=0$ and $\operatorname{rank}N_\ell=6$. Theorem~\ref{abx:criterion} rules out potential plt reduction.

If $S_0$ is ordinary, the slopes on $V_E$ are $0,1$ and those on $V_S$ are $0,0,1,1$. There is exactly one slope below one on $H^3$. It is zero and has Weil weight two, since the weight-zero line of $V_E$ is tensored with the unit-root line of $\bigwedge^2 V_S$. If $S_0$ is supersingular, the minimum slope on $H^3$ is one. In both cases $P$ has dimension one. This explains why the Weil weight of a small-slope eigenvalue matters when the only monodromy hypothesis is $N_\ell^2=0$.
\end{example}

\begin{corollary}[the coherent obstruction and toric rank]\label{abx:rank}
Let $D$ be an abelian threefold, and choose a working field with semistable reduction of toric rank $t$. For any model and program as in Section 1.2 one has
\[
                d=t,\qquad \dim P=\mathbf 1_{\{t=1\}}.
\]
These formulas include the case $h=0$.
\end{corollary}

\begin{proof}
The calculation in Appendix A gives $N_\ell^{t+1}=0$ and $N_\ell^t\ne0$ on $H^3$. If $t=2$ or $3$, the two outer maps in Corollary 8.8 give the result for $d$. For $t=0$, Theorem~\ref{abx:criterion} gives potential plt reduction. For $t=1$, the square of monodromy vanishes but monodromy is nonzero. The same theorem excludes potential plt reduction, leaving only $d=1$. The dimension of $P$ now follows from Theorem 1.1.
\end{proof}

\section{K3 surfaces and simultaneous resolution}\label{k3x:section}

We use Definition~2.1 in relative dimension two. The projectivity in that definition is retained. For good reduction of a K3 surface we allow a smooth proper algebraic space, as in [\hyperlink{refLM}{LM}]. This convention is important when a simultaneous resolution is used. Throughout this section $p>5$.

\begin{theorem}\label{k3x:criterion}
For a projective K3 surface $S/K$, potential plt reduction and potential good reduction are equivalent. If $S$ admits a projective strictly semistable scheme model after a finite extension, these two conditions are also equivalent to finiteness of inertia on $H^2(S_{\bar K},\mathbf Q_\ell)$ for one, equivalently every, $\ell\ne p$.
\end{theorem}

\begin{proof}
Suppose there is a plt model $\mathcal Z/R$ after a change of field, and put $Y=\mathcal Z_k$. The boundary is normal by [\hyperlink{refBMP}{BMP}, Corollary 7.17] for the three-dimensional pair. At points of codimension one in $Y$ the local ring of $\mathcal Z$ is regular since its quotient by the nonzerodivisor $\pi$ is regular. Thus the different is zero. Adjunction gives a klt surface with $K_Y\sim0$. Here $K_Y$ is Cartier. The discrepancies are integers strictly greater than $-1$, hence nonnegative. Normality persists over the perfect residue field after separable extension, and discrepancies can be checked after étale extension. These assertions therefore hold on the geometric fibre.

We recall what the discrepancy condition gives on a surface. Let $f:\widetilde Y\to Y_{\bar k}$ be the minimal resolution and write
\[
 K_{\widetilde Y}=f^*K_{Y_{\bar k}}+D,\qquad D=\sum a_i E_i,\qquad a_i\ge0 .
\]
The exceptional matrix is negative definite. If $K_{\widetilde Y}\cdot E_i<0$, adjunction and $E_i^2<0$ force $E_i$ to be a smooth rational curve of self-intersection $-1$, contrary to minimality. Thus $D^2=K_{\widetilde Y}\cdot D\ge0$, and negative definiteness gives $D=0$. Applying adjunction once more gives
\[
 2p_a(E_i)-2=E_i^2<0.
\]
The exceptional curves are smooth rational $(-2)$-curves. Their connected graphs are of type $A$, $D$ or $E$. This is the surface classification of canonical singularities as rational double points. In particular the minimal resolution is crepant.

The family has smooth generic fibre. Artin's simultaneous resolution theorem [\hyperlink{refAr}{Ar}, Theorem 2], applied as in [\hyperlink{refLM}{LM}, Proposition 3.1], gives a simultaneous resolution after finite extension. The morphism is an isomorphism on the generic fibre. The resolved special fibre is smooth and the resulting proper flat algebraic space is smooth over the trait. This proves potential good reduction.

Conversely, a smooth proper model gives unramified $H^2$ and is a Kulikov model. Indeed its connected smooth geometric fibre is integral, and one can rescale the generic two-form by a power of the uniformizer to trivialize the relative dualizing sheaf. By [\hyperlink{refLM}{LM}, Theorem 1.3] there is a projective scheme model with geometric special fibre a K3 surface with at worst rational double points. We check the pair condition on this projective model. Flatness and the Gorenstein property of its fibres give an invertible relative dualizing sheaf. The total space is normal by Serre's criterion, since it is Cohen--Macaulay and regular in codimension one. The divisor of the generic two-form is a multiple of the integral special fibre, so rescaling trivializes the bundle.

At a closed point of this fibre its completed surface ring is strongly $F$-regular by the classification in [\hyperlink{refHara}{Hara}] for $p>5$. The residue fields are perfect and the rings are $F$-finite. By [\hyperlink{refMS}{MS}, Corollary 6.23] the boundary is BCM-regular. Inversion of adjunction for the normal Cartier boundary and the discrepancy comparison [\hyperlink{refMSTWW}{MSTWW}, Theorems A and B, Corollaries 3.4--3.5] give a plt pair, exactly as in Section 16. This property descends from completion. Thus the projective scheme satisfies Definition~2.1.

Finally a projective strictly semistable scheme model gives, after further finite extension, a minimal strictly semistable algebraic space model with trivial relative dualizing sheaf by [\hyperlink{refTY}{TY}, Definition 5.11 and Theorem 5.12(2)]. This verifies the Kulikov hypothesis in [\hyperlink{refLM}{LM}]. After killing the finite inertia image, the criterion there gives potential good reduction. The reverse implication for every $\ell$ follows from smooth proper base change.
\end{proof}

\subsection{The role of dimension}

In the surface argument there are three geometric objects. The total space of a relative surface model has dimension three. In the semistable minimal model construction it may have isolated terminal singularities. The normal special surface through such a point has a rational double point in the situation of [\hyperlink{refLM}{LM}, Proposition 3.1]. After simultaneous resolution the exceptional curves lie in the resolved surface. A reducible Kulikov fibre of type II or III has crossings and is not a normal surface to which the canonical classification could be applied.

For threefolds, Lemma~3.2 still gives a canonical fibre when $d=0$. The step from canonical singularities to a crepant resolution can already fail locally in the projective category. For example, over $\mathbf C$ the hypersurface germ
\[
                  xy+z^2+t^3=0
\]
is an isolated compound Du Val singularity of type $cA$ and is terminal. It is factorial since $z^2+t^3$ is irreducible. For the affine equation this also follows by inverting $x$ and applying the divisor class exact sequence to the single prime $(x)$. A crepant resolution of a terminal point would have to be small. A projective small resolution of this factorial germ is impossible, since a relatively ample divisor would be the pullback of its Cartier pushforward, of degree zero on every contracted curve. See [\hyperlink{refCHNP}{CHNP}, Section 3]. This local example explains the limitation of that proof. The arithmetic failure of potential smooth reduction is supplied separately by the double octic in Section 11.

\begin{remark}
For a K3 surface a low-slope test may be empty even at a smooth point of the reduction problem. A supersingular K3 surface has only slope one on $H^2$. On the other hand a type II Kulikov fibre supplies the slopes of an elliptic curve, and a type III fibre supplies slope zero of weight zero. Appendix A computes these contributions. Thus $N=0$ decides potential good reduction under the Kulikov hypothesis even when a test requiring a slope below one gives no information.
\end{remark}

\section{Finite inertia and infinite geometric fundamental group}\label{sec:infty}
In this section all the hypotheses of Section 1.2 are imposed on the threefold to which the path argument is applied. The first step assumes (W) and involves no cover. In the case $P\ne0$ of Theorem 1.4, Lemma 7.1 describes the geometric special fibre $F$ of the final terminal model $\mathcal Z$ as a path. Use the normalized components $T_0,\ldots,T_m$ and the normalized double surfaces $U_1,\ldots,U_m$, where $m\ge1$ and $U_i$ joins $T_{i-1}$ to $T_i$. Their finite universal homeomorphisms to the corresponding reduced strata preserve rational étale cohomology. In coherent and crystalline calculations we specify the varieties themselves. The resolutions of the $U_i$ have a common minimal surface $\Sigma$, a K3 surface or an abelian surface. Interior components are birational to $\Sigma\times\mathbf P^1$. The $T_i$ are klt and Cohen--Macaulay. At each end (15) gives
\[
K_T+U\sim 0,\qquad 0\longrightarrow\omega_T\longrightarrow\mathcal O_T\longrightarrow\mathcal O_U\longrightarrow0.\tag{L1}
\]
All strata and maps in weight arguments can be defined after a finite residue extension.

\subsection{A restriction map in degree one}

Let $\widetilde T$ be a smooth projective resolution of a normalized component $T$, isomorphic over its smooth locus. For the next two lemmas suppose that $\Sigma$ is abelian. Then each $U_i$ is itself an abelian surface, since an abelian surface has no rational exceptional curves. Restriction from $\widetilde T$ to an incident $U$ in degree one means pullback by the map from $U$ to $\operatorname{Alb}(\widetilde T)$ induced by the rational inclusion.

\begin{lemma}\hypertarget{thm20.1}{}\label{thm:20.1}
If $H^1(X)$ and $H^2(X)$ are pure of weights one and two and $H^1(X)$ is unramified, then the signed restriction
\[
\bigoplus_{i=0}^m H^1(\widetilde T_i)\ \longrightarrow\ \bigoplus_{j=1}^m H^1(U_j)\tag{L2}
\]
is surjective.
\end{lemma}

\begin{proof}
Let $\mathcal V\subset\mathcal Z$ be the regular strict normal crossings open containing the generic fibre and all generic points of the strata. Write $F^\circ$ for its geometric special fibre. The weight-one part of $H^2(F)$ restricts to zero in $H^2(F^\circ)$. To see this, work over the strict henselization of the trait. Proper base change identifies $H^2(F)$ with $H^2(\mathcal Z_{R^{\mathrm{sh}}},\mathbf Q_\ell)$. The Hochschild--Serre sequence for arithmetic cohomology over $K^{\mathrm{nr}}$ gives
\[
0\to H^1(I_K,H^1(X))\to H^2(X_{K^{\mathrm{nr}}},\mathbf Q_\ell)\to H^2(X)^{I_K}\to0.
\]
The unramifiedness assumption identifies the left term with $H^1(X)(-1)$. Indeed wild inertia contributes no continuous homomorphisms to a $\mathbf Q_\ell$-vector space, and the pro-$\ell$ part of tame inertia is $\mathbf Z_\ell(1)$. The left term therefore has weight three. The right term has weight two. Thus a weight-one class restricts to zero on this generic fibre. On $\mathcal V_{R^{\mathrm{sh}}}$ the kernel of generic restriction comes from cohomology with support in $F^\circ$. By absolute purity and the sequence for a union of supports,
\[
H^2_{F^\circ}(\mathcal V_{R^{\mathrm{sh}}},\mathbf Q_\ell)
\simeq\bigoplus_i H^0(T_i^\circ)(-1).
\]
The pairwise intersections have codimension two, so their support groups vanish in degrees two and three. The displayed group has weight two. The restriction of a weight-one class to $\mathcal V_{R^{\mathrm{sh}}}$ thus lies in an image of weight two. It vanishes there and hence on $F^\circ$.

By the exact sequence of the closed cover, the connecting map sends $\bigoplus_j H^1(U_j)$ to $H^2(F)$ in weight one. Naturality and exactness on $F^\circ$ now show that any tuple of edge classes becomes a difference of vertex restrictions on the open fibre. We may take weight one in the source, since the generalized Frobenius eigenspaces of different weights are disjoint. The weight-one part of $H^1(T_i^\circ)$ is the image of $H^1(\widetilde T_i)$. Indeed localization on the smooth compactification gives an injection in degree one with cokernel contained in the sum of the $H^0(-1)$ of the boundary divisors, after neglecting codimension at least two by purity. Likewise $H^1(U_j)\to H^1(U_j^\circ)$ is injective. Rational maps from the smooth $U_j$ to abelian varieties extend by Weil's extension theorem. This proves (L2).
\end{proof}

\begin{lemma}\hypertarget{thm20.2}{}\label{thm:20.2}
At either end the image of $H^1(\widetilde T)\to H^1(U)$ has dimension at most two.
\end{lemma}

\begin{proof}
Every map $\widetilde T\to A$ to an abelian variety descends to $T$. The fibres of the resolution are rationally chain connected by [\hyperlink{refGNT}{GNT}, Theorem 4.8], applied to the klt threefold $T$. The map is constant on each fibre. Its image graph is proper and quasi-finite over $T$, hence isomorphic to $T$ by normality.

The rank in question is twice the dimension of the image of $U$ in the Albanese variety, after choosing origins. If it is four, Poincaré reducibility gives an abelian surface quotient $A'$ up to isogeny such that the resulting map $T\to A'$ restricts, up to translation, to an isogeny on $U$. Take the Stein factorization $T\to B\to A'$. The surface $B$ is normal and $U\to B$ is finite surjective, since the composite is finite surjective.

The generic fibre $C$ over $\bar k(B)$ is an integral proper regular curve with $H^0(C,\mathcal O_C)=\bar k(B)$. The singular locus of $T$ has dimension at most one and does not dominate $B$. Shrinking to a regular open of $B$ where the morphism is flat, adjunction gives $\omega_C=\mathcal O_C(-U_C)$ by (L1). Riemann--Roch gives
\[
2p_a(C)-2=-[\bar k(U):\bar k(B)].
\]
The degree is two. Since $p>5$, the cover is separable and its involution on the normalization $U$ is translation by a nonzero point of order two. Indeed its difference from the identity lands in the finite kernel of $U\to A'$ and is constant. Thus $B$ is the abelian quotient by this translation. Pullback on $H^2(\mathcal O)$ from $B$ to $U$ is nonzero by trace and factors through $T$. But (L1) makes $H^2(T,\mathcal O_T)\to H^2(U,\mathcal O_U)$ zero. The connecting map is surjective because $H^3(T,\mathcal O_T)=H^0(T,\omega_T)^\vee=0$, and its source and target both have dimension one. This contradiction proves the lemma.
\end{proof}

\subsection{The Albanese action}

\begin{proposition}\hypertarget{thm20.3}{}\label{thm:20.3}
Assume the model hypotheses of Section 1.2 and purity (W). If $r=h^1(X,\mathcal O_X)>0$, then $X$ has potential plt reduction.
\end{proposition}

\begin{proof}
Assume to the contrary that potential plt reduction fails. Purity gives $G_0=G_1=0$. As $d=0$ would give a plt model by Lemma 3.2, the dimension formula forces $d=1$ and $\dim P=1$. Theorem 1.4 now gives a path with at least one edge. Purity forces $N_\ell=0$, because $N_\ell$ lowers weights by two. A smooth point of the open stratum of a component of the initial model is rational over some finite extension of the residue field. Lifting that point gives a base point after a finite unramified extension. Write $a:X\to A$ for the resulting Albanese morphism. Cup product with an ample class embeds $H^1(X)(-1)$ in $H^3(X)$ by hard Lefschetz. Thus $H^1(X)$ is pure of weight one. Inertia acts unipotently by strict semistability, and its logarithm is zero by the same injection. Consequently $H^1(X)$ is unramified over the working field. Pullback by $a$ identifies this group with $H^1(A)$, so the Néron--Ogg--Shafarevich criterion gives good reduction of $A$.

We also need purity of $H^2(X)$. In characteristic zero the pairing
\[
H^0(X,\Omega_X^1)\otimes H^0(X,\Omega_X^2)\longrightarrow H^0(X,\omega_X)
\]
is perfect by Hodge symmetry and Serre duality, as seen by passage to a complex realization. Hence the kernel of cup product $H^2(X)\to\operatorname{Hom}(H^1(X),H^3(X))$ is divisorial. Indeed in Betti cohomology it has only type $(1,1)$ by the pairing and its conjugate, so the Lefschetz theorem on $(1,1)$-classes applies. Comparison and invariance of the geometric Néron--Severi group give the assertion over $\bar K$. The kernel has weight two and so does the target. This proves the required purity.

Let $G=\operatorname{Aut}^0(X)$. Its action on $A$ is by translations, giving a morphism $b:G\to A$. Its differential is the evaluation pairing of vector fields with one-forms. Contraction with a volume form identifies this pairing with the perfect pairing above. Thus $b$ is surjective with finite kernel, using smoothness of algebraic groups in characteristic zero. The connected affine part of $G$ maps trivially to $A$, so $G$ is an abelian variety and $b$ an isogeny. In particular $G$ has good reduction. It fixes a volume form, since the action on the line of top forms is a character. The following geometric arguments take place over the strict henselization of the given models. The split strata are unchanged and no new minimal model program is required.

\textbf{Specialization on a double surface.} Suppose the final fibre is a path with an edge. We claim that each edge has a dominant rational map to $A_{\bar k}$ compatible with the maps on the adjacent components. Here and below $A_{\bar k}$ denotes the special fibre of the abelian scheme. At the generic point of an edge the total space has a regular local ring of dimension two. The map to the proper abelian scheme extends there. Indeed [\hyperlink{refSP}{SP}, Tag 0C5H] resolves its indeterminacy by point blowups. Each exceptional curve is geometrically rational after reduction and maps to a point. The image graph is then finite birational over the regular local scheme. Thus the specialization is well defined at the generic point of each edge. The induced maps on the resolutions of components and edges extend by Weil's theorem.

To see dominance, normalize a volume form $\Omega$ to have divisor zero on $\mathcal Z$ as in Lemma 3.1. Work over the maximal unramified extension, or descend each computation to a finite unramified field. The divisorial valuations normalized to have value group $\mathbf Z$ and satisfying
\[
v(\pi)=2,\qquad 1+\operatorname{ord}_v(\Omega)-v(\pi)=0\tag{L3}
\]
are exactly the exceptional divisors of the blowups of the generic edges, one per edge. The second expression is the log discrepancy of $(\mathcal Z,F)$. A zero-discrepancy centre is a stratum by dlt, and the multiplicity excludes a component. In the chart $xy=\pi$ one has $v(x)=v(y)=1$. Blowing up $(x,y)$ with reduced total boundary is crepant. Since $v(y/x)=0$, the centre lies on the exceptional divisor away from the two strict transforms. There the pair is plt, forcing the valuation to be the exceptional divisor itself. Conversely that divisor has multiplicity two and order one on $\Omega$.

The group $G(K^{\mathrm{nr}})[p']$ of prime-to-$p$ torsion preserves (L3) by functoriality of the relative canonical lattice at a divisorial valuation. To see the invariance of the order, realize the valuation on a normal model and use the normalized graph of the generic automorphism. At the prime realizing the valuation the relative dualizing lattice depends only on its discrete valuation ring over the trait. The automorphism fixes the top form. The torsion group is divisible, since $G$ has good reduction and prime-to-$p$ torsion is finite étale. Its permutation action on the finite set (L3) is trivial. By equivariance of $a$, the image closure of the specialization at any such valuation is invariant under the reductions of $b(G(K^{\mathrm{nr}})[p'])$. These are Zariski dense in $A_{\bar k}$ by the isogeny and good reduction. The closure is therefore all of $A_{\bar k}$. As $a$ extends at the generic edge, the exceptional divisor maps through that edge. This proves dominance. No extension of the action to the entire model is required.

\textbf{Contradiction on the path.} A K3 surface has trivial Albanese, so all the $U_j$ are abelian surfaces. Write $W_j$ for the image of $H^1(A_{\bar k})$ in $H^1(U_j)$. By dominance its dimension is $2r$. The restrictions of the two adjacent Albanese maps agree on a dense open of each $U_j$, hence on the entire surface. In particular both end restriction images contain the corresponding $W_j$. Lemma 20.2 forces $r=1$ and equality at either end.

Pass in (L2) to the target $\bigoplus_j H^1(U_j)/W_j$, of dimension $2m$. The two ends contribute zero. Each interior resolution has first Betti number four by birational invariance and the product description. Its pullback from $A_{\bar k}$ has dimension two and maps to zero in this quotient at both adjacent edges. Thus the rank is at most $2(m-1)$, contradicting Lemma 20.1. This includes $m=1$.
\end{proof}

\subsection{Covers and change of working field}

\begin{proof}[Proof of \hyperlink{thm1.6}{Theorem 1.6}]
If $r_X>0$, the equality $b_1(X)=2r_X>0$ implies that the geometric fundamental group is infinite. Thus it suffices to prove the assertion for infinite geometric fundamental group. Apply the Beauville--Bogomolov decomposition in characteristic zero [\hyperlink{refBea}{Bea}, Part I]. After a finite extension, an infinite geometric fundamental group gives a finite étale Galois cover by an abelian threefold or by $S\times E$, where $S$ is a K3 surface and $E$ is an elliptic curve. Here are details on the form of this input. On a complex realization the topological fundamental group is infinite since its profinite completion is infinite. The torus factor in the decomposition is therefore positive-dimensional. The remaining simply connected factor in dimension at most two is either a point or a K3 surface. Projectivity makes the torus an abelian variety. Passing to the Galois closure still gives a connected finite étale cover of the product, hence a product of the same form, since $S$ is simply connected. See also [\hyperlink{refHK}{HK}, Section 1] in the case $r_X=0$. Finite étale covers are invariant under extension of algebraically closed fields of characteristic zero. The product identification descends by spreading out the varieties, the isomorphism and its inverse and specializing at a closed point over $\bar K$. All finite data descend to a finite extension of $K$.

The abelian case follows from Theorem 12.1. In the second case let $\Gamma$ be the group and $\chi$ its character on the elliptic differential. By (F5) and Proposition 12.4, $\chi^2=1$ and $H^2(S), H^1(E)$ are potentially unramified. Set
\[
Y=(S\times E)/\ker\chi .
\]
The étale quotient $Y$ has trivial canonical bundle by pullback from $X$. Its elliptic differential descends, so its irregularity is positive. We check (W) for $Y$ without using a threefold weight--monodromy theorem. After extension both $H^2(S)$ and $H^1(E)$ are unramified. Weight--monodromy for surfaces and curves [\hyperlink{refItoWM}{ItoWM}, Section 1] therefore makes these groups pure of weights two and one. The entire third cohomology of $S\times E$ is their tensor product. Transfer identifies $H^3(Y)$ with a direct summand, so it is pure of weight three. Proposition 20.3 applies over a field with the model hypotheses for $Y$. The degree of $Y\to X$ divides two, independently of the order of the translation subgroup. If $Y=X$ this finishes the proof.

\textbf{Comparison of the two model fields.} Write $f:Y\to X$ for this cover and fix a volume form $\Omega$ on $X$. Choose independently a working field $K_X$ with the model and program for $X$ and a working field $K_Y$ for $Y$ as in Proposition 20.3. The latter proposition gives potential plt reduction of $Y$. By Lemma~3.3 the form $f^*\Omega$ has a unique minimum component on its initial split strictly semistable model. Choose a finite common extension $L$ containing both working fields and a field of definition of $f$. We compare the two initial models over $L$ without running a program there.

For $U=X,Y$ put $\eta_X=\Omega$, $\eta_Y=f^*\Omega$, $e_U=e(L/K_U)$, and let $m_U$ be the minimum order of $\eta_U$ on the corresponding initial model. For a vertical divisorial valuation $v$ of $L(U)$ with value group $\mathbf Z$, define
\[
 w_{\eta_U}(v)=\frac{1+\operatorname{ord}_v(\eta_U)}{v(\pi_L)}.
\]
We claim that the minimum of this function is $1+e_Um_U$. Each minimum component gives a distinct minimizing valuation over $L$. If the component is unique, the minimizing valuation is unique as well.

To verify the claim, divide $\eta_U$ by $\pi_{K_U}^{m_U}$. This subtracts $e_Um_U$ from all the weights. Write $e=e_U$. In a strictly semistable chart the equation after base change is $x_1\cdots x_r=\pi_L^e$, after absorbing a base unit into one coordinate. The rescaled form is a unit times
\[
 \prod_{i=1}^r x_i^{a_i}\, d\log x_1\wedge\cdots\wedge d\log x_{r-1}
 \wedge dy_1\wedge\cdots\wedge dy_{4-r},
\]
where $a_i\ge0$ and the $y_j$ are smooth coordinates. The logarithmic wedge without the monomial generates the original relative dualizing sheaf. As in Lemma~3.3 one may pass to an étale neighbourhood of the centre and an unramified local extension of the valuation ring for the computation of orders.

For any given valuation centred in this chart, the vector $(v(x_i)/v(\pi_L))_i$ belongs to the simplex $\{b_i\geq0,\ \sum_i b_i=e\}$. Choose a unimodular simplex containing it with integral vertices $b^{(1)},\ldots,b^{(r)}$. Such a subdivision is obtained in the partial-sum coordinates $s_i=b_1+\cdots+b_i$, $1\le i<r$, by cutting $0\le s_1\le\cdots\le s_{r-1}\le e$ into unit cubes and ordering the fractional parts within each cube. Use the chart
\[
 z_1\cdots z_r=\pi_L,\qquad  x_i=\prod_{j=1}^r z_j^{b_i^{(j)}},
\]
keeping the smooth coordinates and pulling back the original étale chart. The differences $b^{(j)}-b^{(r)}$, $j<r$, form a basis of the lattice of vectors of sum zero. Thus the monomial map is an isomorphism on generic fibres and takes the relative logarithmic wedge to a generator up to sign. The values $v(z_j)/v(\pi_L)$ are the barycentric coordinates of the given vector, so the valuation has a centre on this regular chart.

On $z_j=0$ the order of the rescaled form is $d_j=\sum_i b_i^{(j)}a_i\ge0$. The relative log discrepancy of $v$ for this regular chart with its reduced boundary is nonnegative. Adding $\sum_j d_j v(z_j)$ gives $1+\operatorname{ord}_v(\eta_U/\pi_{K_U}^{m_U})-v(\pi_L)$, so every rescaled weight is at least one. Over the smooth open of each minimum component, base change supplies a valuation of weight one. The resulting valuations are distinct because their original centres differ.

Suppose there is just one minimum component. A vertex giving $d_j=0$ must be $e$ times the coordinate vector of that component. There is at most one such vertex. Equality in the discrepancy inequality requires a log canonical centre contained only in boundary components of order zero. This forces the generic point of the single zero-order component in the chart. Its image dominates the original minimum component, since all other $x_i$ are units there and the monomial change is invertible on the corresponding open torus. The split hypothesis makes the base change of that smooth open geometrically integral. It supplies a single divisorial valuation, as claimed.

For a prolongation $v'$ of a vertical divisorial valuation $v$ from $X_L$ to $Y_L$, the ramification index $e'$ divides two. The residue extension is separable since $p>5$, and the different has order $e'-1$. The canonical divisor formula at these discrete valuation rings therefore gives
\[
 1+\operatorname{ord}_{v'}(f^*\Omega)  =e'(1+\operatorname{ord}_{v}\Omega),\qquad  v'(\pi_L)=e'v(\pi_L).
\]
Restriction and prolongation preserve divisorial valuations after normalizing the value groups. Hence the weights agree for each prolongation, and the two minimum weights are equal. Two distinct minimum components on the original model over $K_X$ would give distinct minimum valuations on $X_L$. Their prolongations would be two distinct minimum valuations on $Y_L$, contradicting uniqueness. Therefore $s=1$ over $K_X$ itself. Lemma~3.2 gives plt reduction on the final model over that field.

\end{proof}

\begin{remark}
In fact the product-cover argument also gives (W) directly for $X$ whenever inertia is finite and the geometric fundamental group is infinite. This follows from the same transfer calculation and, in the abelian case, from Theorem 12.1. Thus when $r_X>0$ one may apply Proposition 20.3 directly to $X$, avoiding any model hypothesis for an intermediate cover.
\end{remark}

\section{The integral obstruction for a K3 chain}

Suppose that the hypotheses of Section 1.2 hold, that $X$ is strict, that (W) holds and that $P\ne0$. Let $\mathcal A$ be the original split strictly semistable model and $Y$ its geometric special fibre. Let $A,B,C$ be the disjoint unions of its components, double surfaces and triple curves. Put $c=\#\pi_0(C)$, $W=W(\bar k)$ and
\[
V_D=H^2_{\mathrm{cris}}(D/W)/p\ \subset\ H^2_{\mathrm{dR}}(D),\qquad
J=\dim H^2_{\log{\mathrm{dR}}}(Y/\bar k^{\log})-b_2(X).
\]
This convention includes crystalline torsion. We use Proposition 9.3 in the form
\[
J\ge \dim\operatorname{coker}(V_A\to V_B)-c.\tag{K1}
\]
The common minimal surface $\Sigma$ is supersingular by Theorem 1.4. Assume in this section that it is a K3 surface and let $\sigma$ be its Artin invariant. We call an original double surface active if it joins two minimum-order components. By the stratum correspondence of Section 6 these are exactly the edges of the path, with their individual connected components retained. The signed degree map on a double surface sends a line bundle to its degrees on the incident triple curves with the alternating signs of the restriction complex. We take the sum of these maps over all double surfaces and reduce modulo $p$.

\begin{theorem}\hypertarget{thm21.1}{}\label{thm:21.1}
One has $J\ge\sigma$ if the original model has no triple curves, or more generally if the signed degrees on the triple curves of divisors on the double surfaces have rank $c$ modulo $p$. Without quadruple points one always has $J\ge\sigma-1$. These statements require neither a two-component model nor a trivial relative canonical bundle on $\mathcal A$.
\end{theorem}

\begin{proof}
Write $H=H^2_{\mathrm{cris}}(\Sigma/W)$ and $N=c_1(\operatorname{NS}(\Sigma))\otimes W\subset H$. By the supersingular K3 crystal theorem [\hyperlink{refLi}{Li}, Proposition 4.7 and the discussion following Theorem 4.15], $N$ is generated over $W$ by the elements of $H$ fixed by $\Phi/p$, where $\Phi$ is crystalline Frobenius. The discriminant group of $N$ is killed by $p$ and has length $2\sigma$. Write $N^\vee$ for the dual lattice under the crystalline intersection pairing. Self-duality gives $N\subset H=H^\vee\subset N^\vee$. Thus $pH\subset N$ and the two successive quotients are in perfect duality with values in $W[1/p]/W$. It follows that $\dim_{\bar k}H/N=\sigma$.

\textbf{The integral projection.} There is an equality
\[
\ker\bigl(H\to H^2(\Sigma,W\mathcal O_\Sigma)\bigr)=N.\tag{K2}
\]
Divisor classes are in the kernel by the logarithmic differential description of $c_1$. Conversely the kernel is the image of hypercohomology of $W\Omega^{\ge1}$. The crystalline Frobenius on this subcomplex is divisible by $p$ as a chain map. In degree $i\ge1$ the divided map is $p^{i-1}F$, with $F$ the de Rham--Witt Frobenius. Thus $\Phi/p$ preserves the kernel. The kernel contains $N$, so it is a full lattice. All slopes of $\Phi/p$ are zero, hence the semilinear endomorphism on this lattice is bijective by its determinant. For completeness, write $D$ for the kernel and $T=\Phi/p$ on $D$. Lang's theorem for the general linear group [\hyperlink{refLang}{Lang}] gives a basis of $D/pD$ fixed by $T$. Lift its members inductively. If $Tx-x=p^n y$ for $n\ge1$, replacing $x$ by $x+p^nz$ requires solving $(T-1)z=-y$ modulo $p$. In the fixed basis this is a system of scalar Artin--Schreier equations over $\bar k$. Completeness and Nakayama's lemma give a $W$-basis of $D$ fixed by $T$. Every such vector belongs to $N$, proving (K2). This description is consistent with the computation of the de Rham--Witt differential by Nygaard [\hyperlink{refNy}{Ny}, Theorem 0.1(v)]. In particular the quotient has dimension $\sigma$ before one imposes any condition on the origin of the classes being restricted.

For an active double surface $S$ on the original model, the birational morphism $S\to\Sigma$ is a sequence of point blowups. Project $H^2_{\mathrm{cris}}(S/W)$ to $H$ along the exceptional classes, then to $H/N$. Identify successive copies of $\Sigma$ along the links of Lemma 7.1. Orient the path from one end to the other and use the corresponding signs in the original restriction complex. Summing these projections and taking zero on inactive surfaces defines a surjection
\[
q:V_B\longrightarrow H/N.\tag{K3}
\]
Its restriction to each active summand is surjective. It kills every divisor class. We show that it also kills the image of $V_A$.

\textbf{End components.} For a smooth original end component $D$ one has $h_W^{0,2}(D)=0$ by Corollary 7.2 and its proof. Thus $m^{0,2}=T^{0,2}=0$. Put $M=H^2(D,W\mathcal O_D)$. In the notation of Section 4, the zero domino gives $M=Z_\infty+V^n M$ for every $n$, where $Z_\infty$ consists of elements killed by $dV^a$ for all $a\ge0$. Applying $dV^a$ and restricting to any fixed finite Witt length shows $M=Z_\infty$. Here passage to inverse limits is valid since the finite-level cohomologies have finite length and satisfy Mittag--Leffler. Consequently $M=E_2^{0,2}$ is finitely generated over $W$ by the slope spectral sequence theorem [\hyperlink{refMR}{MR}, Section 1.9, following (8)]. Its rationalization is zero by the slope condition. The images $V^n M$ stabilize, and their intersection vanishes by restriction to finite Witt lengths. Hence $V$ is nilpotent on $M$. On $H^2(\Sigma,W\mathcal O_\Sigma)$ it is injective by $H^1(\Sigma,\mathcal O_\Sigma)=0$. Therefore the end contribution to (K3) is zero by (K2).

\textbf{Interior components.} On any smooth projective varieties related by a proper birational morphism, pullback on $H^j(W_n\mathcal O)$ is an isomorphism. This follows from [\hyperlink{refCR}{CR}] for $\mathcal O$ and induction using the exact sequence for truncation. The same argument applies to projection from $\Sigma\times\mathbf P^1$. To compare the two branches, resolve the graph of the birational map from the original component to $\Sigma\times\mathbf P^1$ given by the link, using [\hyperlink{refCP}{CP}] in dimension three. The two distinguished divisorial valuations correspond to the two sections by Lemma 7.1. Resolving the strict transforms of the two surfaces gives diagrams of proper birational morphisms to the original surfaces and to the two copies of $\Sigma$. On $H^2(W_n\mathcal O)$ the two restrictions are therefore identified with the inverse of the same projection pullback. Passing to the inverse limit is justified by finite length at each Witt level. To see the cancellation integrally, lift a class in $V_A$ to crystalline cohomology. Its two restrictions, after projection to $H$, have the same image in $H^2(\Sigma,W\mathcal O_\Sigma)$ by functoriality. Exceptional classes do not affect this equality since their images in Witt cohomology vanish. By (K2) the projected restrictions have equal images in $H/N$ and enter the oriented sum with opposite signs. Changing the lift by a multiple of $p$ changes neither image because $pH\subset N$. Components off the path have no active incident surface. This proves the assertion about $V_A$.

Let $\rho_{BC}:V_B\to V_C$ be the alternating restriction. Trace identifies $V_C$ with $\bar k^c$. When the signed degree matrix has rank $c$, the map $(\rho_{BC},q)$ has rank $c+\sigma$, since the first coordinate can be corrected by divisor classes. Both coordinates kill restrictions from $V_A$. This proves the first assertion by (K1).

\textbf{A bound without the degree assumption.} Suppose there are no quadruple points. On crystalline cohomology modulo torsion let
\[
\beta:L=H^2_{\mathrm{cris}}(B/W)_{\mathrm{free}}\longrightarrow W^c
\]
be the alternating restriction to $C$, using trace. It has rank $c$ after inverting $p$. Indeed a relation among rows gives, on each surface, a numerically zero signed combination of incident curves by pairing against divisors. These are rational equations on the coefficients, so it suffices to exclude rational relations. Multiply each coefficient by the degree of a fixed global ample divisor on that curve. The resulting vector is a cellular two-cycle on the original dual complex. Its rational second homology vanishes by the weight-zero row in Section 9, and there are no three-cells. All coefficients vanish.

Use $L\to\operatorname{im}\beta$ as a surjection onto a free module of rank $c$. Reduction modulo $p$ now gives $c$ independent equations on $V_B$ annihilating $V_A$. Indeed $\beta\rho_{AB}=0$ holds integrally for the alternating differential $\rho_{AB}$, even with the codomain restricted to $\operatorname{im}\beta$. Both the reduced map and $q$ factor through $L/pL$, a quotient of $V_B$, since $q$ is supported on the torsion-free active summands. In the dual of $L$ these come from the saturation of the row module, since the image is free. We bound their overlap with the $\sigma$ equations given by (K3).

Fix one active $S$. The dual of $q$ restricts injectively to its summand. Project the corresponding classes under the perfect crystalline pairing to $H/pH$. They annihilate $N$ modulo $p$, and projection is still injective since the exceptional lattice is unimodular and killed by $q$. On the other hand, a saturated row, projected integrally to $H$, belongs to the intersection of $H$ with the rational span over $W[1/p]$ of the images of the triple curves on $S$.

The triple curves on $S$ are pairwise disjoint. The residue of the normalized volume form has divisor $\sum_C(a(C)-1)C$ there, where $a(C)$ is the order on the third component after the minimum is set to zero. This follows by restricting the local logarithmic expression of Section 3.1. It is a nonzero regular two-form and its divisor supports exactly the exceptional locus of $S\to\Sigma$. Thus the remaining curves descend unchanged to disjoint smooth curves on $\Sigma$. The rational curves have Gram matrix $-2I$ by adjunction and split off integrally since $p>5$. The other curves have nonnegative square and span at most one line by the Hodge index theorem. Indeed a positive-square vector has negative definite orthogonal complement, while a totally isotropic subspace has dimension at most one. Numerical proportionality here gives proportionality of crystalline classes over $W[1/p]$, since the intersection form on the rational Néron--Severi space is nondegenerate and its divisor classes span $H[1/p]$. They are orthogonal to the rational curves. Saturating can therefore add at most one direction outside the rational-curve summand. A projected row annihilating $N$ modulo $p$ has zero component in that summand by its unimodularity. The overlap is at most one, giving $c+\sigma-1$ independent equations. Apply (K1).
\end{proof}

\begin{corollary}\hypertarget{thm21.2}{}\label{thm:21.2}
Assume in addition that $H^1(Y,\mathcal O_Y)=H^2(Y,\mathcal O_Y)=H^0(Y,\Omega^2_{\log})=0$. Set $\tau=\sum_{i=2,3}\dim_{\mathbf F_p}H^i_{\mathrm{\acute et}}(X_{\bar K},\mathbf Z_p)[p]$. For either lower bound $b$ on $J$ in Theorem 21.1, the absolute ramification index $e$ of the working field satisfies
\[
e\ \ge\ p^{\max(0,b-\tau)}-1.\tag{K4}
\]
This proves the ramification assertion of Theorem 1.7. It applies in particular to Corollary 10.6 without a condition on the image of the crystalline restriction.
\end{corollary}

\begin{proof}
Apply Theorem 10.1 and use $\max(0,b-\tau)\le J-\tau$. In Corollary 10.6 the stated vanishings were obtained from the residue sequence, and $c=0$.
\end{proof}

\section{Gluing along a product of elliptic curves}

We give a separate exclusion that uses projectivity and no ramification bound. Let $S=E\times E'$ be a product of elliptic curves over $\bar k$. Let $F_1,F_2$ denote the two coordinate fibre classes. All normal bundles below are written additively as numerical classes.

\begin{proposition}\hypertarget{thm22.1}{}\label{thm:22.1}
Assume $p>5$. Suppose a projective strictly semistable model with trivial relative canonical bundle has exactly two components meeting along $S$. Assume the components are obtained from smooth projective pairs $(Z_i,S)$ by successively blowing up smooth connected curves in the current strict transform of $S$. Suppose the two original restriction images in $H^2(S,\mathbf Q_\ell(1))$ are contained in the span of $F_1,F_2$ and
\[
N_{S/Z_1}+N_{S/Z_2}=a F_1+b F_2,\qquad a,b\le9.
\]
Let $D_{\mathrm{alg}}\subset\operatorname{NS}(S)\otimes\mathbf Q$ be generated by the two fibre classes and all the blowup centres. Then
\[
 \dim_{\mathbf Q}D_{\mathrm{alg}}\le5,\qquad
 \operatorname{rank}N_\ell\ge6-\dim_{\mathbf Q}D_{\mathrm{alg}}\ge1.
\]
In particular the difference of restrictions is not surjective and inertia on $H^3(X)$ is infinite. No weight--monodromy assumption is needed. The hypotheses include the two products of a projective plane and an elliptic curve, with coordinate plane cubic embeddings in opposite factors.
\end{proposition}

\begin{proof}
Write $H=H^2(S,\mathbf Q_\ell(1))$ and let $D_\ell$ denote the image of $D_{\mathrm{alg}}\otimes\mathbf Q_\ell$ in $H$. A blowup adds only the exceptional divisor in degree two. Its restriction is the class of the centre on $S$, since blowing up a Cartier divisor on $S$ leaves $S$ unchanged. Therefore $U_S\subset D_\ell$ in the notation of Proposition 8.9.

The class $F_1+F_2$ is ample. The Hodge index theorem makes the rational intersection form on $D_{\mathrm{alg}}$ nondegenerate, since this subspace contains that ample class and is negative definite on its orthogonal complement to the ample class. Its Gram determinant stays nonzero in $\mathbf Q_\ell$. Thus $D_\ell$ is nondegenerate of the same dimension. The map \hyperlink{eqR1}{(R1)} restricts to an injection
\[
 D_\ell^\perp\ \hookrightarrow\ H/U_S,
\]
since $D_\ell^\perp\subset U_S^\perp$ and $D_\ell^\perp\cap U_S=0$. This proves the rank bound in terms of $\dim D_{\mathrm{alg}}$. The argument applies to any two-component model whose restriction image lies in a nondegenerate subspace. In particular it does not require a rational structure on the restriction image itself.

It remains to exclude $\dim D_{\mathrm{alg}}=6$. Suppose this equality holds. The projections of the centres to the orthogonal complement of the coordinate plane then span a space of dimension four.

Write $C_j$ for all centres on both sides. Each blowup subtracts $C_j$ from the normal class. The final normal classes sum to zero by strict semistability. Hence $\sum C_j=a F_1+b F_2$. The common relative ample bundle gives a second relation. Write its class on each side as a pullback minus a sum of total exceptional transforms with coefficients $b_j$. All $b_j$ are positive, by evaluating on a strict transform of an exceptional fibre. Moreover if two centres on the same side meet, the earlier coefficient is strictly larger. Indeed, fix a common point and list the blowups through it in order. For consecutive entries the earlier exceptional fibre meets the surface transversely at the point of the next centre. The next blowup decreases the degree of the ample class on its transform by the next coefficient, and further hits can only decrease the degree. Positivity of coefficients and the strict inequalities follow by descending induction. This also covers repeated centres.

Use the $b_j$ with opposite signs on the two sides and combine terms with equal signed coefficient by adding their curve classes. This preserves their rational span after projection to the mixed lattice. Indeed equal signed coefficients occur on the same side and the corresponding centres are pairwise disjoint. Nonzero effective classes on an abelian surface are nef. Two such classes of intersection zero are proportional by the Hodge index theorem, with positive ratio by intersection with an ample divisor. The sum therefore spans the same line. In the lattice $\Lambda=\langle F_1,F_2\rangle^\perp\subset\operatorname{NS}(S)$ write the resulting classes as $x_jF_1+y_jF_2+v_j$. Drop terms with $v_j=0$ and let $n$ denote the number left. On $\Lambda$ use the positive definite form $Q(v)=-v^2/2$. Effective divisors on an abelian surface are nef. The two relations and the dimension of the mixed span give
\[
\begin{gathered}
x_j,y_j\ge1,\quad Q(v_j)\le x_jy_j,\qquad
\sum x_j,\ \sum y_j\le9,\\
\sum v_j=\sum w_jv_j=0,\qquad
w_j\text{ distinct},\qquad \operatorname{rank}\sum\mathbf Z v_j=4.
\end{gathered}\tag{Abl1}
\]
Indeed the signed relation comes from equality of the two restrictions of the polarization, modulo the coordinate classes. The original restriction assumption ensures that the two pullback contributions of the ample bundle have zero mixed coordinate. Indeed this is an equality on divisor classes, detected by the injective rational cycle map. The two fibre classes form a unimodular hyperbolic plane. The four independent mixed classes together with that plane already exhaust the second Betti number six. In particular $6\le n\le9$.

Let $D$ be the Gram determinant for $Q$ in a basis of the lattice generated by the $v_j$. Then $D\ge p^2/16$. To see this, take the six divisor classes given by this basis and the two fibres. Their crystalline classes span a lattice of full rank in the self-dual second crystalline cohomology. Modulo $p$ they belong to $\operatorname{Fil}^1 H^2_{\mathrm{dR}}(S)$ of dimension five, so their index is divisible by $p$ in the sense of lattices over $W$. Their integral intersection determinant is thus divisible by $p^2$. Splitting off the fibres and scaling the four remaining directions gives the bound.

Let $V$ have columns $v_j$ in this lattice basis. Choose a matrix $R_0$ whose rows are an integral basis of $\ker V$ beginning with the primitive all-ones row. Write its columns as $(1,P_j)$. The $P_j$ are distinct by the second relation and affinely span dimension $n-5$. Complementary maximal minors of $R_0$ and $V$ agree up to sign since $V:\mathbf Z^n\to\mathbf Z^4$ is surjective. This follows also by extending the kernel basis by lifts of a basis of the target. In orthonormal coordinates $u_j$ for $Q$, the matrix $M=\sum u_j u_j^{\mathrm{t}}/x_j$ has trace at most nine. Cauchy--Binet and the arithmetic-geometric mean inequality give
\[
\frac{49}{16}\frac{\sum_{|I|=n-4}\det((R_0)_I)^2\prod_{i\in I}x_i}{\prod_j x_j}
\ \le\ \det M\ \le\ (9/4)^4.\tag{Abl2}
\]

For $n=6$ the six integers $P_j$ are distinct. Their squared pairwise differences sum to at least $\sum_{d=1}^5(6-d)d^2=105$, whereas $\prod x_j\le8$. This contradicts (Abl2).

For $n=7$ the seven points lie in the plane and $\prod x_j\le4$. If a maximal line contains $L\ge4$ points, each outside point gives at least $L^2(L^2-1)/12$ in squared determinants with pairs on the line, by using a primitive integral direction. The total is at least $60$. Otherwise each pair lies in at most one collinear triple. At least $35-7=28$ triples are independent and every specified point lies in at least $15-3=12$ independent triples. When the denominator is four, some $x_j\ge2$, giving weighted numerator at least $40$. For denominator at most three, $28$ suffices. Indeed even the smaller ratio $28/3$ gives $(49/16)(28/3)>(9/4)^4$, contradicting (Abl2).

For $n=8,9$ at most two indices fail to have $x_j=y_j=1$. All the remaining mixed classes have $Q=1$, since the surface intersection form is even. Under the usual identification of the mixed lattice with $\operatorname{Hom}(E,E')$, $Q$ is degree. Indeed the normalized graph of a homomorphism of degree $d$ has square $-2d$ after subtracting its two fibre coordinates, and the identification follows from the universal property of the dual elliptic curve. Degree-one maps are isomorphisms and span rank at most two. After fixing one of them this follows from the cyclic origin-preserving automorphism group of order $2,4$ or $6$ in characteristic greater than three. The sum relation in (Abl1) permits at most one further independent direction. This contradicts rank four and completes the proof.
\end{proof}

\textbf{Scope.} A general elliptic fibration on either end need not give the two specified coordinate classes. Even on a product, changing the gluing by a shear can invalidate the normal bundle bound in those coordinates. Proposition 22.1 therefore leaves the general abelian chain case open. In the K3 case the integral obstruction in Section 21 is compatible with sufficiently large ramification. No construction of a mixed-characteristic smoothing with a surjective rational restriction and nonzero coherent cokernel is asserted here.

\section{The remaining finite-inertia question}

Assume $p>5$, the model hypotheses for Theorem 1.6 whenever a cover is needed, and (WM$_{\ge2}$) of Section 1.4. Suppose $X$ has finite inertia on its third cohomology and has no potential plt reduction. Lemma 3.2 implies $s>1$. The restricted weight--monodromy input now gives (W). Theorems 1.1, 1.2, 1.4 and 1.6 give
\[
\begin{gathered}
\#\pi_1^{\mathrm{\acute et}}(X_{\bar K})<\infty,\qquad
H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0,\\
N_\ell=0,\qquad h=0,\qquad d=1,\qquad \dim P=1 .
\end{gathered}
\]
The dual complex is a path. The common minimal double surface is a supersingular K3 surface or a supersingular abelian surface. Theorem 21.1 bounds the first case, and Proposition 22.1 excludes the specified product construction in the second. These are necessary restrictions on a putative counterexample.

\subsection{Three tests on actual models}

It is useful to keep track of which implication is tested by each example. The entries concern potential reduction. The coherent calculation is on the indicated semistable model.
\[
\begin{array}{l|ccc|cc}
  &\operatorname{rank}N_\ell&N_\ell^2&\dim P&\mathrm{plt}&\mathrm{smooth}\\ \hline
 \text{double octic, Section 11}&0&0&0&\text{yes}&\text{no}\\
 \text{nodal quintic, Appendix C}&1&0&0&\text{yes}&\text{no}\\
 \text{Tate product, Section 18}&6&0&1&\text{no}&\text{no}
\end{array}
\]
Both coherent cokernels in the first two rows can be computed without (M). In the double octic the only double surface $D$ is smooth and fibred in conics over $\mathbf P^1$ with smooth general fibre. On a smooth geometric fibre $C$ the restriction $\omega_D|_C$ is $\mathcal O_{\mathbf P^1}(-2)$ by adjunction. Thus every regular two-form vanishes on a dense open, so $H^2(D,\mathcal O_D)=0$ by duality. For the nodal quintic the double surface after the quadratic base change and blowup is a smooth quadric surface, geometrically $\mathbf P^1\times\mathbf P^1$. Its second structure-sheaf cohomology also vanishes. In each case the target of $\rho_0$ is zero. The Tate product has a one-dimensional target on every edge, and summing around the cycle gives exactly one relation among the differences. 

The first row shows why potential smoothness is too strong a conclusion from finite inertia. The second shows why a converse to (Q) would also fail. The third separates the square-zero condition from the coherent obstruction.

\subsection{The smoothing problem}

In the two-component K3 situation of Proposition 17.1 let $S$ be the common surface and $\rho_\ell$ and $\rho_0$ the two alternating restrictions. The simultaneous ranks
\[
 \operatorname{rank}\rho_\ell=22,\qquad
 \operatorname{rank}\rho_0=0
\]
would suffice for a counterexample. Indeed surjectivity over $\mathbf Q_\ell$ removes the weight-two piece and by duality the weight-four piece. There are no other outer weights for two components. Hence $N_\ell=0$, independently of the middle isomorphism in this direction. The two equal orders of a generator of the relative canonical bundle rule out potential plt reduction. A pair of abstract restriction maps with these ranks supplies no smoothing.

For example, a strictly semistable smoothing would require
\[
 N_{S/Y_1}\otimes N_{S/Y_2}\simeq\mathcal O_S,\qquad
 L_1|_S\simeq L_2|_S
\]
for ample line bundles $L_i$ coming from the same relative polarization. The first equality follows by restricting the principal fibre $Y_1+Y_2$ to $S$. The second follows from the existence of a relatively ample line bundle. They constrain the possible gluing even before the integral obstruction is applied. For $\tau_2=\tau_3=0$ and (P1), the combined necessary inequality is $e\ge\max\{p,p^\sigma-1\}$ in the strict case.

\subsection{A numerical form of the remaining question}

Take any strict Calabi--Yau threefold under the hypotheses of Section~1.2, imposing (WM$_{\ge2}$) only where specified below. On the original strictly semistable model let $n_a$ count the connected components of the disjoint union of the geometric $a$-fold intersections. Write $A$ and $B$ for the disjoint unions of components and double surfaces. Put
\[
 \delta=b_2(X)-b_2(A)+b_2(B)+n_2-2n_3+n_4 .
\]
Here $b_2$ denotes the geometric second Betti number. These integers are independent of $\ell$ by comparison on the generic fibre and independence of the Frobenius polynomials of the smooth projective strata.

\medskip\noindent\textbf{Numerical criterion.} One has $\delta\ge0$. If $P\ne0$ and $\delta=0$, then $X$ violates \hyperlink{eqQ}{(Q)} for every $\ell\ne p$, without any hypothesis on the middle monodromy map. Conversely, under (WM$_{\ge2}$) at a fixed $\ell$, every failure of \hyperlink{eqQ}{(Q)} in this class satisfies $P\ne0$ and $\delta=0$.

\begin{proof}
In row two of \hyperlink{eq6}{(6)} the terms in columns $-1,0,1,2$ have dimensions
\[
 n_2,\quad b_2(A)+n_3,\quad b_2(B)+n_4,\quad n_3 .
\]
Since $X$ is strict, $H^1(X)=0$ and $H^2(X)$ and $H^4(X)$ are pure of weights two and four, respectively (Section~4.1). The cohomology dimensions in these columns are therefore $0,b_2(X),\dim G_2,0$. Taking Euler characteristics gives
\[
 b_2(X)-\dim G_2=-n_2+b_2(A)+2n_3-b_2(B)-n_4 .
\]
This proves $\delta=\dim G_2$ in \hyperlink{eqdelta}{(IV)}, recovering the first formula for $b_2(X)$ in \hyperlink{eqT1}{(T1)} when $G_2=0$.

If $P\ne0$, \hyperlink{thm1.1}{Theorem 1.1} gives $d=1$ and $G_0=G_1=0$. Duality leaves only weights two, three and four, with $\dim G_4=\dim G_2$. Thus $\delta=0$ implies purity and hence finite inertia for every $\ell\ne p$, whereas $d=1$ excludes potential plt reduction. Conversely, finite inertia and failure of potential plt reduction force $P\ne0$ by \hyperlink{eqII}{(II)}. There are at least two minimum components. Under (WM$_{\ge2}$) the zero map $N_\ell:G_4\to G_2(-1)$ is an isomorphism, so $\delta=0$.
\end{proof}

Consequently, with the restricted monodromy input at the chosen prime, the outstanding inequality for strict models with $P\ne0$ is
\[
 b_2(X)+b_2(B)+n_2+n_4>b_2(A)+2n_3 .
\]
Without that input a failure of \hyperlink{eqQ}{(Q)} with $\delta>0$ would also exhibit a failure of the middle monodromy isomorphism. In the strict two-component K3 case of \hyperlink{thm17.1}{Proposition 17.1} the difference of the two sides equals $22-\operatorname{rank}\rho_\ell$, since the weight-two quotient is the cokernel of restriction in Section~8.7.

\medskip\noindent\textbf{A test without the middle isomorphism.} If the original model has no triple curves, then $\delta=b-u$ in the notation of \hyperlink{thm8.11}{Proposition 8.11}. For finite inertia one necessarily has
\[
\fitformula{0\le 2\delta\le b-a.}
\]
Thus the possible exception with $\delta>0$ requires at least two dimensions of second cohomology on the double surfaces outside the image of divisor classes from the components. If $a\ge b-1$, the numerical criterion is an equivalence without the restricted monodromy input. For a single K3 double surface the bounds are given explicitly in \hyperlink{eqKbound}{(R4)}.

\subsection{Questions}

\medskip\noindent \textbf{Question 1.} Can the two ranks in \hyperlink{thm17.1}{Proposition 17.1} occur simultaneously in a projective smoothing? For such an example the sequence in (M) would be empty. It would give a failure of \hyperlink{eqQ}{(Q)} even in the presence of weight--monodromy. For Artin invariant one, the first ramification index left by the strict, torsion-free criterion with \hyperlink{eqP1}{(P1)} is $e=p$. For larger $\sigma$, Theorem 1.7 further imposes $e\ge p^\sigma-1$ under the same hypotheses.

\medskip\noindent \textbf{Question 2.} Can two strict Calabi--Yau threefolds over the same $p$-adic field with $p>5$, with isomorphic Frobenius-semisimplified Weil--Deligne parameters on $H^3$, have $d=0$ and $d=1$, respectively? By \hyperlink{thm1.2}{Theorem 1.2} this can happen only if $h=0$. Equality of the congruences \hyperlink{eq28}{(28)} in this case gives much less information than equality of the parameters.

\medskip\noindent \textbf{Question 3.} For a plt model with normal canonical special fibre, can the weight-three cokernel of specialization be described in terms of its singular locus? In \hyperlink{eq35}{(35)} the missing term is $H^1(E)(-1)$, including the twist determined by the discriminant cover. In Appendix C the node contributes instead to the outer weights. A general answer would have to distinguish these two contributions on a single component.

The proof in dimension three makes essential use of the cohomology of curves and of the classification of the resolved double surfaces. In higher dimension the analogue of the coherent restriction map in (1) already has higher-dimensional strata as its target. The question of a numerical invariant in that setting is separate from the existence of a suitable relative minimal model.

\appendix

\section{Toric rank, Kulikov type and Frobenius weights}

\subsection{The same numerical question in three settings}

Let $K$ be a finite extension of $\mathbf Q_p$ and fix $\ell\ne p$. For a smooth projective variety $Z/K$ of dimension $n$ write
\[
\fitformula{V^n_\ell(Z)=H^n_{\mathrm{\acute et}}(Z_{\overline K},\mathbf Q_\ell).}
\]
In this appendix we pass to a finite extension over which the relevant reduction is defined and inertia acts unipotently. We continue to write $K$ for this field and $q$ for the cardinality of its residue field.

Fix a valuation over $p$ on the algebraic numbers, with $v_p(p)=1$, and compatible embeddings for reading algebraic Frobenius eigenvalues. Let $\mathcal R(Z)$ be the multiset of roots of geometric Frobenius on $V^n_\ell(Z)$, counted with algebraic multiplicity. Equivalently one can take the eigenvalues of the Frobenius operator in its Weil--Deligne representation. Indeed, the inertia correction acts trivially on the graded pieces of the monodromy filtration. Put
\[
\fitformula{s_q(\alpha)=\frac{v_p(\alpha)}{v_p(q)},\qquad \mathcal R_{<1}(Z)=\{\alpha\in\mathcal R(Z)\mid s_q(\alpha)<1\}, \qquad h(Z)=\#\mathcal R_{<1}(Z).}
\]
These are slopes of algebraic numbers. This definition requires no identification between $\ell$-adic and $p$-adic vector spaces. The Weil weight $w$ of a root means that $|\iota(\alpha)|=q^{w/2}$ for every complex embedding $\iota$. The slopes and the weights are unchanged by further finite extension. In fact a residue extension of degree $f$ replaces $\alpha$ by $\alpha^f$ and $q$ by $q^f$.

\medskip\noindent \textbf{Comparison proposition.} Consider any one of the following three cases.

\textbf{(1)} $Z=A$ is an abelian variety of dimension $g\ge1$ with semistable reduction. Put $n=g$ and let $d$ be the toric rank of the identity component of the special fibre of its Néron model.

\textbf{(2)} $Z=S$ is a K3 surface in residue characteristic $p>3$ with a split strictly semistable Kulikov model. Put $n=2$ and let $d$ be the dimension of the dual complex of its geometric special fibre.

\textbf{(3)} $Z=X$ is a geometrically integral threefold with $\omega_X\simeq\mathcal O_X$ in residue characteristic $p>5$. Work as in Section 1.2 with a split projective strictly semistable model and a sequence (M) as in Section 2.2. Put $n=3$ and let $d$ be the dimension of the dual complex of the final geometric special fibre. There is no restriction on $h^1(X,\mathcal O_X)$.

If $h(Z)>0$, all elements of $\mathcal R_{<1}(Z)$ have the same Weil weight $w$, and
\[
\fitformula{\boxed{d=n-w.}}
\]
In the first two cases one also has, including when $h(Z)=0$,
\[
\fitformula{d=\max\{j\geq 0\mid N^j V^n_\ell(Z)\ne0\}.}
\]
Here and below we suppress Tate twists when measuring ranks. The second assertion does not extend to singular minimal threefold fibres in general. The proof of the first assertion for threefolds uses \hyperlink{thm1.2}{Theorem 1.2}. In the other two cases we derive it directly from the classical descriptions of reduction.

\subsection{An abelian variety and its toric rank}

We may split the torus after an unramified extension. Write the identity component of the special fibre as an extension
\[
\fitformula{0\longrightarrow T\longrightarrow\mathcal A_k^0 \longrightarrow B\longrightarrow 0,\qquad T\simeq\mathbf G_m^t,\qquad b=\dim B=g-t .}
\]
To keep track of twists, first use the covariant rational Tate module $L=T_\ell(A)\otimes_{\mathbf Z_\ell}\mathbf Q_\ell$. The fixed-part theorem and the orthogonality theorem [\hyperlink{refGr7}{Gr7}, Exp. IX, Proposition 2.2.5 and Theorem 2.4] give a filtration
\[
\fitformula{0\subset L_T\subset L^{I_K}\subset L, \qquad L_T=V_\ell(T),\qquad L^{I_K}/L_T\simeq V_\ell(B),}
\]
where in this display $V_\ell(-)$ denotes the covariant rational Tate module. In detail, the fixed part specializes to the rational Tate module of $\mathcal A_k^0$. The displayed extension gives its toric subspace and abelian quotient. With a polarization the pairing on $L$ has values in $\mathbf Q_\ell(1)$. Orthogonality places $L_T$ in $(L^{I_K})^\perp$, and the two spaces have the same dimension $t=2g-(t+2b)$. Thus
\[
\fitformula{L/L^{I_K}\simeq L_T^\vee(1).}
\]
Dualizing the filtration gives the following Frobenius pieces of $H^1(A_{\overline K},\mathbf Q_\ell)$ in increasing order of weight.
\[
\fitformula{\begin{array}{c|c|c|c} \text{weight}&\text{space}&\text{dimension}&\text{slopes}\\ \hline 0&\mathbf Q_\ell^{\,t}&t&0\\ 1&H^1(B_{\bar k},\mathbf Q_\ell)&2b&\lambda_1,\ldots,\lambda_{2b}\\ 2&\mathbf Q_\ell(-1)^{\,t}&t&1 \end{array}}
\]
In particular the $t$ directions of slope zero in the first row are distinguished by their weight even when the second row also contains slope zero.

\textbf{The middle exterior power.} Let $\beta_1,\ldots,\beta_{2b}$ be the roots in the middle row, ordered by nondecreasing slope. They are algebraic integers and polarization pairs $\beta$ with $q/\beta$. Hence
\[
\fitformula{0\leq\lambda_i\leq1,\qquad \lambda_i+\lambda_{2b+1-i}=1.}
\]
By the exterior algebra description of the cohomology of an abelian variety, the roots on $H^g(A)$ are products of $g$ roots on $H^1(A)$, taken with distinct indices. This description holds even before Frobenius semisimplification, by triangularizing its matrix.

A product of slope less than one cannot use a weight-two direction. Suppose it omitted one of the $t$ weight-zero directions. It would then contain at least $b+1$ factors from $B$. For $b>0$ the smallest possible sum of $b+1$ such slopes satisfies
\[
\fitformula{\lambda_1+\cdots+\lambda_{b+1} \ \geq\ \lambda_b+\lambda_{b+1}=1.}
\]
For $b=0$ there is no abelian factor to choose. Thus every admissible product contains all $t$ weight-zero directions and exactly $b$ weight-one directions. More precisely,
\[
\fitformula{\mathcal R_{<1}(A)= \left\{\prod_{i\in J}\beta_i\,\middle|\, J\subseteq\{1,\ldots,2b\},\quad |J|=b,\quad \sum_{i\in J}\lambda_i<1\right\}}
\]
as multisets. The empty product is one. This proves $w=b=g-t$ whenever the multiset is nonempty.

\textbf{The nilpotency index.} For $\sigma\in I_K$ the image of $\sigma-1$ on $L$ is orthogonal to $L^{I_K}$ by invariance of the pairing and the trivial inertia action on $\mathbf Q_\ell(1)$. Thus it lies in $L_T\subseteq L^{I_K}$. The logarithm on $L$ has square zero and kernel $L^{I_K}$, since inertia acts through the exponential of its tame character times this logarithm. The dual logarithm $N_1$ on $H^1(A)$ therefore has square zero and rank $t$. On $H^g(A)$ the logarithm is the derivation induced by $N_1$, as one sees by differentiating the exterior power of $\exp(zN_1)$.

Every summand of $N^{t+1}$ either applies $N_1$ twice to one entry or takes the wedge of $t+1$ vectors in its $t$-dimensional image. Both vanish. Choose $x_i$ with $N_1x_i=y_i$ for a basis $y_1,\ldots,y_t$ of the image, and choose $z_1,\ldots,z_b$ in $\ker N_1$ independent modulo that image. There is room since $\dim(\ker N_1/\operatorname{im}N_1)=2b$. With $z=z_1\wedge\cdots\wedge z_b$ we obtain
\[
\fitformula{N^t(x_1\wedge\cdots\wedge x_t\wedge z) =t!\,y_1\wedge\cdots\wedge y_t\wedge z\ne0.}
\]
This proves the assertion about monodromy for every $h(A)$. For instance, the product of a Tate elliptic curve and two elliptic curves with good supersingular reduction has $t=1$ and $b=2$. Both selected weight-one factors have slope $1/2$, so $h(A)=0$ although the toric rank is positive.

\subsection{A Kulikov model of a K3 surface}

The classification of the geometric fibre and the monodromy criterion are given in [\hyperlink{refCL16}{CL16}, Corollary 6.3 and Theorem 6.4]. We record the calculation of slopes because a nilpotency index alone does not specify a Frobenius multiset.

Write $Y^{(1)},Y^{(2)},Y^{(3)}$ for the disjoint unions of geometric components, double curves and triple points. In total degree two of the weight spectral sequence, every term carrying a strictly negative Tate twist has slopes at least one. The terms which can contribute a slope below one are therefore confined to
\[
\fitformula{H^2(Y^{(1)}),\qquad H^1(Y^{(2)}),\qquad H^0(Y^{(3)}).}
\]
For this calculation one takes the generalized eigenspaces with the specified slopes throughout each row, including the incoming and outgoing maps. This operation is exact after scalar extension because it is a direct sum of primary projections for Frobenius. The terms on the second page compute the weight quotients since the higher differentials connect distinct weights.

\textbf{Type I.} The fibre is a smooth K3 surface. Smooth proper base change gives weight two for every root. The set of slopes below one may be empty, as happens for a supersingular special fibre. Here $d=0$.

\textbf{Type II.} The geometric fibre is a chain with rational end surfaces and elliptic ruled interior surfaces. Let $m$ denote the number of double curves. The second cohomology of a rational surface or an elliptic ruled surface is generated by divisor classes. Indeed, this holds for a projective plane and for a projective line bundle over a curve by the projective bundle formula, and is preserved by point blowups and their inverses. Its roots have slope one. There are no triple points. The weight-one term on the second page is
\[
\fitformula{\operatorname{coker} \left[\,\bigoplus_{i=0}^{m}H^1(Y_i) \longrightarrow \bigoplus_{j=1}^{m}H^1(C_j)\,\right], \qquad C_j=Y_{j-1}\cap Y_j.}
\]
We use the chain structure to identify the Frobenius action as well as the dimension of this space. Each boundary curve on an interior surface maps to the elliptic base of its ruling. No genus-one boundary curve can be contained in a fibre, whose irreducible components are rational. The two degrees add to two by intersecting $K_{Y_i}+C_i+C_{i+1}\sim0$ with a general ruling fibre. Both degrees are therefore one. The two restrictions on $H^1$ are isomorphisms, since point blowups do not change $H^1$ and the two curves map isomorphically to the base.

After a finite residue extension we can identify all these spaces successively with $H^1(C)$ for a fixed double curve $C$. The $m-1$ interior surfaces then give the successive differences inside $m$ copies of $H^1(C)$, up to choices of signs. The two end surfaces have zero first cohomology. Summation on the $m$ copies identifies the cokernel with exactly one copy of $H^1(C)$. This also covers $m=1$. Consequently
\[
\fitformula{\mathcal R_{<1}(S)= \operatorname{Roots}\!\left(H^1(C_{\bar k},\mathbf Q_\ell)\right)_{<1}.}
\]
An elliptic curve has slopes $0,1$ or $1/2,1/2$. Thus $h(S)=1$ or $2$, and all surviving roots have weight one. Here $d=1$.

\textbf{Type III.} The components are rational, the double curves are rational and the dual complex is a triangulated sphere. Only weight zero can contribute. The degree-two cohomology of the weight-zero row is $H^2(\Delta(Y),\mathbf Q_\ell)$, of dimension one. After splitting the strata, Frobenius acts trivially, so the multiset consists of one root equal to one. Here $d=2$.

These computations give $d=2-w$ whenever $h(S)>0$ and show directly that $h(S)=0$ forces Type I under the stated model hypothesis. The monodromy assertion in the comparison proposition is precisely [\hyperlink{refCL16}{CL16}, Theorem 6.4], with the largest nonvanishing exponent one less than the nilpotency index.

\subsection{The threefold and the failure of the largest-block test}

For the threefold, \hyperlink{thm8.3}{Lemma 8.3} compares $\mathcal R_{<1}(X)$ with the roots on the slope-below-one part of $D_{\mathrm{st}}(V_p)$. If the common extension in that lemma has residue degree $f$, the two multisets agree after raising their entries to the $f$-th power. The normalized slopes, Weil weights and total multiplicity therefore agree already over the working field. For $h(X)>0$, \hyperlink{thm1.2}{Theorem 1.2} gives $d=3-w$. This proves the comparison proposition without invoking weight--monodromy in degree three.

The analogy with Type II for K3 surfaces is closest when $d=1$ and the threefold is strict, that is, $H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0$. In this case the dual complex is a path. After a common finite extension the roots below slope one come from a single copy of $H^2$ of the common resolved double surface, by \hyperlink{eq25}{(25)} in Section 8.5. An elliptic curve always contributes a root below slope one in degree one. A supersingular K3 surface or a supersingular abelian surface contributes none in degree two.

Without the vanishing assumption a circuit can occur. In the example at the end of Section A.2 take the Tate curve to have split reduction of type $I_m$ with $m\ge3$. The product of its minimal regular model with the two smooth elliptic schemes is strictly semistable. Its relative canonical bundle is trivial. Indeed the divisor of an invariant differential on the regular curve model is vertical and has intersection zero with each component by adjunction. The intersection matrix of the polygon has kernel generated by the whole fibre, which is principal. Thus the product requires no negative step in (M). Its dual complex is a circle, although $h(X)=0$. On double surfaces the coherent restriction map is the incidence map of this circle tensored with $H^2(\mathcal O)$ of the abelian surface, so $\dim P=1$. In general, when $h(X)=0$, \hyperlink{thm1.1}{Theorem 1.1} distinguishes $d=0$ from $d=1$ by this same cokernel.

A second difference concerns vanishing cycles. For a threefold, a single canonical component can have a node with nontrivial monodromy on the smoothing. In that case the dual complex of the minimal fibre is a point although a Jordan block can have length two. The formula based on the weight of low-slope roots avoids identifying this contribution with an intersection of minimal components.

\subsection{Potential reduction}

For abelian varieties toric rank zero after semistable extension is equivalent to potential good reduction by [\hyperlink{refST}{ST}]. In dimension three Theorem~\ref{abx:criterion} identifies this with potential plt reduction. In the K3 case Theorem~\ref{k3x:criterion} gives the corresponding equivalence under the stated model assumptions. In relative dimension three the extra coherent test is visible in \hyperlink{eq27}{(27)}. None of these numerical invariants detects descent of a chosen model. For the separate Weyl-group obstruction for K3 surfaces see [\hyperlink{refCLL}{CLL}].

\clearpage

\section{Weil--Deligne parameters and the two outer maps}

\hyperlink{thm1.1}{Theorem 1.1} and \hyperlink{thm1.2}{Theorem 1.2} give two ways to study the Weil--Deligne parameter. The two outer powers of monodromy leave a coherent test in dimensions zero and one. Frobenius also singles out the part of slope below one. Whenever this part is nonzero its Weil weight determines the dimension of the dual complex. We explain when its position in the images of the powers of monodromy recovers the same dimension.

\subsection{Conventions and the two outer maps}

Let $X$ be a smooth projective threefold over a working field $K$ on which a split projective strictly semistable model is given. Write $k$ for its finite residue field, $q=\#k$ and $V=H^3_{\mathrm{\acute et}}(X_{\bar K},\mathbf Q_\ell)$, with $\ell\ne p$. The Weil--Deligne representation attached to $V$ has trivial finite inertia part over this field. Denote its geometric Frobenius by $\Phi$. In the convention where $\mathbf Q_\ell(-1)$ has Frobenius $q$, we have
\[
\fitformula{\Phi N\Phi^{-1}=q^{-1}N,\qquad N^i:G_{3+i}\longrightarrow G_{3-i}(-i),\qquad G_j=\operatorname{Gr}^W_jV=E_2^{3-j,j}.}
\]
When computing kernels and images as vector spaces we suppress Tate twists. The weights here come from the strata of the original model in \hyperlink{eq6}{(6)}. The first page in row $j$ is pure of weight $j$. Thus every differential $d_r$ with $r\geq 2$ vanishes, since its target has weight $j-r+1$. This construction of $G_j$ precedes any identification of $W$ with the monodromy filtration.

\begin{proposition}[outer isomorphisms]\hypertarget{thmB.1}{}\label{thm:B.1}
For a smooth projective threefold with the above strictly semistable model, the two maps
\[
\hypertarget{eqB.1}{}\fitformula{N^3:G_6\xrightarrow{\ \sim\ }G_0(-3),\qquad N^2:G_5\xrightarrow{\ \sim\ }G_1(-2)}\tag{B.1}
\]
are isomorphisms. No hypothesis on the Picard numbers of the threefold components is needed.

\end{proposition}

\begin{proof}

We spell out the argument of Rapoport and Zink [\hyperlink{refRZ}{RZ}, Sections 2.10 and 2.13], as applied to threefolds in Ito [\hyperlink{refItoWM}{ItoWM}, Section 4]. In this proof only, write $A,B,C,D$ for the disjoint unions of the single, double, triple and quadruple strata, respectively. Write $H^a$ for geometric $\ell$-adic cohomology. Choose a common ordering of the components for the restriction and Gysin signs. At the two ends used for $N^i$ the map on the first page is the identity on the common stratum summand, up to the common twist. The maps leaving the left end and entering the right end are adjoint by the projection formula.

For $i=3$ let $\partial:H^0(C)\to H^0(D)$ be alternating restriction. The right end is $\operatorname{coker}\partial$. At the left end, after twisting by $(3)$, the outgoing map identifies with $\partial^{\mathrm t}$ by the trace pairings on the connected curves and points. There is no incoming term there. Consequently $N^3$ up to twist is
\[
\fitformula{\ker\partial^{\mathrm t}\longrightarrow H^0(D)/\operatorname{im}\partial,\qquad x\longmapsto[x].}
\]
In the component bases $\partial$ is an integer matrix. On the rational vector space with basis the points of $D$, the standard dot product restricts nondegenerately to its rational column space, by positivity over $\mathbf R$. This direct sum decomposition over $\mathbf Q$ remains a direct sum after tensoring with $\mathbf Q_\ell$. It gives the claimed isomorphism, including the case $D=\varnothing$.

For $i=2$, put $L=H^1(C)$ and $J=\operatorname{im}(H^1(B)\to L)$ with the alternating restriction map. The outer ends of rows five and one have no further terms, since $H^1(D)=0$. The outgoing map in row five is the signed Gysin map from $H^1(C)(-2)$ to $H^3(B)(-1)$. Its kernel, after twisting by $(2)$, is the orthogonal complement of $J$ for the direct sum of the alternating curve pairings. Thus the map to be studied is
\[
\fitformula{J^\perp\longrightarrow L/J,\qquad x\longmapsto[x].}
\]
To see that $J$ is nondegenerate, over $\bar k$ form the homomorphism of abelian varieties
\[
\fitformula{\prod_{B_i}\operatorname{Pic}^0(B_i)_{\mathrm{red}} \longrightarrow \prod_{C_j}\operatorname{Pic}^0(C_j)}
\]
given by the same signed restrictions of line bundles. The Kummer sequence identifies $J(1)$ with the rational Tate module of the image abelian subvariety. Indeed passage from the source modulo the connected reduced kernel to the image is an isogeny, and finite kernels disappear on rational Tate modules. The product of the canonical principal polarizations of the Jacobians induces the curve pairing up to a common sign and twist. Restriction of its ample line bundle to the image is ample, so the induced alternating pairing there is nondegenerate. Hence $L=J\oplus J^\perp$, as required.

\end{proof}

\subsection{The reduction test without the middle isomorphism}

From now on assume the hypotheses of Section 1.2. In particular $p>5$, $X$ is geometrically integral and $\omega_X\simeq\mathcal O_X$. Let $d$ be the dimension of the dual complex of the final geometric fibre of the sequence (M) of Section 2.2. The cokernel $P$ of the coherent restriction map $\rho_0$ in \hyperlink{eq1}{(1)} is computed on the original model. We impose no irregularity condition except where explicitly stated.

\begin{corollary}\hypertarget{thmB.2}{}\label{thm:B.2}
With the conventions of \hyperlink{eqB.1}{(B.1)}, the dimensions of the images of the two outer powers satisfy
\[
\hypertarget{eqB.2}{}\fitformula{\bigl(\operatorname{rank} N^3,\operatorname{rank}N^2\bigr)=\begin{cases}(1,2)& d=3,\\ (0,2)&d=2,\\ (0,0)&d\le1.\end{cases}}\tag{B.2}
\]

Thus a dual complex of dimension three gives one Jordan block of length four. Dimension two gives two blocks of length three and no longer block. There may be additional blocks of length at most two.
\end{corollary}

\begin{proof}

If $d=3$, the extreme weight quotients are one-dimensional and $G_1=G_5=0$. A single block of length four is forced by \hyperlink{eqB.1}{(B.1)}. In the splitting by generalized Frobenius eigenspaces, $N^2$ can only go from weight six to two and from weight four to zero. Each map has rank at most one and the block already contributes two to the total rank. For $d=2$, weights zero and six vanish and $N^2$ can only act from weight five to weight one. Its rank there is two by \hyperlink{eqB.1}{(B.1)} and \hyperlink{thm1.1}{Theorem 1.1}. If $d\le1$, all weights lie between two and four, so the square vanishes. A block of length $b$ contributes $\max(0,b-j)$ to the rank of $N^j$, proving the statements about lengths.

\end{proof}

The preceding calculation uses no middle isomorphism. To deduce from $N=0$ that all of $V$ has weight three, one still needs control of
\[
\hypertarget{eqB.3}{}\fitformula{N:G_4\longrightarrow G_2(-1).}\tag{B.3}
\]
Indeed \hyperlink{eqB.1}{(B.1)} eliminates weights $0,1,5,6$ when $N=0$. Surjectivity in \hyperlink{eqB.3}{(B.3)} then eliminates weight two, and duality eliminates weight four. Conversely, in this zero-monodromy situation, purity implies that \hyperlink{eqB.3}{(B.3)} is an isomorphism between zero spaces. In the two-component example of \hyperlink{thm8.9}{Proposition 8.9} the defect in \hyperlink{eqB.3}{(B.3)} is measured exactly by $U_S\cap U_S^\perp$.

\subsection{The Weil--Deligne representation of a plt degeneration}

\begin{proposition}\hypertarget{thmB.3}{}\label{thm:B.3}
Suppose in addition that $X$ has potential plt reduction. Write $a=\dim G_2$ and $r=\operatorname{rank}N$. After a suitable finite unramified extension of the working field, denote the new residue cardinality again by $q$ and restrict all representations to this field. Define a two-dimensional Weil--Deligne block $T_q$ with unramified Weil action by
\[
\fitformula{\Phi e_4=q^2e_4,\qquad \Phi e_2=q e_2,\qquad Ne_4=e_2,\qquad Ne_2=0 .}
\]

Then, with zero monodromy on the one-dimensional summands, we have
\[
\hypertarget{eqB.4}{}\fitformula{\begin{aligned} \operatorname{WD}(V)^{\mathrm{F\text{-}ss}} &\simeq G_3^{\mathrm{ss}}\oplus T_q^{\oplus r}\\ &\quad\oplus \bigl(\mathbf Q_\ell(-2)\oplus\mathbf Q_\ell(-1)\bigr)^{\oplus(a-r)} . \end{aligned}}\tag{B.4}
\]
The last summand vanishes precisely when \hyperlink{eqB.3}{(B.3)} is an isomorphism. In particular it vanishes under weight--monodromy.
\end{proposition}

\begin{proof}

By \hyperlink{thm8.7}{Corollary 8.7}, $N^2=0$ and each Frobenius root on $G_2(1)$ is a root of unity. In fact it suffices to know this after a finite extension, since the new roots are powers of the old ones. We may therefore take an unramified extension of degree divisible by all their orders. Duality then gives $G_4^{\mathrm{ss}}\simeq\mathbf Q_\ell(-2)^a$ and $G_2^{\mathrm{ss}}\simeq\mathbf Q_\ell(-1)^a$. The distinct weights give disjoint Frobenius spectra. Thus the generalized eigenspaces grouped by weight split the filtration as Frobenius spaces. The relation $\Phi N=q^{-1}N\Phi$ takes a generalized $\alpha$-eigenspace into the generalized $\alpha/q$-eigenspace. This relation remains true for the semisimple part of $\Phi$. Since only weights two, three and four occur, $N$ can act only from weight four to weight two. Choose a basis of its kernel there, complete it to a basis of weight four, and use the images of the additional vectors as the first $r$ basis vectors of weight two. Completing this last basis gives \hyperlink{eqB.4}{(B.4)}.

\end{proof}

Frobenius semisimplification in \hyperlink{eqB.4}{(B.4)} retains $N$. In particular a block $T_q$ describes infinite unipotent inertia in the original $\ell$-adic representation. The geometric bound supplied by plt reduction is $N^2=0$. A nonzero $N$ is compatible with a single component, since a singularity of that component can contribute a vanishing cycle. Even if $N=0$, the pure weight-three term may carry information lost on contraction, as displayed by \hyperlink{eq35}{(35)}.

\subsection{The position of the low-slope part}

Fix embeddings of the algebraic numbers into $\overline{\mathbf Q}_\ell$ and $\overline{\mathbf Q}_p$. For a geometric Frobenius root $\alpha$ use the slope $\lambda(\alpha)=v_p(\alpha)/v_p(q)$. In $V_{\overline\ell}=V\otimes_{\mathbf Q_\ell}\overline{\mathbf Q}_\ell$ let $L_{<1}$ be the sum of the generalized eigenspaces with $\lambda(\alpha)<1$. This notation depends on the embeddings. Its dimension is $h$ by definition. By \hyperlink{thm8.3}{Lemma 8.3}, the roots on $L_{<1}$ and $D_{<1}$ agree with multiplicities after taking a common positive power. Thus their slopes and weights agree with multiplicities over $K$. We use only this last comparison.

\begin{proposition}\hypertarget{thmB.4}{}\label{thm:B.4}
Assume $h>0$. All the roots on $L_{<1}$ have one Weil weight $w$, and
\[
\hypertarget{eqB.5}{}\fitformula{d=3-w,\qquad X\ \text{has potential plt reduction}\ \Longleftrightarrow\ w=3.}\tag{B.5}
\]

These statements do not require \hyperlink{eqB.3}{(B.3)}. If \hyperlink{eqB.3}{(B.3)} is an isomorphism, then in addition
\[
\hypertarget{eqB.6}{}\fitformula{\begin{aligned} L_{<1}&\subseteq\ker N\cap\operatorname{im}N^d,\\ L_{<1}&\cap\operatorname{im}N^{d+1}=0,\qquad d=\max\{j\geq0:L_{<1}\subseteq\operatorname{im}N^j\}. \end{aligned}}\tag{B.6}
\]
Here $N^0$ is the identity. For $d=0,2,3$ the conclusions in \hyperlink{eqB.6}{(B.6)} hold without the middle isomorphism.
\end{proposition}

\begin{proof}

Equation \hyperlink{eqB.5}{(B.5)} follows from \hyperlink{thm1.2}{Theorem 1.2} and Lemmas 3.1--3.3. All the Frobenius roots in \hyperlink{eq6}{(6)} are algebraic integers, since the strata are smooth proper and all twists on that first page are nonpositive. Thus all slopes on $V$ are nonnegative. As $N$ lowers slopes by one, $L_{<1}\subseteq\ker N$.

Write $V[j]$ for the sum of the generalized eigenspaces of weight $j$. Projection to the weight quotient identifies $V[j]$ with $G_j\otimes\overline{\mathbf Q}_\ell$. Since $L_{<1}\subseteq V[3-d]$, surjectivity of $N^d$ from $V[3+d]$ onto $V[3-d]$ suffices for the first line of \hyperlink{eqB.6}{(B.6)}. For $d=0$ this is the identity. For $d=2,3$ it is \hyperlink{eqB.1}{(B.1)}. For $d=1$ it suffices that the image of \hyperlink{eqB.3}{(B.3)} contain the low-slope part of the target, with the twist removed. For the second line, an image under $N^{d+1}$ of weight $3-d$ could come only from weight $5+d$. That weight is absent for $d=2,3$ by the range of \hyperlink{eq6}{(6)}, and for $d=0,1$ by \hyperlink{thm1.1}{Theorem 1.1} and duality. The maximum follows since the images form a decreasing filtration and $L_{<1}$ is nonzero.

\end{proof}

Equivalently, the low-slope space injects into
\[
\fitformula{\frac{\ker N\cap\operatorname{im}N^d} {\ker N\cap\operatorname{im}N^{d+1}}.}
\]
In a Jordan basis this quotient records the bottom vectors of the blocks of size exactly $d+1$. In particular the number of such blocks is at least $h$ under \hyperlink{eqB.6}{(B.6)}. Other blocks may be longer. This explains why the largest Jordan block alone need not recover the dimension of the geometric dual complex.

\subsection{What remains when the low-slope part vanishes}

If $h=0$, \hyperlink{thm1.2}{Theorem 1.2} leaves $d=0$ and $d=1$. By \hyperlink{eq27}{(27)}, the coherent cokernel $P$ distinguishes the two cases. The spectral test \hyperlink{eqB.5}{(B.5)} has no input here. This gives neither a pair of distinct reduction types with identical full Weil--Deligne parameters nor a proof that the full parameter distinguishes them.

Suppose for this paragraph that $H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0$. If $d=1$, the final dual complex is a path and \hyperlink{eq25}{(25)} shows that $H^2$ of the common resolved double surface $\Sigma$ has no slopes below one. By duality all its slopes are one. Thus the supersingular alternative of \hyperlink{thm1.4}{Theorem 1.4} follows here from $h=0$ without assuming (W). For both dimensions in this strict case, \hyperlink{eq26}{(26)} gives $T^{0,2}(B)-T^{0,2}(A)=\dim P$, and \hyperlink{eq28}{(28)} gives $\#F_k(k_n)\equiv1\pmod{q^n}$.

For arbitrary irregularity the traces in degrees one and two in \hyperlink{eq28}{(28)} can contribute even when $h=0$. For example, in the product in Section A.4 the Tate curve has split fibre of type $I_m$. The polygon has $m(q^n+1)-m=mq^n$ points over $k_n$, so the point count of the product fibre is divisible by $q^n$ for every $n$.

Finally suppose $N=0$. By \hyperlink{eqB.1}{(B.1)} and duality only weights two, three and four can remain. If \hyperlink{eqB.3}{(B.3)} is an isomorphism, only weight three remains. For the implication $h>0\Rightarrow d=0$ it suffices that $G_2$ have no root of slope below one, since \hyperlink{thm8.3}{Lemma 8.3} excludes such roots in weight four. Every root below slope one must then have weight three, and \hyperlink{eqB.5}{(B.5)} applies. Under this weaker hypothesis a failure of potential plt reduction would require both $h=0$ and $\dim P=1$. Without it, a root below slope one in weight two must also be considered.

\clearpage

\section{A nodal quintic and the contribution of vanishing cycles}

The geometric condition that the minimum is a point allows vanishing cycles supported at singularities of the unique component. We give a quintic for which exactly one such cycle contributes to the monodromy rank. The calculation also explains which global restriction map enters when the special fibre has several nodes. Throughout this appendix $\ell\ne p$, cohomology is geometric with coefficients in $\mathbf Q_\ell$, and $G_j=\operatorname{Gr}^W_jH^3(X_{\bar K})$.

\subsection{An explicit smoothing over an unramified field}

\begin{proposition}\hypertarget{thmC.1}{}\label{thm:C.1}
For every prime $p>5$ there is a finite unramified extension $K/\mathbf Q_p$ and a smooth quintic $X\subset\mathbf P^4_K$ with a projective plt model whose special fibre has just one ordinary double point. For every $\ell\ne p$,
\[
\fitformula{N_\ell^2=0,\qquad \operatorname{rank}N_\ell=1,\qquad (\dim G_2,\dim G_3,\dim G_4)=(1,202,1).}
\]

All the other weights in degree three vanish. In particular $X$ does not acquire smooth proper reduction over any finite extension.
\end{proposition}

\textbf{Construction.} Put $k_0=\mathbf F_p(\mu_3)$ and let $k/k_0$ have degree seven. Choose $u\in k$ of degree seven over $k_0$, put $R=W(k)$, $K=\operatorname{Frac}R$, $\pi=p$, and take $a_i=[u]^{i-1}$ for $1\le i\le4$, where brackets denote the Teichmüller lift. In $\mathbf P^4_R$ take the hypersurface
\[
\hypertarget{eqC.1}{}\fitformula{\mathcal X:\quad x_0^3\sum_{i=1}^4x_i^2-\frac{2}{5}\sum_{i=1}^4 a_i^{-3}x_i^5 +\pi x_0^5=0.}\tag{C.1}
\]
It is flat since its equation remains a nonzero divisor modulo $\pi$. Write $X=\mathcal X_K$, $Y=\mathcal X_k$ and $P=[1:0:0:0:0]$.

On $x_0=1$, with coordinates $z_i=x_i/x_0$, write the equation as $f(z)+\pi=0$. In either fibre the critical point conditions are
\[
\fitformula{2z_i(1-z_i^3/a_i^3)=0\quad(1\le i\le4).}
\]
For the subset $I$ of nonzero coordinates, write $z_i=a_i\zeta_i$ with $\zeta_i^3=1$. At such a point
\[
\fitformula{f(z)=\frac35\sum_{i\in I}a_i^2\zeta_i^2.}
\]
If $I$ is nonempty its reduction is a nonzero polynomial in $u$ of degree at most six with coefficients in $k_0$. Its value cannot vanish. In characteristic zero the corresponding critical value is therefore a unit. For $I$ empty the value of $f$ is zero, so this point lies only on the special hypersurface. At $x_0=0$ the four partial derivatives in the other coordinates are $-2a_i^{-3}x_i^4$ and cannot vanish simultaneously. Thus $X$ is smooth and $Y$ has precisely the singular point $P$. Its quadratic term is $\sum z_i^2$, which is nondegenerate. The fibre $Y$ is geometrically integral since two distinct hypersurface components in projective four-space would meet in dimension at least two, and a repeated component would give a positive-dimensional singular locus as well.

Adjunction gives $\omega_{\mathcal X/R}\simeq\mathcal O_{\mathcal X}$. The hypersurface sequence on $\mathbf P^4_K$ gives $H^0(X,\mathcal O_X)=K$ and $H^1(X,\mathcal O_X)= H^2(X,\mathcal O_X)=0$, also after extending the field. Hence $X$ is a strict Calabi--Yau threefold. At $P$ the term $\pi$ has order one in the regular ambient local ring, so the total space is regular there. Elsewhere regularity follows from smoothness over $R$.

\textbf{The plt assertion.} Blow up the closed point $P$ of the regular four-dimensional total space. Write $b$ for this blowup, $E'$ for its exceptional divisor and $\widetilde Y$ for the strict transform. The tangent cone of $Y$ in the four parameters $z_i$ is a smooth projective quadric surface. Consequently $\widetilde Y$ is smooth and meets $E'$ transversally. The canonical coefficient of $E'$ is three, while the order of the special fibre is two. Thus
\[
\fitformula{K_{\widetilde{\mathcal X}/R}+\widetilde Y =b^*(K_{\mathcal X/R}+Y)+(3-2)E'.}
\]
This log resolution has just one coefficient-one strict transform and positive exceptional discrepancy. It proves that $(\mathcal X,Y)$ is plt. In particular the original model already has the required singular reduction.

\subsection{The two components after ramified base change}

To compute inertia, set $R'=R[t]/(t^2-\pi)$ and blow up the singular point of $\mathcal X_{R'}$. Denote the result by $\mathcal W$. This blowup is different from the one used for the discrepancy calculation above. The tangent cone of $\mathcal X_{R'}$ is now given by the quadratic form in five variables
\[
\fitformula{t^2+z_1^2+z_2^2+z_3^2+z_4^2.}
\]
Its projectivization is a smooth quadric threefold $Q$. The strict transform of $Y$ is $A=\operatorname{Bl}_P Y$. Their intersection $B$ is the hyperplane section of $Q$ given by the vanishing of the homogeneous $t$-coordinate.

Here are the local equations verifying strict semistability. In the $z_j$-chart write $z_j=s$, $z_i=s y_i$ for $i\ne j$, $y_j=1$ and $t=sv$. The equations are
\[
\fitformula{sv=t,\qquad v^2+\sum_{i=1}^4 y_i^2-\frac25s^3\sum_{i=1}^4a_i^{-3}y_i^5=0.}
\]
At $s=v=0$ some $y_i$ with $i\ne j$ is nonzero. Its partial derivative in the second equation is a unit. Eliminating that variable étale locally leaves $sv=t$ with two free parameters. At $s=0$, $v\ne0$ one can solve for $s$ and then use the derivative in $v$. In the $t$-chart the substitution $z_i=t y_i$ gives
\[
\fitformula{1+\sum y_i^2-\frac25 t^3\sum a_i^{-3}y_i^5=0,}
\]
smooth along $t=0$. Away from the centre the original morphism was smooth. Hence the special fibre of $\mathcal W$ is reduced with components $A,Q$ and double surface $B$.

Let $\Omega$ generate $\omega_{\mathcal X/R}$. In the regular five-dimensional ambient space over $R'$ the blowup of the closed point has canonical coefficient four. The hypersurface has multiplicity two. Adjunction therefore gives
\[
\fitformula{\operatorname{div}_{\mathcal W}(\Omega)=2Q,\qquad (\nu_A,\nu_Q)=(0,2).}
\]
The full dual complex is an interval and the minimum consists of its $A$-vertex alone. In particular the change of model has separated a contribution that the minimum itself does not record.

\subsection{The restriction image and the lost ruling}

We now work over $\bar k$. Put $Z=\operatorname{Bl}_P\mathbf P^4$, write $H$ for the pullback of a hyperplane and $E$ for the exceptional divisor of $Z$. Then $A$ is a smooth member of $|5H-2E|$. The graph of projection from $P$ embeds $Z$ in $\mathbf P^4\times\mathbf P^3$, and the two hyperplane classes pull back to $H$ and $H-E$. Thus $5H-2E=3H+2(H-E)$ is very ample. Weak Lefschetz and the blowup formula give
\[
\fitformula{H^2(A)(1)=\mathbf Q_\ell H|_A\oplus\mathbf Q_\ell E|_A.}
\]
Identify $B$ with $\mathbf P^1\times\mathbf P^1$ and let $l_1,l_2$ be its two ruling classes. They satisfy $l_1^2=l_2^2=0$ and $l_1l_2=1$. The class $H$ restricts to zero since $B$ lies over $P$. The restriction of $E$ is $-(l_1+l_2)$ because the normal bundle of $E$ in $Z$ is $\mathcal O_E(-1)$. On the other component, $H^2(Q)(1)$ is generated by the hyperplane class restricting to $l_1+l_2$. The signed restriction image is therefore
\[
\fitformula{R_B=\mathbf Q_\ell(l_1+l_2)\subset H^2(B)(1),\qquad R_B^\perp=\mathbf Q_\ell(l_1-l_2).}
\]
In the weight spectral sequence of Section 4 only columns $-1,0,1$ occur. In total degree three the weight-four term is the kernel of signed Gysin from $H^2(B)(-1)$ to $H^4(A)\oplus H^4(Q)$. The weight-two term is the cokernel of signed restriction from $H^2(A)\oplus H^2(Q)$ to $H^2(B)$. The projection formula identifies the former kernel, after twist, with $R_B^\perp$. On the first page monodromy is the identity on the two copies of the double-surface term. Thus, as in \hyperlink{thm8.9}{Proposition 8.9}, the graded map with twists displayed is
\[
\fitformula{N_\ell:G_4(2)\longrightarrow G_2(1),\qquad R_B^\perp\longrightarrow H^2(B)(1)/R_B,\quad x\longmapsto[x].}
\]
The class $l_1-l_2$ survives in the quotient because its square is $-2$ and it is orthogonal to $R_B$. The map has rank one. Monodromy lowers weights by two, so it kills $W_3$ and lands in $W_2$. Its rank on the whole cohomology is therefore one and its square vanishes. No general weight--monodromy assumption enters this calculation.

For completeness, $b_3(X)=204$. Indeed weak Lefschetz and duality give $b_1=b_5=0$ and $b_2=b_4=1$. The coefficient of $H^3$ in $(1+H)^5/(1+5H)$ is $-40$, so the Euler characteristic of the smooth quintic is $-40\cdot5=-200=4-b_3$. Since the outside weights each have dimension one, $\dim G_3=202$. A finite extension preserves the rank of the logarithm of inertia. Smooth proper base change would force this logarithm to vanish after an extension admitting a smooth proper model. This completes the proof of \hyperlink{thmC.1}{Proposition C.1}. \qed

\subsection{Several nodes and the global relations}

\begin{proposition}\hypertarget{thmC.2}{}\label{thm:C.2}
Suppose a projective strictly semistable threefold model has a central smooth component $A$ and $r$ mutually disjoint smooth quadric threefolds $Q_i$. Suppose $B_i=A\cap Q_i$ is a smooth hyperplane section in $Q_i$ and there are no other components or intersections. These hypotheses hold after the same quadratic base change and blowups for disjoint nodes with the local smoothing in \hyperlink{eqC.1}{(C.1)}. Write
\[
\fitformula{M=\bigoplus_{i=1}^r H^2(B_i)(1),\qquad e_i=l_{i,1}+l_{i,2},\quad f_i=l_{i,1}-l_{i,2},}
\]
where the classes on each $B_i$ are the two rulings over $\bar k$. Set $M^+=\bigoplus_i\mathbf Q_\ell e_i$, $M^-=\bigoplus_i\mathbf Q_\ell f_i$. Let $J$ be the image of
\[
\fitformula{H^2(A)(1)\longrightarrow M \xrightarrow{\operatorname{pr}_{M^-}}M^-.}
\]

With orthogonal complement taken inside $M^-$, one has
\[
\hypertarget{eqC.2}{}\fitformula{\operatorname{rank}N_\ell =r-\dim J-\dim(J\cap J^\perp).}\tag{C.2}
\]
If $J$ is defined over $\mathbf Q$ in the indicated basis, the last term vanishes. This rationality holds in particular if the image is generated by restrictions of divisor classes.
\end{proposition}

\begin{proof}

Each $Q_i$ contributes the direction $e_i$ independently. Consequently the entire restriction image in $M$ equals $M^+\oplus J$, since one can subtract the $M^+$ coordinate of any restriction from $A$. The two summands $M^\pm$ are orthogonal and their matrices are $2I_r$ and $-2I_r$, respectively. Applying the preceding three-column calculation to the disjoint union of the $B_i$ yields the map $J^\perp\to M^-/J$. Its kernel is $J^\perp\cap J$, which proves \hyperlink{eqC.2}{(C.2)}. For rational $J$ the form on a rational basis has nonsingular Gram matrix by negative definiteness over $\mathbf R$. Its determinant remains nonzero over $\mathbf Q_\ell$. Divisor classes have rational coordinates by intersection with the two rulings. Without a rational structure, definiteness over $\mathbf R$ alone gives no argument for an arbitrary $\mathbf Q_\ell$-subspace.

\end{proof}

The distinction from the double octic in Section 11 is now explicit. In \hyperlink{eqC.1}{(C.1)} a difference of ruling classes contributes to weights two and four and carries nonzero monodromy. In the double octic, the term $H^1(E)(-1)$ of \hyperlink{eq35}{(35)} has weight three and survives despite zero monodromy. Both models have a unique minimum. The extra cohomology in these two calculations occupies different weights.

\clearpage\phantomsection
\end{document}